\ifdefined\pdftrailerid\pdftrailerid{}\pdfinfoomitdate=1\fi
\documentclass[11pt,a4paper]{amsart}
\usepackage{graphicx}
\usepackage{xcolor}
\usepackage[textwidth=158mm,textheight=243mm,centering]{geometry}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,microtype}
\usepackage{amsmath,amssymb,amsthm,mathtools,mathrsfs}
\usepackage{enumitem,booktabs,tabularx,array,longtable,xurl,needspace,float}
\usepackage{tikz,tikz-cd}
\usetikzlibrary{arrows.meta,positioning,calc,decorations.pathreplacing,fit}
\definecolor{inkblue}{HTML}{20384A}
\definecolor{teal}{HTML}{147D85}
\definecolor{warm}{HTML}{A6641C}
\definecolor{softblue}{HTML}{EFF4F7}
\definecolor{softwarm}{HTML}{FBF3E7}
\usepackage[colorlinks=true,linkcolor=inkblue,citecolor=teal,urlcolor=teal]{hyperref}

\setlist{itemsep=3pt,topsep=5pt,leftmargin=2.2em}
\allowdisplaybreaks[2]
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{maintheorem}{Theorem}

\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}

\newcommand{\GL}{\operatorname{GL}}
\newcommand{\SL}{\operatorname{SL}}
\newcommand{\Spec}{\operatorname{Spec}}
\newcommand{\Frac}{\operatorname{Frac}}

\newcommand{\Gr}{\operatorname{Gr}}

\newcommand{\rank}{\operatorname{rank}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\sgn}{\operatorname{sgn}}

\numberwithin{equation}{section}

\definecolor{JournalInk}{RGB}{24,58,96}
\hypersetup{colorlinks=true,linkcolor=JournalInk,citecolor=JournalInk,urlcolor=JournalInk,
 pdfauthor={Eren Ercan},pdftitle={Alternating tensor restrictions, normalization and generator degrees},bookmarksnumbered=true,bookmarksdepth=2}
\microtypesetup{expansion=false}
\allowdisplaybreaks[2]
\theoremstyle{definition}
\newtheorem{researchquestion}{Question}
\title[Normalization of alternating tensor images]{Alternating tensor restrictions, normalization and generator degrees}
\author{Eren Ercan}
\email{eren321@gmail.com}
\date{}
\newcounter{division}[part]
\renewcommand{\thedivision}{\arabic{part}\Alph{division}}

\newcommand{\divisionheading}[1]{\refstepcounter{division}\par\bigskip
\begin{center}\large\scshape \thedivision.\enspace #1\end{center}\nobreak}
\begin{document}

\begin{abstract}
We classify the normal restriction varieties of the alternating tensor and determine their normalizations over every field. After contracting one-dimensional factors, normality holds exactly in orders at most two and in binary order three. The normalization is a balanced Pl\"ucker algebra in nonbinary formats and a symplectic-complement fixed ring in binary formats, including in characteristic two. Explicit split fibres have $(n-1)!$ and $(n-1)!/2$ branches, respectively, in the stated ranges. We compute the divisor and canonical invariants, reconstruct tensors on the full-flattening open and determine every reduced flattening-rank locus. In characteristic two the binary normalization is factorial and quasi-Gorenstein with unbounded Cohen--Macaulay defect. A cubic detects nonseminormality over every field as soon as three widths are at least three. In square format, for $d=\lceil n/2\rceil$ we exhibit at least $\binom{n+d-1}{d}^n$ necessary generators of degree $d$. In characteristic zero we obtain multiple Rota arrangements for every $k\ge d$. In square rank six, at least $437\,760\,000\,000$ independent additional cubic generators are necessary over every field. We give integral conductor bounds and identify the spinor quotient of the trace ideal in characteristic two. The invariant quotients are lines or plane cusps in $390$ of the first $400$ ranks. The same counts prove Rota's basis conjecture for all regular matroids through rank $123$.
\end{abstract}
\maketitle
\tableofcontents
\part{Normalization of alternating tensor images}\label{book182}
\begingroup

{\small}
\divisionheading{Normalization and arithmetic}\label{c182-divisionA}
\begingroup

\section{Introduction}
\label{c182-sec:introduction}

Let $K$ be a field, let $E_i=K^{m_i}$ with every $m_i>0$, and
let $X_{n,\mathbf m}$ be the variety of tensors
\[
 t(x_1,\ldots,x_n)=\det(A_1x_1,\ldots,A_nx_n),
 \qquad A_i:E_i\longrightarrow K^n.
\]
The image is geometrically closed, so every geometric point of this
variety is an actual determinant restriction. Its coordinate ring
$R=R_{n,\mathbf m}$ is generated by the mixed minors, which select
one original column from each matrix block. For $m_i\ge n$ this
variety is the orbit closure of the alternating $n$-tensor in the
specified local dimensions. Allowing smaller widths includes the
principal-minor varieties and their higher-dimensional analogues.

Write $P=P_{n,\mathbf m}$ for the Pl\"ucker algebra of all maximal
minors of the concatenated matrix. Its multigrading records the
original matrix blocks. The balanced algebra is
\[
 B=B_{n,\mathbf m}=\bigoplus_{q\ge0}P_{(q,\ldots,q)}.
\]
The displayed summand has degree $q$; in particular every original
mixed minor has degree one. The finite map defined by $R\subseteq B$
retains products of all maximal minors with equal total degree in
each original owner. We determine when this finite map is the
normalization, identify the exceptional quadratic cover, and compute
fibres where the number of branches grows factorially with $n$.

These are the original rings governing determinant identities for
Rota's basis problem. In square format, a homogeneous identity
$D_n^k\in R$, where $D_n=\prod_i\det A_i$, expresses a power of
the product of the original basis determinants in products of
transversal determinants. Taking the original column multidegree
forces each labelled column to occur exactly $k$ times. Evaluation
on bases therefore produces a balanced $k$-fold arrangement of
transversal bases. The geometric results below determine the
normalization, singularities and canonical modules of these same
rings, while the final invariant-degree theorems retain the exact
arrangement consequences.

\subsection{Normalization and normality in every format}

\begin{maintheorem}\label{entry1}\label{orig182-1}\label{c182-main:normalization}
The determinant-restriction image is geometrically closed in every
positive format, over every field. If $n\ge3$ and every $m_i\ge2$,
then
\[
 \dim R=n\sum_i m_i-n^2-n+2,\qquad
 \overline R=
 \begin{cases}
 B,&\text{if at least one }m_i\ge3,\\
 B^{\langle\tau\rangle},&\text{if every }m_i=2.
 \end{cases}
\]
In the binary case $\tau$ is an explicit integral involution induced
by symplectic orthogonal complementation on the Pl\"ucker cone;
it fixes every mixed minor, and
$[\operatorname{Frac}B:\operatorname{Frac}R]=2$ is separable,
including in characteristic two.

For an arbitrary positive format, remove the widths equal to one
and let $k$ be the number of remaining widths. The original variety
is normal exactly when $k\le2$, or when $k=3$ and the remaining
format is $(2,2,2)$. Contraction of the width-one columns reduces
its normalization to the displayed formulas in order $k$.
Every positive-format determinant-restriction variety, and hence
its normalization, is rational over its ground field.
\end{maintheorem}

Finiteness comes from Rado's independent-transversal criterion.
If all mixed minors vanish, some collection of column spans has
dimension smaller than the number of owners. Every product of
arbitrary maximal minors balanced in those owners must then vanish.
This identifies the homogeneous nullcones and gives a finite normal
cover. The same argument works for every positive maximal-minor
profile, including nonprimitive profiles in positive characteristic.

On a chart where the first original columns form a basis, put these
columns in the identity matrix and write the second columns as a
matrix $C$. The binary tensor coefficients are its principal minors.
The involution is $C\mapsto C^{\mathsf T}$ on this chart and has an
explicit signed linear extension to every original Pl\"ucker coordinate.
One additional generic column removes this ambiguity: the two full
cofactor images for $C$ and $C^{\mathsf T}$ intersect in precisely
the span supplied by the first two columns. The finite field extension
is already separable, so this exclusion proves birationality in every
nonbinary format. These arguments determine the integral closure of
the whole image ring, including its boundary.

The third-column equations also give rational reconstruction on an
explicit nonempty open, using
$O(n^2+n\sum_i(m_i-2))$ original coefficients and field operations.
Each remaining pair of matrix entries solves a two-by-two linear
system with generically nonzero determinant. This sparse bound
reconstructs a promised determinant restriction; verification against
an arbitrary dense tensor still checks all its coefficients.

\subsection{Exact normalization fibres and local multiplicity}

For $m_i\ge2$, consider the tensor
\[
                         t_n=\prod_i x_{i,1}+\prod_i x_{i,2}.
\]
Its coordinates use the first two original letters of each owner;
every coefficient involving an extra letter is zero.

\begin{maintheorem}\label{entry2}\label{orig182-2}\label{c182-main:factorial-fibres}
For $n\ge3$, the complete normalization fibre at $t_n$ is a reduced
split algebra $K^h$, where
\[
 h=
 \begin{cases}
 (n-1)!,&\text{if some }m_i\ge3,\\
 (n-1)!/2,&\text{if every }m_i=2.
 \end{cases}
\]
Every normalized point is rational and smooth. The variety has
exactly $h$ geometric branches at $t_n$, and
\[
 e(\mathcal O_{X,t_n})
   =\mu_{\mathcal O_{X,t_n}}(\overline R_{t_n})=h,
 \qquad
 \mu_{\mathcal O_{X,t_n}}((\overline R/R)_{t_n})=h-1.
\]
Here $e$ is Hilbert--Samuel multiplicity and $\mu$ denotes the minimal
number of module generators. The same statements hold on the
projective chart at $[t_n]$.
If $c=\sum_i\max(m_i-n+1,0)\ge2$, then also
\[
                    \mu_{\mathcal O_{X,t_n}}(\omega_{X,t_n})=(n-1)!.
\]
In particular this exact canonical-module count holds in every
full-width format $m_i\ge n$.
\end{maintheorem}

The fibre calculation is integral. After fixing the first columns
to the identity, every nonempty proper principal minor of the second
column matrix vanishes, while its determinant is one. Its support is
exactly one directed Hamilton cycle. On each cycle open, consecutive
principal-minor equations eliminate every other entry as ideal
identities, giving one torus of source representations. Primitive
cycle characters remove that torus and leave one reduced point of the
balanced quotient. There are $(n-1)!$ directed cycles. In binary
formats the involution pairs each cycle with its inverse. This action
is free on the entire fibre, so the quotient is finite \emph{\'etale}
there, including in characteristic two. This proves both the exact
scheme structure and the factor of two.

\subsection{Rank loci, reconstruction and the original singularities}

For a tensor $t$, its $i$th flattening is the linear map from $E_i$
to the multilinear forms on the remaining input spaces obtained by
fixing its $i$th argument.

\begin{maintheorem}\label{entry3}\label{orig182-3}\label{c182-main:rank-strata-reconstruction}
Suppose $n\ge3$, every $m_i\ge2$, and
$2\le r_i\le\min(n,m_i)$. The reduced locus $Z_{\mathbf r}$
where every flattening has rank at most $r_i$ is geometrically
irreducible, with
\[
 \operatorname{codim}_{X_{n,\mathbf m}}Z_{\mathbf r}
                  =\sum_i(n-r_i)(m_i-r_i).
\]
Its exact-rank open is nonempty. The Grassmann incidence variety
with fibre $X_{n,\mathbf r}$ maps properly and birationally to
$Z_{\mathbf r}$ and is an isomorphism over that open.
Rank-one factors reduce by contraction to the stated lower-order
formula, giving the dimensions of every flattening-rank locus.

In every positive format, the locus where at least one flattening
has rank $n$ is smooth. Each rational tensor on that locus admits a
deterministic reconstruction over its original field using linear
algebra and determinants. The same calculation recognizes membership
there with polynomial arithmetic complexity in the dense input size.
The matrix parameterization has Zariski-local regular sections on
the entire locus.
\end{maintheorem}

The reconstruction equations keep every original tensor coefficient.
With one full flattening used as the final anchor, the kernel
\[
 \{F:E_i\to K^n:\ t(x_1,\ldots,x_{n-1},Fx_i)=0
                         \text{ as a polynomial}\}
\]
is exactly the line spanned by the $i$th factor map. Strict Rado
inequalities recover its generic image lines, and the resulting
linear system remains valid in characteristic two without division
in a polarization identity. Normalizing these kernel lines regularly
on minor charts produces the local sections and proves smoothness.

\begin{maintheorem}\label{entry4}\label{orig182-4}\label{c182-main:original-depth}
Assume $m_i\ge n\ge3$, and put
\[
 M=\sum_i m_i,\quad d=nM-n^2-n+2,\quad
 c=\sum_i(m_i-n+1).
\]
Let $Z$ be the locus where all flattenings have rank less than $n$.
It is irreducible of codimension $c$. If $n=3$, the singular and
nonnormal loci are exactly $Z$, and the local ring at its generic
point has depth one. If $n\ge4$, the generic point of $Z$ is smooth.
Consequently
\[
 \begin{array}{c|c|c}
  &\text{Serre regularity}&d-\operatorname{depth}R_{R_{>0}}\\ \hline
 n=3&(R_{c-1})&\ge c-1\\
 n\ge4&(R_c)&\ge c
 \end{array}
\]
The original rings are never Cohen--Macaulay or quasi-Gorenstein in
these ranks. Their canonical modules satisfy
\[
 \omega_R\simeq\omega_B,\qquad
 \operatorname{End}_R(\omega_R)=B,\qquad
 \Gamma(X\setminus Z,\mathcal O)=B\supsetneq R.
\]
In arbitrary widths at least two, the weaker regularity
$(R_{c-1})$, depth defect at least $c-1$, and canonical-module
identification hold whenever $c=\sum_i\max(m_i-n+1,0)\ge2$.
\end{maintheorem}

For $n\ge4$, the $(R_c)$, depth-defect, canonical-module and
endomorphism conclusions already hold when every $m_i\ge n-1$
and $c\ge1$, including the boundary case $c=1$.
In order three, the displayed singular-locus classification holds
for every nonbinary format with widths at least two. Moreover, after
contracting width-one factors, the complete Cohen--Macaulay,
quasi-Gorenstein and Gorenstein classification in active order three
consists of $(2,2,2)$ and the permutations of $(3,2,2)$. These are
respectively the ambient eight-dimensional affine space and an
irreducible hypersurface in twelve-dimensional affine space.

The generic point of $Z$ has a core obtained by restricting the
determinant to independent coordinate hyperplanes. Its coefficients
are the derangements. The full stabilizer is a split torus for
$n\ge4$ and has two components in order three. A saturated integral
matching lattice and explicit coefficient equations prove this
statement as a group-scheme calculation in every characteristic.
Smooth quotient charts and a relative-cotangent calculation then
determine the normalization fibre. A reduced singleton fibre gives
local equality of the finite rings by Nakayama's lemma. The depth
bounds follow from $0\to R\to B\to B/R\to0$ and the exact support
codimension.

\subsection{The divisor class group, Cox ring and canonical module}

The next theorem concerns the balanced algebra $B$ in all widths
at least two. In the binary case the normalization of the original
image is its involution-invariant subring, as in Theorem~\ref{c182-main:normalization}.
Write $m_- =\min_i m_i$ and $m_+=\max_i m_i$.

\begin{maintheorem}\label{entry5}\label{orig182-5}\label{c182-main:canonical}
Let $n\ge3$ and every $m_i\ge2$. The algebra $B$ is normal and
Cohen--Macaulay over every field. With
$\Lambda=\{w\in\mathbb Z^n:\sum_iw_i=0\}$,
\[
 \operatorname{Cl}(B)=\operatorname{Cl}(B_{B_{>0}})=\Lambda,
 \qquad \operatorname{Pic}(\operatorname{Spec}B)=0,
 \qquad \operatorname{Cox}(\operatorname{Spec}B)=P.
\]
The class degree of a Pl\"ucker polynomial of block multidegree
$\alpha$ and Pl\"ucker degree $s$ is $\alpha-s\mathbf1$.
The canonical class is $(M-nm_i)_i$, and
\[
 (\omega_B)_q=P_{(q-nm_1,\ldots,q-nm_n)},\qquad
 a(B)=-\max\left\{nm_+,\left\lceil
                 \frac{m_-(M-n)}{m_--1}\right\rceil\right\}.
\]
The ring is $\mathbb Q$-Gorenstein exactly when all widths are equal;
then it is Gorenstein and $\omega_B=B(-nm_1)$. It is never
$\mathbb Q$-factorial at its homogeneous vertex.
It satisfies $(R_{b-1})$, where
\[
 b=\min_{\varnothing\ne J\subsetneq[n]}
           (n-|J|)\left(\sum_{i\in J}m_i-|J|\right)\ge n-1.
\]
For equal widths $m$, one has $b=(n-1)(m-1)$.
Over $F$-finite fields of positive characteristic $B$ is strongly
$F$-regular, and in characteristic zero it has rational singularities.
\end{maintheorem}

The proof uses the open source defined by strict Rado inequalities
for every proper collection of owners. On a rainbow-basis chart,
these inequalities say that the directed graph of nonzero matrix
entries is strongly connected. Nonzero entries on a spanning tree
have primitive root characters, and products along directed cycles
give actual invariant open sets. Their Laurent-coordinate quotients
are smooth and retain every original matrix entry. Both source and
quotient complements have codimension at least two. Descent therefore
computes every divisor class, while extension of semi-invariant
functions identifies the complete Cox ring with $P$.

The canonical-degree formula records the original owner degrees of
the source volume form. Its first nonzero degree is determined by
the exact capacity inequalities for products of maximal minors.
For full widths $m_i\ge n$ it simplifies to $a(B)=-n\max_i m_i$.
For example, in order four and widths $(100,100,100,2)$ it gives
$a(B)=-596$. The additional capacity bound is therefore essential
when small and large widths occur together.
In order two the original ring equals its normalization and is
Gorenstein exactly when $m_1=m_2$ or $\min(m_1,m_2)=2$.

\subsection{The binary normalization and characteristic-dependent singularities}

For the binary format, write $N=B^{\langle\tau\rangle}$ for the
actual normalization, and set
\[
                  g=\binom{n-1}{2},\qquad D=n^2-n+2=2n+2g.
\]

\begin{maintheorem}\label{entry6}\label{orig182-6}\label{c182-main:binary-divisors-and-depth}
Let $n\ge4$. Over every field, the map
$\operatorname{Spec}B\to\operatorname{Spec}N$ is finite \'etale
outside a closed subset of codimension at least three, and
\[
 \operatorname{Cl}(N)=
 \begin{cases}
 \mathbb Z/2\mathbb Z,&\operatorname{char}K\ne2,\\
 0,&\operatorname{char}K=2.
 \end{cases}
\]
Thus $N$ is $\mathbb Q$-factorial in every characteristic.

If $\operatorname{char}K\ne2$, then $N$ is Cohen--Macaulay,
$\operatorname{Cox}(\operatorname{Spec}N)=B$, and $N$ is
Gorenstein exactly when $n\equiv1,2\pmod4$. In those orders
$\omega_N=N(-2n)$; in the other orders the canonical divisor has
exact Cartier index two, including at the homogeneous vertex.
At the rational point represented by $C_{1j}=C_{j1}=1$ for $j>1$
and all other entries zero, the normalization has multiplicity
$2^{g-1}$ and embedding dimension $2n+g+g(g+1)/2$.

If $\operatorname{char}K=2$, then $N$ is factorial and
$\omega_N=N(-2n)$, while it fails Cohen--Macaulayness in every
order $n\ge4$. At the same rational point its depth is exactly
$2n+g+2$, giving Cohen--Macaulay defect $g-2$. At the homogeneous
vertex its defect is at least $g-2$.
\end{maintheorem}

The theorem follows from an explicit quotient on a source chart.
Its coordinates consist of $2n$ smooth parameters and $g$ independent
pairs exchanged simultaneously by $\tau$. Away from characteristic
two, the quotient is a second Veronese cone in $g$ variables times a
smooth factor, which determines the multiplicity. In characteristic
two the entire invariant module is identified, by a polynomial change
of basis, with the direct sum of the Koszul cycle modules of a regular
sequence of length $g$. Their minimal resolutions give the exact
depth. A separate cohomological descent argument proves the same
failure of Cohen--Macaulayness. The divisor calculation uses the
free constant-$C_2$ torsor and its action by $-1$ on the complete
class lattice of $B$.

The corresponding original tensor is
\[
 \prod_i x_{i,1}
 -\sum_{j=2}^n x_{1,2}x_{j,2}
                  \prod_{i\notin\{1,j\}}x_{i,1}.
\]
The sign becomes positive in characteristic two. The statements
concern the actual normalization of the original determinant image,
and the multiplicity of the original image at this tensor is at least
$2^{g-1}$ over every field. The same all-field lower bound holds
for the normalization. It follows in characteristic two by comparing
the complete integral invariant algebra and its maximal-ideal powers
with their characteristic-zero fibres.

\subsection{Seminormality, conductors and Rota identities}

Let $R^{\mathrm{sn}}$ and $R^{\mathrm{wn}}$ denote the seminormalization
and weak normalization in the fraction field. The first extension
is subintegral; the second is a universal homeomorphism. A fibre with
several geometric points consequently separates both from the full
normalization.

\begin{maintheorem}\label{entry7}\label{orig182-7}\label{c182-main:defects}
In every nonnormal positive format,
\[
 R^{\mathrm{sn}}\subsetneq\overline R,
                 \qquad R^{\mathrm{wn}}\subsetneq\overline R.
\]
For full widths $m_i\ge n\ge3$ and $\operatorname{char}K\ne3$,
\[
                         R\subsetneq R^{\mathrm{sn}}\subsetneq B.
\]
The original contracted cubic $Q$ belongs to $R^{\mathrm{sn}}$ in
every characteristic, and over every commutative coefficient ring $A$
its exact coefficient ideal is
\[
                     \{a\in A:aQ\in R_A\}=\operatorname{Ann}_A(3).
\]
Three widths at least three and all remaining widths positive already
force nonseminormality over every field.
Every selected full determinant product $D_J$ satisfies
$D_J^{N_J}B\subseteq R$ for some $N_J>0$, over every field in
full-width formats. Adjoining any or all these products is finite,
birational and subintegral.
\end{maintheorem}

The determinant-product cubic lies in $R$ in characteristic three. The exchanged-column cubic of Theorem~\ref{c182-universalCusp} gives a nonzero class even there. Corollary~\ref{c182-cubicEveryField} counts independent classes in all characteristics. In characteristic zero the cubic
column-group orbit gives the quantitative bound
\begin{equation}\label{c182-eq:intro-cubic-bound}
 \dim_K(R^{\mathrm{sn}}/R)_3\ge
 \sum_{\substack{I\subseteq[n]\\|I|=3}}
        \prod_{i\in I}\binom{m_i}{3}
        \prod_{j\notin I}\binom{m_j+2}{3}.
\end{equation}
For $n\ge4$ the same bound holds after adjoining all full determinant
products. The integral cubic identity is independent of the
reconstruction and divisor arguments.

In square format put $D_n=\prod_i\det A_i$ and
$\Gamma_n=\{k\ge0:D_n^k\in R_n\}$.
\begin{maintheorem}\label{entry8}\label{orig182-8}\label{c182-main:invariant-tail}
In characteristic zero,
\[
                    k\ge\lceil n/2\rceil\quad\Longrightarrow\quad D_n^k\in R_n.
\]
Thus every collection of $n$ labelled bases has a $k$-fold
transversal-basis arrangement for every such $k$.
If $n\ge3$ is odd and $D_n^2\in R_n$, then for a unique
$1\le g\le\lfloor(n+1)/4\rfloor$,
\[
 \Gamma_n=\langle2,2g+1\rangle,\qquad
 R_n^{\mathrm{SL}_n^n}\simeq K[u,v]/(v^2-u^{2g+1}).
\]
The generator degrees are $(2n,(2g+1)n)$, the conductor is
$D_n^{2g}K[D_n]$, and the delta invariant is $g$.
The ordinary cusp occurs exactly when $D_n^3\in R_n$.
\end{maintheorem}

In characteristic zero, the invariant quotient is a line in every
even rank through $122$ and a plane cusp in every odd rank from
$3$ to $121$. Corollary~\ref{c182-cor:finite-cusp-range} extends
this dichotomy to $390$ of the first $400$ ranks, counting the
line in rank one. The square $D_n^2$ belongs to $R_n$ throughout
$[p-2,p+4]$ for every odd prime $p$, and at $2p$ and $2(p-1)$
for every prime $p$. The same counts prove Rota's basis conjecture
for regular matroids through rank $123$.
The prime-characteristic result
proves onefold Rota in dimension and characteristic equal to the same
prime, with a sharp prescribed-position extension \cite{c182-ErcanPrimeRota}.

\subsection{Relation to earlier work and proof organization}

Mixed-minor tensors are Grassmann tensors. Hartley and Schaffalitzky
established generic projective reconstruction, including the
two-solution exception for line targets \cite{c182-HS2004}.
Generic principal-minor reconstruction up to diagonal similarity and
transposition is classical; Chatterjee, Ghosh, Gurjar and Raj give a
complete arbitrary-field characterization of principal-minor
equivalence \cite{c182-CGGR}. The present arguments retain that attribution
and give explicit integral closures, the complete normality
classification, scheme-theoretic special fibres, local multiplicities,
divisor theory and canonical modules. The reconstruction from one full
flattening holds on the whole stated open, including its degenerate
factor maps.

The underlying invariant-theory inputs are the characteristic-free
Pl\"ucker theorem and the singularity properties of its invariant
rings \cite{c182-DCP,c182-HH,c182-SZ,c182-Boutot}. The original full-width canonical proof
also records the invariant canonical-module results of Knop and
Hashimoto \cite{c182-Knop,c182-Hashimoto}. Evaluated invariant degrees and their
semigroups appear in work of B\"urgisser and Ikenmeyer \cite{c182-BI};
Yeliussizov proved uniform saturation by semistability
\cite{c182-Yeliussizov}. The complete integral contraction for the stated
linear tail is reproduced in Section~\ref{c182-app:invariant-tail}.

All rank loci are given their reduced induced structures. Their
dimension and incidence statements do not assert that their displayed
flattening-minor ideals are radical. Statements about the original
ring $R$, the balanced normal cover $B$, and the binary normalization
$B^{\langle\tau\rangle}$ retain these distinct meanings throughout.

\begin{center}
\small\renewcommand{\arraystretch}{1.16}
\begin{tabularx}{\textwidth}{@{}Xll@{}}
\toprule
Result & Statement & Page\\\midrule
Every positive minor profile has closed image
 &\ref{c182-thm:arbitrary-profile-finite-image}&\pageref{c182-thm:arbitrary-profile-finite-image}\\
Reconstruction from one full flattening
 &\ref{c182-thm:one-full-reconstruction}&\pageref{c182-thm:one-full-reconstruction}\\
Every reduced flattening-rank locus
 &\ref{c182-thm:all-flattening-rank-codimensions}&\pageref{c182-thm:all-flattening-rank-codimensions}\\
Exact factorial normalization fibre
 &\ref{c182-thm:factorial-fiber}&\pageref{c182-thm:factorial-fiber}\\
Binary normalization and half-factorial fibre
 &\ref{c182-thm:binary-fixed-ring-normalization}&\pageref{c182-thm:binary-fixed-ring-normalization}\\
Normality in every positive format
 &\ref{c182-thm:normality-every-positive-format}&\pageref{c182-thm:normality-every-positive-format}\\
Generic deficient stratum and original depth
 &\ref{c182-thm:generic-deficiency-smoothness}&\pageref{c182-thm:generic-deficiency-smoothness}\\
All-width Cox ring and canonical module
 &\ref{c182-thm:all-width-cox-canonical}&\pageref{c182-thm:all-width-cox-canonical}\\
Binary divisor class and canonical index
 &\ref{c182-thm:binary-normalization-class-and-canonical}&\pageref{c182-thm:binary-normalization-class-and-canonical}\\
Exact characteristic-two depth
 &\ref{c182-thm:binary-char-two-exact-depth}&\pageref{c182-thm:binary-char-two-exact-depth}\\
Exponential binary multiplicity
 &\ref{c182-cor:binary-exponential-multiplicity}&\pageref{c182-cor:binary-exponential-multiplicity}\\
Cubic coefficient ideal over every ring
 &\ref{c182-thm:ann-three}&\pageref{c182-thm:ann-three}\\
Full-normalization determinant conductors
 &\ref{c182-thm:conductor-chart}&\pageref{c182-thm:conductor-chart}\\
Consecutive invariant degrees
 &\ref{c182-thm:linear-tail}&\pageref{c182-thm:linear-tail}\\
\bottomrule
\end{tabularx}
\end{center}

\section{Mixed minors and the normalization}
\label{c182-sec:normalization}

Let \(K\) be a field, let \(V=K^n\), and fix its ordered volume
form. The normalization problem has \(n\ge2\) matrix blocks
with widths satisfying
\[
 \mathbf m=(m_1,\ldots,m_n),\qquad m_i\ge n,\qquad
 M=\sum_{i=1}^n m_i.
\]
Write \(E_i=K^{m_i}\) and let \(A_i:E_i\to V\) be the generic
linear maps. The polynomial ring in all their entries is
\(S=K[A_1,\ldots,A_n]\). The mixed-minor tensor is the multilinear
form
\begin{equation}\label{c182-eq:mixed-parameterization}
 b(A)(v_1,\ldots,v_n)=\det(A_1v_1,\ldots,A_nv_n).
\end{equation}
Its coordinates and its image algebra are
\[
 b_{j_1\cdots j_n}=\det(A_1e_{j_1},\ldots,A_ne_{j_n}),
 \qquad
 R_{n,\mathbf m}=K[b_{j_1\cdots j_n}]\subset S.
\]
We give each mixed minor degree one. Its matrix-entry degree is \(n\).
The affine variety \(X_{n,\mathbf m}=\Spec R_{n,\mathbf m}\)
has the reduced scheme structure supplied by this image algebra.
When every \(m_i=n\), we abbreviate the notation to \(R_n,X_n\).

Let \(P\subset S\) be the algebra generated by all maximal minors
of the concatenated matrix \([A_1|\cdots|A_n]\).
It is the homogeneous coordinate ring of the affine cone over
\(\Gr(n,M)\), with its block multigrading inherited from \(S\).
Put
\begin{equation}\label{c182-eq:balanced-Plucker}
 B_{n,\mathbf m}
   =\bigoplus_{d\ge0}P_{(d,\ldots,d)}
   =P^T,\qquad
 T=\{(t_1,\ldots,t_n)\in\mathbb G_m^n:\ \prod_i t_i=1\}.
\end{equation}
The torus \(T\) scales the matrix blocks. We give its indicated
diagonal piece degree \(d\), so that
\(R_{n,\mathbf m}\subseteq B_{n,\mathbf m}\) is graded.
A spanning monomial of degree \(d\) in \(B_{n,\mathbf m}\) is a
product of \(d\) maximal minors using \(d\) columns from each
block, counted with multiplicity. Its factors can each use
several columns from the same block.

The characteristic-free first fundamental theorem for \(\SL_n\)
and Pl\"ucker straightening identify
\begin{equation}\label{c182-eq:common-left-invariants}
 P=S^{\SL(V)},\qquad
 B_{n,\mathbf m}=S^{\SL(V)\times T}.
\end{equation}
Here \(\SL(V)\) acts on every block by the same left multiplication.
We use the normality and standard monomial description of \(P\)
in this form; see \cite{c182-DCP}.

\subsection{Independent transversals and finiteness}

The condition defining a mixed minor selects one vector from
each column span. Rado's independent-transversal criterion
\cite{c182-Rado} converts failure of all these selections into a
single dimension inequality. We include its linear form.

\begin{lemma}[Independent transversals]\label{entry9}\label{orig182-9}\label{c182-lem:rado}
Subspaces \(U_1,\ldots,U_s\) of a vector space have linearly
independent representatives \(u_i\in U_i\) if and only if
\[
              \dim\sum_{i\in I}U_i\ge |I|
                       \quad\text{for every }I\subseteq[s].
\]
\end{lemma}
\begin{proof}
Necessity follows by taking the selected vectors with indices
in \(I\). For sufficiency use induction on \(s\).
If a proper nonempty set \(I\) attains equality, apply induction
to its subspaces and then to the remaining subspaces modulo
\(\sum_{i\in I}U_i\). The inequalities for \(I\cup J\)
give the required inequalities in the quotient.
If no such \(I\) exists, every proper nonempty sum has dimension
at least \(|I|+1\). Choose \(0\ne u_s\in U_s\) and pass to the
quotient by its line. All inequalities for the first \(s-1\)
subspaces survive, so induction gives their representatives.
The case \(s=1\) starts the argument.
\end{proof}

The same finiteness argument works for every fixed positive
profile of maximal minors. We state this general form before
returning to the mixed profile.

\begin{theorem}[Fixed profiles of maximal minors]\label{entry10}\label{orig182-10}\label{c182-thm:arbitrary-profile-finite-image}
Let $K$ be a field, let $\alpha_1,\ldots,\alpha_s$ be positive
integers with $\sum_i\alpha_i=n$, and let $m_i\ge\alpha_i$.
For generic matrices $A_i$ of size $n\times m_i$, let $P$ be
the maximal-minor algebra of $[A_1|\cdots|A_s]$.
Let $R_\alpha$ be generated by the maximal minors using exactly
$\alpha_i$ columns from block $i$, and put
\[
                  B_\alpha=\bigoplus_{d\ge0}P_{d\alpha}.
\]
Then $B_\alpha$ is normal and finite over $R_\alpha$.
Over an algebraically closed field, the map sending the matrix
tuple to all its profile-$\alpha$ minors is surjective onto
$\operatorname{Spec}R_\alpha$. Its image is therefore closed.
Both assertions hold geometrically over every ground field.
No primitivity hypothesis on $\alpha$ is needed.
\end{theorem}
\begin{proof}
The algebra $B_\alpha$ is finitely generated.
To see this directly, give one polynomial variable to each
maximal-minor generator of $P$, with its block degree.
The monomials whose degrees lie in $\mathbb N\alpha$ are indexed
by the nonnegative integral solutions of
$\sum_j c_j\beta_j=d\alpha$, where the $\beta_j$ are these
generator degrees. This is the integral semigroup of a rational
polyhedral cone, so it is finitely generated.
Its monomials map onto $B_\alpha$ by the multigrading.
For normality, suppose $x\in\operatorname{Frac}B_\alpha$
is integral over $B_\alpha$. The normality of $P$ puts $x$
in $P$. Write $bx=a$ with $a,b\in B_\alpha$ and $b\ne0$,
and grade $P$ by $\mathbb Z^s/\mathbb Z\alpha$.
Both $a$ and $b$ have degree class zero. Since $P$ is a domain,
every component of $x$ of a nonzero degree class must vanish.
Thus $x\in B_\alpha$, proving normality.

Work over an algebraic closure.
Suppose all profile minors vanish at a matrix tuple, and put
$U_i=\operatorname{im}A_i$.
The determinant of $\alpha_i$ arbitrary representatives from
each $U_i$ expands into profile minors, so no independent
choice of all $n$ representatives exists.
Apply Lemma~\ref{c182-lem:rado} to $\alpha_i$
copies of $U_i$.
A deficient subcollection uses some set of blocks $I$ and at
most $\sum_{i\in I}\alpha_i$ representatives.
Consequently
\[
                  h=\dim\sum_{i\in I}U_i
                                <\sum_{i\in I}\alpha_i.
\]
Every nonzero maximal minor uses at most $h$ columns from
these blocks. A nonzero product of $d$ maximal minors uses at
most $dh$, whereas block degree $d\alpha$ requires
$d\sum_{i\in I}\alpha_i>dh$.
Thus every positive-degree element of $B_\alpha$ vanishes
whenever every profile minor vanishes.

Define $\rho:P\to B_\alpha$ by retaining exactly the
homogeneous components of degrees in $\mathbb Z\alpha$.
Since all $\alpha_i$ are positive and all degrees of $P$ are
nonnegative, these are exactly the degrees in $\mathbb N\alpha$.
The map fixes $1$ and is $B_\alpha$-linear: adding an integral
multiple of $\alpha$ preserves membership in $\mathbb Z\alpha$.

Every geometric point of the affine Pl\"ucker cone is represented
by a matrix. The Nullstellensatz therefore puts a power of every
positive homogeneous generator $f$ of $B_\alpha$ in
$(R_\alpha)_+P$.
Applying $\rho$ puts the same power in
$(R_\alpha)_+B_\alpha$.
The quotient $B_\alpha/(R_\alpha)_+B_\alpha$ is consequently
finite-dimensional. Lifting a homogeneous basis of this
quotient and inducting on degree proves that $B_\alpha$ is
a finite $R_\alpha$-module.
The rings and graded pieces commute with field extension,
so finiteness descends to $K$.

The same projection gives surjectivity from the Pl\"ucker cone.
If $\mathfrak m$ is a maximal ideal of $B_\alpha$ over an
algebraically closed field, then $\mathfrak mP$ is proper:
an equality $1=\sum_jb_jp_j$ with $b_j\in\mathfrak m$ would
give $1=\sum_jb_j\rho(p_j)\in\mathfrak m$.
A maximal ideal of $P$ containing $\mathfrak mP$ therefore
lies over $\mathfrak m$.
Thus $\operatorname{Spec}P\to\operatorname{Spec}B_\alpha$
is surjective on geometric points.
The maximal-minor parameterization is also surjective,
and the finite inclusion $R_\alpha\subseteq B_\alpha$
is surjective on spectra by lying over.
Their composition proves the claimed closed-image statement.

If $\sum_i m_i=n$, then $m_i=\alpha_i$ for every $i$.
There is only one maximal minor, and
$P=B_\alpha=R_\alpha=K[\det(A_1|\cdots|A_s)]$.
This includes the smallest Pl\"ucker cone without any
positive-dimensional Grassmannian assumption.
\end{proof}

\begin{corollary}\label{entry11}\label{orig182-11}\label{c182-cor:all-formats-closed-restrictions}
For the alternating $n$-tensor, the set of its restrictions
to any target dimensions $m_1,\ldots,m_n\ge1$ is geometrically
closed. Every geometric degeneration of any such restriction
is again a restriction of the alternating tensor.
\end{corollary}
\begin{proof}
Take $s=n$ and $\alpha=(1,\ldots,1)$ in
Theorem~\ref{c182-thm:arbitrary-profile-finite-image}.
The profile-minor map is the restriction parameterization.
Its image is stable under the product of the target general
linear groups, since a change of target coordinates composes
with the corresponding matrix map.
Its closedness therefore contains the orbit closure of each
of its points.
\end{proof}

\begin{proposition}\label{entry12}\label{orig182-12}\label{c182-prop:normal-finite}
The inclusion \(R_{n,\mathbf m}\subseteq B_{n,\mathbf m}\)
is finite over every field.
\end{proposition}
\begin{proof}
Apply Theorem~\ref{c182-thm:arbitrary-profile-finite-image}
with \(s=n\) and \(\alpha=(1,\ldots,1)\).
\end{proof}

\begin{figure}[tb]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=Latex,
 box/.style={draw=inkblue!65,fill=softblue,rounded corners=2pt,
             align=center,inner sep=7pt,font=\small,
             text width=4.7cm,minimum height=2.1cm}]
 \node[box] (a) at (0,1.5)
   {No independent\\transversal\\[3pt]
    \(\dim\sum_{i\in I}U_i=h<|I|\)};
 \node[box] (b) at (6.2,1.5)
   {Each nonzero maximal minor\\
    uses at most \(h\) columns\\from \(I\)};
 \node[box] (c) at (6.2,-1.5)
   {A product of \(d\) such minors\\
    uses at most \(dh\) columns\\from \(I\)};
 \node[box,draw=warm,fill=softwarm] (d) at (0,-1.5)
   {Balanced degree \(d>0\)\\requires \(d|I|>dh\)\\columns from \(I\)};
 \draw[->,thick,inkblue] (a)--(b);
 \draw[->,thick,inkblue] (b)--(c);
 \draw[->,thick,warm] (c)--(d);
\end{tikzpicture}
\caption{The column count in the finiteness proof. Rado's dimension
inequality forces the positive-degree nullcones of the mixed-minor
and balanced Pl\"ucker algebras to agree. Projection to torus weight
zero then turns this vanishing statement into a finite module.}
\label{c182-fig:rado-finiteness}
\end{figure}

\subsection{The generic fiber and separability}

\begin{lemma}\label{entry13}\label{orig182-13}\label{c182-lem:alternating-stabilizer}
Over an algebraically closed field, the stabilizer of the alternating
tensor under \(\GL_n^n\) is the smooth group
\[
 H=\{(\lambda_1h,\ldots,\lambda_nh):
       h\in\GL_n,\ \lambda_i\in\mathbb G_m,\
       \det(h)\prod_i\lambda_i=1\}.
\]
It has dimension \(n^2+n-2\). Its tangent space at the identity is
\begin{equation}\label{c182-eq:stabilizer-tangent}
 X_i=X_1+a_iI,\quad a_1=0,\qquad
                 \tr X_1+\sum_{i=2}^n a_i=0.
\end{equation}
\end{lemma}
\begin{proof}
Suppose
\(\det(g_1v_1,\ldots,g_nv_n)=\det(v_1,\ldots,v_n)\)
for all arguments. Set \(v_i=v_j=u\). The other transformed
arguments range over \(V\), so \(g_iu\) and \(g_ju\) are dependent
for every \(u\). A linear automorphism preserving every line
is scalar: apply it to each basis vector and to each sum of two
basis vectors. Hence \(g_i=\lambda_i h\).
Substitution gives \(\det(h)\prod_i\lambda_i=1\), and this
condition also suffices.

Take \(\lambda_1=1\). Then \(h,\lambda_2,\ldots,\lambda_{n-1}\)
are free parameters and
\(\lambda_n=(\det h\prod_{i=2}^{n-1}\lambda_i)^{-1}\).
This gives a smooth subgroup of dimension \(n^2+n-2\).
For a vector in the kernel of the differentiated tensor action,
the same substitution \(v_i=v_j=u\) gives
\((X_i-X_j)u\in Ku\) for every \(u\).
Thus \(X_i-X_j\) is scalar. The remaining differentiated identity
is precisely \eqref{c182-eq:stabilizer-tangent}.
Its solution space has the dimension of the displayed subgroup
in every characteristic. The scheme-theoretic stabilizer is
therefore smooth and equals that subgroup.
\end{proof}

For a tensor \(t\in E_1^*\otimes\cdots\otimes E_n^*\), its
\(i\)th flattening is the map
\[
 \operatorname{Flat}_i(t):E_i
       \longrightarrow\bigotimes_{j\ne i}E_j^*,
 \qquad
 v\longmapsto t(-,\ldots,v,\ldots,-).
\]
If every \(A_j\) is surjective, determinant separation gives
\begin{equation}\label{c182-eq:flattening-kernel}
             \ker\operatorname{Flat}_i(b(A))=\ker A_i.
\end{equation}
Indeed, the other \(n-1\) arguments can be any vectors of \(V\),
and they detect every nonzero value of \(A_iv\).

\begin{theorem}[Normalization]\label{entry14}\label{orig182-14}\label{c182-thm:normalization}
For every field and every \(m_i\ge n\), the normalization of
\(R_{n,\mathbf m}\) is \(B_{n,\mathbf m}\). In particular,
\[
 \widetilde X_{n,\mathbf m}
       =\Spec K[A_1,\ldots,A_n]^{\SL_n\times T},
 \qquad
 \dim X_{n,\mathbf m}=nM-n^2-n+2.
\]
The finite normalization map is compatible with extension of
the ground field.
\end{theorem}
\begin{proof}
The Pl\"ucker algebra \(P\) is normal, and its torus invariant
subring \(B=B_{n,\mathbf m}\) is finitely generated and normal.
For the latter normality assertion, an element of \(\Frac B\)
integral over \(B\) lies in \(P\) by normality of \(P\), and it
has weight zero, so it lies in \(B\).
Proposition~\ref{c182-prop:normal-finite} proves that \(B\) is finite
over \(R=R_{n,\mathbf m}\). We prove birationality over an
algebraic closure.

Suppose two full-row-rank tuples \(A,A'\) give the same tensor.
Equation~\eqref{c182-eq:flattening-kernel} gives
\(\ker A_i=\ker A'_i\), hence \(A'_i=g_iA_i\) for \(g_i\in\GL_n\).
Lemma~\ref{c182-lem:alternating-stabilizer} describes their possible
tuples \(g\). On geometric points, its group \(H\) is the
image of the common left \(\SL_n\) action and \(T\).
To see this, choose an \(n\)th root \(c\) of \(\det h\), put
\(g=c^{-1}h\in\SL_n\), and use the block scalars \(c\lambda_i\),
whose product is one. Thus all these tuples have the same
values on \(B\).

Every geometric point of \(\Spec B\) lifts to a matrix tuple.
The maximal-minor map is onto the affine Pl\"ucker cone, and
the affine quotient of that cone by a torus is onto.
If a tensor has every flattening of rank \(n\), any such lift
has every block of rank \(n\). The preceding fiber calculation
therefore shows that the finite map \(\Spec B\to\Spec R\)
has one geometric point over each tensor in the dense
full-row-rank orbit. Its function-field extension is purely
inseparable.

For separability, let a first-order variation \(\dot A\) be in
the kernel of the differential of \(A\mapsto b(A)\) at a
full-row-rank tuple. Evaluate it on \(v\in\ker A_i\).
All terms except the one containing \(\dot A_i v\) vanish.
Determinant separation forces \(\dot A_iv=0\), so
\(\dot A_i=X_iA_i\). The remaining condition is
\eqref{c182-eq:stabilizer-tangent}. The differential kernel has
dimension \(n^2+n-2\), equal to the dimension of the fiber.
Hence the orbit parameterization is separable. Its induced
extension of function fields is separably generated, so the
finite intermediate extension \(\Frac B/\Frac R\) is separable.
Being both separable and purely inseparable, it is trivial.
This also proves the dimension formula.

Finally the polynomial parameterization, the Pl\"ucker algebra
and all torus weight spaces commute with field extension.
The description of \(B\) makes it geometrically normal.
Finiteness descends faithfully, and the generic rank of the
finite \(R\)-module \(B\) remains one after algebraic closure.
Thus the finite normal algebra \(B\) is birational over \(R\)
over the original field as well.
\end{proof}

\subsection{The orbit boundary and actual restrictions}

Let \(\varepsilon_{n,\mathbf m}\) be the alternating tensor
supported on the first \(n\) coordinates of every \(E_i^*\).
Surjective maps \(A_i:E_i\to V\) are obtained from the standard
projections by changes of coordinates in the \(E_i\).
Their tensors consequently form the orbit
\[
        O_{n,\mathbf m}
          =\left(\prod_i\GL(E_i)\right)\varepsilon_{n,\mathbf m}.
\]
These tuples are dense in the matrix space, so
\(X_{n,\mathbf m}=\overline{O_{n,\mathbf m}}\).

\begin{theorem}[Restrictions and the orbit boundary]\label{entry15}\label{orig182-15}
\label{c182-thm:closed-image}
Over an algebraically closed field, the map
\[
       \prod_i\operatorname{Hom}(E_i,V)
                    \longrightarrow X_{n,\mathbf m},\qquad A\longmapsto b(A),
\]
is surjective on points. Consequently every tensor in the orbit
closure is a restriction of the alternating tensor, obtained
by linear maps on its factors.
Furthermore,
\begin{equation}\label{c182-eq:open-orbit-ranks}
 O_{n,\mathbf m}
   =\{t\in X_{n,\mathbf m}:
              \rank\operatorname{Flat}_i(t)=n\text{ for every }i\}.
\end{equation}
The normalization is an isomorphism over this open orbit.
These assertions hold geometrically over every ground field.
\end{theorem}
\begin{proof}
Corollary~\ref{c182-cor:all-formats-closed-restrictions} gives
surjectivity of the matrix parameterization.

For any lift \(A\), the \(i\)th flattening factors through \(A_i\),
so its rank is at most \(\rank A_i\le n\).
If every flattening has rank \(n\), every \(A_i\) is surjective,
and its tensor is in \(O_{n,\mathbf m}\). Conversely,
\eqref{c182-eq:flattening-kernel} gives rank \(n\) in every slot on
this orbit. This proves \eqref{c182-eq:open-orbit-ranks}.
The orbit is a smooth variety; equivalently its smoothness
follows from the separable homogeneous parameterization used
above. A finite birational normalization is an isomorphism
over a normal open subset, proving the last assertion.
\end{proof}

In tensor terminology, \emph{restriction} allows arbitrary
linear maps on the factors, while \emph{degeneration} allows
a limit of invertible changes of coordinates.
Theorem~\ref{c182-thm:closed-image} identifies these sets in every
format \(m_i\ge n\). Corollary~\ref{c182-cor:all-formats-closed-restrictions}
also proves that restrictions form a closed set in every smaller
target format. These assertions concern geometric points;
lifting a rational tensor to a rational matrix tuple is a
separate descent question.

\section{Canonical modules for arbitrary block widths}
\label{c182-sec:rectangular-canonical}

Retain the matrices, block grading and balanced Pl\"ucker algebra
of Section~\ref{c182-sec:normalization}, and abbreviate
\[
 B=B_{n,\mathbf m},\qquad m_{\max}=\max_i m_i.
\]
For every \(\beta\in\mathbb Z^n\), put \(P_\beta=0\) if a
component of \(\beta\) is negative.

Define a graded \(B\)-module by
\begin{equation}\label{c182-eq:rectangular-canonical-module}
 \mathcal K_d=P_{(d-nm_1,\ldots,d-nm_n)},\qquad
 \mathcal K=\bigoplus_{d\in\mathbb Z}\mathcal K_d.
\end{equation}
The multiplication is the ordinary multiplication in \(P\); its
grading is indexed by \(d\), including the displayed canonical shift.

\begin{theorem}[Rectangular canonical module and Gorenstein criterion]\label{entry16}\label{orig182-16}
\label{c182-thm:rectangular-canonical}
The following statements hold for every field \(K\).
\begin{enumerate}
\item The algebra \(B\) is Cohen--Macaulay, and its graded canonical
module is
\[
                         \omega_B\simeq\mathcal K.
\]
In particular,
\begin{equation}\label{c182-eq:rectangular-a-invariant}
                           a(B)=-n m_{\max}.
\end{equation}
Over every \(F\)-finite field of positive characteristic, \(B\) is
strongly \(F\)-regular.  In characteristic zero it has rational
singularities.
\item If \(n\ge3\), then \(B\) is Gorenstein if and only if
\[
                         m_1=\cdots=m_n.
\]
For this common width \(m\),
\[
                         \omega_B\simeq B(-nm).
\]
\item If \(n=2\), then \(B\) is Gorenstein if and only if
\[
               m_1=m_2\quad\text{or}\quad\min(m_1,m_2)=2.
\]
In every Gorenstein case in rank two,
\(\omega_B\simeq B(-2m_{\max})\).
For widths \((2,s)\), the algebra is a polynomial ring in \(2s\)
mixed minors.  In the coefficient realization
\eqref{c182-eq:rectangular-canonical-module}, its canonical generator is
\[
                         (\det A_1)^{s-2}.
\]
\end{enumerate}
\end{theorem}

\subsection{The invariant canonical-module formula}

\begin{proof}[Proof of part (1) and the equal-width assertions]
Let
\[
 T=\{(t_1,\ldots,t_n)\in\mathbb G_m^n:\prod_i t_i=1\},
 \qquad G=\mathrm{SL}_n\times T.
\]
The first factor acts by common left multiplication and \(T\) scales
the input blocks.  Characteristic-free Pl\"ucker invariant theory gives
\(S^{\mathrm{SL}_n}=P\) and \(S^G=B\).

We first work over an algebraically closed field and verify the
canonical-module hypotheses of Knop and Hashimoto
\cite[Theorems 1.1, 7.1 and Corollary 8.7]{c182-Hashimoto}.
The invariant field is \(\operatorname{Frac}(B)\).  Indeed, if
\(a/b\in\operatorname{Frac}(S)^G\) is in coprime form, unique
factorization makes \(a,b\) semi-invariants of one character.
The special linear factor has no characters, so \(a,b\in P\).
Choose a block degree \(\beta\) occurring in \(a\), and choose
\(c\ge\max_i\beta_i\).  The nonnegative vector
\((c-\beta_i)_i\) has total divisible by \(n\), because the total
degree of every Pl\"ucker monomial is divisible by \(n\).
It is a sum of nonnegative vectors of total \(n\).
Each such vector is realized by a maximal minor, since every block
has at least \(n\) columns.  A product of these minors has the
inverse \(T\)-character of \(a,b\), and multiplication by that
product puts both numerator and denominator in \(B\).

If one block \(A_i\) has row rank \(n\) and every block is nonzero,
a stabilizer element satisfies \(g=t_i^{-1}I\) and \(t_j=t_i\)
for all \(j\).  Its stabilizer is the finite diagonal group scheme
\(\mu_n\).  Hence the positive-dimensional stabilizer locus is
contained in
\[
 \{\operatorname{rank}A_i<n\text{ for every }i\}
                  \ \cup\ \bigcup_i\{A_i=0\}.
\]
The first set has codimension
\(\sum_i(m_i-n+1)\ge n\); the other sets have codimension
\(nm_i\ge n^2\).  These bounds include characteristics dividing
\(n\), when \(\mu_n\) can be nonreduced but still has dimension zero.

The derived group is \(\mathrm{SL}_n\).  On the full-row-rank locus
of the concatenated matrix its action is scheme-theoretically free,
as a right inverse forces a stabilizing matrix to be the identity.
Its orbits are closed: fixed maximal-minor data, including one
nonzero minor, specify exactly one such orbit.  The complementary
determinantal locus has codimension \(M-n+1\ge2\).
The required derived-group stabilizers therefore have constant order
one and are reduced.  In positive characteristic the Pl\"ucker
ring \(P\) is strongly \(F\)-regular, in particular \(F\)-rational
\cite{c182-HH,c182-SZ}.  All the hypotheses for the actual invariant
canonical module, with no remaining reflexive-hull qualification,
are satisfied.

The determinant of the adjoint action of \(G\) on its Lie algebra
is trivial.  A canonical generator of the polynomial ring \(S\)
has block degree \((nm_1,\ldots,nm_n)\); its torus character is
the corresponding product of block characters.  Consequently the
invariant canonical-module formula gives
\[
 \omega_B
 \simeq
 \left(\omega_S\otimes
       {\textstyle\bigwedge^{\mathrm{top}}}\operatorname{Lie}G\right)^G
 \simeq
 \bigoplus_{d\in\mathbb Z}P_{(d-nm_1,\ldots,d-nm_n)}.
\]
The equivariant form of that theorem retains the grading.
In particular, the generally nontrivial torus character of
\(\omega_S\) is included in this formula.

The zero-\(T\)-weight projection splits \(B\subset P\) as a
\(B\)-module map.  Strong \(F\)-regularity descends to this
summand over an \(F\)-finite field, giving Cohen--Macaulayness in
that case.  Algebraically closed fields of positive characteristic
are perfect and hence \(F\)-finite.  In characteristic zero,
Boutot's theorem gives rational singularities and
Cohen--Macaulayness \cite{c182-Boutot}.

For completeness, the full module formula descends to an arbitrary
ground field, including unequal widths.  The graded rings and the
module \(\mathcal K\) commute with field extension.  Cohen--Macaulayness
descends from an algebraic closure, and graded canonical modules
commute with that extension.  The algebraic-closure formula also
implies finite generation of \(\mathcal K\) by faithfully flat
descent.  The degree-zero Hom space
\[
             \operatorname{Hom}_B(\mathcal K,\omega_B)_0
\]
commutes with the field extension.  After extension it is the
degree-zero endomorphism space of a canonical module, hence consists
of scalars.  It is therefore one-dimensional over \(K\).
A nonzero \(K\)-map in that space becomes an isomorphism over the
algebraic closure, so it is already an isomorphism over \(K\).
This proves the asserted formula over every field.

The first possible nonzero degree of \(\mathcal K\) is
\(d_0=nm_{\max}\).  It is nonzero there: choose a maximal minor
\(\Delta_i'\) entirely inside block \(i\), and take
\[
                     \prod_i(\Delta_i')^{m_{\max}-m_i}.
\]
Its block degree is
\((n(m_{\max}-m_i))_i\), as required.
For a Cohen--Macaulay positively graded algebra, the negative
of the initial canonical degree is its \(a\)-invariant.
This proves \eqref{c182-eq:rectangular-a-invariant}.
If all \(m_i=m\), formula
\eqref{c182-eq:rectangular-canonical-module} is simply \(B(-nm)\),
proving Gorensteinness and the equal-width assertion.
\end{proof}

\subsection{A canonical element avoiding each square-block determinant}

\begin{lemma}\label{entry17}\label{orig182-17}\label{c182-lem:rectangular-no-common-det}
Assume \(n\ge3\), and let \(i\) be a block of width \(m_i=n\).
Then \(\det A_i\) does not divide every element of \(\mathcal K\)
in the ambient polynomial ring \(S\).
\end{lemma}
\begin{proof}
Choose an integer
\[
       d\ge\max\{nm_{\max},(n-1)M\},
       \qquad k=d-M,\qquad v_j=d-nm_j.
\]
Then \(v_j\ge0\), \(\sum_jv_j=nk\), and
\[
 (n-1)k-v_i
       =(n-2)d-(n-1)M+n^2\ge0.
\]
Distribute the \(v_i\) occurrences of block \(i\) among \(k\)
rows, using at most \(n-1\) in each row, and then fill the
remaining slots with the prescribed numbers \(v_j\) of the other
blocks.  Each row now has \(n\) slots.  For that row choose a
maximal minor with its indicated block counts.  Distinct columns
can be chosen within a row because \(m_j\ge n\).
The product \(f\) of the \(k\) minors belongs to
\[
                 P_{(v_1,\ldots,v_n)}=\mathcal K_d.
\]

Each chosen minor uses at most \(n-1\) columns of \(A_i\).
It is therefore nonzero at some specialization with
\(\operatorname{rank}A_i=n-1\): place its selected columns from
that block among \(n-1\) independent vectors, and use the other
selected blocks to complete a basis of the \(n\)-space.
Thus \(\det A_i\) divides none of these minors.
The generic determinant is prime in the polynomial ring \(S\),
so it does not divide their product \(f\).
This proves the lemma over every field.
\end{proof}

\subsection{Necessity of the width conditions}

\begin{proof}[Proof of the Gorenstein criterion]
It suffices to prove necessity over an algebraic closure; the
canonical-module formula then gives the same criterion over the
ground field.  Let
\[
                    H=\prod_{i=1}^n\mathrm{GL}_{m_i}
\]
act by independent right column substitutions.  It preserves
both \(B\) and the coefficient module \(\mathcal K\).
If \(B\) is Gorenstein at its homogeneous maximal ideal, its
graded canonical module has one homogeneous generator by graded
Nakayama.  Since it is torsion-free of rank one, write
\(\mathcal K=Bh\) with \(0\ne h\in P\).

For \(g\in H\), both \(h\) and \(gh\) generate \(\mathcal K\).
Their ratio is therefore a unit of \(B\), hence a scalar.
The line \(Kh\) is an \(H\)-semi-invariant line.
For a block with \(m_i>n\), the right \(\mathrm{SL}_{m_i}\) action
is transitive on the dense locus of full-row-rank matrices, so
its invariant polynomial ring on that block is \(K\).
For \(m_i=n\), its invariant ring is \(K[\det A_i]\).
Restricting the character of \(h\) to these special linear groups
and then using the independent scalar characters gives
\begin{equation}\label{c182-eq:rectangular-canonical-generator}
                  h=c\prod_{\{i:m_i=n\}}(\det A_i)^{a_i},
          \qquad c\in K^\times,\quad a_i\ge0.
\end{equation}
These assertions about the right column action are
characteristic-free: in the rectangular case a basis of the
kernel adjusts the determinant of a right change of coordinates,
and in the square case the nonzero determinant fibers are single
special linear orbits.

When \(n\ge3\), Lemma~\ref{c182-lem:rectangular-no-common-det}
excludes every positive exponent in
\eqref{c182-eq:rectangular-canonical-generator}.
Thus \(h\) is constant.  Its membership in a component of
\eqref{c182-eq:rectangular-canonical-module} forces
\(d-nm_i=0\) for every \(i\), so all widths are equal.
The converse was already proved.

Let \(n=2\).  If both widths exceed two, there are no determinants
on the right of \eqref{c182-eq:rectangular-canonical-generator}, so
the same constant-generator argument forces equal widths.
It remains to prove sufficiency when one width is two.
For two blocks, every balanced product of \(2\times2\) minors has
equally many factors lying entirely in either block.
Pair them and apply the Pl\"ucker identity
\[
 [a_ia_j][b_kb_l]
     =[a_ib_k][a_jb_l]-[a_ib_l][a_jb_k].
\]
It follows that \(B\) is generated by the mixed minors.
If \(A_1\) has two columns and \(A_2\) has \(s\) columns,
specializing \(A_1=I_2\) identifies these \(2s\) mixed minors
with the \(2s\) independent entries of \(A_2\), up to signs.
They are algebraically independent, so \(B\) is a polynomial
ring in \(2s\) degree-one variables.

The same Pl\"ucker reduction makes the exceptional canonical
generator explicit.  A Pl\"ucker monomial of block degree
\((d-4,d-2s)\) has \(s-2\) more unmixed factors from the first
block than from the second.  Pairing the remaining unmixed
factors leaves
\[
          \mathcal K_d
              =(\det A_1)^{s-2}B_{d-2s}.
\]
Thus \(\omega_B\simeq B(-2s)\), with the generator claimed in
part (3).  This proves every remaining case, in arbitrary
characteristic.
\end{proof}

The classification uses the complete canonical module.
For example, widths \((3,4,4)\) have a one-dimensional initial
canonical piece generated by \(\det A_1\), but the lemma supplies
higher canonical elements not divisible by that determinant.
The normalization is therefore not Gorenstein.  By contrast,
widths \((2,3)\) give a polynomial ring in six variables.

\section{Reconstruction from one full flattening}
\label{c182-sec:one-full-flattening}

Let $n\ge3$, let $K$ be any field, and let $E_i=K^{m_i}$ with
$m_i\ge n$. Put $V=K^n$, fix its ordered volume form $\omega$, and
write
\[
 \Phi(A_1,\ldots,A_n)(x_1,\ldots,x_n)
       =\omega(A_1x_1,\ldots,A_nx_n).
\]
Let $X=X_{n,\mathbf m}=\operatorname{Spec}R_{n,\mathbf m}$ be the
reduced image closure, and let $B=B_{n,\mathbf m}$ be its finite
normalization. The established normalization theorem identifies
$B$ with the balanced Pl\"ucker algebra, proves that every geometric
point of $X$ has a lift under $\Phi$, and gives
\[
 d:=\dim X=n\sum_i m_i-n^2-n+2.
\]
Let
\[
 U=\{t\in X:\operatorname{rank}\operatorname{Flat}_i(t)=n
                   \text{ for at least one }i\},\qquad Z=X\setminus U.
\]
Full rank is required in just one factor in this definition.

\begin{theorem}\label{entry18}\label{orig182-18}\label{c182-thm:one-full-reconstruction}
Over every field $K$, the following statements hold.
\begin{enumerate}
\item The variety $U$ is smooth over $K$. The map $\Phi$ admits
Zariski-local regular sections over $U$, and the normalization is an
isomorphism over $U$.
\item Every $K$-rational tensor in $U$ has an actual determinant
restriction over $K$. Given its coefficients, the factor maps can be
recovered deterministically by linear algebra and determinant
computations, in a number of field operations polynomial in the dense
input size and the format dimensions. The same algorithm recognizes
membership in $X$ for an arbitrary input with a rank-$n$ flattening.
\end{enumerate}
\end{theorem}

\subsection{Strict transversal inequalities}

For subspaces $W_1,\ldots,W_{s-1}$ of an $s$-dimensional space $W$,
let $\mathcal C(W_1,\ldots,W_{s-1})\subseteq W^*$ be the span of
\[
       w\longmapsto\omega_W(w_1,\ldots,w_{s-1},w),
              \qquad w_j\in W_j.
\]
Here a choice of nonzero volume form only scales the subspace.

\begin{lemma}\label{entry19}\label{orig182-19}\label{c182-lem:strict-transversal-cofactors}
One has $\mathcal C(W_1,\ldots,W_{s-1})=W^*$ if and only if
\[
 \dim\sum_{j\in J}W_j\ge |J|+1
             \quad\text{for every nonempty }J\subseteq[s-1].
 \tag{$\ast$}
\]
\end{lemma}
\begin{proof}
If a sum on the left has dimension less than $|J|$, every
transversal wedge is zero. If it has dimension exactly $|J|>0$,
any nonzero vector in that sum is annihilated by every transversal
cofactor: the vectors selected from those $J$ spaces, together with
that vector, are dependent. Thus fullness implies $(\ast)$.

Conversely fix any nonzero $w\in W$. Condition $(\ast)$ implies
\[
 \dim\bigl((\sum_{j\in J}W_j+Kw)/Kw\bigr)\ge|J|.
\]
Rado's independent-transversal theorem in $W/Kw$ supplies vectors
$w_j\in W_j$ whose images form a basis of that quotient. Their
cofactor does not annihilate $w$. Hence the annihilator of
$\mathcal C$ is zero, proving the assertion. This argument uses
linear spans and does not require that $K$ be infinite.
\end{proof}

Suppose that the last flattening of $t=\Phi(A)$ has rank $n$.
Its factorization through $A_n$ proves that $A_n$ is surjective and
that the cofactor span of $U_i:=\operatorname{im}A_i$, $i<n$, is
$V^*$. In particular
\begin{equation}\label{c182-eq:strict-source-rado}
 \dim U_J\ge |J|+1,\qquad
 U_J:=\sum_{j\in J}U_j,
       \quad\varnothing\ne J\subseteq[n-1].
\end{equation}
Every $U_i$ has dimension at least two.

\begin{lemma}\label{entry20}\label{orig182-20}\label{c182-lem:generic-line-recovery}
Fix $i<n$. On a nonempty Zariski-open subset of $U_i$, the covectors
\[
 v\longmapsto
  \omega(u_1,\ldots,u_{i-1},u,u_{i+1},\ldots,u_{n-1},v),
                   \qquad u_j\in U_j\ (j\ne i),
\]
span the hyperplane $u^\perp\subseteq V^*$.
\end{lemma}
\begin{proof}
Work over an algebraic closure. For a nonempty
$J\subseteq[n-1]\setminus\{i\}$, condition
\eqref{c182-eq:strict-source-rado} gives $\dim U_J\ge|J|+1$.
If equality holds, its application to $J\cup\{i\}$ gives
$U_i\not\subseteq U_J$. Choose $u\in U_i$ nonzero and outside
each of these finitely many proper subspaces $U_i\cap U_J$.
Then, for every such $J$,
\[
 \dim((U_J+Ku)/Ku)\ge |J|+1.
\]
Apply Lemma~\ref{c182-lem:strict-transversal-cofactors} to the $n-2$
projected spaces in the $(n-1)$-dimensional quotient $V/Ku$.
Their cofactor span is its entire dual, identified with $u^\perp$.
\end{proof}

\subsection{The actual linear reconstruction}

First take $m_n=n$ and $A_n=I$. For $i<n$ define a linear subspace
of $\operatorname{Hom}(E_i,V)$ by polynomial identities:
\begin{equation}\label{c182-eq:linear-reconstruction-space}
 L_i(t)=\{F:\ t(x_1,\ldots,x_{n-1},Fx_i)=0
                         \text{ as a polynomial in all }x_j\}.
\end{equation}
The occurrence of $x_i$ in its original slot is retained in this
formula. The equation has degree two in $x_i$ and degree one in
every other input.

\begin{lemma}\label{entry21}\label{orig182-21}\label{c182-lem:one-dimensional-reconstruction}
If the last flattening has rank $n$ and $t=\Phi(A_1,\ldots,A_{n-1},I)$,
then
\[
                              L_i(t)=K A_i.
\]
The equality remains true after every field extension.
\end{lemma}
\begin{proof}
The determinant with a repeated column gives $A_i\in L_i(t)$.
For any $F\in L_i(t)$, Lemma~\ref{c182-lem:generic-line-recovery} gives
$Fx\in K A_ix$ for generic $x\in E_i$, after algebraic closure.
Thus $Fx\wedge A_ix=0$ identically as a polynomial in $x$.
We recall the elementary linear conclusion, including its kernel.
If $x\in\ker A_i$, compare $x+y$ and $y$ for two vectors whose
$A_i$-images are independent; it follows that $Fx=0$.
Consequently $F$ factors through $A_i$. An endomorphism of
$\operatorname{im}A_i$ preserving every line is scalar: compare
two independent vectors and their sum. Since $\operatorname{rank}A_i\ge2$,
this proves $F=cA_i$. The linear systems are defined over $K$,
so their dimensions and kernels commute with field extension.
\end{proof}

For clarity, no polarization division is used. In coordinates the
linear system consists of the coefficients of $x_{ia}^2$ and of
$x_{ia}x_{ib}$ for $a<b$. The latter equation is the sum of the two
ordered contributions. These are the original polynomial coefficients
in characteristic two as well.

For arbitrary $m_n\ge n$, select $n$ independent columns of the last
flattening. Express every other flattening column in this basis,
and let $C:E_n\to K^n$ be the resulting matrix, with its selected
columns equal to the identity. Then
\[
 t(x_1,\ldots,x_n)=\widehat t(x_1,\ldots,x_{n-1},Cx_n).
\]
These equations also define $C$ regularly on an open where a selected
$n$ by $n$ flattening minor is invertible. Every determinant
representation of $t$ has $\ker A_n=\ker C$, so after a common change
of the ambient coordinates and a scalar adjustment in one other block
it gives a representation of $\widehat t$ with last block the identity.

Compute $L_i(\widehat t)$ for $i<n$. On the promised locus each is
one-dimensional. Choose a nonzero solution $F_i$ over $K$ and put
\[
 t_F(x_1,\ldots,x_{n-1},v)
       =\det(F_1x_1,\ldots,F_{n-1}x_{n-1},v).
\]
Over an algebraic closure, Lemma~\ref{c182-lem:one-dimensional-reconstruction}
makes $t_F$ a nonzero scalar multiple of $\widehat t$. The scalar
belongs to $K$: read it from any nonzero coefficient of the two
$K$-tensors. Absorb its inverse into $F_1$. The maps
$F_1,\ldots,F_{n-1},C$ are then an actual representation over $K$.

This construction is also a recognition algorithm without a membership
promise. If one of the linear systems has dimension different from
one, reject. Otherwise construct $t_F$, check that it is nonzero and
proportional to $\widehat t$, and accept exactly when that check
succeeds. Necessity was proved above and sufficiency follows from
the produced determinant representation. All tests are coefficient
identities. Gaussian elimination and one determinant for each output
tensor coordinate have polynomial arithmetic complexity in the dense
input size and format dimensions; no polynomial factorization or
choice of a random field element is required.

\subsection{Regular sections and smoothness}

Over $U_n:=\{t:\operatorname{rank}\operatorname{Flat}_n(t)=n\}$,
choose an invertible flattening minor, so that $C$ and $\widehat t$
are regular. Each coefficient matrix defining $L_i(\widehat t)$ has
constant corank one on geometric points. On the reduced variety
$U_n$ its larger minors vanish identically. Localizing at an appropriate
maximal nonzero minor makes its kernel a free line. Normalize a
nonzero coordinate of its generator to one, and use Gaussian elimination
or Cramer's rule to obtain $F_i$ regularly.

Choose a nonzero coefficient of $t_F$ and localize further at that
coefficient. The ratio between $\widehat t$ and $t_F$ is regular;
its nonvanishing allows the scalar adjustment above. These local
formulas give a regular section $s:W\to\prod_i\operatorname{Hom}(E_i,V)$
of $\Phi$ on an open neighbourhood $W$ of every point of $U_n$.
The identities hold on the reduced schemes, since they hold after
algebraic closure at all geometric points. The construction is defined
over $K$ and covers arbitrary residue fields.

The open inverse image $\Phi^{-1}(W)$ is smooth over $K$, and $W$ is
its retract via $s$ and $\Phi$. Smoothness follows directly from the
infinitesimal lifting criterion: compose a map from a nilpotent
thickening's closed subscheme to $W$ with $s$, lift locally through the
smooth source, and compose the lift with $\Phi$. Since $W$ is of finite
presentation, this is smoothness. Relabeling the anchor proves that
$U$ is smooth. Its normalization is therefore an isomorphism there.
This proves Theorem~\ref{c182-thm:one-full-reconstruction}.

\begin{corollary}[Arbitrary positive formats]\label{entry22}\label{orig182-22}\label{c182-cor:reconstruction-all-formats}
The rational reconstruction, recognition algorithm and local regular
section conclusions hold for every positive format $(m_1,\ldots,m_n)$
on the locus of rank $n$ in at least one flattening. No lower bound on
the other widths is imposed. The local section also proves smoothness
there. The codimension and depth conclusions proved later retain their
stated full-width hypotheses.
\end{corollary}
\begin{proof}
The established closed-restriction theorem supplies a geometric lift in
every positive format. Strict transversal inequalities, the generic
annihilator-line argument, and the coefficient linear systems use only
that the anchor flattening has rank $n$. The same proof therefore
applies without a width change or an additional hypothesis.
\end{proof}

\subsection{The complement in the full matrix source}
\begin{lemma}\label{entry23}\label{orig182-23}\label{c182-lem:source-complement-codimension}
For $m_i\ge n\ge3$, the complement of $\Phi^{-1}(U)$ in
$\mathcal A=\prod_i\operatorname{Hom}(E_i,K^n)$ has codimension
at least $n$.
\end{lemma}
\begin{proof}
If some $A_a$ has rank $n$ but its tensor flattening does not,
the strict cofactor criterion gives a nonempty
$J\subseteq[n]\setminus\{a\}$ with
$\operatorname{rank}[A_j]_{j\in J}\le |J|$.
The complement is therefore contained in the union of the locus
where every $A_i$ is singular and these concatenated determinantal loci.
The first has codimension $\sum_i(m_i-n+1)\ge n$.
For $|J|=j$, the second has codimension
\[
 (n-j)\left(\sum_{i\in J}m_i-j\right)
 \ge j(n-j)(n-1)\ge(n-1)^2\ge n.
\]
The codimension bound follows for their finite union.
\end{proof}

\section{All flattening rank loci of rank at least two}
\label{c182-sec:all-flattening-rank-loci}

Let $n\ge3$. For positive integers $m_1,\ldots,m_n$, write
$E_i=K^{m_i}$ and let $X_{n,\mathbf m}$ be the closed variety of
determinant restrictions
\[
 (x_1,\ldots,x_n)\longmapsto
       \det(A_1x_1,\ldots,A_nx_n),
 \qquad A_i:E_i\longrightarrow K^n.
\]
The closed-image theorem ensures that every geometric point has
such a representation. All rank loci below carry their reduced
induced scheme structure. Let $P_{n,\mathbf m}$ be the Pl\"ucker
algebra of maximal minors of the concatenated $n$ by
$\sum_i m_i$ matrix. Let
\[
 T=\{(t_1,\ldots,t_n):\prod_i t_i=1\},\qquad
 B_{n,\mathbf m}=P_{n,\mathbf m}^{T},
\]
where $T$ scales the matrix blocks. The original mixed-minor
algebra $R_{n,\mathbf m}$ is finite inside this balanced
Pl\"ucker algebra for every positive format. Birationality is
not required in this section.

\begin{lemma}\label{entry24}\label{orig182-24}\label{c182-lem:dimension-all-widths-two}
If every $m_i\ge2$, then over every field
\[
 \dim X_{n,\mathbf m}
 =\dim B_{n,\mathbf m}
 =n\sum_i m_i-n^2-n+2.
\]
\end{lemma}
\begin{proof}
Set $P=P_{n,\mathbf m}$, $B=B_{n,\mathbf m}$, and
$M=\sum_i m_i$. For each $i<n$ choose a maximal minor
$p_i^+$ with block profile
$\mathbf1+e_i-e_n$, and a maximal minor $p_i^-$ with profile
$\mathbf1-e_i+e_n$. These profiles are feasible because every
block has at least two columns, and every chosen minor is a
nonzero element of the domain $P$. Their $T$-characters are
$e_i-e_n$ and $-e_i+e_n$. Put
\[
                        f=\prod_{i<n}p_i^+p_i^-\in B.
\]
It is a nonzero invariant, and all the $p_i^+$ become units in
$P_f$.

The characters of all Pl\"ucker generators lie in the lattice
generated freely by $e_i-e_n$, $i<n$: a generator with profile
$\alpha$ has $\sum_i\alpha_i=n$, so its character is represented
by $\alpha-\mathbf1$, whose coordinate sum is zero. The displayed
root characters are independent in
$X^*(T)=\mathbb Z^n/\mathbb Z\mathbf1$, including in
characteristics dividing $n$. Every homogeneous element of
$P_f$ can therefore be multiplied by a unique Laurent monomial
in $p_1^+,\ldots,p_{n-1}^+$ to become invariant. Weight
decomposition gives the explicit isomorphism
\[
 P_f\simeq B_f[(p_1^+)^{\pm1},\ldots,(p_{n-1}^+)^{\pm1}].
\]
There are no relations over $B_f$ between distinct Laurent
monomials because their characters are distinct. This argument
uses the actual character lattice, without treating the possible
central $\mu_n$ kernel as a smooth subgroup.

The Pl\"ucker cone has dimension $n(M-n)+1$. The Laurent
decomposition subtracts $n-1$ from its dimension, proving the
formula for $B$. The established finite inclusion $R\subseteq B$
gives the same dimension for $R$ and $X$. Nonempty localization
does not change the dimension of these affine domains.
\end{proof}

\begin{lemma}\label{entry25}\label{orig182-25}\label{c182-lem:compression-flattening-kernels}
Every geometric tensor $t\in X_{n,\mathbf m}$ admits a
determinant representation in which
\[
                  \operatorname{rank}A_i
                    =\operatorname{rank}\operatorname{Flat}_i(t)
                    \quad\text{for every }i.
\]
More generally, $t$ belongs to a core variety with factor
dimensions equal to its flattening ranks, pulled back along
the quotient maps by the flattening kernels.
\end{lemma}
\begin{proof}
Start with any determinant representation $t=\Phi(A)$.
Put $N_i=\ker\operatorname{Flat}_i(t)$, let
$\pi_i:E_i\to E_i/N_i$ be the quotient, and choose a linear
section $s_i:E_i/N_i\to E_i$. Since $t$ vanishes whenever
an argument belongs to the corresponding $N_i$, multilinearity
gives
\[
 t(x_1,\ldots,x_n)
  =t(s_1\pi_1x_1,\ldots,s_n\pi_nx_n).
\]
Thus replacing $A_i$ by $A_i s_i\pi_i$ leaves the tensor
unchanged and makes the factor-map rank at most
$\dim(E_i/N_i)=\operatorname{rank}\operatorname{Flat}_i(t)$.
Every flattening factors through its factor map, which gives
the reverse inequality. Restricting each $A_i$ to $s_i(E_i/N_i)$
proves the core assertion.
\end{proof}

\begin{theorem}\label{entry26}\label{orig182-26}\label{c182-thm:all-flattening-rank-codimensions}
Suppose $m_i\ge2$ and choose integers
$2\le r_i\le\min(n,m_i)$ for every $i$. Then the closed
flattening-rank locus
\[
 Z_{\mathbf r}
   =\{t\in X_{n,\mathbf m}:\operatorname{rank}
                    \operatorname{Flat}_i(t)\le r_i\text{ for all }i\}
\]
is geometrically irreducible and has codimension
\[
 \boxed{\quad
  \operatorname{codim}_{X_{n,\mathbf m}}Z_{\mathbf r}
       =\sum_{i=1}^n(n-r_i)(m_i-r_i).
       \quad}
\]
The open subset where all the displayed ranks equal $r_i$ is
nonempty and dense. The standard Grassmann incidence variety,
with fibre $X_{n,\mathbf r}$ over the product of Grassmannians
of $r_i$-dimensional quotients of $E_i$, maps properly and
birationally onto $Z_{\mathbf r}$ and is an isomorphism over
this exact-rank open subset.
\end{theorem}
\begin{proof}
Work first over an algebraic closure. Let
\[
             G=\prod_i\operatorname{Gr}(r_i,E_i)
\]
denote the Grassmannians of quotient spaces, with tautological
quotient bundles $\mathcal Q_i$. In the vector bundle
$\bigotimes_i\mathcal Q_i^*$ over $G$, take the associated
closed subvariety $\mathcal X$ whose fibre is the determinant
restriction variety $X_{n,\mathbf r}$. This is well-defined
because that variety is invariant under changes of bases in
each quotient. On each standard Grassmann chart it is the
product of the chart and $X_{n,\mathbf r}$. It is irreducible,
and
\[
 \dim\mathcal X
  =\sum_i r_i(m_i-r_i)+n\sum_i r_i-n^2-n+2.
\]
Here the core dimension follows from
Lemma~\ref{c182-lem:dimension-all-widths-two}.

The inclusion of quotient duals into $E_i^*$ gives a morphism
$\mathcal X\to\bigotimes_iE_i^*$. Its graph is a closed
incidence subvariety in
$G\times\bigotimes_iE_i^*$, so the map is proper because $G$
is projective. Its image lies in $Z_{\mathbf r}$. Conversely,
Lemma~\ref{c182-lem:compression-flattening-kernels} represents every
$t\in Z_{\mathbf r}$ on its minimal quotient spaces, whose
dimensions are at most $r_i$. Choose subspaces of the flattening
kernels with quotient dimensions exactly $r_i$, and extend the
minimal core by zero to those quotients. Linear pullback preserves
determinant restrictions, so the resulting core belongs to
$X_{n,\mathbf r}$. Hence the map is onto $Z_{\mathbf r}$.
This already proves geometric irreducibility.

The exact-rank open is nonempty. Choose generic maps
$A_i:K^{r_i}\to K^n$ of rank $r_i$. For each subset $J$ of the
input indices, their images satisfy
\[
 \dim\sum_{j\in J}\operatorname{im}A_j
       =\min\left(n,\sum_{j\in J}r_j\right).
\]
These are finitely many nonempty open conditions on the
independent matrix entries. For a nonempty $J$ avoiding a
fixed index $i$, the right hand side is at least $|J|+1$,
because $r_j\ge2$ and $|J|\le n-1$. The strict Rado cofactor
criterion therefore makes the cofactor map of the other blocks
injective on $K^n$, and the $i$th flattening has rank exactly
$r_i$.

Over a tensor with these exact ranks, the only possible
Grassmann quotient in each factor is its quotient by the
flattening kernel. Its core tensor is also uniquely determined.
On the constant-rank locus these kernels depend regularly on
the tensor, by the usual minor charts for kernels of matrices.
This supplies the inverse morphism there. Thus the incidence
map is an isomorphism over the nonempty exact-rank open, and
is proper birational. In particular $Z_{\mathbf r}$ has the
displayed dimension of $\mathcal X$.

Subtracting it from
$\dim X_{n,\mathbf m}=n\sum_i m_i-n^2-n+2$ yields
\[
 \sum_i\bigl(nm_i-r_im_i+r_i^2-nr_i\bigr)
                  =\sum_i(n-r_i)(m_i-r_i).
\]
All varieties, morphisms and equations are defined over $K$;
the dimension and geometric irreducibility conclusions therefore
hold over the original field as stated.
\end{proof}

\begin{corollary}\label{entry27}\label{orig182-27}\label{c182-cor:rank-one-contraction-strata}
Allow arbitrary positive widths $m_i$ and choose
$1\le r_i\le\min(n,m_i)$. Put
\[
 I=\{i:r_i=1\},\quad J=[n]\setminus I,\quad k=|J|.
\]
If $k\ge2$, set $q_j=\min(r_j,k)$ for $j\in J$. Then the
rank locus $Z_{\mathbf r}$ is geometrically irreducible, and
\[
 \dim Z_{\mathbf r}
   =\sum_{i\in I}(m_i-1)
      +\sum_{j\in J}q_j(m_j-q_j)
      +k\sum_{j\in J}q_j-k^2-k+2.
\]
If $k\le1$, the locus is the cone of decomposable tensors and
has dimension
\[
                        \sum_i(m_i-1)+1.
\]
The exact positive rank profile $\mathbf r$ is nonempty precisely
when either every $r_i=1$, or $k\ge2$ and $r_j\le k$ for every
$j\in J$. A cap of zero in any factor gives only the zero tensor.
\end{corollary}
\begin{proof}
The case $I=\varnothing$ is the preceding rank-profile theorem.
For a nonzero tensor with rank at most one in every factor of
$I$, ordinary tensor factorization gives
\[
                        t=\left(\bigotimes_{i\in I}\ell_i\right)
                               \otimes u,
                 \qquad 0\ne\ell_i\in E_i^*.
\]
Compress a determinant representation as in
Lemma~\ref{c182-lem:compression-flattening-kernels}. Its maps in the
rank-one factors become $w_i\ell_i$. The $w_i$, $i\in I$,
are linearly independent, because a dependence would make
every determinant vanish. Contracting the fixed volume form
against them gives a nonzero alternating $k$-form on the
$k$-dimensional quotient by their span. Consequently
$u\in X_{k,(m_j)_{j\in J}}$. Conversely, embedding a
$k$-dimensional determinant representation alongside $|I|$
independent fixed vectors realizes every such tensor $t$.
Thus the locus is the affine Segre product of the linear
factor cones and the indicated active determinant-rank locus.

When $k\ge3$, the active caps are
$2\le q_j\le\min(k,m_j)$. The preceding theorem applied in
order $k$ computes its dimension and irreducibility. When
$k=2$, both active caps equal two. The alternating bilinear
restriction variety is the ordinary matrix variety of rank
at most two: every matrix of that rank factors as $A^T J B$
with $J$ the invertible alternating two by two matrix.
This holds in characteristic two as well. Its dimension is
$2(m_{j_1}+m_{j_2})-4$, which is exactly the displayed active
formula for $q_{j_1}=q_{j_2}=2$. Its rank-two open is nonempty.

Taking an affine Segre product with the $|I|$ nonzero linear
factor cones adds $\sum_{i\in I}m_i-|I|$ to the active
dimension and preserves irreducibility. This proves the
formula for $k\ge2$. For $k=1$ the contracted determinant is
linear; for $k=0$ it is a scalar. Both cases give the usual
decomposable-tensor cone with the stated dimension. Finally,
the active determinant has order $k$, so active ranks cannot
exceed $k$. The nonempty exact-rank opens already established
prove sufficiency of the listed conditions.
\end{proof}

\begin{corollary}\label{entry28}\label{orig182-28}\label{c182-cor:dimension-every-positive-format}
Let $s$ be the number of widths equal to one, let $k=n-s$,
and let $J$ index the widths greater than one. For every
positive target format,
\[
 \dim X_{n,\mathbf m}=
 \begin{cases}
 k\sum_{j\in J}m_j-k^2-k+2,&k\ge2,\\
 \prod_i m_i,&k\le1.
 \end{cases}
\]
In the second case the restriction variety is the entire
ambient tensor space, which is a line or one vector space.
\end{corollary}
\begin{proof}
The width-one factors contract the determinant to order $k$.
For $k\ge3$ apply
Lemma~\ref{c182-lem:dimension-all-widths-two}; for $k=2$ use the
rank-two matrix dimension computed above. The remaining
cases are the linear and scalar determinant contractions.
\end{proof}

\begin{corollary}\label{entry29}\label{orig182-29}\label{c182-cor:exact-all-deficient-boundary}
For $m_i\ge n\ge3$, the locus $Z$ where all flattenings have
rank less than $n$ is geometrically irreducible and
\[
 \operatorname{codim}_X Z
          =c:=\sum_i(m_i-n+1).
\]
The reconstruction theorem consequently gives $(R_{c-1})$ and
\[
 \operatorname{depth}R_{R_{>0}}\le d-c+1,
 \qquad d-\operatorname{depth}R_{R_{>0}}\ge c-1.
\]
At equal width $m$ the defect is at least $n(m-n+1)-1$.
All canonical-module and generic-local-depth conclusions apply
with this value of $c$.
\end{corollary}
\begin{proof}
Take $r_i=n-1\ge2$ in the theorem. The smooth reconstruction
open is $X\setminus Z$, so $\operatorname{Supp}(B/R)\subseteq Z$.
The remaining assertions follow from the depth and canonical-module arguments proved below.
\end{proof}

\section{Depth and extension of regular functions}
\label{c182-sec:depth-and-hartogs}
Assume $m_i\ge n\ge3$, put $M=\sum_i m_i$ and
\[
 d=nM-n^2-n+2,\qquad c=\sum_i(m_i-n+1),\qquad C=B/R.
\]
The exact flattening-rank theorem gives $\operatorname{codim}_X Z=c$,
and reconstruction makes $X\setminus Z$ smooth. Hence $R$ satisfies
Serre's condition $(R_{c-1})$, and $\dim C\le d-c$.

\begin{theorem}\label{entry30}\label{orig182-30}\label{c182-thm:depth-defect-original}
Over every field, the original mixed-minor ring is not
Cohen--Macaulay in any full-width rank $n\ge3$. At its homogeneous
maximal ideal $\mathfrak m=R_{>0}$,
\[
 \operatorname{depth}R_{\mathfrak m}\le d-c+1,
 \qquad d-\operatorname{depth}R_{\mathfrak m}\ge c-1.
\]
For equal widths $m$, the defect is at least $n(m-n+1)-1$.
In particular, at fixed order three it is at least $3m-7$.
For $n\ge4$ Theorem~\ref{c182-thm:generic-deficiency-smoothness}
improves these bounds to $\operatorname{depth}R_{\mathfrak m}\le d-c$
and defect at least $c$, and improves regularity to $(R_c)$.
\end{theorem}
\begin{proof}
The known all-field nonnormality gives $C\ne0$.
The finite normalization $B$ is Cohen--Macaulay of dimension $d$,
and $\sqrt{\mathfrak mB}=B_{>0}$ because the extension is graded,
finite, and has common degree-zero field. Thus
$\operatorname{depth}_{R_{\mathfrak m}}B_{\mathfrak m}=d$.
The nonzero module $C_{\mathfrak m}$ has depth at most its dimension,
which is at most $d-c<d-1$. The depth lemma in
\[
 0\longrightarrow R\longrightarrow B\longrightarrow C\longrightarrow0
\]
gives $\operatorname{depth}R_{\mathfrak m}
=1+\operatorname{depth}C_{\mathfrak m}\le d-c+1$.
Substituting equal widths gives the displayed bounds.
The final strengthening follows from the independently proved
generic-stratum theorem, which places $\operatorname{Supp}C$
in a proper closed subset of the irreducible locus $Z$.
\end{proof}

\begin{corollary}\label{entry31}\label{orig182-31}\label{c182-cor:high-codimension-hartogs}
For every full-width format in rank $n\ge3$, over every field,
\[
 \Gamma(U,\mathcal O_U)=B\supsetneq R,
 \qquad\operatorname{codim}_X(X\setminus U)=c.
\]
The normalization is the finite $(S_2)$-ification of $R$.
Thus these determinant images fail extension of regular functions
across closed sets of arbitrarily high codimension, while they
are regular at every point of smaller codimension.
\end{corollary}
\begin{proof}
The inverse image of $Z$ under the finite normalization has the
same codimension $c\ge3$. On a normal affine variety regular
functions extend across a closed set of codimension at least two.
The normalization is an isomorphism over $U$, so its ring of
regular functions there is $B$. Nonnormality gives the strict inclusion.
Since $R$ satisfies $(R_1)$, its height-one local rings already
agree with those of the normalization. Their intersection in
the common fraction field is $B$, which is the finite $(S_2)$-hull.
\end{proof}

\subsection{The canonical module and the generic nonnormal local rings}

Retain the notation and hypotheses of the one-full-flattening
reconstruction theorem. Set $M=\sum_i m_i$,
$d=nM-n^2-n+2$, and
\[
                     c=\sum_i(m_i-n+1).
\]
Thus $c\ge n\ge3$. The exact flattening-rank theorem proves that
the omitted locus has codimension $c$. The finite normalization
$B$ is Cohen--Macaulay and $C=B/R$ is nonzero. The generic-boundary
theorem sharpens its support bound to
\[
 \dim C\le
 \begin{cases}
 d-c,&n=3,\\
 d-c-1,&n\ge4.
 \end{cases}
\]
Consequently the homogeneous-vertex depth is at most $d-c+1$
in rank three and at most $d-c$ in every rank at least four.

\begin{proposition}\label{entry32}\label{orig182-32}\label{c182-prop:canonical-module-original}
Let $\mathfrak m=R_{>0}$. Then the following assertions hold over
every field.
\begin{enumerate}
\item The natural map induces a graded isomorphism
\[
 H^d_{\mathfrak m}(R)\simeq H^d_{B_{>0}}(B).
\]
Consequently the graded canonical module of $R$, viewed as an
$R$-module, is the already determined canonical module of $B$:
\[
 (\omega_R)_q\simeq P_{(q-nm_1,\ldots,q-nm_n)}.
\]
The top local cohomology $a$-invariant is
$a(R)=-n\max_i m_i$.
\item If $s=\dim C$, then
\[
 H^i_{\mathfrak m}(R)\simeq H^{i-1}_{\mathfrak m}(C)
 \quad(1\le i\le d-1),
\]
and hence $H^{s+1}_{\mathfrak m}(R)\ne0$, whereas
$H^i_{\mathfrak m}(R)=0$ for $s+2\le i\le d-1$.
\item If $\mathfrak p$ is any minimal prime of
$\operatorname{Supp}_R C$, then
\[
 \dim R_{\mathfrak p}=\operatorname{ht}\mathfrak p\ge c,
 \qquad \operatorname{depth}R_{\mathfrak p}=1.
\]
For $n\ge4$, the dimension lower bound improves to $c+1$.
\end{enumerate}
\end{proposition}
\begin{proof}
Apply local cohomology to
$0\longrightarrow R\longrightarrow B\longrightarrow C
\longrightarrow0$. Since $B$ is Cohen--Macaulay of dimension $d$
and $\sqrt{\mathfrak mB}=B_{>0}$, its local cohomology vanishes
below $d$. Since $\dim C\le d-c\le d-3$, the two terms
$H^{d-1}_{\mathfrak m}(C)$ and $H^d_{\mathfrak m}(C)$ vanish.
This proves the top isomorphism and all the lower displayed
isomorphisms. Graded local duality identifies the graded dual
of the top local cohomology with the canonical module. The known
formula for $\omega_B$ therefore gives the formula for $\omega_R$
and its $a$-invariant. Grothendieck nonvanishing for the nonzero
finite graded module $C$ gives $H^s_{\mathfrak m}(C)\ne0$.

At a minimal prime $\mathfrak p$ of the support, $C_{\mathfrak p}$
is a nonzero module of finite length. Its depth is zero.
The finite birational extension is between affine domains of the
same dimension, so primes of $B$ above $\mathfrak p$ have height
$\operatorname{ht}\mathfrak p$. Cohen--Macaulayness of $B$ then
gives
$\operatorname{depth}_{R_{\mathfrak p}}B_{\mathfrak p}
=\operatorname{ht}\mathfrak p\ge c\ge3$.
The localized exact sequence and the depth lemma give
$\operatorname{depth}R_{\mathfrak p}=1$.
When $n\ge4$, the improved support codimension gives
$\operatorname{ht}\mathfrak p\ge c+1$.
\end{proof}

\begin{corollary}\label{entry33}\label{orig182-33}\label{c182-cor:canonical-endomorphisms-original}
For $n\ge3$ and $m_i\ge n$, over every field,
\[
                  \operatorname{End}_R(\omega_R)=B.
\]
In particular neither $R$ nor its localization at the homogeneous
maximal ideal is quasi-Gorenstein.
\end{corollary}
\begin{proof}
The canonical module $\omega_R\simeq\omega_B$ is torsion-free
of rank one over the common fraction field $F$ of $R$ and $B$.
After choosing an $F$-linear identification of
$\omega_B\otimes_B F$ with $F$, every $R$-linear endomorphism
of $\omega_R$ is multiplication by an element of $F$ that
preserves $\omega_B$. Such multiplication is automatically
$B$-linear. Therefore
\[
 \operatorname{End}_R(\omega_R)
       =\operatorname{End}_B(\omega_B)=B.
\]
For the final equality, $\omega_B$ is a rank-one reflexive
module over the normal domain $B$. At each height-one prime it
is free of rank one, so an element of $F$ preserving it belongs
to every height-one localization of $B$ and hence to $B$.
Multiplication by each element of $B$ plainly preserves it.

If $\omega_R$ were free of rank one, its endomorphism ring would
be $R$, contrary to $B\ne R$. The same argument applies after
localizing at $\mathfrak m$: the finite module $C=B/R$ remains
nonzero there, so $B_{\mathfrak m}\ne R_{\mathfrak m}$.
Canonical modules and the endomorphism ring of a finite module
commute with this localization. Thus
$\omega_{R_{\mathfrak m}}$ is not free of rank one either.
\end{proof}

\begin{corollary}\label{entry34}\label{orig182-34}\label{c182-cor:original-serre-cm-quasi-gorenstein}
For the full-width formats $m_i\ge n$, the following
classifications hold over every field.
\begin{enumerate}
\item The original mixed-minor algebra $R_{n,\mathbf m}$ is
normal, satisfies $(S_2)$, and is Cohen--Macaulay exactly in
ranks $n=1$ and $n=2$.
\item It is quasi-Gorenstein exactly when either $n=1$, or
$n=2$ and
\[
             m_1=m_2\quad\hbox{or}\quad\min(m_1,m_2)=2.
\]
In these cases it is Gorenstein.
\end{enumerate}
\end{corollary}
\begin{proof}
Rank one is a polynomial ring. In rank two the established
Pl\"ucker replacement theorem gives $R=B$, and the historical
Cohen--Macaulay and Gorenstein theorems give the assertions.
For $n\ge3$, all-field nonnormality and the new $(R_1)$
property imply failure of $(S_2)$ by Serre's normality
criterion. The depth bound proves failure of
Cohen--Macaulayness, and the preceding corollary proves failure
of the quasi-Gorenstein property. For a Cohen--Macaulay ring
with a canonical module, quasi-Gorensteinness is equivalent to
Gorensteinness, which completes the rank-two classification.
\end{proof}

\begin{corollary}\label{entry35}\label{orig182-35}\label{c182-cor:factorial-canonical-generators}
Let
\[
                 t_n=\prod_{i=1}^n x_{i,1}
                               +\prod_{i=1}^n x_{i,2}
\]
be the tensor of Theorem~\ref{c182-thm:factorial-fiber}. For every
$n\ge3$, every $m_i\ge n$, and every field,
\[
 \mu_{R_{t_n}}\bigl((\omega_R)_{t_n}\bigr)=(n-1)!.
\]
The same number is required to generate the canonical module
of the projective local ring at $[t_n]$. Neither local ring is
quasi-Gorenstein. Every global generating set of $\omega_R$ as
an $R$-module has at least $(n-1)!$ elements; in particular
\[
              \mu_{R_{R_{>0}}}\bigl((\omega_R)_{R_{>0}}\bigr)
                               \ge(n-1)!.
\]
\end{corollary}
\begin{proof}
By Proposition~\ref{c182-prop:canonical-module-original}, the
canonical module of $R$ is $\omega_B$. The exact normalization
fibre at $t_n$ consists of $(n-1)!$ reduced rational points,
each smooth on $\operatorname{Spec}B$. At each such point the
canonical module of $B$ is locally free of rank one. Therefore
\[
                  \omega_B\otimes_R k(t_n)
                          \simeq k^{(n-1)!}.
\]
This assertion needs only the fibres of the canonical lines,
and does not require compatible choices of their trivializations.
Nakayama's lemma gives the exact local generator count. Since
$(n-1)!>1$, the canonical module is not free of rank one.

The original mixed minor
$d=\det(a_1,\ldots,a_n)$ has degree one and $d(t_n)=1$.
The corresponding cone chart is
\[
                  R_d\simeq (R_d)_0[d,d^{-1}],
\]
and likewise for $B$. Thus it is the product of the projective
chart with $\mathbb G_m$. Canonical modules under this Laurent
polynomial extension are obtained by scalar extension, since
$\mathbb G_m$ has a free canonical line. Their generator counts
at $[t_n]$ and $t_n$ consequently agree, proving the projective
claim.

Every global generating set remains a generating set after
localization, so the exact local count is a lower bound globally.
Finally a basis of
$\omega_R/R_{>0}\omega_R$ can be lifted homogeneously to a
global generating set by graded Nakayama. Its cardinality is
the minimal generator count at the homogeneous maximal ideal,
which proves the last inequality.
\end{proof}

\section{Explicit quotient charts on the full-flattening locus}

Let $k$ be a field, let $n\geq3$, and let $m_1,\ldots,m_n\geq n$.
Write $V=k^n$, $E_i=k^{m_i}$, and
\[
 S=k[\operatorname{Hom}(E_1,V)\oplus\cdots\oplus
       \operatorname{Hom}(E_n,V)].
\]
For a tuple $A=(A_1,\ldots,A_n)$, put
\[
 \Phi(A)(x_1,\ldots,x_n)
       =\det(A_1x_1,\ldots,A_nx_n).
\]
Let $R$ be the algebra generated by the coefficients of $\Phi$, and
let $X=\operatorname{Spec}R$.  The existing normalization theorem identifies
the normalization with
\[
 B=S^{\mathrm{SL}(V)\times T},\qquad
 T=\{(t_1,\ldots,t_n)\in\mathbb G_m^n:\prod_i t_i=1\}.
\]
In particular, $\nu:Y=\operatorname{Spec}B\longrightarrow X$ is finite
and birational, and the matrix parameterization factors as
$\Phi=\nu\circ\pi$, with every geometric point of $Y$ admitting
a matrix lift.  Its dimension is
\[
 D=n\sum_i m_i-n^2-n+2.
\]
All statements below concern the full matrix source and its original
owner blocks.  No owner spaces are identified.

\begin{lemma}[Strict transversal inequalities]\label{entry36}\label{orig182-36}\label{c182-lem:strict-transversal}
Suppose $A_a$ has rank $n$, and set $U_i=\operatorname{im}A_i$.
The $a$th flattening of $\Phi(A)$ has rank $n$ if and only if
\begin{equation}\label{c182-eq:strict-transversal}
 \dim\sum_{i\in J}U_i\geq |J|+1
 \quad\text{for every nonempty }J\subseteq[n]\setminus\{a\}.
\end{equation}
Under these conditions, for every $j\ne a$ there is a nonzero maximal
minor $M_j$ which uses one column from every owner other than $a$ and
one additional column from owner $j$.
\end{lemma}

\begin{proof}
The flattening has full rank precisely when the covectors
\[
 v\longmapsto\det(u_1,\ldots,u_{a-1},v,u_{a+1},\ldots,u_n),
 \qquad u_i\in U_i,
\]
span $V^*$.  If $\dim U_J<|J|$, all such determinants
vanish.  If $\dim U_J=|J|$, all these covectors vanish on $U_J$.
Both possibilities exclude full rank.

Conversely, assume \eqref{c182-eq:strict-transversal} and fix $0\ne v\in V$.
In $V/kv$ the images of the $U_i$ satisfy the usual transversal
inequalities, since quotienting by a line decreases every dimension
by at most one.  Rado's independent-transversal theorem therefore
provides $n-1$ independent choices in this quotient.  Their determinant
with $v$ is nonzero.  Thus the displayed covectors have zero common
kernel and span $V^*$.

To construct $M_j$, apply the same theorem to the list of $n$ subspaces
consisting of every $U_i$, $i\ne a$, together with a second copy of
$U_j$.  The only additional inequalities are exactly
\eqref{c182-eq:strict-transversal}.  Expansion in the original columns
then supplies a nonzero minor of the required owner degrees.
\end{proof}

\begin{theorem}[Explicit smooth normalization chart]\label{entry37}\label{orig182-37}\label{c182-thm:explicit-chart}
At every matrix tuple for which some flattening has rank $n$, the
normalization has a Zariski neighborhood isomorphic to an open subset
of $\mathbb A^{D-1}\times\mathbb G_m$.  The source map to this
neighborhood is, after the indicated invariant localization, a product
projection with factor $\mathrm{SL}_n\times\mathbb G_m^{n-1}$.
These descriptions are defined over $\mathbb Z$ and apply in every
characteristic, including characteristics dividing $n$.
\end{theorem}

\begin{proof}
Relabel the anchor as $a=n$.  Choose $n$ anchor columns whose matrix
$G$ is invertible, and put $d=\det G$.  Set
\[
 X_i=G^{-1}A_i\quad(i<n),\qquad
 Z=G^{-1}A_{n,\mathrm{remaining}}.
\]
The entries of $Z$ are absent when $m_n=n$.  On $d\ne0$, the
$\mathrm{SL}_n$ quotient is the polynomial ring
\[
 k[d,d^{-1},(X_i)_{i<n},Z].
\]
This follows directly by writing
$G=L\operatorname{diag}(d,1,\ldots,1)$ with $L\in\mathrm{SL}_n$.
Thus it is a statement about the whole coordinate ring, not only its
fraction field.

Choose nonzero minors $M_j$ as in Lemma~\ref{c182-lem:strict-transversal}.
Then
\[
 f=d\prod_{j<n}M_j
\]
has degree $n$ in every original owner block.  Consequently $f\in B$,
and $f$ does not vanish at the tuple under consideration.  The
localization at $f$ makes $d$ invertible, so the preceding coordinates
are available on the actual invariant open $Y_f$.

For each $i<n$ choose an entry $x_i$ of $X_i$ which is nonzero at the
tuple.  Define
\[
 Y_i=x_i^{-1}X_i,\qquad \delta=d\prod_{i<n}x_i.
\]
The selected entry of each $Y_i$ is one.  The torus acts by
\[
 X_i\longmapsto z_iX_i,\qquad
 d\longmapsto\Bigl(\prod_{i<n}z_i\Bigr)^{-1}d,
 \qquad Z\longmapsto Z,
\]
where $z_i=t_i/t_n$.  This is the effective split torus.  Its
invariant ring agrees with the original torus invariant ring because
the homomorphism $T\longrightarrow\mathbb G_m^{n-1}$ is faithfully
flat.  No extraction of an $n$th root is used.

In particular, $\delta$ is an invariant regular function on $Y_f$.
Each $M_j$ equals $d$ times the corresponding determinant in the
$X_i$.  After substitution $X_i=x_iY_i$, the total exponent of every
$x_i$ in their product is $n$.  Therefore
\[
 f=\delta^n F(Y),
 \qquad
 F(Y)=\prod_{j<n}m_j(Y),
\]
where $m_j(Y)$ is the same selected minor in the normalized blocks.
It follows that the complete invariant localization is
\begin{equation}\label{c182-eq:full-chart-ring}
 B_{f,\delta}
   =k[\delta,\delta^{-1},\text{all unselected entries of }Y_i,
                    Z,F(Y)^{-1}].
\end{equation}
This is an open Laurent-polynomial ring.  There are
$n\sum_i m_i-n^2-(n-1)$ free entries and the additional coordinate
$\delta$, giving dimension $D$.

In the full localized matrix source, retain the independent unit
coordinates $x_1,\ldots,x_{n-1}$ and the factor $L\in\mathrm{SL}_n$.
The substitutions above and
\[
 d=\delta\prod_{i<n}x_i^{-1},\qquad X_i=x_iY_i
\]
are mutually inverse.  Thus the full source is the product of the
chart \eqref{c182-eq:full-chart-ring} with
$\mathrm{SL}_n\times\mathbb G_m^{n-1}$, and $\pi$ is its projection.
Every unselected matrix entry remains unrestricted, including zero.
\end{proof}

\begin{lemma}[Uniqueness and differential rigidity]\label{entry38}\label{orig182-38}
Let $t=\Phi(A)$ have a rank-$n$ flattening.  Every matrix lift of $t$
belongs to a single effective gauge orbit, and the kernel of the
matrix parameterization differential has dimension $n^2+n-2$.
\end{lemma}

\begin{proof}
Again use the anchor $a=n$ and the selected $n$ anchor columns $G$.
The full flattening has the same kernel as $A_n$.  Hence its tensor
coordinates determine both the invertibility of the selected columns
in every lift and the normalized remaining columns $Z$.
Normalize the selected anchor columns to the identity by applying
$G^{-1}$ on the left and multiplying one other owner by $\det G$;
this preserves the tensor.  Comparing
two normalized lifts now amounts to comparing maps $A_i,A_i':E_i\to V$
for $i<n$ that produce the same multilinear form with final slot $V$.

Fix $i<n$.  A generic $u\in U_i$ lies outside $U_J=\sum_{j\in J}U_j$
whenever $J\subseteq[n-1]\setminus\{i\}$ and
$\dim U_J=|J|+1$.  Indeed, the strict inequality for $J\cup\{i\}$
implies $U_i\not\subseteq U_J$.  In $V/ku$, the remaining $n-2$
subspaces therefore satisfy the strict transversal inequalities.
Applying Lemma~\ref{c182-lem:strict-transversal} in this quotient shows
that, with $x_i$ fixed and $A_ix_i=u$, the covectors obtained by
varying the other inputs span $u^\perp$.

For the other lift these same covectors annihilate $A_i'x_i$,
because insertion of this vector in the anchor slot repeats the
$i$th vector in a determinant.  Hence $A_i'x_i\in kA_ix_i$ for
generic $x_i$.  The strict inequality for the singleton $\{i\}$
gives $\operatorname{rank}A_i\geq2$.  The elementary linear-map
lemma that two maps are proportional when their generic values are
collinear and one has rank at least two now gives $A_i'=c_iA_i$.
The product of the $c_i$ equals one because $t\ne0$.
Restoring the arbitrary anchor matrix gives one effective gauge
orbit, of dimension $n^2+n-2$.

The same argument proves the assertion about the differential.
First remove the anchor variation by a common left change of basis.
For a deformation $A_i+\epsilon\dot A_i$ whose tensor derivative is
zero, differentiate the determinant identity obtained by inserting
$A_ix_i$ in the anchor slot.  It gives
$t(\ldots,x_i,\ldots,\dot A_ix_i)=0$.  The preceding annihilator
calculation forces $\dot A_i=c_iA_i$, and $\sum_{i<n}c_i=0$.
Together with the anchor directions, this gives exactly
$n^2+n-2$ tangent directions.  This argument uses the polynomial
identity with repeated vectors and remains valid in characteristic
two.
\end{proof}

\begin{corollary}[The normalization is an isomorphism there]\label{entry39}\label{orig182-39}
The finite normalization map $\nu$ is an isomorphism over the union
of the rank-$n$ flattening opens.  This open subset of $X$ is smooth
over $k$.
\end{corollary}

\begin{proof}
It suffices to check the assertion after algebraic closure.  The
previous lemma gives a single geometric point in every normalization
fiber over this open.  The explicit product chart shows that the
matrix source differential surjects onto the normalization tangent
space, with kernel of dimension $n^2+n-2$.  The differential-rigidity
lemma therefore makes the tangent map $T_yY\to T_xX$ injective.
The finite fiber has a single point and zero tangent space; its
Artin local ring is the residue field by Nakayama's lemma.

Localize the finite inclusion $R\subset B$ at $x$.  Since the fiber
ring is the residue field, $1$ spans $B_x/\mathfrak m_xB_x$.
The finite module $B_x/R_x$ has zero reduction modulo
$\mathfrak m_x$, and another application of Nakayama gives
$B_x=R_x$.  Thus the finite map is an isomorphism on this open.
Smoothness follows from \eqref{c182-eq:full-chart-ring} and descends to
the original field.
\end{proof}

\section{Divisor classes and the complete Cox ring}
\label{c182-sec:classes-and-cox}

Keep $n\ge3$, $m_i\ge n$, and $M=\sum_i m_i$.  Write
$\mathcal A=\prod_i\operatorname{Hom}(k^{m_i},k^n)$ for the full
matrix source, $X=\operatorname{Spec}R$ for its determinant-tensor
image, and $Y=\operatorname{Spec}B$ for the normalization.  Let
$U\subset X$ be the open where at least one flattening has rank $n$.
The reconstruction theorem identifies $U$ with its inverse image in
$Y$.  Both $Y\setminus U$ and $\mathcal A\setminus\Phi^{-1}(U)$
have codimension at least $n$.

Put
\[
 \Lambda=\{w=(w_1,\ldots,w_n)\in\mathbb Z^n:\sum_iw_i=0\}.
\]
Let $P=k[\mathcal A]^{\mathrm{SL}_n}$ be the full Pl\"ucker algebra,
graded by the original owner multidegrees.  If $p\in P$ has block
multidegree $\alpha$ and Pl\"ucker degree $d$, then
$\sum_i\alpha_i=nd$.

\begin{theorem}\label{entry40}\label{orig182-40}\label{c182-thm:class-and-cox}
Over every field, the following statements hold.
\begin{enumerate}
\item There are natural isomorphisms
\[
              \operatorname{Cl}(B)\simeq\operatorname{Pic}(U)
                       \simeq\Lambda\simeq\mathbb Z^{n-1}.
\]
Localization at the homogeneous vertex induces an isomorphism
$\operatorname{Cl}(B)\simeq\operatorname{Cl}(B_{B_{>0}})$.
Moreover $\operatorname{Pic}(Y)=0$, and $Y$ is not
$\mathbb Q$-factorial at its vertex.
\item With the associated-bundle convention specified below, the
canonical class is
\[
              [\omega_B]=(M-nm_1,\ldots,M-nm_n)\in\Lambda.
\]
\item The Cox ring of $Y$ is the full Pl\"ucker algebra $P$, with
class-group grading
\[
                  \deg_{\operatorname{Cl}}(p)=\alpha-d\mathbf1.
\]
In particular its degree-zero part is exactly the normalization $B$.
Equivalently, the module of sections of the divisorial class $w$ is
\[
       P^{[w]}=\bigoplus_{d\ge0}P_{d\mathbf1+w},
\]
where a component with a negative block degree is zero.
\item The normalization is $\mathbb Q$-Gorenstein if and only if all
widths $m_i$ are equal.  If the widths are unequal, it fails to be
$\mathbb Q$-Gorenstein already at the homogeneous vertex.  If they
are equal, the established canonical-module theorem makes $B$
Gorenstein over every field.
\end{enumerate}
\end{theorem}

\subsection{The effective gauge torsor}

The effective group preserving every determinant tensor is
\[
 H=
 \{(g,\lambda_1,\ldots,\lambda_n):
        g\in\mathrm{GL}_n,\ \lambda_i\in\mathbb G_m,
        \det(g)\prod_i\lambda_i=1\}
 \big/\{(zI,z^{-1},\ldots,z^{-1})\}.
\]
It acts by $A_i\mapsto\lambda_i gA_i$.  There is a unique representative
with $\lambda_1=1$, and then $\lambda_n$ is eliminated by the displayed
determinant relation.  Thus
\[
                    H\simeq\mathrm{GL}_n\times\mathbb G_m^{n-2}
\]
as a smooth group over $k$.  Its derived subgroup is the original
$\mathrm{SL}_n$.  A character of $H$ is uniquely
\[
                   \chi_w(g,\lambda)=\prod_i\lambda_i^{w_i},
                          \qquad w\in\Lambda.
\]
Indeed the condition $\sum_iw_i=0$ is exactly descent through the
central scalar quotient.  This description does not require that
the characteristic be coprime to $n$.

Let $\mathcal V=\Phi^{-1}(U)$.  The reconstruction theorem gives
Zariski-local regular sections of $\mathcal V\to U$ and identifies
each geometric fiber with one gauge orbit.  The action is scheme-free:
if a full anchor block is fixed, its surjectivity makes $g$ scalar;
the other nonzero blocks then make every $\lambda_i$ the reciprocal
scalar, which is the identity in $H$.  The explicit normalization
charts, or the same reconstruction formulas applied to two lifts,
identify
\[
                  H\times\mathcal V
                       \xrightarrow{\ \sim\ }
                          \mathcal V\times_U\mathcal V.
\]
Hence $\mathcal V\to U$ is an $H$-torsor, locally trivial in the
Zariski topology.  All these assertions hold as scheme statements.

\subsection{All line bundles and all sections}

The complement of $\mathcal V$ in affine space has codimension at
least two.  Consequently
\[
 \Gamma(\mathcal V,\mathcal O)=k[\mathcal A],\qquad
 \Gamma(\mathcal V,\mathcal O)^*=k^*,\qquad
 \operatorname{Pic}(\mathcal V)=0.
\]
The first equality is extension across codimension two in a normal
affine space.  The last follows because affine space is factorial,
and deleting a subset of codimension at least two preserves its
divisor class group.

Every $H$-linearized line bundle on $\mathcal V$ is therefore a
trivial line bundle with a linearization.  An invertible function on
$H\times\mathcal V$ extends to $H\times\mathcal A$ and has the form
$c\chi(h)$: this follows directly from
$H\simeq\mathrm{GL}_n\times\mathbb G_m^{n-2}$ and the fact that
adjoining polynomial variables adds no units.  The cocycle and
identity conditions make $c=1$ and $\chi$ a character.  Thus
\[
                \operatorname{Pic}^H(\mathcal V)=X^*(H)=\Lambda.
\]
Descent along the torsor identifies this with $\operatorname{Pic}(U)$.
Since $U$ is smooth and its complement in the normal variety $Y$ has
codimension at least two, restriction gives
$\operatorname{Cl}(B)=\operatorname{Cl}(U)=\operatorname{Pic}(U)$.

For the sign convention, let $L_w$ be the associated line bundle
obtained from the action
\[
                  h\cdot(A,z)=(hA,\chi_w(h)z).
\]
A section of $L_w$ is exactly a regular function $f$ on $\mathcal V$
satisfying $f(hA)=\chi_w(h)f(A)$.  Such a function extends uniquely
to the full matrix source.  Summing these spaces over all characters
gives
\[
 \bigoplus_{w\in\Lambda}\Gamma(U,L_w)
        =k[\mathcal A]^{H_{\mathrm{der}}}
        =k[\mathcal A]^{\mathrm{SL}_n}=P.
\]
The tensor products of the associated line bundles give the same
multiplication as polynomial multiplication in $P$.  Reflexive
extension from $U$ to $Y$ supplies the divisorial sheaves that define
the Cox ring, so this is an isomorphism of graded algebras, not just
an identification of their graded vector spaces.

Finally, a maximal-minor polynomial of multidegree $\alpha$ and
Pl\"ucker degree $d$ transforms by
\[
                (\det g)^d\prod_i\lambda_i^{\alpha_i}
                         =\prod_i\lambda_i^{\alpha_i-d}.
\]
Its class degree is therefore $\alpha-d\mathbf1$, as asserted.
Every original owner degree is retained in this description.

\subsection{The canonical class and the vertex}

The determinant of the action of $H$ on the ambient matrix space is
\[
               (\det g)^M\prod_i\lambda_i^{nm_i}.
\]
The natural action on top differential forms has the inverse
character.  The determinant of the adjoint action on
$\operatorname{Lie}H$ is one, since $H$ is reductive.  Thus the
relative cotangent determinant of the torsor contributes no
character, and $\omega_U$ corresponds to
\[
 (\det g)^{-M}\prod_i\lambda_i^{-nm_i}
          =\prod_i\lambda_i^{M-nm_i}.
\]
This proves the canonical-class formula, consistently with the
complete canonical-module formula already established in the paper.

For any class $w$, its divisorial module $P^{[w]}$ is finite,
graded, and rank-one torsion-free.  If it is invertible at the
homogeneous maximal ideal, its reduction there has dimension one,
so choose a homogeneous generator
of that reduction.  Graded Nakayama makes it a generator of the
entire module.  Torsion-freeness then gives a graded isomorphism
$P^{[w]}\simeq B(a)$ for some shift $a$, and hence $w=0$.
The localization map on class groups is surjective because every
prime divisor in the local scheme is the restriction of its closure
in $Y$; the preceding argument proves injectivity.  Any globally
invertible divisorial module is invertible at the vertex, proving
$\operatorname{Pic}(Y)=0$.  A nonzero class has no Cartier positive
multiple at the vertex because $\Lambda$ is torsion-free.  Since
$n-1>0$, this also proves failure of $\mathbb Q$-factoriality there.

Apply the same argument to a positive reflexive power
$\omega_B^{[r]}$ that is invertible at the vertex.  It yields
$r[\omega_B]=0$ in the divisor class group.

The class group is torsion-free.  Therefore the displayed canonical
class must vanish, which is equivalent to $nm_i=M$ for every $i$,
and hence to equality of all widths.  Conversely, for equal widths
the established formula $\omega_B\simeq B(-nm_1)$ proves
Gorensteinness.  This establishes the exact $\mathbb Q$-Gorenstein
classification without assuming that an arbitrary Cartier divisor
on the affine cone is principal.

\section{An exact factorial normalization fiber}
\label{c182-sec:factorial-normalization-fiber}

Let $k$ be any field, let $n\ge3$, and let $m_i\ge n$.  Keep the
original owner spaces $E_i=k^{m_i}$ and the ambient space $V=k^n$.
Let $R=R_{n,\mathbf m}$ be the mixed-minor algebra, let $B$ be its
established normalization, and let
$\nu:Y=\operatorname{Spec}B\to X=\operatorname{Spec}R$ be the
finite normalization map.  The coordinates $x_{i,j}$ below are the
original input coordinates of owner $i$.

\begin{theorem}\label{entry41}\label{orig182-41}\label{c182-thm:factorial-fiber}
For the explicit tensor
\[
                 t_n=\prod_{i=1}^n x_{i,1}
                              +\prod_{i=1}^n x_{i,2},
\]
the entire normalization fiber is
\begin{equation}\label{c182-eq:factorial-fiber-algebra}
                  B\otimes_R k(t_n)\simeq k^{(n-1)!}.
\end{equation}
Every point of this fiber is $k$-rational and smooth on $Y$.
Consequently:
\begin{enumerate}
\item $X$ has exactly $(n-1)!$ geometric branches at $t_n$, and
each normalized branch is smooth.
\item The minimal numbers of local module generators are exactly
\[
 \mu_{R_{t_n}}(B_{t_n})=(n-1)!,\qquad
 \mu_{R_{t_n}}((B/R)_{t_n})=(n-1)!-1.
\]
In particular, any global set of generators of the normalization
as an $R$-module has at least $(n-1)!$ elements.
\item The Hilbert--Samuel multiplicity and the minimal number of
canonical-module generators at the same point are exactly
\[
 e(\mathcal O_{X,t_n})=(n-1)!,\qquad
        \mu_{R_{t_n}}(\omega_{R,t_n})=(n-1)!.
\]
\item The normalization is strictly larger than the
seminormalization and the weak normalization in every rank
$n\ge3$, over every field.
\end{enumerate}
The same fiber and branch count occur for the projective
normalization over the line $[t_n]$.
\end{theorem}

\subsection{A complete integral coefficient scheme}

Write the first and second vectors of owner $i$ as $a_i,b_i$.
The coefficient of $\prod_i x_{i,1}$ forces
$\det(a_1,\ldots,a_n)=1$.  Thus a common $\mathrm{SL}_n$ change of
coordinates normalizes $a_i=e_i$.  Let $C=[b_1\ \cdots\ b_n]$.
Every remaining coefficient containing only the first two original
letters is a principal minor of $C$.  The complete equations are
\begin{equation}\label{c182-eq:principal-minor-fiber}
 \det C_J=0\quad(\varnothing\ne J\subsetneq[n]),\qquad
                         \det C=1.
\end{equation}
These equations are considered over $\mathbb Z$, with all $n^2$
entries of $C$ retained.

\begin{lemma}\label{entry42}\label{orig182-42}\label{c182-lem:cycle-scheme}
The entire scheme \eqref{c182-eq:principal-minor-fiber} is the disjoint
union of $(n-1)!$ copies of $\mathbb G_m^{n-1}$ over $\mathbb Z$.
The components are indexed by the directed Hamilton cycles on
$[n]$.  On the component indexed by $\sigma$, the only nonzero
entries are
\[
                    c_i=C_{\sigma(i),i},\qquad
                \prod_i c_i=(-1)^{n-1}.
\]
\end{lemma}

\begin{proof}
First classify geometric points over an arbitrary residue field.
Draw an edge $i\to j$ when $C_{j,i}\ne0$.  The full determinant is
nonzero, so the graph contains a directed cycle.  Choose a shortest
one, of length $\ell$.  Any additional edge between its vertices
would be a chord that, together with a segment of the cycle, gives
a shorter directed cycle.  Hence the induced subgraph on these
vertices is exactly that cycle, and its principal determinant is
its nonzero edge product up to sign.  Equation
\eqref{c182-eq:principal-minor-fiber} forces $\ell=n$.  Any further edge
on this Hamilton cycle would again give a shorter cycle, so the
support is exactly one Hamilton cycle.

It remains to retain the scheme structure.  Fix a cycle and invert
all its edge entries.  In cyclic order, consider consecutive
intervals of length $\ell=1,\ldots,n-1$.  Inductively suppose that
every return chord closing a shorter interval has vanished.  In the
principal determinant of an interval of length $\ell$, the last
vertex has no permissible image except the first: its other
backward edges have already vanished, as has its diagonal entry.
Once that image is fixed, the preceding vertex must map to the
last, and continuing backwards forces every forward cycle edge.
Thus this principal determinant is, up to sign, the interval's
return chord times its $\ell-1$ cycle edges.  The edge factors are
units, so the return chord vanishes.  At the end of the induction
every noncycle entry is zero.

The full determinant now reduces to
$(-1)^{n-1}\prod_i c_i=1$.  The localized coordinate ring is
therefore
\[
 \mathbb Z[c_1^{\pm1},\ldots,c_n^{\pm1}]
             /(\prod_i c_i-(-1)^{n-1})
          \simeq\mathbb Z[c_1^{\pm1},\ldots,c_{n-1}^{\pm1}].
\]
Every step was an ideal identity using only unit cycle edges.
The cycle opens cover all geometric points by the preceding graph
argument, and hence cover the whole scheme.  Distinct cycle opens
have empty intersection because every edge outside a chosen cycle
is zero on its chart.  This proves the integral disjoint-union
description, including reducedness in every characteristic.
\end{proof}

The original extra input columns are also determined scheme-theoretically.
Fix an owner $i$ and one of its columns beyond the second, denoted
$z$.  On a cycle chart, for each ambient coordinate $j$ choose first
or second vectors from the other owners so that they cover every
coordinate basis vector except $e_j$.  Explicitly, begin with all
first vectors except $a_i$.  For $j=i$ this is already the desired
choice.  For $j\ne i$, replace them by second vectors along the
proper directed cycle path from $j$ to the predecessor of $i$;
this path avoids owner $i$.
The missing coordinate moves from $i$ to $j$.  The coefficient
containing $z$ and these chosen vectors is a unit times its $j$th
coordinate.  The tensor $t_n$ makes that coefficient zero.  Thus
every coordinate of every extra original column vanishes, without
dropping any original coefficient equation.

\subsection{The actual normalization chart}

The preceding source decomposition alone does not assume that
invariants commute with taking a fiber.  We now construct the
normalization chart on which that conclusion is valid.

Before setting the tensor equal to $t_n$, put
\[
 A=[a_1\ \cdots\ a_n],\qquad d=\det A,
       \qquad X_{j,i,\ell}=(A^{-1}A_i e_\ell)_j\quad(\ell\ge2).
\]
The nonzero function $d$ is an original mixed minor, so $d\in R$.
On $d\ne0$, the complete $\mathrm{SL}_n$ quotient ring is
\[
                  k[d,d^{-1},(X_{j,i,\ell})].
\]
For a Hamilton cycle $\sigma$, define the original minor product
\begin{equation}\label{c182-eq:cycle-separator}
 Q_\sigma=\prod_{i=1}^n
  \det(a_1,\ldots,a_{\sigma(i)-1},b_i,
                         a_{\sigma(i)+1},\ldots,a_n).
\end{equation}
Every owner occurs $n$ times across these $n$ factors: it is removed
once as a first vector and inserted once as a second vector.
Consequently $Q_\sigma\in B$ with original owner degrees
$(n,\ldots,n)$.  In the quotient coordinates,
\[
                    Q_\sigma=d^n\prod_i X_{\sigma(i),i,2}.
\]
Localizing at $dQ_\sigma$ therefore inverts every cycle edge.

The residual effective torus acts by
\[
            X_{j,i,\ell}\longmapsto t_i t_j^{-1}X_{j,i,\ell}.
\]
Its character lattice is
$\Lambda=\{w\in\mathbb Z^n:\sum_iw_i=0\}$.
The cycle-edge weights $e_i-e_{\sigma(i)}$ have the single relation
that their sum is zero; deleting any one gives a primitive basis
of $\Lambda$.  Normalize the corresponding $n-1$ unit edges to
one.  This is a Laurent-monomial change of variables with an
integral inverse.  In particular it requires no root extraction
in characteristics dividing $n$.

Let $u$ be the product of the original cycle edges, and normalize
every other $X$ entry using its character in that basis.  Denote
all these unrestricted normalized entries by $z_\alpha$.  The
complete invariant chart is
\begin{equation}\label{c182-eq:cycle-quotient-chart}
                     B_{dQ_\sigma}
                       =k[d,d^{-1},u,u^{-1},(z_\alpha)].
\end{equation}
The full matrix source on this open is the product of this chart
with $\mathrm{SL}_n\times\mathbb G_m^{n-1}$.  Thus the source map
is faithfully flat there, and every original unrestricted matrix
entry remains a coordinate of this product until the actual fiber
equations are imposed.  The chart is smooth of dimension
$n\sum_i m_i-n^2-n+2$.

By Lemma~\ref{c182-lem:cycle-scheme} and the original extra-column
equations, the fiber in \eqref{c182-eq:cycle-quotient-chart} is exactly
\[
                       d=1,\qquad u=(-1)^{n-1},\qquad z_\alpha=0.
\]
It is one reduced $k$-rational point.  Every geometric point of
the normalization fiber lifts to the original matrix source by
the normalization theorem.  The classification of that source
therefore shows that these charts cover the entire normalization
fiber.  They are disjoint on it, proving
\eqref{c182-eq:factorial-fiber-algebra}.

More explicitly, $(-1)^{n-1}Q_\sigma$ is the coordinate idempotent
of the point indexed by $\sigma$: it has value one on that cycle
and zero on every other cycle.  The fiber algebra and its complete
set of idempotents are thus specified in the original Pl\"ucker
coordinates.

\subsection{Branches, generators, and seminormalization}

All points of the normalization fiber are rational and smooth,
so they remain distinct and geometrically unibranch after every
field extension.  For an excellent reduced local ring with finite
normalization, its geometric branches are indexed by this geometric
normalization fiber.  This gives the exact branch count.

Nakayama's lemma gives
$\mu_{R_{t_n}}(B_{t_n})=\dim_k(B\otimes_R k(t_n))=(n-1)!$.
After tensoring $R\to B\to B/R\to0$ with $k(t_n)$, the image of
$R\otimes_R k(t_n)$ is exactly the one-dimensional span of $1$.
The second generator equality follows.

For the multiplicity, put $A=R_{t_n}$ and $\widetilde A=B_{t_n}$.
The reduced split fiber gives
$\mathfrak m_A\widetilde A=\operatorname{Jac}(\widetilde A)$.
Completing decomposes $\widetilde A$ into $(n-1)!$ regular local
rings of dimension $\dim A$, each with residue field $k$, and the
extended ideal is their maximal ideal.  Each contributes
Hilbert--Samuel multiplicity one.  Thus
$e_{\mathfrak m_A}(\widetilde A)=(n-1)!$.
The finite birational module $\widetilde A$ has rank one over $A$;
equivalently its quotient by $A$ has smaller dimension.
Additivity of multiplicities therefore gives
$e(A)=e_{\mathfrak m_A}(\widetilde A)=(n-1)!$.

The full-flattening reconstruction theorem shows that $B/R$ is
supported in codimension at least $n\ge3$.  The canonical modules
consequently agree: $\omega_R\simeq\omega_B$ as $R$-modules.
For completeness, write $R$ as a quotient of a polynomial ring
$S$ of dimension $N$, and put $a=N-\dim R$.  The dimension bound
on $B/R$ makes $\operatorname{Ext}^a_S(B/R,S)$ and
$\operatorname{Ext}^{a+1}_S(B/R,S)$ vanish.  Applying
$\operatorname{Ext}_S(-,S)$ to $0\to R\to B\to B/R\to0$
gives the asserted canonical-module isomorphism.
At $t_n$, every normalization point is smooth, so the canonical
module of the semilocal ring $\widetilde A$ is invertible and
hence free of rank one.  Its $A$-module generator number is
therefore the same as that of $\widetilde A$, namely $(n-1)!$.
This is a statement about the canonical module; it does not
assign a Cohen--Macaulay type to the non-Cohen--Macaulay ring $R$.

The finite seminormalization map is subintegral, and the weak
normalization map is a universal homeomorphism.  Each therefore
has only one geometric point over $t_n$.  Since $(n-1)!\ge2$,
neither can equal the normalization.  Finally $d$ is a degree-one
original tensor coordinate and $d(t_n)=1$.  Fixing that coordinate
identifies the relevant affine chart of the projective tensor
variety with the same fiber problem, proving the projective assertion.

\section{Binary formats and the symplectic-complement involution}
\label{c182-sec:binary-normalization}

Let $n\ge3$, let each original owner space have dimension two, and
write $R=R_{n,(2,\ldots,2)}$.  Let $P$ be the full Pl\"ucker algebra
of the $n$ by $2n$ source, and let
\[
              B=\bigoplus_{d\ge0}P_{(d,\ldots,d)}.
\]
The arbitrary-profile finite-image theorem gives a finite inclusion
$R\subseteq B$, and $B$ is normal.  In this binary format that
inclusion has generic degree two, rather than being birational.

\begin{theorem}\label{entry43}\label{orig182-43}\label{c182-thm:binary-fixed-ring-normalization}
Over every field, including characteristic two, there is an integral
graded involution $\tau$ on $B$ which fixes every original mixed
minor.  It is induced by symplectic orthogonal complementation on
the full Pl\"ucker cone, and
\[
       [\operatorname{Frac}B:\operatorname{Frac}R]=2,
       \qquad \overline R=B^{\langle\tau\rangle}.
\]
The field extension is separable.  Thus the full balanced Pl\"ucker
algebra is a canonical quadratic cover of the normalization of the
binary determinant-restriction variety.
\end{theorem}

\subsection{An integral involution on the whole Pl\"ucker source}

Let
\[
 W=\bigoplus_{i=1}^n(\mathbb Z a_i\oplus\mathbb Z b_i)
\]
with symplectic form $\langle a_i,b_j\rangle=\delta_{ij}$,
$\langle b_i,a_j\rangle=-\delta_{ij}$ and the other pairings zero.
Use the ordered volume
$a_1\wedge\cdots\wedge a_n\wedge b_1\wedge\cdots\wedge b_n$.
Let $\beta_n$ be the induced perfect pairing on $\Lambda^nW$,
given on decomposable vectors by
$\beta_n(u_1\wedge\cdots\wedge u_n,v_1\wedge\cdots\wedge v_n)
=\det(\langle u_i,v_j\rangle)$.  Define $\tau$ by
\begin{equation}\label{c182-eq:integral-symplectic-complement}
                  \beta_n(\tau\xi,\eta)
                         =[\xi\wedge\eta]_{\mathrm{vol}}.
\end{equation}
Both pairings are unimodular,
so this defines an integral linear isomorphism.

For a decomposable $\xi$ representing an $n$-plane $L$, its image
represents $L^\perp$.  On the chart where the first-column minor
is $d\ne0$, write the source row space as the graph of a matrix
$C$, with Pl\"ucker vector $d\,\bigwedge\operatorname{rows}[I\mid C]$.
The symplectic orthogonal complement is the graph of $C^{\mathsf T}$.
The first-column coordinate is unchanged by
\eqref{c182-eq:integral-symplectic-complement}, so the actual cone map is
\begin{equation}\label{c182-eq:transpose-chart}
    d\,\bigwedge\operatorname{rows}[I\mid C]
       \longmapsto
    d\,\bigwedge\operatorname{rows}[I\mid C^{\mathsf T}].
\end{equation}
This proves that the Pl\"ucker cone is preserved and that $\tau^2=1$;
the identities extend from the dense chart in every characteristic.

An explicit signed-coordinate formula removes any convention about
the lift from the Grassmannian to its cone.  For subsets $I,J\subseteq[n]$
with $|I|+|J|=n$, let $p_{I,J}$ denote the minor with first columns
$a_I$, followed by second columns $b_J$, each in increasing order.
Let $\epsilon(I)$ be the sign of the permutation listing $I$ and
then $I^c$, both increasingly.  Then
\begin{equation}\label{c182-eq:explicit-binary-involution}
                \tau(p_{I,J})
                   =\frac{\epsilon(I)}{\epsilon(J^c)}
                              p_{J^c,I^c}.
\end{equation}
Indeed $p_{I,J}=d\epsilon(I)\det C_{I^c,J}$ on the chart, so this
formula is exactly \eqref{c182-eq:transpose-chart}.  Its signs are units
over $\mathbb Z$ and it squares to the identity.  The Pl\"ucker
relations are preserved because they are preserved on this chart;
the integral Pl\"ucker algebra injects into its localization at $d$.
For a mixed index $J=I^c$ the sign ratio is one and the index is fixed.

On a Pl\"ucker generator, the owner multidegree
$\alpha\in\{0,1,2\}^n$ is sent to $2\mathbf1-\alpha$.
On Pl\"ucker degree $d$, the multidegree is therefore sent to
$2d\mathbf1-\alpha$.  Hence $\tau$ preserves the complete balanced
algebra $B$.  An original mixed minor chooses one of $a_i,b_i$
from every owner, in owner order.  On the graph chart its value is
$d\det C_J$, where $J$ is the set of owners choosing $b_i$.
Transposition fixes this principal minor.  Consequently $\tau$
fixes every original generator of $R$ on the full source, not only
after a generic specialization.

\subsection{The exact generic principal-minor field}

We give the field proof in order to retain separability in
characteristic two.  Generic determination by principal minors up
to diagonal similarity and transposition is classical; see
R.~Loewy, \emph{Principal minors and diagonal similarity of matrices},
Linear Algebra Appl.\ \textbf{78} (1986), 23--64,
doi:10.1016/0024-3795(86)90015-7.  The argument below works with the
complete original binary source and uses only minors of sizes at
most three.

On $d\ne0$ the $\mathrm{SL}_n$ quotient has coordinates $d^{\pm1}$
and all entries of $C$.  The residual effective torus acts by
diagonal conjugation.  Its invariant field is therefore the field
of $B$.  On the open where $C_{1i}$ and $C_{i1}$ are nonzero,
normalize $C_{1i}=1$ for $i>1$ by diagonal conjugation and write
\[
 s_i=C_{i1},\qquad z_{ij}=s_jC_{ij}
            \quad(i,j>1,\ i\ne j).
\]
The field $F=\operatorname{Frac}B$ is the rational field in
$d$, the diagonal entries, the $s_i$, and the $z_{ij}$.
Let $K=\operatorname{Frac}R$.

The principal minors of sizes one and two determine the diagonal
entries, every $s_i$, and every pair product $C_{ij}C_{ji}$.
The principal minor on $\{1,i,j\}$, after subtracting its known
diagonal and pair terms, determines
\[
                       z_{ij}+z_{ji}.
\]
Moreover $z_{ij}z_{ji}=s_is_jC_{ij}C_{ji}$ is known.  Thus each
unordered pair $\{z_{ij},z_{ji}\}$ is the pair of roots of a
quadratic over $K$.  These quadratics are generically separable
in every characteristic, since the two roots are independent
variables; in characteristic two their sum is generically nonzero.
It follows that $F/K$ is finite and separable, and every embedding
over $K$ selects either the original order or its reversal for
each such pair.

For distinct $i,j,k>1$, the principal minor on $\{i,j,k\}$
determines
\begin{equation}\label{c182-eq:triangle-cycle-sum}
                  z_{ij}z_{jk}z_{ki}+z_{ik}z_{kj}z_{ji},
\end{equation}
after multiplication by $s_is_js_k$ and subtraction of the known
diagonal and pair terms.  The six variables in this expression
are algebraically independent.  Reversing a nonempty proper subset
of its three unordered pairs produces two different monomials,
so it cannot preserve the expression over any field.  Therefore
the choices on every triangle must all agree.  When $n\ge4$,
triangles in the complete graph on $\{2,\ldots,n\}$ force the
choices on all edges to agree.  When $n=3$ there is just one pair.
In either case there are at most two embeddings of $F$ over $K$.

The nontrivial global involution $\tau$ reverses all these pairs.
Indeed transposing the normalized matrix and restoring the first
row to ones sends $z_{ij}$ to $z_{ji}$.  This is nontrivial for
$n\ge3$, including characteristic two.  Hence $[F:K]=2$ and
$K=F^{\langle\tau\rangle}$.

Since $B$ is normal, its finite-group invariant ring is normal in
every characteristic.  Its fraction field is $F^{\langle\tau\rangle}$:
an invariant fraction acquires invariant numerator and denominator
by multiplying the denominator by its conjugate.  The ring
$B^{\langle\tau\rangle}$ is finite over $R$, as a submodule of
the finite $R$-module $B$.  It is therefore precisely the integral
closure of $R$ in $K$, proving the theorem without a Reynolds
operator or a division by two.

\subsection{The exact fiber at the binary diagonal tensor}

\begin{corollary}\label{entry44}\label{orig182-44}\label{c182-cor:binary-half-factorial-fiber}
Let $t_n=\prod_i x_{i,1}+\prod_i x_{i,2}$.  For the actual
normalization $C=B^{\langle\tau\rangle}$ of the binary format,
\[
                     C\otimes_R k(t_n)
                          \simeq k^{(n-1)!/2}.
\]
Every displayed normalization point is smooth.  Consequently the
number of geometric branches, the Hilbert--Samuel multiplicity,
and the minimal number of generators of the local normalization
module are all exactly $(n-1)!/2$.
The local defect module requires exactly $(n-1)!/2-1$ generators.
\end{corollary}

\begin{proof}
The complete Hamilton-cycle source calculation applies to the finite
balanced map $\operatorname{Spec}B\to\operatorname{Spec}R$
in every width at least two; it does not require birationality to
prove its fiber.  It gives a reduced split fiber with $(n-1)!$
points, each in the explicit smooth Laurent chart.  By
\eqref{c182-eq:transpose-chart}, the involution sends a directed cycle
$\sigma$ to its inverse.  These are distinct when $n\ge3$.

Thus the fixed subscheme of $\tau$ misses the fiber.  Its image
under the finite map to $\operatorname{Spec}R$ is closed and
misses $t_n$.  Restrict to the complementary open.  There the
constant group scheme $C_2$, which is finite \emph{\'etale} even
in characteristic two, acts freely.  The map
\[
                 \operatorname{Spec}B\longrightarrow
                         \operatorname{Spec}B^{\langle\tau\rangle}
\]
is an \emph{\'etale} torsor on this open.  Descent along this torsor
commutes with arbitrary base change, so its fiber quotient is the
algebra of functions on the $(n-1)!/2$ inverse-cycle pairs.
This proves the displayed algebra equality without assuming that
invariants commute with arbitrary fibers outside the free locus.
Smoothness of the quotient points descends along the \emph{\'etale}
map.

The branch, generator, and multiplicity conclusions follow exactly
as in the full Hamilton-cycle theorem: the actual normalization
fiber is reduced and split, all of its local rings are regular,
and its module has generic rank one over $R$.
\end{proof}

\begin{corollary}\label{entry45}\label{orig182-45}\label{c182-cor:binary-rationality}
The binary determinant-restriction variety and its normalization
are rational over every field.
\end{corollary}
\begin{proof}
In the rational coordinates used above, the involution fixes
$d$, the diagonal entries and the $s_i$, and simultaneously swaps
the $E=\binom{n-1}{2}$ independent pairs $(z_{ij},z_{ji})$.
List these pairs as $(x_e,y_e)$, $1\le e\le E$.
If the characteristic is not two, put $u_e=x_e+y_e$ and
$v_e=x_e-y_e$.  The fixed field is generated by
\[
                       (u_e)_{e=1}^E,\qquad
                         v_1^2,\qquad
                       (v_e/v_1)_{e=2}^E,
\]
together with the already fixed coordinates.  These are
algebraically independent and generate the fixed field because
adjoining $v_1$ recovers every $v_e$ and is its quadratic extension.

In characteristic two put $u_e=x_e+y_e$ and $w_e=x_e/u_e$ in the
function field.  Then $\tau(w_e)=w_e+1$, and the fixed field is
generated by
\[
                     (u_e)_{e=1}^E,\qquad
                        w_1^2+w_1,\qquad
                     (w_e+w_1)_{e=2}^E,
\]
again together with the fixed coordinates.  Adjoining $w_1$
recovers all the original variables and is the separable
Artin--Schreier extension of degree two.  The displayed number of
generators equals the transcendence degree, so they form a
transcendence basis.  This proves rationality in every characteristic.
\end{proof}

\begin{corollary}\label{entry46}\label{orig182-46}\label{c182-cor:all-positive-format-rationality}
Every positive-format determinant-restriction variety is rational
over its ground field.
\end{corollary}
\begin{proof}
Contract the one-dimensional owner spaces.  With at most two
remaining owners the variety is an affine space or an ordinary
rank-at-most-two determinantal variety, whose usual matrix minor
chart is rational.  With at least three remaining owners, a
nonbinary format has the balanced Pl\"ucker algebra as its
normalization, and the explicit Hamilton-cycle quotient chart is
a Laurent-polynomial chart.  The binary case is the preceding
corollary.  Rationality is unchanged by finite birational normalization.
\end{proof}

\paragraph{Literature connection.}
The chart identifies the binary determinant-restriction problem
with the principal-minor assignment problem.  A complete
characterization of principal-minor equivalence over arbitrary
fields, including nongeneric cut-transpose operations, is proved
by A.~Chatterjee, S.~Ghosh, R.~Gurjar and R.~Raj,
\emph{Characterizing and Testing Principal Minor Equivalence of
Matrices}, STOC 2025, doi:10.1145/3717823.3718146.
The present argument uses only the generic two-choice statement;
the integral symplectic-complement map specifies its action on
the entire original balanced Pl\"ucker source.

\section{Normalization in every positive target format}
\label{c182-sec:normalization-all-positive-formats}

\subsection{An additional column determines the generic representation}

Let $n\ge3$. For an $n$ by $n$ matrix $C$ over a field and
$z\in K^n$, define a vector $L_1(C)z$ with coordinates indexed
by subsets $S\subseteq\{2,\ldots,n\}$. Its $S$th coordinate
is the determinant obtained by putting $z$ in column one,
putting $C e_i$ in column $i$ when $i\in S$, and putting
$e_i$ in every other column. This is the full original
coefficient vector involving an extra column of the first owner.

\begin{lemma}\label{entry47}\label{orig182-47}\label{c182-lem:extra-column-cofactor-intersection}
For a generic matrix $C$ over every field,
\[
 \operatorname{im}L_1(C)\cap\operatorname{im}L_1(C^T)
   =\operatorname{span}\{L_1(C)e_1,L_1(C)Ce_1\}.
\]
Both maps are injective, and the displayed intersection has
dimension two. More precisely, if
$L_1(C)z=L_1(C^T)z'$, then
\[
             z=\alpha e_1+\beta Ce_1,
             \qquad z'=\alpha e_1+\beta C^Te_1.
\]
All these assertions hold on an explicitly nonempty open subset
defined by nonvanishing of entries and differences of distinct
monomials, uniformly in every characteristic.
\end{lemma}
\begin{proof}
The empty-subset coefficient gives $z_1=z'_1$. The coefficient
for $S=\{j\}$ gives
\[
 C_{jj}z_1-C_{1j}z_j
       =C_{jj}z'_1-C_{j1}z'_j,
 \qquad z'_j=\frac{C_{1j}}{C_{j1}}z_j.
\]
In particular the empty and singleton coordinates already
prove injectivity when the relevant entries are nonzero.
For $j,k\ge2$, $j\ne k$, substitute these expressions into
the coefficient for $S=\{j,k\}$. Expanding this original
three by three determinant and cancelling its diagonal terms
gives exactly
\[
 \left(C_{1k}C_{kj}
       -\frac{C_{1j}C_{k1}C_{jk}}{C_{j1}}\right)
 \left(z_j-\frac{C_{j1}}{C_{k1}}z_k\right)=0.
\]
After multiplication by $C_{j1}$, the first factor is a
difference of two distinct monomials, so it is a nonzero
polynomial in every characteristic. On the common nonvanishing
open, $z_j/C_{j1}$ is independent of $j\ge2$. Calling this
ratio $\beta$ and setting $\alpha=z_1-\beta C_{11}$ gives
the claimed forms of $z$ and $z'$.

Conversely the first original column $e_1$ and the second
original columns $Ce_1,C^Te_1$ have the same full coefficient
vectors: these coefficients are the same principal minors of
$C$ and $C^T$. Thus every displayed pair gives equality in
all subset coordinates, not only those used above. The two
vectors are independent, for example by the empty and one
singleton coordinate, since $C_{1j}C_{j1}\ne0$.
\end{proof}

\begin{corollary}\label{entry48}\label{orig182-48}\label{c182-cor:sparse-generic-reconstruction}
In every nonbinary format of
Theorem~\ref{c182-thm:nonbinary-all-widths-normalization}, the
factor maps of a promised determinant restriction can be
reconstructed on an explicit nonempty open subset using
\[
                O\!\left(n^2+n\sum_i(m_i-2)\right)
\]
original tensor coefficients and field operations. The
reconstruction is rational and deterministic, and uses no
root extraction in any characteristic. For recognition of an
arbitrary proposed input, the reconstruction is followed by
comparison of every tensor coefficient. That full comparison
has the additional cost of reading and checking the entire
input; the displayed bound is the reconstruction bound for
promised restrictions.
\end{corollary}
\begin{proof}
Relabel an owner with a third column as owner one. Invert
the original all-first coefficient $d$, divide the observations
by $d$, and use the diagonal gauge $C_{1j}=1$ for $j>1$.
Write $p_J=\det C_J$ for the binary coefficient indexed by
$J$, and put $s_j=C_{j1}$. The diagonal entries are
$C_{ii}=p_{\{i\}}$, and
\[
                    s_j=C_{11}C_{jj}-p_{\{1,j\}}.
\]
Let $f_S$ be the normalized coefficient using the third
column of owner one, second columns at owners in $S$, and
first columns elsewhere. For this third column $z$,
\[
                 z_1=f_\varnothing,
                 \qquad z_j=z_1C_{jj}-f_{\{j\}}.
\]
For each $1<j<k\le n$, form the known quantities
\begin{align*}
 S_{jk}&=p_{\{1,j,k\}}-C_{11}p_{\{j,k\}}
                         +s_jC_{kk}+s_kC_{jj},\\
 T_{jk}&=f_{\{j,k\}}-z_1p_{\{j,k\}}
                         +z_jC_{kk}+z_kC_{jj}.
\end{align*}
The original three by three determinant expansions give
\[
 \begin{pmatrix}s_k&s_j\\z_k&z_j\end{pmatrix}
 \begin{pmatrix}C_{jk}\\C_{kj}\end{pmatrix}
             =\begin{pmatrix}S_{jk}\\T_{jk}\end{pmatrix}.
\]
Solve these two by two systems where
$s_kz_j-s_jz_k\ne0$. Their simultaneous nonvanishing is a
nonempty open condition on the unrestricted generic matrix
and third column over every characteristic. This recovers
the complete binary matrix $C$ using $O(n^2)$ coefficients
and field operations.

For any further original column $w$ of owner $i$, its
all-first coefficient gives $w_i$. Its coefficient $g_j$
with only owner $j\ne i$ changed to the second column gives
\[
             g_j=w_iC_{jj}-w_jC_{ij},\qquad
             w_j=\frac{w_iC_{jj}-g_j}{C_{ij}}.
\]
Work on the further open where every off-diagonal entry
$C_{ij}$ is nonzero. Each extra column then costs $O(n)$
observations and operations. Finally take
$A_0=\operatorname{diag}(d,1,\ldots,1)$ and multiply every
reconstructed normalized column by $A_0$. The original
first columns become $A_0e_i$, and the determinant tensor
has the original scale $d$. The formulas reconstruct the
entire tensor on the specified open. For an input without
a membership promise, construct these maps and compare all
their tensor coefficients with the supplied input; agreement
is an actual determinant representation, and disagreement
rejects membership on this reconstruction open.
\end{proof}

\begin{theorem}\label{entry49}\label{orig182-49}\label{c182-thm:nonbinary-all-widths-normalization}
Let $n\ge3$, let every $m_i\ge2$, and suppose at least one
$m_i\ge3$. Then over every field the balanced Pl\"ucker
algebra $B_{n,\mathbf m}$ is the normalization of the original
mixed-minor algebra $R_{n,\mathbf m}$.
\end{theorem}
\begin{proof}
The historical arbitrary-profile theorem gives a finite normal
extension $R\subseteq B$. We prove equality of their fraction
fields. Choose the first two columns of every owner as the
binary source. Write $a_i$ for the first and $b_i$ for the
second, set $A=[a_1\ \cdots\ a_n]$, and invert the original
mixed minor $d=\det A$. In the complete common-left quotient,
the coordinates are
\[
                 d^{\pm1},\qquad C=A^{-1}[b_1\ \cdots\ b_n],
                  \qquad z=A^{-1}v
\]
for every extra original column $v$. The residual torus acts
by diagonal conjugation on $C$, and on an extra column of
owner $j$ by $z\mapsto t_j\operatorname{diag}(t_i)^{-1}z$.
Choose a diagonal gauge on a nonempty open, for example by
normalizing the nonzero first-row entries of $C$ to one.
This uses the primitive root-character lattice; no extraction
of an $n$th root is involved.

Let $K_0$ be the binary mixed-minor fraction field and $L_0$
the binary balanced-Pl\"ucker fraction field, embedded in the
full fraction field $F=\operatorname{Frac}B$. The binary
principal-minor theorem proves that $L_0/K_0$ is separable
quadratic. Its nontrivial automorphism sends $C$ to $C^T$,
followed by the diagonal change needed to restore the chosen
gauge. Put $E=\operatorname{Frac}R$, so $K_0\subseteq E$.

All extra column coordinates are recovered rationally from
$E$ and $L_0$. Indeed the coefficient using that column in
owner $j$ and first columns elsewhere gives $z_j$. Replacing
also the first column of one other owner $i$ by its second
gives $C_{ii}z_j-C_{ji}z_i$. Since $C_{ji}\ne0$ generically,
this recovers every $z_i$. All coefficients have first been
divided by the known nonzero $d$. The diagonal gauge leaves
the extra column coordinates algebraically independent over
$L_0$. We have therefore proved
\[
                              F=E L_0.
\]
In particular $F/E$ is separable of degree at most two.

Relabel an owner with an extra column as owner one. If the
degree were two, its nontrivial automorphism would send the
binary matrix to its transpose, up to diagonal gauge, and
would preserve all the original coefficients involving this
extra column. Undoing the diagonal gauge would give
$L_1(C)z=L_1(C^T)z'$ for some $z'$. By the lemma the generic
extra column would then belong to
$\operatorname{span}(e_1,Ce_1)$, contrary to the algebraic
independence of its coordinates over $L_0$. Consequently
$F=E$. The finite normal extension is birational and hence is
the normalization, as claimed.
\end{proof}

\begin{corollary}\label{entry50}\label{orig182-50}\label{c182-cor:factorial-fiber-nonbinary-formats}
In every format of
Theorem~\ref{c182-thm:nonbinary-all-widths-normalization}, the tensor
$t_n=\prod_i x_{i,1}+\prod_i x_{i,2}$ has the exact reduced
normalization fibre $K^{(n-1)!}$. All its normalized points
are rational and smooth, and the local normalization module
requires exactly $(n-1)!$ generators.
\end{corollary}
\begin{proof}
The integral cycle equations, the elimination of every extra
column, and the primitive cycle-character quotient chart in
Theorem~\ref{c182-thm:factorial-fiber} use only two original columns
in each owner. The full-width hypothesis there was needed
only to know that $B$ is the normalization. The preceding
theorem supplies that fact in the present formats, so the
complete scheme computation and Nakayama argument apply
without any change.
\end{proof}

\subsection{Width-one contraction and the complete normality classification}

\begin{lemma}\label{entry51}\label{orig182-51}\label{c182-lem:width-one-algebra-contraction}
Suppose $s$ original widths equal one, and put $k=n-s$.
If $k\ge2$, contraction of those fixed columns identifies
the original mixed-minor algebra and balanced Pl\"ucker
algebra with their counterparts in order $k$ on the remaining
widths. If $k\le1$, the original image algebra is a polynomial
ring on the ambient tensor coordinates.
\end{lemma}
\begin{proof}
Write $w_1,\ldots,w_s$ for the columns of the width-one
owners. If they are dependent, every original mixed minor
vanishes. Otherwise contracting the volume form against
these independent columns gives a nonzero alternating
$k$-form on the quotient by their span. The remaining mixed
minors are precisely the restrictions of this form. Conversely,
fixing the $w_i$ to distinct coordinate vectors realizes every
order-$k$ mixed-minor tensor. This is an equality of reduced
closed image varieties, defined over the original field,
and hence an isomorphism of their coordinate algebras.

The same assertion for balanced Pl\"ucker algebras retains
their original generators. A balanced product of $d$ maximal
minors uses each width-one column exactly $d$ times. Each of
the $d$ minors uses a particular column at most once, so every
minor in the product contains all $w_i$. Thus the balanced
algebra is generated by balanced products of the contracted
$k$-minors. Every relation among order-$k$ minors holds among
these contractions: check it where the $w_i$ are independent,
then continue the polynomial identity. Specializing the
$w_i$ to coordinate vectors gives the inverse map and proves
that no additional relation occurs. For $k=1$ this gives
independent linear coordinates; for $k=0$ there is one
determinant coordinate, which gives a polynomial ring in one
variable.
\end{proof}

\begin{theorem}\label{entry52}\label{orig182-52}\label{c182-thm:normality-every-positive-format}
Let all target widths be positive, discard the widths equal
to one, and let $k$ be the number of remaining widths. Over
every field, the original determinant restriction variety is
normal exactly in the following cases:
\begin{enumerate}
\item $k\le2$;
\item $k=3$ and all three remaining widths equal two.
\end{enumerate}
Its normalization in every other format is given as follows.
If a remaining width is at least three, it is the corresponding
balanced Pl\"ucker algebra in order $k$. If all remaining
widths equal two, it is the fixed ring of that balanced algebra
under the integral symplectic-complement involution.
\end{theorem}
\begin{proof}
Apply Lemma~\ref{c182-lem:width-one-algebra-contraction}. Orders
zero and one give polynomial rings. Order two gives the
ordinary matrix variety of rank at most two, whose coordinate
ring is normal by the established order-two Pl\"ucker theorem.
In order three with all widths two, the dimension formula
gives dimension eight in the eight-dimensional ambient tensor
space. The image is irreducible and closed, so it is the entire
space and its ring is polynomial.

For $k\ge3$ with a width at least three, the preceding
nonbinary theorem identifies the normalization, and the
exact fibre in
Corollary~\ref{c182-cor:factorial-fiber-nonbinary-formats} has
$(k-1)!\ge2$ points. The original variety is therefore
nonnormal. If all active widths equal two and $k\ge4$,
Theorem~\ref{c182-thm:binary-fixed-ring-normalization} identifies
the normalization with the stated fixed ring. Its exact
fibre in Corollary~\ref{c182-cor:binary-half-factorial-fiber}
has $(k-1)!/2\ge3$ points, so it is again nonnormal.
These cases exhaust all positive formats.
\end{proof}

\subsection{An entire nonnormal rank locus}

\begin{corollary}\label{entry53}\label{orig182-53}\label{c182-cor:rank-two-locus-nonnormal}
Let $n\ge3$, let every $m_i\ge2$, and let at least one
$m_i\ge3$. The nonnormal locus contains the entire reduced
closed locus where every flattening has rank at most two.
In particular the nonnormal locus has codimension at most
\[
                         (n-2)\sum_i(m_i-2).
\]
\end{corollary}
\begin{proof}
In the binary core chart with first columns $I$, a generic
matrix $C$ and its transpose give the same original tensor,
since every coefficient is a principal minor. They give
distinct balanced-Pl\"ucker points: a three-cycle product
has the two values
$C_{21}C_{32}C_{13}$ and $C_{12}C_{23}C_{31}$, which are
distinct monomials in every characteristic. Include this
binary source in the full original source by setting every
other column to zero. Inclusion of its balanced invariants
has the zero-column retraction, so the two points remain
distinct in the full normalization.

This produces multiple normalization points over a dense
set of the binary core image. Varying the supporting
two-dimensional quotients gives a dense set of the entire
rank-two locus, by the proper Grassmann incidence and its
exact-rank open in
Theorem~\ref{c182-thm:all-flattening-rank-codimensions}. The
nonnormal locus is the closed support of $B/R$, so it contains
the closure of this dense set. The displayed codimension is
the rank-profile formula with every $r_i=2$.
\end{proof}

\section{The generic simultaneous-deficiency stratum}
\label{c182-sec:generic-simultaneous-deficiency}

Let $n\ge3$, let $m_i\ge n$, and retain the determinant image
$X=X_{n,\mathbf m}$, its coordinate ring $R$, and its finite normal
balanced Pl\"ucker algebra $B$. Put
\begin{gather*}
 d=n\sum_i m_i-n^2-n+2,\qquad c=\sum_i(m_i-n+1),\\
 Z=\{t\in X:\operatorname{rank}\operatorname{Flat}_i(t)<n
 \text{ for every }i\}.
\end{gather*}
The rank-stratum theorem proves that $Z$ is geometrically irreducible
of codimension $c$. The reconstruction theorem proves that $X\setminus Z$
is smooth. The assertions below hold over every field, including
characteristics dividing $n$.

\begin{theorem}\label{entry54}\label{orig182-54}\label{c182-thm:generic-deficiency-smoothness}
If $n\ge4$, the generic point of $Z$ is smooth in $X$.
Consequently $R$ satisfies $(R_c)$, the nonnormal locus has
codimension at least $c+1$, and
\[
       \operatorname{depth}R_{R_{>0}}\le d-c,\qquad
       d-\operatorname{depth}R_{R_{>0}}\ge c.
 \tag{GS1}
\]
If $n=3$, the singular locus and the nonnormal locus are both exactly
$Z$, with their reduced structures. At its geometric generic point
the normalization has exactly two points, both smooth, and its fibre
is reduced. The local ring at the generic point of $Z$ has depth one.
\end{theorem}

The proof computes the full scheme stabilizer of the generic core,
then verifies the normalization fibre and its relative cotangent
module. Maximal rank of the parameter differential will only be
used for this relative-cotangent assertion.

\subsection{The core tensor and its full stabilizer}

Work first over an algebraically closed field. Put
$H_i=\langle e_j:j\ne i\rangle\subset K^n$ and let
\[
 \tau_n(x_1,\ldots,x_n)=\det(x_1,\ldots,x_n),\qquad x_i\in H_i.
\]
Its nonzero coefficients are exactly the derangements:
\[
 \tau_n=\sum_{\substack{\sigma\in S_n\\\sigma(i)\ne i\ \forall i}}
               \operatorname{sgn}(\sigma)
                   x_{1,\sigma(1)}\cdots x_{n,\sigma(n)}.
 \tag{GS2}
\]
Let $G_0=\prod_i\operatorname{GL}(H_i)$ act by precomposition.
The following is an equality of group schemes.

\begin{lemma}\label{entry55}\label{orig182-55}\label{c182-lem:derangement-tensor-stabilizer}
For $n\ge4$, the stabilizer of $\tau_n$ in $G_0$ is the split torus
\[
 T_0=\left\{(x_{ij}\mapsto a_i b_jx_{ij})_{i\ne j}:
                 \prod_i a_i\prod_j b_j=1\right\}/\mathbb G_m,
 \tag{GS3}
\]
where the redundant scalar sends $(a_i,b_j)$ to $(u a_i,u^{-1}b_j)$.
Its dimension is $2n-2$. For $n=3$ the stabilizer is
$T_0\rtimes C_2$, where the second component interchanges the two
derangement monomials. In every characteristic the entire stabilizer
is smooth; $C_2$ here is the constant, reduced group scheme.
\end{lemma}

\begin{proof}
Write $B_i\in\operatorname{End}(H_i)$ for an infinitesimal
stabilizer. Fix distinct $a,b,k$. Consider a coefficient whose
arguments in rows $a,k$ are both $e_b$, while the remaining rows
are matched bijectively to $[n]\setminus\{a,b\}$, with no fixed
point. Such a matching exists: for a residual size at least two
the complete bipartite graph with some diagonal edges deleted
satisfies Hall's condition; at residual size one, the remaining
row is $b$ and the remaining column is $k$, which are distinct.
The indicated tuple repeats colour $b$ and omits colour $a$.
Only changing one of its two repeated entries can yield a determinant.
Row $a$ cannot output colour $a$, since $B_a$ preserves $H_a$.
Thus the full infinitesimal coefficient is precisely
$\pm(B_k)_{ab}$, so every off-diagonal entry of every $B_k$ is zero.
This argument uses a coefficient equal to $1$ or $-1$, without
division or a characteristic assumption.

Write the remaining diagonal entries as $d_{ij}$, $i\ne j$.
They satisfy
\[
                  \sum_i d_{i,\sigma(i)}=0
                    \quad\text{for every derangement }\sigma.
 \tag{GS4}
\]
We record the integral lattice behind this system. On the crown
bipartite graph with edges $(i,j)$, $i\ne j$, differences of
perfect-matching incidence vectors generate its entire integral
circulation lattice. Indeed, for any integral circulation $z$, add
a sufficiently large multiple of the all-edge vector, which is
a strictly positive regular bipartite flow. The resulting flow
and the original regular flow have equal row and column margins
and are nonnegative. Each decomposes into perfect matchings by
the integral bipartite matching theorem. Their difference is $z$.
The circulation lattice is saturated, since the oriented incidence
matrix of a connected graph has unimodular maximal minors.

It follows over every field that (GS4) says exactly
\[
        d_{ij}=\alpha_i+\beta_j,\qquad
                     \sum_i\alpha_i+\sum_j\beta_j=0,
 \tag{GS5}
\]
modulo the redundant common scalar. Thus the stabilizer Lie algebra
has dimension $2n-2$, equal to the dimension of the displayed torus.
The stabilizer scheme is consequently smooth at its identity and
hence everywhere, with identity component precisely $T_0$.

Every stabilizer element normalizes $T_0$. Its projection to each
$\operatorname{GL}(H_i)$ normalizes the full diagonal torus there:
the projection of $T_0$ onto that diagonal torus is surjective.
It is therefore monomial in every factor. Let
$\pi_i:[n]\setminus\{i\}\to[n]\setminus\{i\}$ be its permutation.

For $n\ge4$, every pair of distinct allowed column choices in two
different rows extends to a derangement, by the same residual
matching argument with residual size $n-2\ge2$. Hence the projection
of the support (GS2) onto rows $i,k$ consists exactly of the pairs
$(a,b)$ with $a\ne b$. Preservation of this support gives
\[
                  \pi_i(a)=\pi_k(a)\qquad(i,k\ne a).
\]
Call this common value $\pi(a)$. Since $\pi_i(a)\ne i$ for every
$i\ne a$, it follows that $\pi(a)=a$. Thus every $\pi_i$ is the
identity. Finally, the integral circulation-lattice argument also
applies multiplicatively: equality of all matching products forces
the diagonal entries to be $a_i b_j$, with their common matching
product one. Saturation excludes additional root-of-unity components.
This proves (GS3), including the full scheme assertion.

For $n=3$ the support consists of two complementary monomials.
The only coordinate permutations preserving it are the identity
and the simultaneous interchange of these monomials. Their diagonal
conditions are exactly (GS3). Smoothness already proved above shows
that this second component remains reduced in characteristic two.
\end{proof}

\subsection{All normalization points over the generic core}

Let $Y_0=\prod_i\operatorname{Hom}(K^{n-1},K^n)$, and denote its
balanced Pl\"ucker algebra by $B_0$ and its mixed-minor image algebra
by $R_0$. The arbitrary-profile finite-image theorem makes
$B_0$ normal and finite over $R_0$, and every geometric point of
$\operatorname{Spec}B_0$ has a matrix representative. No birationality
in the smaller format is assumed.

For each $A_i$ let $\ell_i$ be its maximal exterior cofactor,
viewed as a covector using the fixed volume form. The polynomial
\[
                            H(A)=\det(\ell_1,\ldots,\ell_n)
 \tag{GS6}
\]
belongs to $B_0$, since it has degree $n-1$ in every block and
is invariant under the common $\operatorname{SL}_n$ action.
Its nonzero locus is exactly the locus of injective factor maps
with independent hyperplane normals. It is a semi-invariant under
$G_0$, with character $\prod_i\det(g_i)$.

The image of this nonzero locus in $\operatorname{Spec}R_0$ is the
single orbit $O=G_0\tau_n$, and it is dense: any independent normal
frame can be taken to the coordinate normals by a common change
of ambient basis, with its determinant absorbed in one factor.
The finite image of the proper invariant closed set $\{H=0\}$
in $\operatorname{Spec}B_0$ is a proper closed $G_0$-stable set.
It cannot meet the dense orbit $O$. Therefore every point over
$O$ has a representative with independent hyperplane normals.

Two such representatives of $\tau_n$, modulo the common ambient
change and block scalars of determinant product one, differ exactly
by an element of its $G_0$ stabilizer modulo $T_0$. The lemma thus
gives one normalization point for $n\ge4$ and at most two for $n=3$.
In order three the two are distinct over every field. To see this
without a discriminant computation, use bases $a_i=e_i$ and put
$b_i=e_{\sigma(i)}$ for either of the two $3$-cycles. Both tensors
have only the all-$a$ and all-$b$ coefficients, both equal to one.
For a fixed $3$-cycle $\sigma$, the balanced invariant
\[
 Q_\sigma=\prod_{i=1}^3
   \det(a_1,\ldots,a_{\sigma(i)-1},b_i,
                         a_{\sigma(i)+1},\ldots,a_3)
 \tag{GS7}
\]
has value one on that cycle and zero on the inverse cycle.
Its three block-profile deviations add to zero, so it is an
element of $B_0$. This proves that there are exactly two points.

The Grassmann incidence description of the exact-rank stratum shows
that its core orbit $O$, together with arbitrary flattening kernels,
is a single dense orbit of $\prod_i\operatorname{GL}(K^{m_i})$ in $Z$.
The same conclusion applies to its full-width normalization fibre.
Choose complements to the flattening kernels of a tensor in the
generic simultaneous-deficiency orbit. Scaling its unused input
columns by a connected torus fixes that tensor. The torus therefore
fixes every geometric point of its finite normalization fibre.
Represent such a point by matrices and let all these column scalars
tend to zero. Evaluation of every balanced Pl\"ucker polynomial
is unchanged, so the point has a representative with all unused
columns zero. It is therefore a point of the core quotient above.
Conversely the inclusion and zero-column retraction identify the
core invariant algebra with the corresponding closed subvariety
of the full quotient. Hence the full fibre has precisely the
points just classified.

\subsection{A smooth chart of the normalization at each classified point}

At the canonical core choose an $n$-cycle $\sigma$, and in block $i$
select the columns $a_i=e_{\sigma(i)}$ and
$b_i=e_{\sigma^2(i)}$. These are distinct allowed columns for
every $n\ge3$. The selected $a_i$ form a basis; localize at their
mixed determinant $D$. On the Pl\"ucker chart, coordinates consist
of $D^{\pm1}$ and the entries of every other column in this basis.
The remaining effective block-torus characters are the root lattice
\[
                         L=\{z\in\mathbb Z^n:\sum z_i=0\}.
\]
The coefficient of $a_{\sigma(i)}$ in $b_i$ is one at the canonical
point and has character $e_i-e_{\sigma(i)}$. The product of these
$n$ coefficients is invariant and nonzero. Localize also at it.
The first $n-1$ edge characters of this directed cycle form an
integral basis of $L$. Multiplying each remaining coordinate by
the unique Laurent monomial in those $n-1$ units makes it invariant.
Thus the chart is explicitly the tensor product of its invariant
coordinate ring with a Laurent polynomial ring in $n-1$ variables;
the invariant coordinate ring is a localization of a polynomial ring.

It follows that $B$ is smooth at the canonical point, and that the
matrix-to-$B$ map is a smooth submersion there, of relative dimension
$n^2+n-2$. The same holds at every point in the classified fibre by
the factor changes of bases. This is an integral character-basis
calculation. It introduces no extraction of $n$th roots and does not
treat the possible central $\mu_n$ kernel as a smooth group.

\subsection{The full parameter differential and the finite-module descent}

Write the canonical full-width maps as the coordinate hyperplane
inclusions, extended by zero on the unused columns. Suppose
$(\dot A_i)$ belongs to the kernel of the differential of $\Phi$.
A coefficient with an argument in one unused column and all other
arguments in their hyperplanes receives a contribution only from
that block. The cofactors of the other $n-1$ hyperplanes span
$(K^n)^*$ by the strict Rado criterion. Consequently $\dot A_i$
vanishes on every unused column.

On the active columns, subtract a common ambient infinitesimal
change with off-diagonal entry $(i,j)$ equal to the $e_i$ component
of $\dot A_i(e_j)$. This removes every normal motion of the
hyperplanes. Its trace is zero, so it is a genuine infinitesimal
gauge motion preserving the determinant. What remains is an
infinitesimal stabilizer on $\bigotimes_iH_i$, already computed in
the lemma. Its dimension is $2n-2$. The common off-diagonal motion
has dimension $n(n-1)$, so
\[
          \dim\ker d\Phi=n^2+n-2,\qquad
                       \operatorname{rank}d\Phi=d.
 \tag{GS8}
\]
The smooth normalization chart has the same fibre dimension for
the matrix-to-$B$ map. Hence the differential of the finite map
$\nu:\operatorname{Spec}B\to X$ is injective at every point of the
classified fibre. Equivalently, its relative cotangent module
vanishes there. The finite geometric fibre is consequently reduced.

For $n\ge4$ this fibre is a single residue-field point. In the
local finite extension at the target point $x$ this says
\[
                            B\otimes_R k(x)=k(x).
\]
The finite module $(B/R)_x$ therefore has zero quotient modulo
the maximal ideal; Nakayama's lemma gives $(B/R)_x=0$.
Thus $\nu$ is an isomorphism on a neighbourhood of $x$, and the
smooth chart of $B$ proves smoothness of $X$ there. This proves
generic smoothness along $Z$ without any assertion that the
image rank in (GS8) already equals the target tangent dimension.

For $n=3$ the reduced fibre has two points, so the normalization is
not an isomorphism there. The support of the finite module $B/R$
is closed, is contained in $Z$, and contains its dense orbit.
Since $Z$ is irreducible, this support is exactly $Z$. Hence the
nonnormal and singular loci are exactly $Z$: the complement is
smooth and every point of $Z$ is nonnormal. At its generic point
the localization of $B/R$ is a nonzero finite-length module. The
normalization has smooth local rings of dimension $c\ge3$ there.
The depth lemma in $0\to R\to B\to B/R\to0$ gives local depth one.

For $n\ge4$, the support of $B/R$ is instead a proper closed
subset of the irreducible codimension-$c$ locus $Z$. Its dimension
is at most $d-c-1$. The previously established Cohen--Macaulayness
of $B$ and nonnormality of $R$ therefore give (GS1) by the same
depth lemma. Every point of codimension at most $c$ is either
outside $Z$ or its smooth generic point, proving $(R_c)$.
All constructions and modules commute with field extension, and
smoothness descends from an algebraic closure. This proves the
stated all-field conclusions.

\subsection{The generic boundary in narrower formats}

\begin{corollary}\label{entry56}\label{orig182-56}\label{c182-cor:generic-boundary-nearly-full-widths}
Let $n\ge4$, let every $m_i\ge n-1$, and suppose
\[
                   c=\sum_i\max(m_i-n+1,0)\ge1.
\]
Put $d=n\sum_i m_i-n^2-n+2$. The locus $Z$ where all
flattenings have rank less than $n$ is geometrically
irreducible of codimension $c$, and its generic point is
smooth in $X_{n,\mathbf m}$. Consequently
\[
 R\text{ satisfies }(R_c),\qquad
 \dim(B/R)\le d-c-1,\qquad
 \operatorname{depth}R_{R_{>0}}\le d-c.
\]
Moreover
\[
                \omega_R\simeq\omega_B,
                 \qquad \operatorname{End}_R(\omega_R)=B.
\]
In particular the original image ring is not Cohen--Macaulay
and is not quasi-Gorenstein, even at its homogeneous vertex.
At the explicit binary diagonal tensor $t_n$, its canonical
module requires exactly $(n-1)!$ local generators.
\end{corollary}
\begin{proof}
All widths are at least three, so the all-format
normalization theorem identifies $B$ with the actual
normalization. The rank-profile theorem with $r_i=n-1$
gives irreducibility and codimension $c$. The generic core
is exactly the same restriction to the coordinate
hyperplanes $H_i=e_i^\perp$ used in
Theorem~\ref{c182-thm:generic-deficiency-smoothness}.

Every step of that generic-core proof applies here. The
finite balanced cover in format $(n-1)^n$ excludes dependent
normal frames above its dense orbit. The full stabilizer is
the same split torus. The unused-column scaling torus again
compresses the entire normalization fibre to that core;
an owner of width $n-1$ simply has no unused column. The
primitive root-character chart and the full parameter
differential have the same dimensions and prove that the
normalization is an isomorphism over the generic point of
$Z$, which is smooth there. None of these arguments needs
an unused column in every owner.

The complement of $Z$ is smooth by the one-full-flattening
reconstruction. Hence $B/R$ is supported on a proper closed
subset of $Z$. It is nonzero by the factorial fibre, and
the usual depth lemma gives the stated bound. The support
has codimension at least $c+1\ge2$, so top local cohomology
and canonical modules agree for $R$ and $B$. The rank-one
reflexive canonical module of $B$ has endomorphism ring
$B$, and every $R$-linear endomorphism acts by multiplication
in the common fraction field. This gives the endomorphism
identity and rules out a free rank-one canonical module
for $R$. The exact factorial canonical-module count follows
from the smooth, reduced normalization fibre at $t_n$.
\end{proof}

\begin{corollary}\label{entry57}\label{orig182-57}\label{c182-cor:rank-three-complete-singular-locus}
Let $n=3$, let every $m_i\ge2$, and suppose at least one
width is greater than two. Put $c=\sum_i(m_i-2)\ge1$.
The singular locus and the nonnormal locus of
$X_{3,\mathbf m}$ are both exactly
\[
                Z=\{t:\operatorname{rank}\operatorname{Flat}_i(t)
                                     \le2\text{ for all }i\},
\]
with their reduced structures. This locus is geometrically
irreducible of codimension $c$. Its geometric generic
normalization fibre consists of two reduced points, both
smooth on the normalization. The local ring at its generic
point has depth one.
\end{corollary}
\begin{proof}
The all-format theorem identifies $B$ with the normalization.
The proof of the rank-three part of
Theorem~\ref{c182-thm:generic-deficiency-smoothness} uses the
binary core $(2,2,2)$ and a zero-column retraction; it
applies to the present widths without change. The core is
the entire eight-dimensional tensor space and its generic
orbit has the two normalization points distinguished by
the original cycle invariant. The full fibre is reduced
by the same relative-cotangent calculation. Thus the
closed support of $B/R$ contains the dense orbit of $Z$.
Outside $Z$ the reconstruction theorem proves smoothness.
Irreducibility therefore makes the nonnormal and singular
loci exactly $Z$. The rank-profile theorem gives its
codimension.

At the generic point, $(B/R)$ has finite nonzero length.
If $c\ge2$, the normalization is Cohen--Macaulay of local
dimension $c$ and the depth lemma gives depth one for $R$.
If $c=1$, the original local ring is a one-dimensional
local domain and has depth one directly.
\end{proof}

\subsection{The original rings through active order three}

\begin{corollary}\label{entry58}\label{orig182-58}\label{c182-cor:low-order-cm-quasi-gorenstein}
Discard all original width-one factors and let $k\le3$
be the number of remaining factors. Over every field:
\begin{enumerate}
\item For $k\le1$, the image ring is polynomial.
\item For $k=2$, the image ring is normal and
Cohen--Macaulay. It is quasi-Gorenstein, equivalently
Gorenstein, exactly when its two active widths are equal
or one of them equals two.
\item For $k=3$, the image ring is Cohen--Macaulay,
quasi-Gorenstein, or Gorenstein exactly in the following
two formats, up to permutation:
\[
                         (2,2,2),\qquad (3,2,2).
\]
The first is a polynomial ring in eight variables. The
second is an irreducible hypersurface of dimension eleven
in a twelve-dimensional affine space. Every other
three-active-factor format fails Cohen--Macaulayness and
the quasi-Gorenstein property at the homogeneous vertex.
\end{enumerate}
\end{corollary}
\begin{proof}
Width-one contraction is an isomorphism of the original
graded image algebras. The assertions for $k\le2$ are
therefore the elementary polynomial cases and the
established rank-two determinantal-ring theorems.

For $k=3$, the format $(2,2,2)$ is the full ambient tensor
space. In format $(3,2,2)$, the dimension theorem gives
$3(3+2+2)-3^2-3+2=11$ in an ambient space of dimension
twelve. Its defining ideal is a height-one prime in a
polynomial ring, so it is generated by one irreducible
polynomial. It is therefore a hypersurface and Gorenstein
in every characteristic.

In every other active-order-three format, all widths are
at least two and $c=\sum_i(m_i-2)\ge2$. The normalization
quotient is nonzero and supported in codimension $c$ by
the preceding corollary. Cohen--Macaulayness of $B$ and
the depth lemma give a positive Cohen--Macaulay defect
at the homogeneous vertex. Codimension at least two also
gives $\omega_R\simeq\omega_B$, and hence
$\operatorname{End}_R(\omega_R)=B\ne R$, including after
localization at that vertex. The canonical module is
therefore not free of rank one. This proves the exact
quasi-Gorenstein and Gorenstein classifications as well.
\end{proof}

\section{The balanced Pl\"ucker algebra in every width}
\label{c182-sec:all-width-canonical}

Let $n\ge3$, let every $m_i\ge2$, and put
$M=\sum_i m_i$, $m_- =\min_i m_i$, and $m_+=\max_i m_i$.
Let $S$ be the polynomial ring on the complete matrix source,
$P=S^{\mathrm{SL}_n}$ its Pl\"ucker algebra, and
$B=\bigoplus_{d\ge0}P_{(d,\ldots,d)}$ its balanced subalgebra.
Write $D=nM-n^2-n+2$ and
\begin{equation}\label{c182-eq:strict-boundary-codimension}
 b=\min_{\varnothing\ne J\subsetneq[n]}
             (n-|J|)\left(\sum_{i\in J}m_i-|J|\right).
\end{equation}
The Pl\"ucker algebra is normal.  In positive characteristic its
standard Grassmannian cone is strongly $F$-regular over an
$F$-finite field \cite{c182-HH,c182-SZ}, and the split torus invariant subring is a pure
direct summand, hence strongly $F$-regular and Cohen--Macaulay.
In characteristic zero the Grassmannian cone has rational
singularities, which descend to its reductive torus quotient \cite{c182-Boutot},
again giving Cohen--Macaulayness.  These are the same Pl\"ucker
singularity and invariant-descent results used in the
normalization proof, and they apply for every total width
$M\ge n$.  Descent from an algebraic closure, together with the
integral standard-monomial basis and its torus weight decomposition,
gives normality and Cohen--Macaulayness over every field.  The dimension of $B$ is $D$
by the all-format Laurent chart.

\begin{theorem}\label{entry59}\label{orig182-59}\label{c182-thm:all-width-cox-canonical}
Over every field:
\begin{enumerate}
\item The balanced Pl\"ucker variety $Y=\operatorname{Spec}B$ has
an explicit smooth open with complement of codimension at least
$b\ge n-1$.  In particular $B$ satisfies $(R_{b-1})$.
For equal widths $m_i=m$, one has $b=(n-1)(m-1)$.
\item With $\Lambda=\{w\in\mathbb Z^n:\sum_iw_i=0\}$,
\[
 \operatorname{Cl}(B)=\operatorname{Cl}(B_{B_{>0}})=\Lambda,
       \qquad \operatorname{Pic}(Y)=0,
       \qquad \operatorname{Cox}(Y)=P.
\]
The class degree of a Pl\"ucker element of multidegree $\alpha$
and Pl\"ucker degree $d$ is $\alpha-d\mathbf1$.
\item With the associated-bundle sign convention already specified,
the canonical class is $(M-nm_1,\ldots,M-nm_n)$, and the complete
graded canonical module is
\begin{equation}\label{c182-eq:all-width-canonical-module}
                  (\omega_B)_q
                       =P_{(q-nm_1,\ldots,q-nm_n)}.
\end{equation}
Its exact $a$-invariant is
\begin{equation}\label{c182-eq:all-width-a-invariant}
 a(B)=-\max\left\{nm_+,\,
           \left\lceil\frac{m_-(M-n)}{m_--1}\right\rceil\right\}.
\end{equation}
\item The ring $B$ is $\mathbb Q$-Gorenstein if and only if all
widths are equal.  In that case it is Gorenstein, with
$\omega_B=B(-nm_1)$.  Unequal widths already fail the
$\mathbb Q$-Gorenstein condition at the homogeneous vertex.
In every case $Y$ is not $\mathbb Q$-factorial at that vertex.
\end{enumerate}
\end{theorem}

\subsection{Strict Rado inequalities and actual invariant charts}

For a matrix tuple put $U_i=\operatorname{im}A_i$ and consider the
source open $\mathcal V$ defined by
\begin{equation}\label{c182-eq:strict-all-subsets}
              \dim\sum_{i\in J}U_i\ge |J|+1
                 \qquad(\varnothing\ne J\subsetneq[n]).
\end{equation}
The inequalities for subsets of size $n-1$ imply that the full
source spans $k^n$.  Its complement is the union of the ordinary
determinantal loci
$\operatorname{rank}[A_i]_{i\in J}\le|J|$, whose codimensions
are the terms in \eqref{c182-eq:strict-boundary-codimension}.
Since $m_i\ge2$, every such term is at least
$|J|(n-|J|)\ge n-1$.

At any point of $\mathcal V$, Rado's theorem supplies one vector
$a_i$ from each owner which together form a basis.  Expansion in
the original columns supplies such a basis of actual original
columns.  Its determinant $d$ is an original mixed minor.  After
localizing at $d$, quotienting the common $\mathrm{SL}_n$ action
gives the full ring
\[
                         k[d,d^{-1},(X_{j,i,\ell})],
\]
where $X_{j,i,\ell}$ is the $j$th coordinate of a remaining
original column of owner $i$ in this first-column basis.
The residual effective torus has character lattice $\Lambda$;
the entry $X_{j,i,\ell}$ has character $e_i-e_j$.

Draw an edge $i\to j$ whenever one of these entries is nonzero.
For an owner subset $J$, its image sum already contains the
coordinate span of $e_i$, $i\in J$.  Thus it has dimension greater
than $|J|$ precisely when there is an edge from $J$ to its
complement.  Condition \eqref{c182-eq:strict-all-subsets} is therefore
exactly strong connectivity of this directed graph.

Choose nonzero entries on an undirected spanning tree, with their
actual edge orientations.  Their $n-1$ characters form a primitive
integral basis of $\Lambda$.  Each selected edge lies on a directed
cycle because the graph is strongly connected.  The product of
the entries on each such cycle is an invariant regular function
on the $d$-chart.  Localize at the product $f$ of these cycle
monomials.  This is a genuine invariant open of $Y$, and it makes
every chosen tree entry invertible.

Normalize each tree entry to one, and multiply every other entry
by the unique Laurent monomial in the tree entries that makes
its character zero.  This is an integral monomial change with
an integral inverse.  The complete invariant chart has the form
\[
                  k[d,d^{-1},(z_\alpha),F(z)^{-1}],
\]
and the full source chart is its product with
$\mathrm{SL}_n\times\mathbb G_m^{n-1}$.  All unselected source
entries are retained.  The union of the chosen directed cycles
contains the spanning tree and is strongly connected, so every
point of this source chart satisfies the strict inequalities.
These charts cover $\mathcal V$.

Consequently their invariant images form an open $U_B\subset Y$
with exact inverse image $\mathcal V$.  The source map
$\mathcal V\to U_B$ is the actual effective gauge torsor, locally
trivial in these charts.  Every source fiber over $Y\setminus U_B$
stays in the source complement.  Every nonempty fiber has dimension
at least $n^2+n-2$, by the dimension theorem, so
\[
 \dim(Y\setminus U_B)
    \le(nM-b)-(n^2+n-2)=D-b.
\]
The charts are smooth, proving the first assertion of the theorem.

\subsection{Divisors and the canonical module}

Both complements just used have codimension at least two.  Thus
the proof of the full divisor and Cox-ring theorem applies to this
larger open with no width restriction beyond $m_i\ge2$:
$\mathcal V$ has coordinate ring $S$, units $k^*$ and Picard group
zero; descent along its effective gauge torsor identifies
$\operatorname{Pic}(U_B)$ with
$X^*(H)=\Lambda$.  Removing the codimension-two complement in
the normal variety $Y$ identifies this Picard group with
$\operatorname{Cl}(B)$.  Sections of the associated character
line bundles extend to the full original source, and their sum
is $S^{H_{\mathrm{der}}}=S^{\mathrm{SL}_n}=P$.  This proves the
class group and complete Cox-ring assertions.

For the grading of the canonical module, the top differential
form on the matrix source has original owner multidegree
$(nm_1,\ldots,nm_n)$.  Contract it with the fundamental vector
fields of the effective gauge group.  These vector fields have
degree zero in every owner grading, and their wedge has trivial
adjoint determinant character.  The resulting horizontal form
therefore has the same owner multidegree.  Multiplication by a
Pl\"ucker polynomial of multidegree
$(q-nm_1,\ldots,q-nm_n)$ gives a balanced canonical section of
degree $q$, and every canonical section arises this way on the
torsor open.  Reflexivity extends the equality across the
codimension-two complement, proving
\eqref{c182-eq:all-width-canonical-module}.

Equivalently, the canonical character is
$(M-nm_i)_i$, while a Pl\"ucker coefficient of degree $d$ has
canonical degree $q=d+M$.  The torsion-free class group and graded
Nakayama argument from the divisor theorem give all remaining
local class-group, Picard, and $\mathbb Q$-Gorenstein assertions.
For equal widths the displayed module is exactly $B(-nm_1)$.

\subsection{The exact first canonical degree}

A Pl\"ucker multidegree $\alpha$ of total degree $nd$ occurs
if and only if
\begin{equation}\label{c182-eq:plucker-block-capacities}
                    0\le\alpha_i\le m_i d\quad\text{for every }i.
\end{equation}
Necessity follows because each maximal minor contains at most
$m_i$ columns of owner $i$.  For sufficiency, distribute the
$\alpha_i$ occurrences among $d$ rows, each of total size $n$,
with at most $m_i$ occurrences of owner $i$ per row.  The
capacitated bipartite matching conditions hold: for $0\le s\le d$,
\[
                  \sum_i\min(\alpha_i,sm_i)
                       \ge\frac{s}{d}\sum_i\alpha_i=sn,
\]
where $d=0$ is the immediate constant case.  Integral flow gives
the desired distribution.  Each row is an admissible original
maximal-minor profile; the product of the chosen minors is nonzero
in the Pl\"ucker domain.  This proves sufficiency without a
characteristic assumption.

For the canonical component in degree $q$, put
\[
                     \alpha_i=q-nm_i,\qquad d=q-M.
\]
Nonnegativity is exactly $q\ge nm_+$.  This already implies
$q\ge M$.  The upper capacity inequalities are
\[
                    (m_i-1)q\ge m_i(M-n).
\]
Since $m_i/(m_i-1)$ decreases with $m_i$, their strongest lower
bound occurs at $m_-$.  The first canonical degree is therefore
the maximum in \eqref{c182-eq:all-width-a-invariant}, proving that
formula.  If all $m_i\ge n$, the second bound is at most $nm_+$:
using $M\le(n-1)m_++m_-$, the difference after clearing
denominators is $(m_--n)(m_+-m_-)\ge0$.  Thus the formula recovers
the earlier full-width value $a(B)=-nm_+$.

\begin{corollary}[Image rings with normalization defect in codimension at least two]\label{entry60}\label{orig182-60}
\label{c182-cor:all-width-depth-canonical}
Keep $m_i\ge2$ and put
\[
                        c=\sum_i\max(m_i-n+1,0).
\]
If $c\ge2$, then $B$ is the normalization of the mixed-minor
algebra $R$, and
\[
 R\text{ satisfies }(R_{c-1}),\qquad
 \dim R-\operatorname{depth}R_{R_{>0}}\ge c-1,\qquad
                         \omega_R\simeq\omega_B.
\]
At the original binary diagonal tensor $t_n$, the canonical
module requires exactly $(n-1)!$ local generators.
\end{corollary}
\begin{proof}
The inequality $c\ge2$ implies that the format is nonbinary, so
the all-format birationality theorem identifies $B$ with the
normalization.  The one-full-flattening reconstruction proof
requires only that the anchor have width at least $n$ and the
other owners have their given spans; it applies unchanged here.
Apply the exact rank-stratum formula with
$r_i=\min(m_i,n-1)\ge2$.  The complement of this smooth open
has codimension
$\sum_i(n-r_i)(m_i-r_i)=c$.
Thus $B/R$ is supported in codimension at least $c$, and it is
nonzero by the factorial fiber theorem.  The depth lemma gives
the asserted defect.  Codimension at least two makes the two
Ext groups adjacent to the canonical module vanish, giving
$\omega_R\simeq\omega_B$.  All normalized points over $t_n$
are smooth and its normalization fiber is reduced with
$(n-1)!$ points, so the exact canonical-module generator count
follows from the same semilocal argument as before.
\end{proof}

\section{Divisors and characteristic dependence of the binary normalization}
\label{c182-sec:binary-normalization-divisors}

Let $K$ be any field, let $n\ge4$, and put
\[
 B=\bigoplus_{d\ge0}P_{(d,\ldots,d)},\qquad
 N=B^{\langle\tau\rangle},\qquad
 D=n^2-n+2,\qquad g=\binom{n-1}{2},
\]
for the binary format $(2,\ldots,2)$. Thus $N$ is the actual
normalization of the original binary determinant-restriction algebra,
whereas $B$ is its canonical separable quadratic cover.

\begin{theorem}\label{entry61}\label{orig182-61}\label{c182-thm:binary-normalization-class-and-canonical}
The following statements hold over every field.
\begin{enumerate}
\item The involution has fixed locus of codimension at least
$\min\{g,n-1\}\ge3$ in $\operatorname{Spec}B$. Consequently
$\operatorname{Spec}B\to\operatorname{Spec}N$ is finite
\'etale outside a closed subset of codimension at least three.
\item The complete divisor class group is
\[
 \operatorname{Cl}(N)\simeq
 \begin{cases}
 \mathbb Z/2\mathbb Z,&\operatorname{char}K\ne2,\\
 0,&\operatorname{char}K=2.
 \end{cases}
\]
In particular the binary normalization is $\mathbb Q$-factorial
in every characteristic, and is factorial in characteristic two.
Away from characteristic two, its Cox ring is $B$, with the
torsion-class multiplication supplied by the actual quadratic
cover. In characteristic two its Cox ring is $N$.
\item If $\operatorname{char}K\ne2$, then $N$ is Cohen--Macaulay.
It is Gorenstein precisely when $n\equiv1,2\pmod4$; in those
ranks $\omega_N=N(-2n)$. If $n\equiv0,3\pmod4$, its canonical
divisor has exact Cartier index two, already at the homogeneous
vertex.
\item If $\operatorname{char}K=2$, then
$\omega_N=N(-2n)$, so $N$ is quasi-Gorenstein. It is not
Cohen--Macaulay, including at the homogeneous vertex, and
therefore is not Gorenstein.
At that vertex its Cohen--Macaulay defect is at least
$\binom{n-1}{2}-2$; this defect occurs exactly at the explicit
point of Theorem~\ref{c182-thm:binary-char-two-exact-depth}.
\end{enumerate}
\end{theorem}

\subsection{The fixed locus and its codimension}

Write $Y=\operatorname{Spec}B$ and let $U_B$ be the smooth
strict-Rado open of
Theorem~\ref{c182-thm:all-width-cox-canonical}. In the binary format,
its complement has codimension at least $n-1$. On the corresponding
Pl\"ucker-cone open, the quotient by the effective block torus $T$
is a torsor. The involution satisfies
\[
                         \tau(t\xi)=t^{-1}\tau(\xi).
\]
This follows directly from its action on a Pl\"ucker multidegree:
$\alpha\mapsto2d\mathbf1-\alpha$ in Pl\"ucker degree $d$.

Work over an algebraic closure to compute dimensions. If a point
$y\in U_B$ is fixed, choose a Pl\"ucker lift $\xi$. There is
$t\in T$ such that $\tau(\xi)=t\xi$. Choose $u\in T$ with
$u^2=t$; such a point exists over an algebraically closed field
also in characteristic two. Then $\tau(u\xi)=u\xi$.
The fixed decomposable vectors of the integral symplectic Hodge
map form the cone over the Lagrangian Grassmannian. Indeed their
planes satisfy $L=L^\perp$, and the graph chart of a symmetric
matrix verifies that the actual cone scalar is one. This cone
has dimension $n(n+1)/2+1$. Its image contains every fixed point
in $U_B$, so the fixed locus there has codimension at least
\[
       D-\left(\frac{n(n+1)}2+1\right)=\binom{n-1}{2}=g.
\]
Outside $U_B$ its codimension is at least $n-1$. This proves
the asserted global bound. The use of a torus square root is
only a geometric dimension argument; none of the scheme charts
or reconstructions requires extracting a root from the base field.

Remove from $Y$ its fixed locus and both complements of $U_B$
and $\tau U_B$. The resulting invariant smooth open $U$ has
complement of codimension at least three. Its quotient $V$ is
a smooth open of $\operatorname{Spec}N$ with the same codimension
bound, and $U\to V$ is a torsor for the constant group $C_2$.
This group is finite \'etale in characteristic two as well.

\subsection{The full divisor class group}

The all-width theorem gives
\[
 \operatorname{Pic}(U)=\operatorname{Cl}(B)
     =\Lambda:=\{w\in\mathbb Z^n:\textstyle\sum_iw_i=0\},
       \qquad \Gamma(U,\mathcal O_U)^*=K^*.
\]
The involution sends the divisorial section module
$\bigoplus_dP_{d\mathbf1+w}$ to
$\bigoplus_dP_{d\mathbf1-w}$. Its action on $\Lambda$ is
therefore multiplication by $-1$, and
$\operatorname{Pic}(U)^{C_2}=0$.

Every line bundle on $V$ thus pulls back to a trivial line bundle
on $U$. Its descent datum on the trivial line is a character
$C_2\to K^*$, since the only units on $U$ are constants. Two such
characters give isomorphic descended line bundles exactly when
they are equal: a change of trivialization is again a constant,
and the group acts trivially on constants. Consequently
\[
 \operatorname{Cl}(N)=\operatorname{Pic}(V)
       \simeq\operatorname{Hom}(C_2,K^*).
\]
This group is cyclic of order two away from characteristic two,
and is trivial in characteristic two. No averaging or division
by the group order occurs in this argument.

If the characteristic is different from two, the nontrivial
class is the character line bundle of the actual torsor $U\to V$.
The algebra of that cover is the sum of its trivial and nontrivial
character bundles. Its multiplication gives the specific
trivialization of the square of the nontrivial class. Extending
both bundles and their sections across the codimension-two
complements gives
\[
             \operatorname{Cox}(\operatorname{Spec}N)
                       =N\oplus B^-=B,
       \qquad B^-:=\{f\in B:\tau(f)=-f\}.
\]
Thus the torsion-class multiplication is the one already present
in the original quadratic cover. In characteristic two the class
group is zero, so the Cox ring is $N$ itself. In particular, away
from characteristic two, the two successive Cox rings are $B$
and the full original Pl\"ucker algebra $P$.

\subsection{The actual canonical generator and its character}

On the first-column chart write the source as $A[I\mid C]$,
where $d=\det A\ne0$. For $j>1$, set
\[
 x_j=C_{1j},\qquad s_j=C_{1j}C_{j1},\qquad
 z_{ij}=s_j\frac{x_i}{x_j}C_{ij}
       \quad(i,j>1,\ i\ne j).
\]
On the invariant open where all $s_j$ are nonzero, the primitive
diagonal gauge sets every $x_j$ to one. The complete balanced
chart is
\[
 K[d,d^{-1},C_{11},\ldots,C_{nn},
                     (s_j,s_j^{-1})_{j>1},(z_{ij})_{i\ne j>1}].
\]
The involution fixes $d$, the diagonal entries and the $s_j$,
and exchanges $z_{ij}$ with $z_{ji}$. It exchanges exactly
$g$ independent pairs.

The canonical character must include the coefficient of the
actual horizontal source form. The matrix-source change
$[A\mid AC]$ contributes $d^n$, and contraction by the
$\mathrm{SL}_n$ fields contributes $d^{n-1}\,\mathrm dd$.
Thus the Pl\"ucker-cone form is
$d^{2n-1}\,\mathrm dd\wedge\mathrm dC$.
The Jacobian of the displayed change of coordinates in $C$ is
\[
                   \prod_{j>1}x_j^{-1}
                        \prod_{j>1}s_j^{-(n-2)}.
\]
Contracting the remaining torus Euler fields cancels the first
product. Hence, up to a fixed nonzero orientation constant, the
actual generator of $\omega_B=B(-2n)$ on this chart is
\[
 \eta_B=d^{2n-1}\prod_{j>1}s_j^{-(n-2)}
   \,\mathrm dd\wedge
   \bigwedge_i\mathrm dC_{ii}\wedge
   \bigwedge_{j>1}\mathrm ds_j\wedge
   \bigwedge_{i\ne j>1}\mathrm dz_{ij}.
\]
Its coefficient is fixed by $\tau$. Therefore
\[
                              \tau\eta_B=(-1)^g\eta_B.
\]
The chart calculation determines the action on the global
graded canonical generator, since its only possible multiplier
is a constant unit.

Canonical forms descend along $U\to V$. Since both complements
have codimension at least two, their reflexive extensions give
the canonical module on the full normal varieties. Thus the
canonical class of $N$ is the character $(-1)^g$ in the class
group just computed. If it is trivial, the degree is retained
and $\omega_N=N(-2n)$. Away from characteristic two the character
is trivial exactly for $n\equiv1,2\pmod4$; otherwise its order is
exactly two. Exactness persists at the homogeneous vertex:
if the corresponding graded rank-one module became free there,
graded Nakayama would make it a graded shift of $N$ globally,
contradicting its nonzero global divisor class.

If the characteristic is different from two, the Reynolds
projection splits $N\subseteq B$. Since $B$ is a finite
Cohen--Macaulay module over $N$ of the same dimension, a system
of parameters of $N$ is regular on $B$ and hence on its direct
summand $N$. This proves Cohen--Macaulayness. The canonical-class
calculation now gives the asserted Gorenstein classification.

\subsection{Failure of Cohen--Macaulayness in characteristic two}

Assume $\operatorname{char}K=2$. The balanced algebra $B$ is
Cohen--Macaulay, and the complement of $U$ has codimension at
least three. Local cohomology on the affine variety $Y$ gives
\[
             \Gamma(U,\mathcal O_U)=B,
                       \qquad H^1(U,\mathcal O_U)=0.
\]
The descent spectral sequence for the finite \'etale torsor
$U\to V$ therefore yields
\[
 H^1(V,\mathcal O_V)
       \simeq H^1(C_2,B)
       =\frac{\ker(1+\tau:B\to B)}{(\tau-1)B}.
\]
The class of $1$ is nonzero: its trace is $2=0$, while the
degree-zero component of $(\tau-1)B$ is zero because the action
preserves the positive grading and fixes $B_0=K$.
Consequently $H^1(V,\mathcal O_V)\ne0$.

If $N$ were Cohen--Macaulay, its complement of $V$, which has
codimension at least three, would instead give
$H^1(V,\mathcal O_V)=0$ by local cohomology. This contradiction
proves that $N$ is not Cohen--Macaulay. The non-Cohen--Macaulay
locus is closed and invariant under the positive grading action;
every nonempty such closed subset contains the homogeneous
vertex. The failure therefore occurs at that vertex as well.
The already proved equality $\omega_N=N(-2n)$ establishes
quasi-Gorensteinness despite this depth failure.
The complete Koszul module calculation in
Theorem~\ref{c182-thm:binary-char-two-exact-depth} strengthens the
failure to
\[
 \operatorname{depth}N_{N_{>0}}\le2n+\binom{n-1}{2}+2,
 \qquad
 D-\operatorname{depth}N_{N_{>0}}\ge\binom{n-1}{2}-2,
\]
and attains the displayed upper depth bound at its specified
rational point. It uses the whole original swap chart and
therefore applies over every characteristic-two field.

\subsection{Exponential multiplicities over every field}

\begin{corollary}\label{entry62}\label{orig182-62}\label{c182-cor:binary-exponential-multiplicity}
Let $K$ be any field and let $n\ge4$. At the
normalization point represented by $C_{1j}=C_{j1}=1$ for $j>1$
and all other entries zero, the Hilbert--Samuel multiplicity is
at least
\[
                  2^{g-1}=2^{\binom{n-1}{2}-1}.
\]
If $\operatorname{char}K\ne2$, equality holds and the embedding
dimension is $2n+g+g(g+1)/2$. The original binary
determinant-restriction variety has multiplicity at least $2^{g-1}$
over every field at the corresponding original tensor
\[
 t_* =\prod_{i=1}^n x_{i,1}
       -\sum_{j=2}^n x_{1,2}x_{j,2}
                         \prod_{i\notin\{1,j\}}x_{i,1}.
\]
\end{corollary}
\begin{proof}
First suppose $\operatorname{char}K\ne2$. In the complete swap
chart write $a_i=x_i+y_i$ and
$b_i=x_i-y_i$ for each exchanged pair. The involution fixes
every $a_i$ and negates every $b_i$, so the actual normalization
chart is
\[
 S_0[a_1,\ldots,a_g]\otimes_K
       \bigoplus_{r\ge0}K[b_1,\ldots,b_g]_{2r}.
\]
The second factor is the standard graded second-Veronese ring.
Its Hilbert function in degree $r$ is
$\binom{2r+g-1}{g-1}$, whose leading coefficient gives
multiplicity $2^{g-1}$. Its maximal ideal has
$g(g+1)/2$ independent quadratic generators. The smooth
factor has dimension $2n+g$, giving both asserted local values.
The displayed matrix has just the empty principal minor and
the minors on $\{1,j\}$ nonzero, with values $1$ and $-1$,
which gives the stated original tensor.

To retain the multiplicity lower bound in characteristic two,
consider the complete integral swap-invariant ring
\[
 A_{\mathbb Z}
   =\mathbb Z[x_1,y_1,\ldots,x_g,y_g]^{C_2},
                       \qquad \mathfrak a=(A_{\mathbb Z})_{>0}.
\]
Its basis over $\mathbb Z$ consists of the sums over the
monomial orbits, including the one-element orbits. The invariant
condition is equality of the coefficients of two exchanged
monomials. Consequently, for every field $L$,
\[
 A_{\mathbb Z}\otimes_{\mathbb Z}L
       =L[x_1,y_1,\ldots,x_g,y_g]^{C_2}=:A_L.
\]
This assertion includes characteristic two and uses no averaging.
The integral invariant ring is finite over the polynomial ring
on $x_i+y_i$ and $x_iy_i$: the full polynomial ring is finite
free over that ring, and its invariant submodule is finite.
It follows that $A_{\mathbb Z}/\mathfrak a^r$ is a finite
$\mathbb Z$-module for every $r\ge1$.

Base change also gives the exact quotient
\[
 (A_{\mathbb Z}/\mathfrak a^r)\otimes L
                     =A_L/(\mathfrak a A_L)^r.
\]
For $L=\mathbb F_2$, its dimension is at least the rank over
$\mathbb Z$ of the integral quotient, which is its dimension
after tensoring with $\mathbb Q$. Thus the Hilbert--Samuel
functions at the positive maximal ideals satisfy
\[
 \dim_{\mathbb F_2}
   A_{\mathbb F_2}/(\mathfrak a A_{\mathbb F_2})^r
 \ge
 \dim_{\mathbb Q}A_{\mathbb Q}/(\mathfrak a A_{\mathbb Q})^r
                         \qquad(r\ge1).
\]
Both local rings have dimension $2g$. Comparing the leading
coefficients of their Hilbert--Samuel polynomials gives
$e(A_{\mathbb F_2})\ge e(A_{\mathbb Q})=2^{g-1}$.
Field extension preserves these lengths and multiplicities.
The fixed smooth factor of dimension $2n$ in the original
normalization chart preserves the multiplicity as well.
This proves the lower bound for the normalization over every
characteristic-two field. The tensor formula is integral;
its minus signs become plus signs in characteristic two.

For the last assertion, localize the finite birational map
$\operatorname{Spec}N\to\operatorname{Spec}R$ at $t_*$.
The normalization module has generic rank one, so its
Hilbert--Samuel multiplicity for the extended original maximal
ideal equals that of $R$. It is the sum of the corresponding
local multiplicities at the normalization points, with residue
degrees. At the specified rational point the extended original
maximal ideal is contained in the normalization maximal ideal;
monotonicity of multiplicities therefore makes its contribution
at least $2^{g-1}$. This proves the lower bound for the original
image without assuming that this is its only normalization point.
\end{proof}

\section{A Koszul model for the characteristic-two normalization}
\label{c182-sec:binary-char-two-koszul}

Work over a field $k$ of characteristic two.  Let $N$ be the
normalization of the binary determinant-restriction variety of
order $n\ge3$, and put
\[
                 e=\binom{n-1}{2},\qquad q=2n,
                       D=q+2e=n^2-n+2.
\]
On the actual invariant chart where the first-column determinant
and all first-row pair products are nonzero, the balanced Pl\"ucker
algebra has the presentation
\[
 B_{\mathrm{star}}=S_0[x_1,y_1,\ldots,x_e,y_e],\qquad
 S_0=k[d^{\pm1},c_{11},\ldots,c_{nn},s_2^{\pm1},\ldots,s_n^{\pm1}],
\]
where $S_0$ has dimension $q$ and the original transpose involution
interchanges each pair $x_i,y_i$ and fixes $S_0$.
Thus $N_{\mathrm{star}}=B_{\mathrm{star}}^{C_2}$.

\begin{theorem}\label{entry63}\label{orig182-63}\label{c182-thm:binary-char-two-exact-depth}
There is an explicit $k$-rational point on this chart at which
\[
 \operatorname{depth}N_{\mathrm{star},\mathfrak m}
       =q+\min(2e,e+2).
\]
For $n\ge4$, this is $q+e+2$, so the local Cohen--Macaulay defect
is exactly $e-2$.  At the homogeneous vertex of $N$,
\[
 \operatorname{depth}N_{N_{>0}}\le 2n+e+2,\qquad
 D-\operatorname{depth}N_{N_{>0}}
                  \ge\binom{n-1}{2}-2.
\]
Consequently the characteristic-two binary normalization is not
Cohen--Macaulay for every $n\ge4$.
\end{theorem}

\begin{proof}
Put $u_i=x_i+y_i$, $v_i=x_i$, and
$h_i=v_i^2+u_iv_i$.  Then
\[
 A=S_0[u_1,v_1,\ldots,u_e,v_e],\qquad
 A_0=S_0[u_1,\ldots,u_e,h_1,\ldots,h_e],
\]
and $A$ is a free $A_0$-module with basis
$v_I=\prod_{i\in I}v_i$, $I\subseteq[e]$.  The involution is
$\tau(v_i)=v_i+u_i$, and the invariant ring, as its complete
$A_0$-module, is $\ker(\tau-1)$.

Write $D_r=\tau_r-1$ on the first $r$ pairs.  It satisfies
$D_r^2=0$.  With the original decomposition
$A_r=A_{r-1}\oplus v_rA_{r-1}$, its exact matrix is
\[
 D_r=
 \begin{pmatrix}
 D_{r-1}&u_r(I+D_{r-1})\\
 0&D_{r-1}
 \end{pmatrix}.
\]
The polynomial module automorphism
\[
 T_r=\operatorname{diag}(I,I+D_{r-1})
                    =T_r^{-1}
\]
gives the exact conjugacy
\begin{equation}\label{c182-eq:full-koszul-conjugacy}
 T_r^{-1}D_rT_r
       =\begin{pmatrix}D_{r-1}&u_rI\\0&D_{r-1}\end{pmatrix}.
\end{equation}
Starting with $D_1=\left(\begin{smallmatrix}0&u_1\\0&0\end{smallmatrix}\right)$,
recursion therefore identifies the full operator $D_e$ with the
Koszul differential for $u_1,\ldots,u_e$, after forgetting the
homological grading.  Every matrix in this conjugacy is defined
over the original coefficient ring.  No coefficient is made
generic or inverted.

Let $Z_j$ be the degree-$j$ cycle module of this Koszul complex.
The conjugacy gives an actual $A_0$-module isomorphism
\[
                         A^{C_2}\simeq\bigoplus_{j=0}^e Z_j.
\]
Here $Z_0=A_0$, $Z_e=0$, and exactness of the Koszul complex in
positive degree gives, for $1\le j\le e-1$, the resolution
\[
                  0\to K_e\to\cdots\to K_{j+1}\to Z_j\to0.
\]
At the maximal ideal where all $u_i,h_i$ vanish, this resolution
is minimal because every differential entry belongs to
$(u_1,\ldots,u_e)$.  Thus
\[
                    \operatorname{pd}_{A_0}Z_j=e-j-1.
\]
After localizing the fixed coordinates at a rational smooth
point, $A_0$ is regular local of dimension $q+2e$.
Auslander--Buchsbaum and the direct sum give
\[
            \operatorname{depth}_{A_0}A^{C_2}
                        =q+\min(2e,e+2).
\]
The finite algebra $A^{C_2}$ has a unique point over the chosen
maximal ideal of $A_0$: its integral extension $A$ there has
$v_i^2=0$ in the residue fiber, so its sole prime is $v_i=0$.
The extended maximal ideal therefore has the same radical as
the invariant ring's maximal ideal.  Depth as an $A_0$-module
equals the local ring depth, proving the exact formula.

For an explicit point, take $d=s_i=1$, all diagonal entries zero,
and $x_i=y_i=0$.  In the original normalized matrix this is
$C_{1j}=C_{j1}=1$ for $j>1$, with all other entries zero.
Its original tensor is
\[
 \prod_i x_{i,1}
       +\sum_{j=2}^n x_{1,2}x_{j,2}
                         \prod_{i\notin\{1,j\}}x_{i,1}.
\]
Thus the point and all chart units are defined over every
characteristic-two ground field.

Finally present the positively graded affine ring $N$ as a
quotient of a polynomial ring on homogeneous generators.
A minimal graded free resolution is minimal at the homogeneous
vertex.  Its projective dimension there is consequently at
least its projective dimension at any other closed point.
The ambient polynomial local rings have the same dimension at
these rational closed points.  Auslander--Buchsbaum therefore
makes the vertex depth at most the depth at the displayed point.
For $e\ge3$, subtracting $q+e+2$ from $D=q+2e$ gives the stated
lower bound $e-2$ for the vertex defect.
\end{proof}

\paragraph{Canonical consequence.}
Combined with the all-characteristic binary class-group and
canonical-character calculation, this gives normal factorial
binary varieties in characteristic two with
$\omega_N\simeq N(-2n)$ and a Cohen--Macaulay defect at the vertex
of at least $\binom{n-1}{2}-2$.  Thus their canonical module is
free while their failure of Cohen--Macaulayness grows quadratically
with the determinant order.

\section{Retractions to smaller ranks}
\label{c182-r24-rd:retractions}

Write \(A_i=(a_{i1},\ldots,a_{im_i})\) for the matrix blocks
of Section~\ref{c182-sec:normalization}. We continue to give every
mixed minor degree one, abbreviate to \(R_n,B_n\) in square
format, and put
\[
                        D_n=\prod_{i=1}^n\det A_i.
\]

Smaller ranks occur inside these algebras by contracting against one
column in each unused block. For \(2\le r\le n\), put
\[
 w_j=a_{j1}\quad(j>r),\qquad
 c_{j_1\cdots j_r}
   =\det(a_{1j_1},\ldots,a_{rj_r},w_{r+1},\ldots,w_n),
\]
and define
\begin{equation}\label{c182-r24-rd:eq:Q}
 Q_{n,\mathbf m;r}
   =\prod_{i=1}^r
      \det(a_{i1},\ldots,a_{ir},w_{r+1},\ldots,w_n).
\end{equation}
This polynomial has degree \(r\) in every original block, including
each block supplying a frozen column. For \(r=n\), it is the product
of the determinants formed by the first \(n\) columns of the blocks.

\begin{theorem}[Retractions in rank and width]\label{entry64}\label{orig182-64}
\label{c182-r24-rd:thm:retraction}
Let \(2\le r\le n\), and choose integers
\(r\le\ell_i\le m_i\) for \(1\le i\le r\).
There are graded homomorphisms
\[
 R_{r,\boldsymbol\ell}
   \xrightarrow{\ \iota\ }R_{n,\mathbf m}
   \xrightarrow{\ \pi\ }R_{r,\boldsymbol\ell},
 \qquad \pi\iota=1,
\]
where \(\iota\) sends a rank-\(r\) mixed-minor coordinate to the
corresponding \(c_{j_1\cdots j_r}\). These maps also exist for the
image algebras over \(\mathbb Z\).

For every integer \(k\ge0\), over any field and over \(\mathbb Z\),
\begin{equation}\label{c182-r24-rd:eq:monoid-transport}
 Q_{n,\mathbf m;r}^{\,k}\in R_{n,\mathbf m}
       \quad\Longleftrightarrow\quad
 D_r^k\in R_r.
\end{equation}
The construction permits any \(r\) original blocks and any selected
columns, after the corresponding relabelling.
\end{theorem}

\begin{proof}
First work where \(w_{r+1},\ldots,w_n\) are independent, and let
\(W\) be their span. The alternating form
\[
 \omega_W(\bar v_1,\ldots,\bar v_r)
       =\det(v_1,\ldots,v_r,w_{r+1},\ldots,w_n)
\]
is well defined and nonzero on \(K^n/W\). Choose coordinates on this
\(r\)-dimensional quotient in which \(\omega_W\) is the standard
volume form. The selected columns of the first \(r\) blocks then form
\(r\) matrices of sizes \(r\) by \(\ell_i\), and their mixed minors
are exactly the polynomials \(c\). Consequently every defining
relation of \(R_{r,\boldsymbol\ell}\) holds after substitution.

This verifies the relation on a dense open subset of the ambient
matrix space. It is therefore a polynomial identity on the entire
space. Over a finite ground field, this argument is made after
extension to an algebraic closure and then descended as a polynomial
identity; it uses no density assertion about finite sets of rational
points. The substitution consequently defines \(\iota\).

To construct \(\pi\), let \(C_i\) be a generic \(r\) by \(\ell_i\)
matrix. For \(i\le r\), place \(C_i\) in the first \(r\) rows and
first \(\ell_i\) columns of \(A_i\), and set every other entry to zero.
For \(j>r\), set \(A_j=e_je_1^{\mathsf T}\), with the indicated
rectangular size. Every mixed minor specializes to zero or to a
mixed minor of the \(C_i\), and each selected \(c\) specializes to
its corresponding rank-\(r\) coordinate. Thus \(\pi\iota=1\).
Figure~\ref{c182-r24-rd:fig:retraction} displays the two constructions.

For the forward implication in \eqref{c182-r24-rd:eq:monoid-transport},
use this specialization with \(\ell_1=\cdots=\ell_r=r\).
It sends \(Q_{n,\mathbf m;r}\) to \(D_r\), so an expression for
the former power specializes to an expression for the latter.
For the reverse implication, the quotient-volume construction
identifies the first \(r\) selected columns in each active block with
a square rank-\(r\) input. Under this identification the product of
their determinants is precisely \(Q_{n,\mathbf m;r}\). Every
polynomial identity for \(D_r^k\) therefore transports, and polynomiality
extends it across the dependent-\(w\) locus.

All substitutions are integral. For the image algebras over
\(\mathbb Z\), a transported identity holds over \(\mathbb Q\) by
the preceding argument and hence over \(\mathbb Z\), since the
ambient polynomial ring has no integer torsion. The reverse
specialization is integral as well.
\end{proof}

\begin{figure}[tbp]
\centering
\begin{tikzpicture}[
  >=Latex,
  panel/.style={draw=inkblue!55,fill=softblue,rounded corners=2pt,
    text width=5.8cm,minimum height=3.6cm,align=center,inner sep=8pt,
    anchor=north},
  ring/.style={draw=inkblue,fill=white,rounded corners=2pt,
    inner xsep=13pt,inner ysep=8pt},
  every node/.style={font=\small}
]
\node[panel] (quot) at (-3.5,0) {
  \textcolor{inkblue}{\textbf{Quotient volume}}\\[5pt]
  \(W=\langle w_{r+1},\ldots,w_n\rangle\)\\[3pt]
  \(\dim(K^n/W)=r\)\\[4pt]
  \(\omega_W(\bar v_1,\ldots,\bar v_r)\)\\[2pt]
  \(=\det(v_1,\ldots,v_r,w_{r+1},\ldots,w_n)\)\\[5pt]
  Mixed minors give the selected \(c\).
};
\node[panel,draw=warm!65,fill=softwarm] (spec) at (3.5,0) {
  \textcolor{warm}{\textbf{Specialization}}\\[5pt]
  \(A_i=\begin{pmatrix}C_i&0\\0&0\end{pmatrix}
       \quad(1\le i\le r)\)\\[5pt]
  \(A_j=e_je_1^{\mathsf T}\quad(j>r)\)\\[5pt]
  Mixed minors become\\smaller mixed minors or zero.\\[3pt]
  \(Q_{n,\mathbf m;r}\mapsto D_r\) in square format.
};
\node[ring] (small) at (-3.5,-5.4) {\(R_{r,\boldsymbol\ell}\)};
\node[ring] (large) at (3.5,-5.4) {\(R_{n,\mathbf m}\)};
\draw[->,thick,inkblue]
  (small.north east) to[bend left=12]
  node[above,fill=white,inner sep=2pt]
  {\(\iota:\ b^{(r)}\longmapsto c\)} (large.north west);
\draw[->,thick,warm]
  (large.south west) to[bend left=12]
  node[below,fill=white,inner sep=2pt]
  {\(\pi:\) specialization} (small.south east);
\node[font=\small,text=inkblue] at (0,-7.0)
  {\(\pi\circ\iota=1\), over every field and over \(\mathbb Z\)};
\end{tikzpicture}
\caption{The quotient volume constructs the inclusion, while the
block specialization supplies its left inverse. The quotient is used
on the independent-column open set; its polynomial identities extend
to the entire parameter space. This is why a lower-rank identity
transports and a lower-rank obstruction is also preserved.}
\label{c182-r24-rd:fig:retraction}
\end{figure}

\begin{lemma}\label{entry65}\label{orig182-65}\label{c182-r24-rd:lem:retract-descent}
Normality and seminormality descend along a ring retraction between
domains.
\end{lemma}
\begin{proof}
Let \(A\subseteq C\) have a retraction \(\pi:C\to A\).
If \(x\in\operatorname{Frac}(A)\) is integral over \(A\) and \(C\)
is normal, then \(x\in C\). Write \(x=a/b\), with \(a,b\in A\)
and \(b\ne0\). Applying \(\pi\) to \(bx=a\) gives
\(b\pi(x)=a\), and hence \(x=\pi(x)\in A\).
For seminormality use the same argument with \(x^2,x^3\in A\):
the square--cube criterion first places \(x\) in \(C\), and the
retraction then places it in \(A\).
\end{proof}

\section{Two integral rank-three identities}
\label{c182-r24-rd:rank-three}

The defects in larger ranks are transported from two explicit
polynomials on \(3\) by \(3\) by \(3\) tensors. We give their
evaluations, including their signs, so that the characteristic
restrictions follow directly from the formulas.

Write \(\varepsilon_{ijk}\) for the ordered three-dimensional volume
tensor, with \(\varepsilon_{123}=1\). Define the degree-six polynomial
\begin{align}
 F_6(T)=
 \sum_{\mathbf a,\mathbf b,\mathbf c\in[3]^6}
 &\varepsilon_{a_1a_2a_3}\varepsilon_{a_4a_5a_6}
  \varepsilon_{b_1b_2b_4}\varepsilon_{b_3b_5b_6}
 \notag\\[-1mm]
 &{}\cdot
  \varepsilon_{c_1c_3c_5}\varepsilon_{c_2c_4c_6}
  \prod_{s=1}^6T_{a_sb_sc_s}.
 \label{c182-r24-rd:eq:F6}
\end{align}
Each local tensor space occurs in two volume forms. Thus \(F_6\)
transforms by the character
\((\det g_1\det g_2\det g_3)^2\).

For the degree-nine polynomial, let \(U,V,W\) be three ordered
three-dimensional spaces. If
\(T=\sum_\alpha u_\alpha\otimes v_\alpha\otimes w_\alpha\), set
\[
 K_T:U\otimes V^*\longrightarrow\Lambda^2U\otimes W,\qquad
 K_T(u\otimes\beta)
   =\sum_\alpha(u_\alpha\wedge u)\otimes w_\alpha\,\beta(v_\alpha).
\]
Let \(h:\Lambda^2U\to U^*\) be
\(h(x\wedge y)(z)=\varepsilon(x,y,z)\).
Order the domain basis \(u_p\otimes v^q\) lexicographically in
\((p,q)\), and order the codomain basis
\(h^{-1}(u^\ell)\otimes w_k\) lexicographically in \((\ell,k)\).
Define
\begin{equation}\label{c182-r24-rd:eq:G9}
                              G_9(T)=\det K_T
\end{equation}
in these bases. Its character is
\((\det g_1\det g_2\det g_3)^3\). Indeed, for invertible \(g_i\),
\[
 K_{(g_1\otimes g_2\otimes g_3)T}
  =(\Lambda^2g_1\otimes g_3)\,K_T\,
       (g_1^{-1}\otimes g_2^*),
\]
and taking determinants gives precisely that character.

\begin{proposition}[The square and cube certificates]\label{entry66}\label{orig182-66}
\label{c182-r24-rd:prop:rank-three-certificates}
With the preceding integral conventions,
\[
 F_6(\varepsilon_3)=-72,\qquad G_9(\varepsilon_3)=-2.
\]
Consequently the following identities hold over \(\mathbb Z\):
\begin{equation}\label{c182-r24-rd:eq:square-cube}
 F_6(b(A))=-72D_3^2,\qquad
 G_9(b(A))=-2D_3^3.
\end{equation}
\end{proposition}

\begin{proof}
For \(F_6\), simultaneous permutation of the three color labels in
\(\mathbf a,\mathbf b,\mathbf c\) preserves every summand at
\(\varepsilon_3\). We may therefore fix
\((a_1,a_2,a_3)=(1,2,3)\) and multiply by six. Write
\[
 (a_4,a_5,a_6)=\tau,\qquad
 (b_1,b_2,b_4)=x,\qquad
 (b_3,b_5,b_6)=y,
\]
where \(\tau,x,y\) are permutations of \(123\).
A nonzero tensor entry requires \(a_s\ne b_s\) and then forces
\(c_s=6-a_s-b_s\). The two remaining volume factors require
\((c_1,c_3,c_5)\) and \((c_2,c_4,c_6)\) to be permutations.
These conditions leave exactly the following twelve cases:
\[
\begin{array}{c|l}
\tau&(x,y)\\ \hline
123&(213,132)\\
132&(213,123),\ (213,213)\\
213&(213,231),\ (231,231)\\
231&(213,123),\ (213,213),\ (231,123),\ (231,213)\\
312&(231,231)\\
321&(231,132),\ (312,213).
\end{array}
\]
In each case the product of the six volume signs in
\eqref{c182-r24-rd:eq:F6} and the six signs of the tensor entries is
\(-1\). This proves \(F_6(\varepsilon_3)=-6\cdot12=-72\).

For \(G_9\), identify both ordered bases with row-major matrix units.
The elementary epsilon contraction gives
\[
                 K_{\varepsilon_3}(X)=\operatorname{tr}(X)I-X^{\mathsf T}.
\]
On each of the three pairs of off-diagonal coordinates this map
has determinant \(-1\). On the diagonal coordinates its matrix is
\(\mathbf1\mathbf1^{\mathsf T}-I\), whose determinant is \(2\).
Thus its full determinant is \((-1)^3\cdot2=-2\).

Finally,
\(b(A)=(A_1^{\mathsf T}\otimes A_2^{\mathsf T}
\otimes A_3^{\mathsf T})\varepsilon_3\).
The two character formulas give \eqref{c182-r24-rd:eq:square-cube} for
invertible matrices over \(\mathbb Q\). Both sides are integer
polynomials, so the identities extend to all matrices over
\(\mathbb Z\) and hence over every field.
\end{proof}

\begin{lemma}[The exact rank-three exponent monoid]\label{entry67}\label{orig182-67}
\label{c182-r24-rd:lem:rank-three-monoid}
If \(\operatorname{char}K\notin\{2,3\}\), then
\[
 D_3\notin R_3,\qquad
 \{k\ge0:D_3^k\in R_3\}=\{0,2,3,4,\ldots\}.
\]
\end{lemma}

\begin{proof}
The coefficients in \eqref{c182-r24-rd:eq:square-cube} are invertible
under the stated hypothesis, so \(D_3^2,D_3^3\in R_3\).
Suppose that \(D_3\) belonged to \(R_3\). Its degree is three.
Project a proposed expression onto the component of degree one in
each of the nine original matrix columns. This leaves products of
three mixed minors that use every column of every block once.

Apply the alternating sum for column permutations in each of the
three blocks. It kills each retained product: a transposition of
two product positions leaves the commutative product unchanged
and reverses the sign in each of the three column alternators.
Pairing these terms gives zero. The same alternating sum multiplies
\(D_3\) by \((3!)^3\), which is nonzero. This contradiction proves
the missing first power. Every integer at least two is generated
additively by two and three, giving the exact monoid.
\end{proof}

\section{Cubic seminormal defects in every rectangular format}
\label{c182-r24-rd:cubic}

For a domain \(R\), we take its seminormalization \(R^{\mathrm{sn}}\)
inside its normalization in \(\operatorname{Frac}(R)\). A finite
integral extension is \emph{subintegral} if its map on spectra is
bijective and the induced residue-field extensions are all trivial.
These definitions will distinguish the cubic witness below, which
belongs to the seminormalization, from the quadratic witness in
Section~\ref{c182-r24-rd:quadratic}.

\subsection{A cubic that survives in characteristic three}
The determinant-product cubic can enter the image ring after reduction modulo three. An exchange of two columns between its factors produces a different cubic whose obstruction is primitive over the integers.

\begin{theorem}[A cubic obstruction over every field]\label{entry68}\label{orig182-68}\label{c182-universalCusp}
Let three blocks have at least three columns and all other blocks at least one. Write $U_i,V_i,W_i$ for the chosen columns of the three blocks, indexed by $0,1,2$, and $C$ for a list of one column from every other block. Set
\[
 H_C=[V_0,U_1,U_2,C]\,[U_0,V_1,V_2,C]\,[W_0,W_1,W_2,C].
\]
In the algebra $R_A$ generated by the mixed determinants over any commutative ring $A$,
\[
 H_C^2,H_C^3\in R_A,\qquad
 \{a\in A:aH_C\in R_A\}=0,\qquad
 R_A\cap A[H_C]=A[H_C^2,H_C^3].
\]
Thus the image ring is not seminormal over any field. In square rank three the vertex has depth one in every characteristic.
\end{theorem}
\begin{proof}
First take only the nine selected columns in rank three. Write $H=H_\varnothing$ and $t_{ijk}=[U_i,V_j,W_k]$. Consider the sum of the three coefficient functionals at
\[
 M_s=\prod_{i=0}^2 U_{ii} V_{i-s,i} W_{i+s,i},\qquad s\in\mathbb Z/3.
\]
Here the first index specifies a row. Only $M_0$ contributes to $H$, with coefficient one. In this multidegree the mixed monomials are $\prod_i t_{i,\sigma(i),\tau(i)}$ with $\sigma,\tau\in S_3$. A contribution requires $i+\sigma(i)+\tau(i)=0$ modulo three for each $i$. Since all permutations are affine over $\mathbb F_3$, the only possibilities are $\sigma(i)=i+a$, $\tau(i)=i-a$. The contribution at $s=a$ vanishes and the other two have opposite signs. The functional therefore kills the mixed component over $\mathbb Z$ and over every $A$.

We give the finite integer calculation for the positive identities. It proves directly that $Ht_{ijk}$ and $H^2$ are mixed polynomials. Set $U=I$ and use row indices modulo three. The columns to multiply are
\[
 t_{ijk}=V_{i+1,j}W_{i+2,k}-V_{i+2,j}W_{i+1,k},
 \qquad H=V_{00}(V_{11}V_{22}-V_{12}V_{21})\det W .
\]
For a target, form the three lists of column labels prescribed by its multidegree, in increasing order. Keep the first list fixed and permute the other two independently. Read the triples at successive positions, keeping just the distinct lexicographically sorted sequences. Expand the corresponding products by the displayed binomials.
\[
\begin{array}{lrrr}
 \text{target}&\text{degree}&\text{candidate products}&\text{nonzero remainder terms}\\ \hline
 Ht_{ijk}\ (27\text{ choices})&4&74&0\\
 H^2&6&1152&0
\end{array}
\]
For reproducibility, the supplementary integer certificates give the product indices and multipliers. For each target subtract the indicated combination and collect identical exponent vectors. All coefficients vanish. The square certificate uses 234 products. The program \texttt{cubic.py} also generates these certificates from scratch by eliminating unit entries, with no division by nonunits. Restoring $U$ is legitimate since both sides have the same determinant weight under a common change of rows and localization at $\det U$ is injective over $\mathbb Z$. Multiplying the positive-degree expression for $H^2$ by $H$ and using the quartic identities gives $H^3$.

To pass to higher rank work first over the fraction field of the generic integer matrices. Quotient by the span of $C$. Each determinant against $C$ now equals the corresponding three-dimensional determinant times the same scalar. All identities are homogeneous in the brackets, so they hold in the original polynomial ring and then by every base change. Conversely specialize $C$ to the last coordinate vectors, place the nine columns in the first three coordinates and kill unused columns. This retracts $H_C$ to $H$ and each mixed generator to zero or a rank-three mixed generator up to sign. Thus no nonzero multiple of $H_C$ by a scalar lies in the image. Separating homogeneous degrees proves the intersection formula.

Over a field, $H_C=H_C^3/H_C^2$ gives the required square--cube obstruction in the fraction field. In square rank three the quartic identities give $R[H]/R=K(-3)$ annihilated by $R_+$. This quotient injects into $H^1_{R_+}(R)$ since $R[H]$ is a domain. The vertex has depth one.
\end{proof}

\begin{corollary}\label{entry69}\label{orig182-69}\label{c182-cubicEveryField}
Over every field the cubic component of the seminormalization quotient has dimension at least
\[
 \sum_{\substack{I\subseteq[n]\\ \# I=3}}
 \prod_{i\in I}\binom{m_i}{3}\prod_{j\notin I}m_j .
\]
\end{corollary}
\begin{proof}
Use one witness for each choice of three active blocks, their three-element column sets, and one column in each remaining block. Distinct choices have distinct column multidegrees. Projection to any such degree detects the corresponding nonzero class.
\end{proof}

\begin{theorem}[The explicit square--cube identities]\label{entry70}\label{orig182-70}
\label{c182-r24-rd:thm:cubic}
Let \(n\ge3\), let \(m_i\ge n\), and suppose
\(\operatorname{char}K\notin\{2,3\}\).
Set \(R=R_{n,\mathbf m}\) and \(Q=Q_{n,\mathbf m;3}\).
Then
\[
 Q\notin R,\qquad Q^2,Q^3\in R,\qquad
 Q=\frac{Q^3}{Q^2}\in\operatorname{Frac}(R),
\]
and
\begin{equation}\label{c182-r24-rd:eq:cubic-intersection}
                         R\cap K[Q]=K[Q^2,Q^3].
\end{equation}
The extension \(R\subset R[Q]\) is proper, finite, birational and
subintegral. It is generated as an \(R\)-module by \(1,Q\), and
its conductor contains \(Q^2R[Q]\).
In particular \(R_{n,\mathbf m}\) is not seminormal in every such
format.
\end{theorem}

\begin{proof}
Theorem~\ref{c182-r24-rd:thm:retraction} transports and reflects every
power of \(D_3\), so Lemma~\ref{c182-r24-rd:lem:rank-three-monoid}
gives the first assertions. Distinct powers of \(Q\) have distinct
homogeneous degrees. Membership of a polynomial in \(Q\) therefore
implies membership of each of its homogeneous terms, proving
\eqref{c182-r24-rd:eq:cubic-intersection}.

The relation \(Q^2\in R\) reduces every polynomial in \(Q\) to an
\(R\)-linear combination of \(1,Q\); it also proves integrality.
The displayed quotient proves birationality. Since every power
of \(Q\) of exponent at least two lies in \(R\),
\(Q^2R[Q]\subseteq R\), giving the conductor assertion.

For completeness, consider a prime of \(R\) with residue field
\(\kappa\). In a fiber of the finite extension, the adjoined
element \(z\) satisfies \(z^2=a\) and \(z^3=b\), with \(a,b\in\kappa\).
If \(a\ne0\), its image in every residue field equals \(b/a\).
If \(a=0\), that image is zero. Integrality supplies a prime in
the fiber, and these observations show that it is unique and has
residue field \(\kappa\). Thus the extension is subintegral.
It is proper because \(Q\notin R\), which proves the failure of
seminormality.
\end{proof}

Theorem~\ref{c182-thm:cubic-seminormal-all-fields} below proves
nonseminormality also in characteristic two, using a full
consecutive tail from the normalization conductor.
The displayed square--cube identities retain their sharper
exponents in the stated characteristic range.

The retraction preserves every smaller-rank exponent monoid.
This gives a uniform form of the conductor statements attached
to the linear tail theorem.

\begin{corollary}[Transport of the complete exponent monoid]\label{entry71}\label{orig182-71}
\label{c182-r24-rd:cor:complete-monoid}
In characteristic zero, put
\[
 \Gamma_r=\{k\ge0:D_r^k\in R_r\},\qquad
 q_r=\lceil r/2\rceil.
\]
For \(2\le r\le n\), write \(Q=Q_{n,\mathbf m;r}\). Then
\[
 R_{n,\mathbf m}\cap K[Q]
             =K[Q^k:k\in\Gamma_r].
\]
Moreover \(Q\in\operatorname{Frac}(R_{n,\mathbf m})\), and
\(R_{n,\mathbf m}\subseteq R_{n,\mathbf m}[Q]\) is finite,
birational and subintegral. The elements
\(1,Q,\ldots,Q^{q_r-1}\) generate it as a module, and
\[
             Q^{q_r}R_{n,\mathbf m}[Q]\subseteq R_{n,\mathbf m}.
\]
Over every field, the same equality of exponent-monoid algebras
holds, and \(R_{n,\mathbf m}\subseteq R_{n,\mathbf m}[Q]\) remains
finite, birational and subintegral. In that generality some
consecutive tail is supplied by the full normalization conductor;
the displayed bound \(q_r\) is the characteristic-zero bound.
\end{corollary}

\begin{proof}
The equality of intersections follows from
\eqref{c182-r24-rd:eq:monoid-transport} and homogeneity.
Theorem~\ref{c182-thm:linear-tail} gives \(D_r^k\in R_r\) for every
\(k\ge q_r\), hence \(Q^k\in R_{n,\mathbf m}\) for every such
\(k\). Two consecutive powers put \(Q\) in the fraction field.
The equation for \(Q^{q_r}\) gives the stated module generators,
and the entire tail gives the conductor inclusion. In a residue
field, \(z^{q_r}=0\) forces the residue of \(z\) to be zero;
otherwise it is the quotient \(z^{q_r+1}/z^{q_r}\).
The same fiber argument as in Theorem~\ref{c182-r24-rd:thm:cubic}
proves subintegrality.

For an arbitrary field, Theorem~\ref{c182-thm:conductor-chart} applied
in square rank \(r\) supplies an integer \(N_r\) such that
\(D_r^k\in R_r\) for every \(k\ge N_r\).
The same actual retraction transports this entire tail to \(Q\).
Two consecutive powers give its fraction-field expression, and
the preceding residue-field argument proves subintegrality.
The equality of exponent-monoid algebras uses only the retraction
and the grading, so it holds in every characteristic.
\end{proof}

\subsection{Adjoining all products of full determinants}

For each \(n\)-element set \(J_i\subseteq[m_i]\), let
\(A_i[J_i]\) denote its columns in increasing order, and put
\[
 \Delta_{J_1,\ldots,J_n}
      =\prod_{i=1}^n\det A_i[J_i],\qquad
 R_{n,\mathbf m}^{\mathrm{det}}
      =R_{n,\mathbf m}[\Delta_{J_1,\ldots,J_n}:|J_i|=n].
\]
Each generator has mixed-minor degree \(n\) and lies in
\(B_{n,\mathbf m}\). This definition includes all column choices
and is preserved by the independent column groups. In square
format it is exactly \(R_n[D_n]\).

\begin{proposition}\label{entry72}\label{orig182-72}\label{c182-r24-rd:prop:det-adjunction}
For \(n\ge4\) and \(\operatorname{char}K\ne3\),
\(R_{n,\mathbf m}^{\mathrm{det}}\) is not seminormal.
The contracted cubic \(Q_{n,\mathbf m;3}\) is absent from this
ring and belongs to its seminormalization.
Its square and cube already lie in the original ring when
\(\operatorname{char}K\notin\{2,3\}\).

Over every field, the full determinant adjunction is finite,
birational and subintegral, and
\[
 R_{n,\mathbf m}\subseteq R_{n,\mathbf m}^{\mathrm{det}}
                 \subseteq R_{n,\mathbf m}^{\mathrm{sn}}.
\]
The second inclusion is strict for \(n\ge4\) and
\(\operatorname{char}K\ne3\).
In characteristic zero, the first inclusion is strict when \(n\)
is odd.
\end{proposition}

\begin{proof}
First consider the square--cube assertion in characteristics
other than two and three.

All additional generators have degree \(n\). Hence for \(n\ge4\),
\[
       (R_{n,\mathbf m}^{\mathrm{det}})_3
                    =(R_{n,\mathbf m})_3.
\]
The cubic \(Q_{n,\mathbf m;3}\) is absent from this component,
whereas its square and cube already lie in \(R_{n,\mathbf m}\).
This proves the first assertion by the square--cube criterion.

In characteristic zero, apply Theorem~\ref{c182-thm:linear-tail} to
each selected square tuple \(A_i[J_i]\). Every power
\(\Delta_{J_1,\ldots,J_n}^{\,k}\) with \(k\ge\lceil n/2\rceil\)
belongs to \(R_{n,\mathbf m}\), so the residue-field argument
above puts each \(\Delta_{J_1,\ldots,J_n}\) in its seminormalization.
There are finitely many generators, and adjoining them gives a
finite birational subintegral extension. The cubic is still
absent, proving the strict second inclusion.

For odd \(n\), the column-alternation argument of
Lemma~\ref{c182-r24-rd:lem:rank-three-monoid} applies with \(n\) in
place of three: exchanging two product positions reverses the
sign in \(n\) column alternators, while the alternator multiplies
\(D_n\) by \((n!)^n\). Thus \(D_n\notin R_n\) in characteristic
zero. The width retraction obtained by selecting \(n\) columns
in every block reflects this nonmembership, so each selected
determinant product is absent from \(R_{n,\mathbf m}\).

Over any field, Theorem~\ref{c182-thm:conductor-chart} gives a
consecutive tail for each selected determinant product, placing
every adjoined generator in the seminormalization.
There are finitely many such generators, so the full adjunction
is finite, birational and subintegral.
In characteristic two, Theorem~\ref{c182-thm:ann-three} still excludes
\(Q\) from the degree-three component of \(R^{\mathrm{det}}\).
Theorem~\ref{c182-thm:cubic-seminormal-all-fields} supplies all
sufficiently large powers of \(Q\) in \(R\), and therefore
in \(R^{\mathrm{det}}\).
Its adjunction is a proper finite birational subintegral extension,
which proves nonseminormality and the strict second inclusion
also in characteristic two.
\end{proof}

\subsection{The size of the degree-three defect}

The independent column groups produce a whole family of cubic
defects from each choice of three active blocks. The resulting
dimension bound grows with every local width.

\begin{theorem}[Degree-three modules in the seminormalization]\label{entry73}\label{orig182-73}
\label{c182-r24-rd:thm:degree-three}
Suppose \(\operatorname{char}K=0\), \(n\ge3\), and \(m_i\ge n\).
For every three-element subset \(I\subseteq[n]\), the quotient
\((R_{n,\mathbf m}^{\mathrm{sn}}/R_{n,\mathbf m})_3\) contains a
copy of
\[
 M_I=
 \bigotimes_{i\in I}\Lambda^3K^{m_i}
 \ \otimes\
 \bigotimes_{j\notin I}\operatorname{Sym}^3K^{m_j},
\]
and the copies for distinct \(I\) form a direct sum. Consequently
\begin{equation}\label{c182-r24-rd:eq:rectangular-bound}
 \dim_K(R_{n,\mathbf m}^{\mathrm{sn}}/R_{n,\mathbf m})_3
 \ \ge\
 \sum_{\substack{I\subseteq[n]\\|I|=3}}
   \prod_{i\in I}\binom{m_i}{3}
   \prod_{j\notin I}\binom{m_j+2}{3}.
\end{equation}
For \(n\ge4\), the same direct sum and lower bound hold in
\((R_{n,\mathbf m}^{\mathrm{sn}}/
R_{n,\mathbf m}^{\mathrm{det}})_3\).
In square format the bound is
\[
                         \binom n3^{\!4}\binom{n+2}{3}^{\,n-3}.
\]
\end{theorem}

\begin{proof}
Let \(G=\prod_i\operatorname{GL}_{m_i}\) act by column substitution,
\((g\cdot f)(A)=f(A_1g_1,\ldots,A_ng_n)\).
This action preserves \(R_{n,\mathbf m}\) and its fraction field,
and therefore preserves its intrinsic seminormalization.

Relabel \(Q_{n,\mathbf m;3}\) so that its active blocks are exactly
\(I\), and denote it by \(Q_I\). In each active block it is
alternating in the first three columns; in each inactive block
it is cubic in the first column. Upper triangular substitutions
therefore preserve its line, with highest weight
\((1,1,1,0,\ldots,0)\) in an active block and
\((3,0,\ldots,0)\) in an inactive block.
It is nonzero, since the retraction sends it to \(D_3\).
Complete reducibility in characteristic zero shows that the cyclic
module generated by this highest-weight vector is one copy of
the displayed irreducible \(M_I\).

Every translate of \(Q_I\) has its square and cube in
\(R_{n,\mathbf m}\), and hence lies in its seminormalization.
The same is true of their linear span. The intersection of this
irreducible module with \(R_{n,\mathbf m}\) is a submodule; it
must be zero because \(Q_I\notin R_{n,\mathbf m}\).
Distinct sets \(I\) have distinct tuples of highest weights.
Their irreducible images consequently form a direct sum in the
quotient. All these statements are defined over \(K\); one may
equivalently verify them after algebraic closure and descend the
resulting injections.

Taking dimensions yields \eqref{c182-r24-rd:eq:rectangular-bound}.
For \(n\ge4\), the equality of degree-three components in
Proposition~\ref{c182-r24-rd:prop:det-adjunction} gives the identical
statement after adjoining all full determinant products.
When \(m_i=n\), every summand has dimension
\(\binom n3^3\binom{n+2}{3}^{n-3}\), and there are
\(\binom n3\) summands.
\end{proof}

\section{A quadratic function separating normalization branches}
\label{c182-r24-rd:quadratic}

The seminormalization leaves a second obstruction to normality.
It is visible in degree two and at a rational boundary point.
For \(n\ge3\), abbreviate
\[
 a_\ell=a_{1\ell},\qquad b_\ell=a_{2\ell},\qquad
 c_\ell=a_{3\ell}\quad(\ell=1,2),\qquad
 [u,v,z]=\det(u,v,z,w_4,\ldots,w_n),
\]
where \(w_j=a_{j1}\). Define
\begin{equation}\label{c182-r24-rd:eq:quadratic}
 Q'=[a_1,a_2,b_2][b_1,c_1,c_2]
           -[a_1,a_2,b_1][b_2,c_1,c_2].
\end{equation}
Each product uses two columns from every block, including every
frozen block. Thus \(Q'\in(B_{n,\mathbf m})_2\).
It is alternating in each of the three selected column pairs:
for the \(a\)- and \(c\)-pairs this follows from the determinant
sign, and exchanging \(b_1,b_2\) exchanges the two displayed products.
In rank three it is the familiar identity
\[
 Q'=\det(a_1\times a_2,\ b_1\times b_2,\ c_1\times c_2),
\]
with the ordered-volume convention.

\begin{theorem}[Two rational points in one normalization fiber]\label{entry74}\label{orig182-74}
\label{c182-r24-rd:thm:two-points}
Let \(n\ge3\), \(m_i\ge n\), and \(\operatorname{char}K\ne2\).
The normalization map
\[
 \operatorname{Spec}B_{n,\mathbf m}
             \longrightarrow \operatorname{Spec}R_{n,\mathbf m}
\]
has two distinct \(K\)-points above the tensor whose only nonzero
coordinates are
\[
                   b_{1,1,1,1,\ldots,1}
                    =b_{2,2,2,1,\ldots,1}=1.
\]
The polynomial \(Q'\) takes values \(1\) and \(-1\) at these
points, while every full determinant product \(\Delta_{J_1,\ldots,J_n}\)
vanishes at both. The common image is neither unibranch nor
geometrically unibranch, and
\[
 Q'\notin R_{n,\mathbf m}^{\mathrm{sn}},
 \qquad
 Q'\notin R_{n,\mathbf m}^{\mathrm{det}}.
\]
In particular,
\[
 R_{n,\mathbf m}^{\mathrm{sn}}\subsetneq B_{n,\mathbf m},
 \qquad
 R_{n,\mathbf m}^{\mathrm{det}}\subsetneq B_{n,\mathbf m}.
\]
\end{theorem}

\begin{proof}
At the first tuple \(A^+\), prescribe
\[
 (a_1,a_2)=(e_2,e_3),\qquad
 (b_1,b_2)=(e_3,e_1),\qquad
 (c_1,c_2)=(e_1,e_2).
\]
Set all other columns in these blocks to zero. In each later
block set \(w_j=e_j\) and all other columns to zero.
A mixed minor can be nonzero only if it selects one of the first
two columns in each active block and the first column in each
later block. Of the eight active choices, \(111\) and \(222\)
are the two positive three-cycles of \(e_1,e_2,e_3\). Every
other choice repeats a coordinate vector. This proves the stated
complete list of nonzero tensor entries.

At \(A^+\), the first product in \eqref{c182-r24-rd:eq:quadratic}
equals one and its second product equals zero. Thus \(Q'(A^+)=1\).
Form \(A^-\) by exchanging the first two columns in each of the
three active blocks. This exchanges the two unit mixed-minor
entries, so it leaves the entire mixed tensor unchanged.
The three alternating signs give \(Q'(A^-)=-1\).
These data are displayed in Figure~\ref{c182-r24-rd:fig:branches}.
All active blocks have rank two and every later block has rank
one, so every full \(n\)-minor in every block vanishes.

Evaluation at \(A^+\) and \(A^-\) gives two \(K\)-points of the
normalization with the same restriction to \(R_{n,\mathbf m}\).
Their different \(Q'\)-values make them distinct. Localizing the
finite normalization over their common image leaves two maximal
ideals, so the local ring is not unibranch. The points remain
distinct over an algebraic closure, proving the geometric assertion.

The two evaluations agree on \(R_{n,\mathbf m}^{\mathrm{det}}\),
because they agree on every mixed minor and vanish on every added
determinant product. Hence that ring cannot contain \(Q'\).
They also agree on every subintegral intermediate ring. Indeed,
such a ring has only one point over the common image and its
residue field there is still \(K\), so both \(K\)-valued
evaluations have the same restriction. Apply this to
\(R_{n,\mathbf m}^{\mathrm{sn}}\) to obtain the other
nonmembership and the two strict inclusions.
\end{proof}

\begin{figure}[tbp]
\centering
\begin{tikzpicture}[
  >=Latex,
  tuple/.style={draw=inkblue!60,fill=softblue,rounded corners=2pt,
    text width=4.7cm,align=center,inner sep=7pt},
  point/.style={circle,fill=inkblue,inner sep=2.5pt},
  every node/.style={font=\small}
]
\node[tuple] (plus) at (-3.25,2.6) {
  \(\begin{array}{c|cc}
     &\text{column }1&\text{column }2\\ \hline
    A_1^+&e_2&e_3\\
    A_2^+&e_3&e_1\\
    A_3^+&e_1&e_2
   \end{array}\)
};
\node[tuple,draw=warm!65,fill=softwarm] (minus) at (3.25,2.6) {
  \(\begin{array}{c|cc}
     &\text{column }1&\text{column }2\\ \hline
    A_1^-&e_3&e_2\\
    A_2^-&e_1&e_3\\
    A_3^-&e_2&e_1
   \end{array}\)
};
\draw[->,thick,inkblue] (plus.east) -- (minus.west)
  node[midway,above=3pt,align=center,font=\scriptsize]
  {exchange\\each pair};
\node[point] (xp) at (-3.25,.25) {};
\node[point,fill=warm] (xm) at (3.25,.25) {};
\node[above=5pt of xp,align=center] {\(x_+\in\operatorname{Spec}B_{n,\mathbf m}\)};
\node[above=5pt of xm,align=center] {\(x_-\in\operatorname{Spec}B_{n,\mathbf m}\)};
\node[left=6pt of xp,align=right,text=inkblue] {\(Q'=1\)\\all \(\Delta=0\)};
\node[right=6pt of xm,align=left,text=warm] {\(Q'=-1\)\\all \(\Delta=0\)};
\node[point] (y) at (0,-1.2) {};
\draw[->,thick,inkblue] (xp) -- (y);
\draw[->,thick,warm] (xm) -- (y);
\node[below=5pt of y,align=center] {
  the same point of \(\operatorname{Spec}R_{n,\mathbf m}\)\\[3pt]
  \(b_{1111\cdots1}=b_{2221\cdots1}=1\), all other \(b\)'s zero
};
\end{tikzpicture}
\caption{The two explicit normalization points are defined over the
ground field. Later blocks have the single column \(e_j\), and every
undisplayed column is zero. The complete mixed tensor and all full
determinant products agree, while the balanced quadratic \(Q'\)
separates the points when the characteristic is different from two.}
\label{c182-r24-rd:fig:branches}
\end{figure}

\begin{corollary}[Normal and seminormal ranks]\label{entry75}\label{orig182-75}
\label{c182-r24-rd:cor:rank-classification}
For all full-width formats \(m_i\ge n\), the normal ranks are
exactly one and two over every field.
In every characteristic different from three, these are also
exactly the seminormal ranks.
More generally, three widths at least three and all remaining
widths positive force nonnormality over every field and
nonseminormality whenever the characteristic is different from
three.
\end{corollary}

\begin{proof}
For \(n=1\), the mixed minors are independent matrix entries.
For \(n=2\), write \([u,v]\) for a two-column determinant.
In a balanced product of maximal minors, let \(a\) count factors
using two columns of the first block, let \(b\) count those using
two columns of the second block, and let \(c\) count mixed
factors. Equality of the block degrees gives \(2a+c=2b+c\),
so \(a=b\).

Pair each first-block factor with a second-block factor.
The integral Pl\"ucker identity
\[
 [u,u'][v,v']
       =[u,v][u',v']-[u,v'][u',v]
\]
replaces their product by products of mixed minors.
Repeating this for every paired factor expresses every balanced
Pl\"ucker monomial in the mixed-minor algebra. Thus
\(B_{2,(m_1,m_2)}=R_{2,(m_1,m_2)}\), proving normality over
every field, including characteristic two.
For higher ranks, Theorem~\ref{c182-r24-rd:thm:two-points} proves
nonnormality outside characteristic two, and
Theorem~\ref{c182-r24-rd:thm:cubic} proves nonseminormality outside
characteristics two and three.

Theorem~\ref{c182-thm:three-wide-nonnormal} removes the characteristic-two
exclusion from nonnormality and gives the stated smaller-width
scope over every field.
Theorem~\ref{c182-thm:cubic-seminormal-all-fields} removes the
characteristic-two exclusion from nonseminormality in the same
scope. These arguments use the exact cubic coefficient ideal
and the all-field normalization conductor.
\end{proof}

\begin{corollary}[The three distinct intermediate rings]\label{entry76}\label{orig182-76}
\label{c182-r24-rd:cor:hierarchy}
For \(n\ge3\), \(m_i\ge n\), and
\(\operatorname{char}K\ne3\),
\[
 R_{n,\mathbf m}\subsetneq
 R_{n,\mathbf m}^{\mathrm{sn}}\subsetneq B_{n,\mathbf m}.
\]
In characteristic zero and for \(n\ge4\), the full determinant
adjunction gives the more detailed chain
\[
 R_{n,\mathbf m}\subseteq
 R_{n,\mathbf m}^{\mathrm{det}}\subsetneq
 R_{n,\mathbf m}^{\mathrm{sn}}\subsetneq B_{n,\mathbf m}.
\]
Its first inclusion is strict in every odd rank. For square blocks,
the middle ring is \(R_n[D_n]\).
In characteristic two,
\[
 R_{n,\mathbf m}\subsetneq R_{n,\mathbf m}^{\mathrm{sn}}
                       \subsetneq B_{n,\mathbf m},
\]
while in characteristic three,
\[
 R_{n,\mathbf m}\subsetneq R_{n,\mathbf m}^{\mathrm{sn}}
                       \subsetneq B_{n,\mathbf m}.
\]
The first inclusion is strict also in characteristic three by Theorem~\ref{c182-universalCusp}.
\end{corollary}

\begin{proof}
The cubic \(Q\) belongs to the seminormalization and is absent
from \(R_{n,\mathbf m}\). For \(n\ge4\), it remains absent after
adjoining all full determinant products.
The quadratic \(Q'\) belongs to the normalization and is absent
from the seminormalization. The preceding theorems give exactly
the stated field scopes and the odd-rank strictness.

The characteristic-two lower strict inclusion follows from
Theorem~\ref{c182-thm:cubic-seminormal-all-fields}; the upper strict
inclusion follows from Theorem~\ref{c182-thm:factorial-fiber}.
The characteristic-three strict inclusion is the original
quadratic separation in Theorem~\ref{c182-r24-rd:thm:two-points}.
\end{proof}

\begin{researchquestion}\label{entry77}\label{orig182-77}\label{c182-question:seminormalization}
In characteristic zero and rank at least three, what is a finite presentation of
\(R_{n,\mathbf m}^{\mathrm{sn}}\) inside \(B_{n,\mathbf m}\)?
Which additional generators, beyond the transported cubic
modules and the full determinant products, are needed?
\end{researchquestion}

The quadratic in Theorem~\ref{c182-r24-rd:thm:two-points} cannot
belong to this ring, because a subintegral extension preserves
the equality of its two residue values.
The lower bound \eqref{c182-eq:intro-cubic-bound} gives a minimum
number of independent degree-three classes that any
presentation must account for.

\section{Prime-characteristic descent and defects in every characteristic}
\label{c182-sec:all-characteristic-defects}

Let $p$ be a prime, let $A$ be any commutative $\mathbb F_p$-algebra,
and let $n\ge p$,
and let $X_i=(x_{i1},\ldots,x_{im_i})$ be generic $n$ by $m_i$
matrices.  All original column labels are distinct, even when a
specialization makes their vector values equal.  Define the actual
mixed-determinant algebra
\[
 R_{n,\mathbf m;A}
   =A[\det(x_{1j_1},\ldots,x_{nj_n})]
   \subseteq A[\text{all matrix entries}].
\]
Each displayed generator has degree one.
Choose $p$ active blocks with widths at least $p$, and assume only
width at least one for every inactive block.  Relabel the active
blocks as $1,\ldots,p$, select $p$ columns
$a_{i1},\ldots,a_{ip}$ in active block $i$, and select an original
column $w_j$ in each inactive block $j>p$.  For any $p$ vectors put
\[
 [u_1,\ldots,u_p]_w
   =\det(u_1,\ldots,u_p,w_{p+1},\ldots,w_n),
 \qquad
 Q=\prod_{i=1}^p[a_{i1},\ldots,a_{ip}]_w.
\]
The vectors $w_j$ need not be independent, and no selected determinant
is inverted in the following identity.

\begin{theorem}[The prescribed coefficient identity]\label{entry78}\label{orig182-78}
\label{c182-thm:all-rank-prime}
Let $p$ be an odd prime and put $\lambda_p=(-1)^{(p+1)/2}$.
For every $a=(a_1,\ldots,a_{p-1})\in[p]^{p-1}$,
\begin{equation}\label{c182-eq:all-rank}
 \boxed{
 \lambda_p Q
 =
 \sum_{\substack{\sigma_1,\ldots,\sigma_p\in S_p\\
                   \sigma_i(i)=a_i\ (i<p)}}
  \left(\prod_{i=1}^p\sgn\sigma_i\right)
  \prod_{c=1}^p
       [a_{1,\sigma_1(c)},\ldots,a_{p,\sigma_p(c)}]_w .
 }
\end{equation}
This holds in the original matrix polynomial ring over every
commutative $\mathbb F_p$-algebra.  In particular $Q\in
R_{n,\mathbf m;A}$, homogeneously in degree $p$.
Every active selected label occurs once in each summand, while
every fixed inactive label occurs $p$ times.

The same identity, with $\lambda_2=1$ and the evident two-column
sum, holds for $p=2$.
\end{theorem}
\begin{proof}
The rank-$p$ prescribed-position identity is
\cite[Theorem~1]{c182-ErcanPrimeRota}.
Its proof uses exterior covariants, an integral reconstruction
identity and the prime Latin-square congruence, independently
of the orbit-closure results of this paper.
We apply that identity to
the quotient by the span of the entire fixed list $w$ without
discarding singular specializations.

First work over the universal polynomial ring over $\mathbb F_p$.
Choose fixed vectors $e_1,\ldots,e_p$ and put
\[
 \Delta=\det(e_1,\ldots,e_p,w_{p+1},\ldots,w_n).
\]
After relabelling ambient coordinates, $\Delta$ is a nonzero
polynomial.  When $n=p$ put $\Delta=1$.
In the localization at $\Delta$, the displayed $n$ vectors form
a frame.  Let $c(u)$ be the first $p$ coordinates of $u$ in
this frame.  Multiply the first coordinate of $c(u)$ by
$\Delta$ to obtain $\widetilde c(u)$.  Then
\[
 \det(\widetilde c(u_1),\ldots,\widetilde c(u_p))
       =[u_1,\ldots,u_p]_w .
\]
Substitution of these actual quotient coordinates into the
rank-$p$ identity proves \eqref{c182-eq:all-rank} after localization.  Both sides of
\eqref{c182-eq:all-rank} are polynomials and the original polynomial ring injects
into this localization.  Hence \eqref{c182-eq:all-rank} holds before localization,
including when the fixed list $w$ becomes dependent.
The identity over any commutative $\mathbb F_p$-algebra follows
by base change.

Every determinant on the right of \eqref{c182-eq:all-rank} takes one original
column from every input block, so it is an original mixed
minor.  The label and degree assertions follow directly.
For $p=2$ the same argument applies the integral two-dimensional
Pl\"ucker identity.
\end{proof}

\begin{corollary}[The entire original column-coefficient family]\label{entry79}\label{orig182-79}
\label{c182-cor:coefficient-family}
Allow each active selected vector and each inactive vector
$w_j$ to be an arbitrary linear combination of columns of its
own original input block, with independent formal coefficients.
Every coefficient of the resulting polynomial $Q$ belongs
to $R_{n,\mathbf m;A}$.
Consequently adjoining any of these contracted rank-$p$
determinant products, or the whole family, leaves the original
mixed-determinant algebra unchanged.
\end{corollary}
\begin{proof}
Make these substitutions in \eqref{c182-eq:all-rank} over the polynomial extension
of $A$ by all the formal coefficients.  Multilinearity expresses
every mixed determinant on its right as a linear combination
of original mixed determinants.  Extract each coefficient.
This retains the full coefficient family in finite
characteristic; it does not replace it by a characteristic-zero
Schur decomposition or by a span of finitely many evaluated
group elements.
\end{proof}

\begin{corollary}[Simultaneous extension of a partial transversal]\label{entry80}\label{orig182-80}
\label{c182-cor:completion}
Let $K$ have characteristic $p$ and let $n\ge p$.
Given $n$ labelled bases of $K^n$, fix an independent partial
transversal $C$ containing one vector from each of any $n-p$
input bases.  From each of the remaining $p$ bases choose
$p$ labels whose images form a basis of $K^n/\operatorname{span}C$.
There are $p$ full transversal bases that all contain $C$
and use every one of these $p^2$ selected active labels
exactly once in total.
One selected vector from each of any $p-1$ active rows may
also be prescribed to distinct members of this list.
\end{corollary}
\begin{proof}
The hypothesis makes every factor of $Q$ nonzero.
Equation \eqref{c182-eq:all-rank} then has a nonzero summand.  Its $p$
determinants are the required bases, with exactly the
displayed original labels and prescriptions.
Such a quotient basis can always be selected from each
remaining original basis because its quotient images span
the quotient.
\end{proof}

\subsection{The complete cubic family in characteristic three}
For $p=3$ the sign is $\lambda_3=1$.
For any set $I$ of three active blocks, choose three columns
in each active block and one column in every other block.
Define the contracted cubic by
\[
 Q_I=\prod_{i\in I}
       \det(a_{i1},a_{i2},a_{i3},
                       w_{j_1},\ldots,w_{j_{n-3}}),
\]
where the inactive owners are listed in increasing order.
All these cubics, and every original coefficient obtained by
independent column substitutions, belong to
$R_{n,\mathbf m;\mathbb F_3}$ in every ambient rank $n\ge3$.
For example choose the first selected label in each of the
first two active rows and prescribe them to columns one and
two.  Then the explicit formula is
\[
 Q_I=
 \sum_{\substack{\sigma_1,\sigma_2,\sigma_3\in S_3\\
                    \sigma_1(1)=1,\;\sigma_2(2)=1}}
  \sgn(\sigma_1)\sgn(\sigma_2)\sgn(\sigma_3)
  \prod_{c=1}^3
       [a_{1,\sigma_1(c)},a_{2,\sigma_2(c)},
                               a_{3,\sigma_3(c)}]_w .
\]
There are $2!\,2!\,3!=24$ displayed ordered terms.
The formula is over characteristic three and contains no
division.

Theorem~\ref{c182-r24-rd:thm:cubic} gives the square--cube
identities outside characteristics two and three, and the actual
rank retraction transports them to the present smaller-width
scope. The identity above determines the characteristic-three
behavior of the entire cubic family: every one of its original
column-substitution coefficients already belongs to the original
mixed-determinant algebra.

\subsection{The exact cubic coefficient ideal over every ring}
The cubic membership statement admits an exact converse over
arbitrary coefficient rings, including characteristic two.
In this section $A$ is any commutative ring, $n\ge3$, the three
active widths are at least three, and every inactive width is
at least one.  All image algebras are their actual polynomial
images over $A$.

\begin{theorem}\label{entry81}\label{orig182-81}\label{c182-thm:ann-three}
For every contracted cubic $Q_I$,
\begin{equation}\label{c182-eq:ann-three}
 \{a\in A:aQ_I\in R_{n,\mathbf m;A}\}
       =\operatorname{Ann}_A(3)
       =\{a\in A:3a=0\}.
\end{equation}
Consequently, over a field, $Q_I$ belongs to the original
mixed-determinant algebra if and only if the characteristic is
three.  If $A$ is nonzero, the full family is contained in that
algebra if and only if $3=0$ in $A$.
\end{theorem}
\begin{proof}
First take three generic $3$ by $3$ matrices $A_1,A_2,A_3$,
which in the following coefficient computation we denote by
$U,V,W$.  Index their rows and columns by $\mathbb Z/3\mathbb Z$.
Define the integral linear functional
\[
 \ell(f)=\sum_{j\in\mathbb Z/3\mathbb Z}[M_j]f,\qquad
 M_j=\left(\prod_iU_{ii}\right)
      \left(\prod_iV_{i-j,i}\right)
      \left(\prod_iW_{i+j,i}\right).
\]
Here $[M]f$ denotes the coefficient of the actual matrix-entry
monomial $M$.
For $D_3=\det U\det V\det W$ all three coefficients are one,
because the three cyclic permutations have positive sign.
Thus $\ell(D_3)=3$.

We show that $\ell$ annihilates the original mixed-determinant
algebra.  It suffices to consider its multihomogeneous component
of degree one in each of the nine original columns.  This
component is spanned over $A$ by
\[
 G_{\sigma,\tau}
    =\prod_{i\in\mathbb Z/3\mathbb Z}
          \det(U_i,V_{\sigma(i)},W_{\tau(i)}),
 \qquad \sigma,\tau\in S_3,
\]
since any product in that component contains each original
column exactly once.
Selecting the factor $\prod_iU_{ii}$ is the same coefficient
calculation as setting $U=I$.
The coefficient $[M_j]G_{\sigma,\tau}$ is therefore
\[
 \prod_i\varepsilon_{i,\,\sigma(i)-j,\,\tau(i)+j},
\]
where $\varepsilon$ is the three-dimensional alternating tensor.
It can be nonzero only if
$i+\sigma(i)+\tau(i)=0$ for every $i$ in $\mathbb Z/3\mathbb Z$.
Every permutation of this three-element set is affine.
Writing $\sigma(i)=s i+t$ and $\tau(i)=u i+v$, with
$s,u\in\{1,-1\}$, the displayed condition forces
$s=u=1$ and $v=-t$.
In that case the contribution for $j=t$ is zero.  The other two
values of $j$ exchange the last two entries in each alternating
factor, and hence their products have opposite signs.
Their sum is zero over $\mathbb Z$.
This proves $\ell(G_{\sigma,\tau})=0$ integrally, and therefore
over every $A$.
If $aD_3$ belongs to the image algebra, applying $\ell$ gives
$3a=0$.

For the converse, let $P$ be the integral ordered sum in
the rank-three version of \eqref{c182-eq:all-rank}.  The identity in characteristic
three says coefficientwise that
$P=D_3+3H$ for an integral matrix polynomial $H$.
If $3a=0$, then $aD_3=aP$ belongs to the actual image algebra.
This proves the rank-three assertion over every ring.

For arbitrary ambient rank, specialize the three active blocks
to generic $3$ by $3$ matrices in their selected first three
rows and columns, set their other entries to zero, and
specialize each inactive block to the single column $e_j$,
with all other columns zero.  Every original mixed determinant
becomes a rank-three mixed determinant or zero, and $Q_I$
becomes $D_3$.  This proves the necessity of $3a=0$.
For sufficiency, the integral difference between the
all-rank cubic ordered sum and $Q_I$ is divisible by three,
by \eqref{c182-eq:all-rank} over the universal ring $\mathbb F_3$.
Multiplication by $a$ kills that difference.
The full coefficient-family assertion follows from
Corollary~\ref{c182-cor:coefficient-family}, while its necessity
already follows by taking one of the original cubics.
\end{proof}

The coefficient functional above is supported on exactly three
matrix-entry monomials.  In one-based indices, after extracting
$U_{11}U_{22}U_{33}$ it sums the coefficients of
\[
 V_{11}V_{22}V_{33}W_{11}W_{22}W_{33},\quad
 V_{12}V_{23}V_{31}W_{13}W_{21}W_{32},\quad
 V_{13}V_{21}V_{32}W_{12}W_{23}W_{31}.
\]
Thus the characteristic-two nonmembership and the all-ring
annihilator statement use an explicit integral identity.

\subsection{Cubic seminormality and normality in every format}
\begin{theorem}\label{entry82}\label{orig182-82}\label{c182-thm:cubic-seminormal-all-fields}
Over every field $K$, in every format with three active
widths at least three and all other widths positive, the
contracted cubic $Q_I$ belongs to the seminormalization of
the actual mixed-determinant algebra.
It belongs to the original algebra exactly in
characteristic three.
Consequently, in every characteristic different from
three, including two, every such algebra is not seminormal.
\end{theorem}
\begin{proof}
Apply Theorem~\ref{c182-thm:all-field-conductor} to the square
rank-three algebra.  It gives $D_3^k\in R_3$ for all
$k\ge N$ for some $N$.
For every such identity, replace each rank-three determinant
by its determinant against the fixed original list
$w_4,\ldots,w_n$.
The quotient-coordinate substitution in
Theorem~\ref{c182-thm:all-rank-prime} proves the transported identity
before any localization.
Hence $Q_I^k\in R_{n,\mathbf m;K}$ for all $k\ge N$.
Since $Q_I$ is a nonzero polynomial,
$Q_I=Q_I^{N+1}/Q_I^N$ belongs to the fraction field of the
original image algebra.
The same consecutive-power argument as in the preceding
proof makes its adjunction finite, birational and
subintegral.
The exact membership condition is
Theorem~\ref{c182-thm:ann-three}.
\end{proof}

\begin{theorem}\label{entry83}\label{orig182-83}\label{c182-thm:three-wide-nonnormal}
Let $K$ be any field, let $n\ge3$, and let every width $m_i$
be positive.  If three of the original blocks have widths
at least three, then $R_{n,\mathbf m;K}$ is not normal.
\end{theorem}
\begin{proof}
First consider the square rank-three algebra $R_3$.
The all-characteristic normalization theorem, Theorem~\ref{c182-thm:normalization},
identifies its full normalization as
$B_3=\bigoplus_{d\ge0}P_{(d,d,d)}$.
The product $D_3$ belongs to $B_3$.
If $\operatorname{char}K\ne3$, Theorem~\ref{c182-thm:ann-three}
puts $D_3$ outside $R_3$, including in characteristic two.
If $\operatorname{char}K=3$, Proposition~\ref{c182-r24-rd:thm:two-points}
puts $Q'$ in $B_3$ and outside $R_3$.
Thus $R_3$ is not normal over every field.

There is an actual rank retraction
\[
 R_3\xrightarrow{\ \iota\ }R_{n,\mathbf m;K}
       \xrightarrow{\ \pi\ }R_3,\qquad \pi\iota=1.
\]
Select three original columns in each of the three wide
blocks and one fixed column $w_j$ in each other block.
The map $\iota$ replaces each rank-three determinant by its
original $n$-dimensional determinant against all $w_j$.
It is well-defined on the image algebra: any relation among
rank-three mixed determinants remains a relation after
substitution of the quotient coordinates used in
Theorem~\ref{c182-thm:all-rank-prime}.  Injectivity of the generic
polynomial ring into the frame localization then proves the
relation before localization.
The map $\pi$ sets the selected active columns to generic
three-vectors in the first three coordinates, all other
active entries to zero, and each inactive block to its
single coordinate column $e_j$.  It sends every original
mixed minor to a rank-three mixed minor or zero and
satisfies $\pi\iota=1$.

Normality descends along such a retraction of domains.
Indeed, if $x=a/b\in\operatorname{Frac}(R_3)$ is integral
over $R_3$ and the larger algebra were normal, its image
would belong to that larger algebra.  Applying $\pi$ to
$bx=a$ would give $b\pi(x)=a$, with $b\ne0$, and hence
$x=\pi(x)\in R_3$.  This would make $R_3$ normal,
contrary to the preceding paragraph.
\end{proof}

The cubic coefficient family is contained in the original algebra
in characteristic three. The quadratic separation still gives
\(R^{\mathrm{sn}}\subsetneq B\) there in full-width formats.
Theorem~\ref{c182-universalCusp} shows why a different cubic is needed in this characteristic.

\section{Determinant charts and the conductor}
\label{c182-sec:conductor-charts}

Choose \(n\) columns \(J_i\subseteq[m_i]\) in each block, and put
\[
           D_J=\prod_{i=1}^n\det A_i[:,J_i]\in B_{n,\mathbf m}.
\]
It has degree \(n\). In the square format it is the single
polynomial \(D_n=\prod_i\det A_i\).
For a finite extension \(R\subseteq B\), its \emph{conductor} is
the ideal
\[
                  (R:B)=\{f\in B:\ fB\subseteq R\},
\]
which is an ideal of both rings.

\begin{theorem}[Normalization on a determinant chart]\label{entry84}\label{orig182-84}
\label{c182-thm:conductor-chart}\label{c182-thm:all-field-conductor}
For every field and every choice of \(J\),
\begin{equation}\label{c182-eq:det-chart}
 B_{n,\mathbf m}[D_J^{-1}]
       =R_{n,\mathbf m}[D_J,D_J^{-1}].
\end{equation}
There is an integer \(N_J>0\) such that
\[
                 D_J^{N_J}B_{n,\mathbf m}
                         \subseteq R_{n,\mathbf m}[D_J].
\]
Over every field there is an integer \(M_J>0\) such that
\begin{equation}\label{c182-eq:full-conductor-existence}
                   D_J^{M_J}B_{n,\mathbf m}
                                 \subseteq R_{n,\mathbf m}.
\end{equation}
Thus a power of each full determinant product lies in the
conductor of the full normalization.
Moreover \(D_J^k\in R_{n,\mathbf m}\) for every \(k\ge M_J\),
and \(R_{n,\mathbf m}\subseteq R_{n,\mathbf m}[D_J]\) is finite,
birational and subintegral over every field.
In particular \(D_J\in R_{n,\mathbf m}^{\mathrm{sn}}\).
\end{theorem}
\begin{proof}
Work first over an algebraic closure. If \(D_J\ne0\) at a point
of \(\Spec B\), a matrix lift has all its selected square
blocks invertible. Its image lies in the smooth open orbit
of Theorem~\ref{c182-thm:closed-image}.
The normalization is already an isomorphism over that orbit,
so \(D_J\) descends there to a regular function.

Put \(A=R[D_J]\). Since \(R\subseteq A\subseteq B\), the
intermediate finite morphism \(\Spec A\to\Spec R\) is also
an isomorphism over the open orbit. Every point of
\(\Spec A[D_J^{-1}]\) lifts through the finite map from
\(\Spec B\); its image therefore lies in that orbit.
Thus this open is exactly the graph of the descended regular
function \(D_J\) over its nonzero locus in the orbit.
It is normal, so its finite normalization is identical to it.
This proves \eqref{c182-eq:det-chart}, and the equality descends
faithfully to the ground field.

The finite \(A\)-module \(B/A\) vanishes after inverting \(D_J\).
A common power of \(D_J\) annihilates a finite generating set,
giving the first conductor inclusion.

In characteristic zero, set \(q=\lceil n/2\rceil\).
The integral contraction proved in
Theorem~\ref{c182-thm:linear-tail}, applied to the selected square
blocks, gives \(D_J^q,D_J^{q+1}\in R\). Therefore
\[
     R[(D_J^q)^{-1}]
          =R[D_J,D_J^{-1}]=B[D_J^{-1}].
\]
The finite \(R\)-module \(B/R\) is annihilated by a power of
\(D_J^q\). This proves \eqref{c182-eq:full-conductor-existence}.

The full-normalization conclusion has no characteristic
restriction. Let
\[
 I=(R:B)=\{f\in B:fB\subseteq R\}.
\]
This is an ideal of \(B\) contained in \(R\).
The normalization is an isomorphism over the open orbit, so
the conductor is the unit ideal above that orbit.
Every geometric point of \(\Spec B\) with \(D_J\ne0\)
lies above that orbit, by the matrix-lift argument at the
start of the proof. Hence
\[
                     V_B(I)\subseteq V_B(D_J).
\]
Since \(B\) is a finitely generated algebra, this says
\(D_J\in\sqrt I\), and therefore \(D_J^{M_J}\in I\) for
some \(M_J>0\). The inclusion descends to the ground field;
equivalently it may be checked on geometric points of the
finite normalization. This proves
\eqref{c182-eq:full-conductor-existence} over every field.
Multiplication by \(D_J^{k-M_J}\in B\) gives the full tail.

For completeness, adjoining \(D_J\) is finite because it
satisfies \(T^{M_J}-D_J^{M_J}=0\), and it is birational
because \(D_J=D_J^{M_J+1}/D_J^{M_J}\).
In a residue field over a prime of \(R\), its value \(z\)
satisfies \(z^{M_J}=\alpha\) and
\(z^{M_J+1}=\beta\) with \(\alpha,\beta\) in the original
residue field. If \(\alpha=0\), then \(z=0\); otherwise
\(z=\beta/\alpha\). Integrality supplies a point of the
fiber, and these equations make it unique with the same
residue field. Thus the adjunction is subintegral.
\end{proof}

The theorem gives a full-normalization conductor exponent
over every field. The separate, explicit characteristic-zero bound
\(D_n^{\lceil n/2\rceil}R_n[D_n]\subseteq R_n\) for adjoining
the single determinant product will follow in
Section~\ref{c182-sec:invariant-quotients}.
The two assertions concern different finite extensions.

\section{Determinant adjunctions and invariant quotients}
\label{c182-sec:invariant-quotients}

In this section every block has width $n$, and the ground field $K$
has characteristic zero unless a statement specifies otherwise.
Write $R_n$ for the mixed-minor algebra of the $n$ square blocks,
and put
\[
              D_n=\prod_{i=1}^n\det A_i,\qquad
              H=\operatorname{SL}_n^n.
\]
The group $H$ acts by independent right substitutions in the
matrix blocks. This action differs from the common left action
used to describe the normalization.
Each mixed minor has degree one, so $D_n$ has degree $n$.

\subsection{The evaluated invariant ring}

Let $\varepsilon_n\in W_n=(K^n)^{\otimes n}$ be the alternating
tensor. Define
\[
 \Gamma_n=\{a\ge0:D_n^a\in R_n\},\qquad
 E_n=\{d\ge0:\text{some }F\in K[W_n]^H_d
                              \text{ has }F(\varepsilon_n)\ne0\}.
\]
The first set records powers of one specified rational function,
while the second records degrees of invariant polynomials.

\begin{proposition}\label{entry85}\label{orig182-85}\label{c182-prop:evaluated-mixed-minors}
Over every field one has
\[
       R_n^H=K[D_n^a:a\in\Gamma_n],
\]
and every nonzero homogeneous component of this invariant ring
is one-dimensional.
In characteristic zero,
\[
                       E_n=n\Gamma_n.
\]
In that characteristic, if $a\in\Gamma_n$, a degree-$na$ ambient
tensor invariant can be chosen to restrict to $D_n^a$ on the
mixed-minor parameterization.
\end{proposition}
\begin{proof}
For one generic square matrix, the invariants of right
$\operatorname{SL}_n$ are generated by its determinant.
Indeed, on the invertible locus its determinant fibers are precisely
the right special-linear orbits. An invariant there is a Laurent
polynomial in the determinant, and regularity on the full matrix
space excludes negative powers. Applying this argument to the
independent blocks gives
\[
 K[\operatorname{Mat}_n^n]^H
       =K[\det A_1,\ldots,\det A_n].
\]
The argument may be made over an algebraic closure and then descended.

A homogeneous element of mixed-minor degree $d$ has degree $d$
in every matrix block. An invariant in that multidegree must therefore
have $d=na$ and lie on the line $K D_n^a$.
This proves the invariant-ring description.

Substitution of the mixed-minor tensor defines a homogeneous,
$H$-equivariant surjection $K[W_n]\to R_n$.
In characteristic zero, exactness of invariants for a reductive
group makes the induced map on each homogeneous invariant space
surjective. Thus a power $D_n^a$ in $R_n$ lifts to an invariant
polynomial of degree $na$; evaluation at $A_i=I$ gives value one.
Conversely, an invariant of degree $d$ with nonzero value at
$\varepsilon_n$ restricts to a nonzero invariant in $R_n$.
The preceding multidegree argument forces $d=na$ and identifies
its restriction as $F(\varepsilon_n)D_n^a$.
\end{proof}

\begin{lemma}\label{entry86}\label{orig182-86}\label{c182-lem:odd-first-gap}
If $n\ge3$ is odd, then $1\notin\Gamma_n$.
\end{lemma}
\begin{proof}
In a proposed mixed-minor expression for $D_n$, keep the component
of degree one in every original matrix column.
It is a linear combination of products of $n$ mixed minors that
use each column label exactly once.
Alternate independently over the $n$ column labels in each block.
In the alternating sum for such a product, interchange two factor
positions simultaneously in all $n$ blocks.
The product of minors is unchanged, and its alternating coefficient
changes by $(-1)^n=-1$. Hence every such alternating sum is zero.
Applied to $D_n$, however, the same operator gives $(n!)^nD_n$.
This is nonzero in characteristic zero, proving the assertion.
\end{proof}

\subsection{A consecutive tail and the determinant adjunction}

The following elementary statement isolates the ring-theoretic
content of a consecutive sequence of powers. Its characteristic
scope is unrestricted.

\begin{proposition}\label{entry87}\label{orig182-87}\label{c182-prop:tail-adjunction}
Let $R$ be a domain contained in a domain $C$, and let
$0\ne x\in C$. Suppose $x^a\in R$ for every integer $a\ge q$,
where $q\ge1$. Then $x\in\operatorname{Frac}R$, and
$R\subseteq R[x]$ is finite, birational and subintegral.
It is generated as an $R$-module by
$1,x,\ldots,x^{q-1}$, and its conductor contains
\[
                             x^qR[x].
\]
\end{proposition}
\begin{proof}
The equation $X^q-x^q$ proves integrality and reduces every
power to the asserted module generators.
The equality $x=x^{q+1}/x^q$ proves birationality.
Every exponent in $x^qR[x]$ is at least $q$, proving the
conductor inclusion.

Let $\mathfrak p$ be a prime of $R$.
If $x^q\notin\mathfrak p$, then $x=x^{q+1}/x^q$ already lies
in $R_{\mathfrak p}$.
If $x^q\in\mathfrak p$, the fiber is a nonzero quotient of
$\kappa(\mathfrak p)[X]/(X^q)$, so it has exactly one prime
and its residue field is $\kappa(\mathfrak p)$.
Integrality supplies the nonzero fiber. Thus the extension
is bijective on prime spectra and preserves residue fields.
\end{proof}

\begin{theorem}\label{entry88}\label{orig182-88}\label{c182-thm:determinant-conductor}
Assume characteristic zero and put $q_n=\lceil n/2\rceil$. Then
$R_n\subseteq R_n[D_n]$ is finite, birational and subintegral,
is generated by $1,D_n,\ldots,D_n^{q_n-1}$ as an $R_n$-module,
and satisfies
\begin{equation}\label{c182-eq:determinant-conductor}
                       D_n^{q_n}R_n[D_n]\subseteq R_n.
\end{equation}
The exponent monoid $\Gamma_n$ contains every integer at least
$q_n$. If $c_n$ is its exact conductor, including $c_n=0$
when $\Gamma_n=\mathbb N_0$, then
\[
 \overline{R_n^H}=(R_n^H)^{\mathrm{sn}}=K[D_n],\qquad
 (R_n^H:K[D_n])=D_n^{c_n}K[D_n],\qquad c_n\le q_n.
\]
The invariant ring is generated in degrees at most
$n(2q_n-1)$.
\end{theorem}
\begin{proof}
Theorem~\ref{c182-thm:linear-tail}, proved in
Section~\ref{c182-app:invariant-tail}, gives $D_n^a\in R_n$
for every integer $a\ge q_n$.
Proposition~\ref{c182-prop:tail-adjunction} proves the first assertions.

Proposition~\ref{c182-prop:evaluated-mixed-minors} identifies the
invariant ring with the numerical-semigroup algebra
$K[D_n^{\Gamma_n}]$.
It has fraction field $K(D_n)$ because it contains consecutive
powers of $D_n$. Adjoining $D_n$ is integral, and $K[D_n]$
is normal, so it is the normalization.
The same fiber proof as in Proposition~\ref{c182-prop:tail-adjunction}
makes this normalization subintegral. It is therefore also the
seminormalization.

For a monomial $D_n^a$, membership in the conductor is equivalent
to $a+\mathbb N_0\subseteq\Gamma_n$.
The grading then gives the displayed conductor ideal and the
bound $c_n\le q_n$.
Finally, if $a\ge2q_n$, then
$a=q_n+(a-q_n)$ expresses it as a sum of two positive members
of $\Gamma_n$. Hence every minimal additive generator is at most
$2q_n-1$, proving the degree bound.
\end{proof}

The explicit exponent in \eqref{c182-eq:determinant-conductor}
belongs to the determinant adjunction.
For the full normalization $B_n$, the smooth-orbit argument gives
some power $D_n^M B_n\subseteq R_n$; its exponent is not identified
with $q_n$.
For $n\ge4$, the strict containment
$R_n[D_n]\subsetneq R_n^{\mathrm{sn}}$ proved above shows why
these are distinct conductor questions.

The explicit exponent bound and the displayed module generators
also hold over every field whose characteristic does not divide
$\prod_{a=q_n}^{2q_n-1}F_{n,a}(\varepsilon_n)$, by
Corollary~\ref{c182-cor:tail-finite-characteristics}.
This conclusion uses the integral membership identities and
Proposition~\ref{c182-prop:tail-adjunction}; it requires no exactness
of reductive invariants in positive characteristic.

\begin{corollary}\label{entry89}\label{orig182-89}\label{c182-cor:normalized-invariant-quotient}
Over every field, the full seminormalization and normalization
have the same invariant quotient under the independent right action:
\[
 (R_n^{\mathrm{sn}})^H=B_n^H
       =\overline{R_n^H}=(R_n^H)^{\mathrm{sn}}=K[D_n].
\]
The exponent monoid \(\Gamma_n\) contains every sufficiently
large integer in every characteristic.
\end{corollary}
\begin{proof}
First, in characteristic zero, the original explicit tail gives
the following proof.

The normalization $B_n$ is a subalgebra of the polynomial ring
on the matrix blocks, and every element of mixed-minor degree $d$
has block degrees $(d,\ldots,d)$.
The ambient invariant computation in
Proposition~\ref{c182-prop:evaluated-mixed-minors} therefore gives
$B_n^H\subseteq K[D_n]$.
The determinant product is a balanced product of maximal minors,
so $D_n\in B_n$.
Theorem~\ref{c182-thm:determinant-conductor} places $D_n$ in
$R_n^{\mathrm{sn}}\subseteq B_n$, proving both equalities.

Over an arbitrary field, the same ambient invariant calculation
uses only determinant fibers and regularity, so it remains valid.
Theorem~\ref{c182-thm:conductor-chart} places \(D_n\) in
\(R_n^{\mathrm{sn}}\) and supplies all sufficiently large powers
in \(R_n^H\). Consequently the invariant ring has fraction field
\(K(D_n)\), its normalization is \(K[D_n]\), and adjoining
\(D_n\) is subintegral by the same consecutive-power proof.
This proves every equality in the statement without exactness
of reductive invariants in positive characteristic.
\end{proof}

\subsection{Plane cusps from the second exponent}

\begin{theorem}\label{entry90}\label{orig182-90}\label{c182-thm:plane-cusp}
Let $n\ge3$ be odd and suppose $D_n^2\in R_n$, equivalently
$2n\in E_n$. There is a unique integer
\[
                  1\le g_n\le\left\lfloor\frac{n+1}{4}\right\rfloor
\]
such that
\begin{align}
 \Gamma_n&=\langle2,2g_n+1\rangle,\label{c182-eq:cusp-monoid}\\
 R_n^H&=K[D_n^2,D_n^{2g_n+1}]
       \simeq K[u,v]/(v^2-u^{2g_n+1}).\label{c182-eq:cusp-quotient}
\end{align}
Here $\deg u=2n$ and $\deg v=(2g_n+1)n$.
The invariant quotient has a plane curve singularity of type
$A_{2g_n}$ at the origin and is smooth elsewhere.
Its normalization and seminormalization are $K[D_n]$, its
conductor is $D_n^{2g_n}K[D_n]$, and its delta invariant is $g_n$.
It is a Gorenstein hypersurface with Milnor and Tjurina numbers
$2g_n$.
\end{theorem}
\begin{proof}
The hypothesis supplies every even exponent.
The consecutive tail supplies an odd exponent, and
Lemma~\ref{c182-lem:odd-first-gap} excludes the exponent one.
Write the least odd member as $2g_n+1$.
Adding two supplies every larger odd member; minimality excludes
every smaller one. This proves \eqref{c182-eq:cusp-monoid} and uniqueness.
The least odd integer at least $q_n$ gives
\[
             g_n\le\lfloor q_n/2\rfloor
                          =\left\lfloor\frac{n+1}{4}\right\rfloor.
\]

The map $u\mapsto D_n^2$, $v\mapsto D_n^{2g_n+1}$ has kernel
$(v^2-u^{2g_n+1})$: reduction by this monic equation writes a
residue class uniquely as $a(u)+vb(u)$, whose two substitutions
have disjoint even and odd exponents.
The missing exponents are precisely
$1,3,\ldots,2g_n-1$.
Every exponent at least $2g_n$ occurs, giving the conductor,
while the $g_n$ missing monomials give the delta invariant.
The normalization and seminormalization follow from
Theorem~\ref{c182-thm:determinant-conductor}.

The equation in \eqref{c182-eq:cusp-quotient} is the defining equation
of type $A_{2g_n}$. Its Jacobian ideal is $(v,u^{2g_n})$.
The Jacobian and Tjurina algebras both have basis
$1,u,\ldots,u^{2g_n-1}$, so both dimensions are $2g_n$.
The hypersurface is Gorenstein, and the same derivatives show
that the origin is its only singular point.
\end{proof}

\begin{figure}[tb]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=Latex,font=\small]
 \begin{scope}[shift={(-3.2,0)}]
  \draw[->,inkblue!65](-.25,0)--(2.5,0) node[right]{\(u\)};
  \draw[->,inkblue!65](0,-1.35)--(0,1.45) node[left]{\(v\)};
  \draw[teal,very thick,domain=-1.05:1.05,samples=90]
    plot({1.8*\x*\x},{\x*\x*\x});
  \fill[warm](0,0) circle(2pt);
  \node[align=center] at (1.15,2.15)
    {\(A_2:\ v^2=u^3\)\\\(D\longmapsto(D^2,D^3)\)};
  \node[align=center] at (1.1,-1.8)
    {\(\Gamma=\langle2,3\rangle,\quad\delta=1\)\\
     conductor \(D^2K[D]\)};
 \end{scope}
 \begin{scope}[shift={(3.2,0)}]
  \draw[->,inkblue!65](-.25,0)--(2.5,0) node[right]{\(u\)};
  \draw[->,inkblue!65](0,-1.35)--(0,1.45) node[left]{\(v\)};
  \draw[teal,very thick,domain=-1.02:1.02,samples=90]
    plot({1.8*\x*\x},{\x*\x*\x*\x*\x});
  \fill[warm](0,0) circle(2pt);
  \node[align=center] at (1.15,2.15)
    {\(A_4:\ v^2=u^5\)\\\(D\longmapsto(D^2,D^5)\)};
  \node[align=center] at (1.1,-1.8)
    {\(\Gamma=\langle2,5\rangle,\quad\delta=2\)\\
     conductor \(D^4K[D]\)};
 \end{scope}
 \foreach \j in {0,2,3,4,5,6,7}{
  \fill[inkblue]({-3.1+.34*\j},-2.65) circle(2pt);}
 \draw[warm,thick](-2.76,-2.65) circle(2.3pt);
 \foreach \j in {0,2,4,5,6,7}{
  \fill[inkblue]({3.3+.34*\j},-2.65) circle(2pt);}
 \foreach \j in {1,3}{
  \draw[warm,thick]({3.3+.34*\j},-2.65) circle(2.3pt);}
 \foreach \j in {0,...,7}{
  \node[font=\scriptsize] at ({-3.1+.34*\j},-2.99){\j};
  \node[font=\scriptsize] at ({3.3+.34*\j},-2.99){\j};}
\end{tikzpicture}
\caption{The first two possible invariant quotient curves in odd
rank. Filled points mark exponents in the monoid, and open points
mark its gaps. The least odd exponent determines the equation,
the number of gaps and the conductor. Both normalizations are
the affine \(D\)-line and both maps are subintegral. The drawings
show their real loci; the statements about the rings hold over
every characteristic-zero field.}
\label{c182-fig:plane-cusps}
\end{figure}

\begin{corollary}\label{entry91}\label{orig182-91}\label{c182-cor:ordinary-cusp}
Under the hypotheses of Theorem~\ref{c182-thm:plane-cusp}, the following
conditions are equivalent:
$D_n^3\in R_n$; $3n\in E_n$; $g_n=1$; and
$\Gamma_n=\{0,2,3,4,\ldots\}$.
They are also equivalent to the graded invariant quotient being
the ordinary cusp, with generator degrees $2n$ and $3n$.
\end{corollary}
\begin{proof}
These are the equivalent ways in which the least odd exponent
in \eqref{c182-eq:cusp-monoid} is three.
\end{proof}

More generally, the same argument applies to any exponent monoid
that excludes one, contains two and contains every integer at least
$q$: its invariant curve is $A_{2g}$ for a unique
$1\le g\le\lfloor q/2\rfloor$.
Thus the bound in Theorem~\ref{c182-thm:plane-cusp} uses the complete
consecutive tail, rather than a statement about sufficiently large
degrees with an unspecified threshold.

\subsection{Alon--Tarsi coefficients and the second exponent}

We give the degree-two input by an explicit contraction.
Use colors $0,\ldots,n-1$ and let
$\varepsilon_n(c_0,\ldots,c_{n-1})$ denote the sign of the
listed permutation, with value zero when its entries repeat.
Cut the diagonal sites of the ordered $n\times n$ volume grid.
The resulting integral operator
$\mathcal C_n$ on $(\mathbb Z^n)^{\otimes n}$ has entries
\begin{equation}\label{c182-eq:quotient-crown}
\begin{aligned}
(\mathcal C_n)_{a,b}
 &=\sum_{(x_{ij})_{i\ne j}}
   \prod_{i=0}^{n-1}
     \varepsilon_n(x_{i0},\ldots,x_{i,i-1},a_i,
                              x_{i,i+1},\ldots,x_{i,n-1})\\
 &\hspace{13mm}\cdot
   \prod_{j=0}^{n-1}
     \varepsilon_n(x_{0j},\ldots,x_{j-1,j},b_j,
                              x_{j+1,j},\ldots,x_{n-1,j}),
\end{aligned}
\end{equation}
where $a,b$ and every summed index take values in
$\{0,\ldots,n-1\}$. Transposing the grid exchanges the two
boundaries and the row and column factors, proving
$\mathcal C_n^{\mathsf T}=\mathcal C_n$.

For completeness, its degree-$2n$ invariant is defined as follows.
Take source vertices $(\ell,i)$ and volume vertices $(\ell,j)$,
where $\ell\in\{0,1\}$ and $0\le i,j<n$.
The $j$th slot of source $(\ell,i)$ meets volume $(\ell,j)$
if $i\ne j$, and volume $(1-\ell,i)$ if $i=j$.
Order source slots by $j$ and the incoming slots at each volume
by $i$. Put the arbitrary tensor
$t\in V_0\otimes\cdots\otimes V_{n-1}$ at each of the $2n$
source vertices and a volume form at every volume vertex.
The two volume vertices with second coordinate $j$ both belong
to the original factor $V_j$.
Every source meets one volume of each original factor, so this
contraction defines an integral polynomial $F_n^\Delta(t)$
of degree $2n$, with relative character
$(\prod_j\det g_j)^2$.
Closing the two diagonal boundaries crosswise gives
\begin{equation}\label{c182-eq:quotient-crown-norm}
 F_n^\Delta(\varepsilon_n)
     =\operatorname{tr}(\mathcal C_n^2)
     =\sum_{a,b}(\mathcal C_n)_{a,b}^2.
\end{equation}
Thus $\mathcal C_n\ne0$ makes this evaluation a positive integer.
Substituting the mixed-minor parameterization gives
$F_n^\Delta(t(A))=F_n^\Delta(\varepsilon_n)D_n^2$.
Division by its nonzero integer coefficient proves
$D_n^2\in R_n$ over every characteristic-zero field.

We distinguish three signed Latin-square counts.
Write $\operatorname{AT}_{\mathrm{ord}}(r)$ for the sum of
row-sign times column-sign over all Latin squares of order $r$.
Write $u_r$ for the same sum restricted to squares whose diagonal
is one specified symbol, and write $U_r$ for the sum with the
additional requirement that the first row is $0,1,\ldots,r-1$,
with diagonal symbol zero.
The last is the normalized unipotent Alon--Tarsi constant.
Relabelling the other $r-1$ symbols preserves the row-times-column
sign and normalizes the first row uniquely, so
\begin{equation}\label{c182-eq:quotient-unipotent-normalization}
                         u_r=(r-1)!U_r.
\end{equation}
For even $r$, the free action of column permutations has exactly
one square in each orbit whose specified symbol lies on the
diagonal. The action preserves the row-times-column sign, since
it changes the product of row signs by
$\operatorname{sgn}(\pi)^r=1$ and only reorders the column signs.
Consequently
\begin{equation}\label{c182-eq:quotient-ordinary-normalization}
             \operatorname{AT}_{\mathrm{ord}}(r)
                         =r!u_r=r!(r-1)!U_r\qquad(r\text{ even}).
\end{equation}
For odd $r\ge3$, a transposition of rows reverses the
row-times-column sign, so
$\operatorname{AT}_{\mathrm{ord}}(r)=0$.

\begin{proposition}\label{entry92}\label{orig182-92}\label{c182-prop:adjacent-AT-exponent}
If $U_n\ne0$ or $U_{n+1}\ne0$, then $D_n^2\in R_n$.
In particular, the same conclusion holds if
$\operatorname{AT}_{\mathrm{ord}}(n)\ne0$ or
$\operatorname{AT}_{\mathrm{ord}}(n+1)\ne0$.
\end{proposition}
\begin{proof}
The entry of $\mathcal C_n$ with all open indices zero is
$u_n$, so $U_n\ne0$ implies $\mathcal C_n\ne0$.
Tracing the operator identifies its two diagonal indices and
sums over their colors. Formula~\eqref{c182-eq:quotient-crown}
then gives exactly
\[
                 \operatorname{tr}\mathcal C_n
                             =\operatorname{AT}_{\mathrm{ord}}(n).
\]
This proves the implication from the ordinary constant in order $n$.

For the adjacent order, put
\[
 \omega=\sum_a\varepsilon_n(a)
                  e_{a_0}\otimes\cdots\otimes e_{a_{n-1}}.
\]
We claim that
\begin{equation}\label{c182-eq:quotient-bordered-coefficient}
                       \omega^{\mathsf T}\mathcal C_n\omega=u_{n+1}.
\end{equation}
In a nonzero summand on the left, keep the entries $x_{ij}$
off the old diagonal, place the new symbol $n$ on the entire
diagonal of an $(n+1)\times(n+1)$ square, and place $a_i$
in position $(i,n)$ and $b_j$ in position $(n,j)$.
The conditions for that summand to be nonzero say exactly that
the resulting square is Latin. This construction is a bijection
with the Latin squares counted by $u_{n+1}$.
In an old row, append $n$ to its original length-$n$
permutation and exchange positions $i$ and $n$; its sign gains
a factor $-1$. Each old column gains the same factor.
These $2n$ factors cancel, while the new last row and column
have signs $\varepsilon_n(b)$ and $\varepsilon_n(a)$.
Relabelling its new diagonal symbol $n$ as zero preserves the
row-times-column sign. The bijection therefore preserves the complete sign, proving
\eqref{c182-eq:quotient-bordered-coefficient}.
Thus $U_{n+1}\ne0$ implies $\mathcal C_n\ne0$.
An ordinary nonzero constant in order $n+1$ has even order and
implies $U_{n+1}\ne0$ by
\eqref{c182-eq:quotient-ordinary-normalization}.
Equation~\eqref{c182-eq:quotient-crown-norm} finishes all cases.
\end{proof}

\begin{corollary}\label{entry93}\label{orig182-93}\label{c182-cor:ordinary-AT-line}
If $\operatorname{AT}_{\mathrm{ord}}(n)\ne0$, then
$D_n\in R_n$, $\Gamma_n=\mathbb N_0$ and $R_n^H=K[D_n]$.
The invariant quotient is an affine line.
\end{corollary}
\begin{proof}
Use one source vertex for each row and one volume vertex
for each column of the uncut $n\times n$ grid.
Their complete incidence defines a degree-$n$ invariant,
with relative character $\prod_j\det g_j$.
At $\varepsilon_n$ its signed contraction is
$\operatorname{AT}_{\mathrm{ord}}(n)$.
Substituting the mixed-minor tensor and dividing by that
nonzero scalar gives $D_n\in R_n$.
Its powers and Proposition~\ref{c182-prop:evaluated-mixed-minors}
give the remaining assertions.
\end{proof}

For $n\ge3$, these affine-line invariant quotients accompany
the cubic nonseminormality of the full mixed-minor algebra
proved above.

\begin{corollary}\label{entry94}\label{orig182-94}\label{c182-cor:AT-plane-cusps}
If the ordinary Alon--Tarsi conjecture holds in every even
order, then $D_n^2\in R_n$ for every $n\ge2$.
In every odd rank $n\ge3$, the invariant quotient is therefore
one of the plane cusps in Theorem~\ref{c182-thm:plane-cusp},
with $1\le g_n\le\lfloor(n+1)/4\rfloor$.
\end{corollary}
\begin{proof}
Use the ordinary constant of order $n$ when $n$ is even,
and of order $n+1$ when $n$ is odd.
Proposition~\ref{c182-prop:adjacent-AT-exponent} supplies the second
exponent, and Theorem~\ref{c182-thm:plane-cusp} gives the quotient.
\end{proof}

For the unconditional prime-order applications, Drisko's
congruence for the normalized unipotent constant \cite{c182-Drisko1998}, independently
proved in \cite[Corollary~1]{c182-Kotlar}, is
\[
             U_p\equiv(-1)^{(p-1)/2}\pmod p
                         \qquad(p\text{ an odd prime}).
\]
Hence $D_p^2\in R_p$ for every odd prime $p$.
Glynn's ordinary Alon--Tarsi theorem in order $p-1$
\cite{c182-Glynn} also gives $D_{p-2}^2\in R_{p-2}$ when $p\ge5$.
Proposition~\ref{c182-prop:prime-plus-two-cusp-input}, proved in
Section~\ref{c182-app:prime-neighbour}, supplies $D_{p+2}^2\in R_{p+2}$.
Thus Theorem~\ref{c182-thm:plane-cusp} applies in every odd rank
$n\ge3$ for which at least one of $n-2,n,n+2$ is prime.
For example, the rank-eleven quotient is one of $A_2,A_4,A_6$.

\begin{corollary}\label{entry95}\label{orig182-95}\label{c182-cor:finite-cusp-range}
Let $m\ge4$ be even with nonzero ordinary Alon--Tarsi count. In
characteristic zero the invariant quotient in rank $m$ is a line,
and in rank $m-1$ it is a cusp of type $A_{2g}$ with
$1\le g\le\lfloor m/4\rfloor$. In particular $D_n^2\in R_n$ in
every rank through $122$. Up to $400$ the two descriptions apply
in every rank $n\ge2$ outside
\[
 \{123,124,207,208,219,220,303,304,327,328\}.
\]
Rank one gives a line. The even and odd conclusions also apply
to $m=2p$ for every prime $p\ge7$ with
$\binom{2p}{p}\not\equiv2\pmod{p^4}$.

For every odd prime $p$ the square belongs to $R_n$ throughout
$[p-2,p+4]$ and at $2p,2(p-1)$. Thus the same cusp description
holds for each odd $n\ge3$ in these families.
\end{corollary}
\begin{proof}
Use Corollary~\ref{c182-cor:ordinary-AT-line} at $m$ and
Proposition~\ref{c182-prop:adjacent-AT-exponent} at $m-1$.
The latter puts $D_{m-1}^2$ in $R_{m-1}$, so
Theorem~\ref{c182-thm:plane-cusp} applies. The line at order
two follows directly from its two Latin squares.
By Juenemann~\cite[Theorem~1.1 and Corollary~1.2]{ATtwice},
the ordinary count is nonzero for the indicated primes, and
for every even $m\le400$ outside $124,208,220,304,328$.
Pairing each covered order with its predecessor gives the list.

For the other prime families take the nonzero signed contraction
in the proof of \cite[Theorem~B.1]{c182-ErcanArithmetic}.
Identify the two input bases of each colour. At the alternating
tensor this still has the same nonzero value $c$, since the
coefficient is computed on standard bases. Its two volume forms
of each colour give the relative character
$\prod_j(\det g_j)^2$. On invertible matrices the resulting
polynomial in the mixed minors therefore evaluates to $cD_n^2$.
Density extends the identity to arbitrary matrices. Division by
$c$ gives the required ring membership. This uses the signed
coefficient, not just existence of a transversal arrangement.
\end{proof}

\begin{corollary}[Consecutive ranks for regular matroids]\label{entry96}\label{regular-pairs}
Rota's basis conjecture holds for regular matroids through rank
$123$, and through rank $401$ outside the ten ranks $m,m+1$
with $m\in\{124,208,220,304,328\}$. It also holds in ranks
$2p,2p+1$ for every prime $p\ge7$ satisfying the binomial
condition above.
\end{corollary}
\begin{proof}
The same nonzero count in order $m$ supplies a onefold certificate
in rank $m$. A totally unimodular representation gives common
good reduction at two for any list of bases. Hence the
consecutive-rank implication of
\cite[Corollary~14.6]{c182-ErcanArithmetic} gives the conclusion
in rank $m+1$ as well. Apply the order list in the preceding proof.
Rank one is immediate.
\end{proof}

\begin{corollary}\label{entry97}\label{orig182-96}\label{c182-cor:small-odd-cusps}
In ranks $n=3,5,7$ one has
\[
         \Gamma_n=\{0,2,3,4,\ldots\},\qquad
         R_n^H=K[D_n^2,D_n^3].
\]
The invariant quotient is the ordinary cusp, with generator
degrees $(6,9)$, $(10,15)$ and $(14,21)$, respectively.
\end{corollary}
\begin{proof}
For $n=3$, Theorem~\ref{c182-thm:linear-tail} supplies exponents two
and three. For $n=5$, the prime-order argument supplies exponent
two, and the same theorem supplies exponent three.
For $n=7$, the prime-order argument supplies exponent two, while
Proposition~\ref{c182-prop:rank-seven-boundary} supplies exponent three.
Lemma~\ref{c182-lem:odd-first-gap} excludes one in all three cases.
Corollary~\ref{c182-cor:ordinary-cusp} completes the proof.
\end{proof}

Together with Corollary~\ref{c182-cor:ordinary-AT-line} in the even
ranks $2,4,6,8$, these identities give
$D_n^k\in R_n$ for every integer $k\ge2$ and every $2\le n\le8$.

Each invariant membership identity also has its pointwise
transversal-basis consequence: expand its original volume
contraction on the input mixed-minor tensor, and take a nonzero
balanced determinant product. The converse requires a separate
argument. In particular, the cusp classification concerns the
evaluated invariant ring; it does not identify that ring from
pointwise arrangements alone.

\section{Transversal bases and the pointwise ideal criterion}
\label{c182-sec:rota-meaning}

Let \(A_1,\ldots,A_n\) now be invertible square matrices over a
field \(K\). Their columns are \(n\) labelled bases of \(K^n\);
vectors with different labels remain distinct inputs even when
their values agree. A \emph{\(k\)-fold transversal-basis arrangement}
is a list of \(kn\) bases, each containing one vector from every
original basis, in which every original column label occurs
exactly \(k\) times.

\begin{proposition}\label{entry98}\label{orig182-97}\label{c182-prop:membership-rota}
If \(D_n^k\in R_n\), then every tuple of \(n\) labelled bases
over \(K\) has a \(k\)-fold transversal-basis arrangement.
Consequently, over every field of characteristic zero,
such an arrangement exists for every integer
\[
                              k\ge\lceil n/2\rceil.
\]
\end{proposition}
\begin{proof}
Take a homogeneous expression for \(D_n^k\) in mixed minors
and retain the component of degree \(k\) in each of the \(n^2\)
original columns. The left side already has that multidegree.
Every surviving monomial on the right is a product of \(kn\)
mixed minors and uses each original label exactly \(k\) times:
\[
             D_n^k=\sum_\alpha c_\alpha
                     \prod_{s=1}^{kn}
                      b_{j_1(\alpha,s),\ldots,j_n(\alpha,s)}.
\]
At an input tuple of bases, \(D_n\ne0\). Some product on the
right is therefore nonzero, and each of its \(kn\) determinants
is nonzero. Its labelled transversals give the arrangement.
The final assertion follows from Theorem~\ref{c182-thm:linear-tail}.
\end{proof}

This gives every multiplicity in a consecutive range depending
only linearly on \(n\). Yeliussizov's semistability theorem
gives a uniform multiplicity depending on \(n\), using a
nonzero invariant of the Levi-Civita tensor
\cite[Theorems 9 and 17]{c182-Yeliussizov}.
The degree estimate in \cite[Remark 14]{c182-Yeliussizov} gives
the bound \(\ell\le n^{n^3-1}\) for one such multiplicity.
Proposition~\ref{c182-prop:membership-rota} and the integral
contraction of Section~\ref{c182-app:invariant-tail} extend this
existence statement to every \(k\ge\lceil n/2\rceil\),
over every characteristic-zero field.

The exact pointwise condition allows coefficients of higher
degree. Let \(J_{n,k}\subseteq K[A_1,\ldots,A_n]\) be the ideal
generated by all products of \(kn\) mixed minors in which
each original column label occurs exactly \(k\) times.
The multiplicity \(k\) is fixed in this definition.

\begin{proposition}\label{entry99}\label{orig182-98}\label{c182-prop:pointwise-ideal}
Over an algebraically closed field, the following are equivalent:
\begin{enumerate}
\item every tuple of \(n\) labelled bases has a \(k\)-fold
transversal-basis arrangement;
\item \(V(J_{n,k})\subseteq V(D_n)\);
\item \(D_n\in\sqrt{J_{n,k}}\);
\item \(D_n^N\in J_{n,k}\) for some integer \(N>0\).
\end{enumerate}
\end{proposition}
\begin{proof}
A generating product of \(J_{n,k}\) is nonzero at a tuple
precisely when all of its transversals are bases. All generating
products vanish precisely when no \(k\)-fold arrangement
exists. The first equivalence follows after restricting to
the basis locus \(D_n\ne0\). The Nullstellensatz gives the
second equivalence, and the definition of the radical gives
the last.
\end{proof}

The exponent \(N\) in this criterion belongs to an ideal
certificate. It does not change the number of times that an
input label occurs in a generating product.
The stronger homogeneous condition \(D_n^k\in R_n\) gives
such a certificate in the balanced degree itself.
In particular, the ordinary-cusp criterion classifies the
evaluated invariant ring and implies every multiplicity
\(k\ge2\). Homogeneous membership is not necessary in general:
Chan proved the onefold arrangement in rank three for all
matroids \cite{c182-Chan}, whereas Lemma~\ref{c182-lem:odd-first-gap}
gives \(D_3\notin R_3\) in characteristic zero.
The pointwise and homogeneous conditions are therefore kept
separate throughout the cusp classification.

\section{Questions determined by the normalization}
\label{c182-sec:questions}

For the question on odd exponents, assume characteristic zero
and \(n\ge3\). In this setting, the full seminormalization lies
strictly between the mixed-minor ring and its explicitly presented
normalization. The cubic retractions and the quadratic separation
of points constrain its generators.
The conductor question applies over every field.

\begin{researchquestion}\label{entry100}\label{orig182-99}\label{c182-question:full-conductor}
What is the conductor \((R_{n,\mathbf m}:B_{n,\mathbf m})\)?
What are the least possible exponents \(M_J\) in \eqref{c182-eq:full-conductor-existence} as functions of the widths and the characteristic?
\end{researchquestion}

The normalization is an isomorphism wherever one flattening has
full rank, so the conductor is supported on the simultaneous-deficiency
locus. In order three its radical defines exactly that locus.
In orders at least four its support is a proper closed subset of it,
under the full-width hypotheses.
For comparison, the integral bound of Part~\ref{book348} gives an exponent below $n^4\sum_i m_i$ in full widths and at most $(n^3-2n+1)(n-1)(n-2)(n+1)$ in square rank $n\ge3$.

\begin{researchquestion}\label{entry101}\label{orig182-100}\label{c182-question:odd-exponents}
In every odd rank, is \(D_n^2\in R_n\)? When this membership
holds, is \(D_n^3\in R_n\)?
\end{researchquestion}

The first assertion places the invariant quotient in the
finite list \(A_{2g}\),
\(1\le g\le\lfloor(n+1)/4\rfloor\). The second makes it
the ordinary cusp and yields all homogeneous multiplicities
at least two. The ideal criterion
\(D_n^N\in J_{n,2}\) is the exact pointwise twofold target,
with \(N\) free to vary.

\section{The consecutive invariant degrees}\label{c182-app:invariant-tail}

This section constructs the integral invariants used in the conductor
and quotient theorems. The construction keeps every original tensor
factor separate. Its arithmetic input is a factorial divisibility on
an explicitly defined integral Weyl lattice.

Let $K$ be a field, let $n\ge2$, and put
$V_{\mathbb Z}=\mathbb Z^n$.
Let $\varepsilon_n$ be the alternating tensor with coordinate
$(\varepsilon_n)_{0,\ldots,n-1}=1$.
Write $b=\binom n2$ and $q=\lceil n/2\rceil$.

\begin{theorem}\label{entry102}\label{orig182-101}\label{c182-thm:linear-tail}
For every $k\ge1$ there is a polynomial $F_{n,k}$ with integer
coefficients, homogeneous of degree $nk$ on $(K^n)^{\otimes n}$,
which transforms by
\[
 F_{n,k}((g_0\otimes\cdots\otimes g_{n-1})t)
       =\left(\prod_{j=0}^{n-1}\det g_j\right)^kF_{n,k}(t).
\]
For every integer $k\ge q$ its evaluation satisfies
\[
                \nu_2\bigl(F_{n,k}(\varepsilon_n)\bigr)=b.
\]
In particular, over every field of characteristic zero,
\[
                     D_n^k\in R_n\qquad(k\ge q).
\]
\end{theorem}

\subsection{The original contraction}

Take source vertices $(\ell,i)$ and volume vertices $(\ell,j)$,
where $\ell\in\mathbb Z/k\mathbb Z$ and $0\le i,j<n$.
Join the $j$th slot of source $(\ell,i)$ to volume vertex
$(\ell,j)$ when $i\ge j$, and to $(\ell-1,j)$ when $i<j$.
The slots at a source are ordered by $j$; the incoming slots
at a volume vertex are ordered by $i$.
Place $t$ at each source and the ordered volume form at each
volume vertex, and contract along these labelled edges.
This defines $F_{n,k}(t)$.

For each tensor factor $j$, its $nk$ slots meet $k$ volume
vertices, each of degree $n$. This proves the determinant
character in Theorem~\ref{c182-thm:linear-tail}, directly over
$\mathbb Z$. It also proves that $F_{n,k}$ has degree $nk$.

To evaluate the contraction, put $r=n-1$ and introduce the
integer exterior carrier
\[
 U_{\mathbb Z}
     =\Lambda^rV_{\mathbb Z}\otimes\Lambda^{r-1}V_{\mathbb Z}
                         \otimes\cdots\otimes V_{\mathbb Z}.
\]
An exterior word always has its indices in increasing order.
The transfer $T$ extracts one vector from each word, wedges
the extracted vectors in factor order, and retains the remainders:
\begin{equation}\label{c182-eq:tail-transfer}
 T\left(\bigotimes_{i=0}^{r-1}I_i\right)
  =\sum_{0\le a_i<r-i}(-1)^{\sum_i a_i}
     \left(e_{I_0[a_0]}\wedge\cdots\wedge
                              e_{I_{r-1}[a_{r-1}]}\right)
       \otimes\bigotimes_{i=0}^{r-2}
                          (I_i\setminus I_i[a_i]).
\end{equation}
Here the positions in each word begin at zero. A repeated extracted
index makes its wedge zero.

\begin{lemma}\label{entry103}\label{orig182-102}\label{c182-lem:tail-source-transfer}
With $\sigma_n=(-1)^{n\binom{n-1}{2}}$, one has
\[
             F_{n,k}(\varepsilon_n)
                        =\sigma_n^k\operatorname{tr}(T^{nk})
                        \qquad(k\ge1).
\]
\end{lemma}
\begin{proof}
Give a source and its corresponding volume vertex the time
$t=n\ell+i$. The edges are then
$t_{\mathrm L}\longrightarrow(t-d)_{\mathrm R}$ for
$0\le d<n$. A cut between consecutive times has rows of lengths
$r,r-1,\ldots,1$, ordered by the left endpoints of the crossing
edges; within each row, order the edges by their right endpoints.

On the raw boundary $L=(\mathbb Z^n)^{\otimes b}$ write each
input row as $(\eta_i,a_i)$, with $|\eta_i|=r-i-1$.
Moving the cut across one left--right vertex pair gives the
operator $G$ whose nonzero coefficients are
\[
 G_{(\beta,\eta_0,\ldots,\eta_{r-2}),
                  ((\eta_0,a_0),\ldots,(\eta_{r-1},a_{r-1}))}
       =\det[\delta_{\beta_j,a_i}]_{0\le i,j<r}.
\]
The transmitted remainders must agree.
For the sign, at time $t\equiv i\pmod n$ the left and right
volume orders differ from time order by cyclic rotations with
signs $(-1)^{r(i+1)}$ and $(-1)^{ri}$.
Their product is $(-1)^r$. The diagonal-edge contraction is
therefore
\[
 (-1)^r\sum_c
  \varepsilon_{\beta_0\cdots\beta_{r-1}c}
  \varepsilon_{ca_0\cdots a_{r-1}}
  =\det[\delta_{\beta_j,a_i}].
\]
Thus the same literal gate $G$ occurs at every cut, and closing
the period gives $F_{n,k}(\varepsilon_n)=\operatorname{tr}(G^{nk})$.

Let $\iota:U_{\mathbb Z}\to L$ be the unnormalized alternating
inclusion in every row. Moving an extracted vector from position
$a_i$ to the last position of its row contributes
$(-1)^{r-i-1-a_i}$. Substitution in the determinant kernel gives
\[
                 G\iota=\kappa\iota T,\qquad
                 \kappa=(-1)^{\binom r2}.
\]
The image of $\iota$ is saturated: its basis vectors have disjoint
row-permutation supports, each containing a coefficient equal to one.
Each application of $G$ creates an alternating first row and preserves
alternation in the transmitted remainders. Hence
$G^{n-2}L\subseteq\iota U_{\mathbb Z}$ when $n\ge3$.
For $n=2$ that exterior image is all of $L$.
The quotient operator is nilpotent, so
$\operatorname{tr}(G^m)=\kappa^m\operatorname{tr}(T^m)$ for every
$m\ge1$. Taking $m=nk$ proves the assertion.
\end{proof}

\subsection{Row weights and connected supports}

Put $\delta=(n-1,n-2,\ldots,0)$. By listing row labels before
vector indices, $U_{\mathbb Q}$ is the row-weight-$\delta$
space in
$\Lambda^b(\mathbb Q^n\otimes\mathbb Q^n)$.
The two general linear groups act on the vector and row labels,
respectively. The exterior Cauchy decomposition gives
\begin{equation}\label{c182-eq:tail-howe}
 U_{\mathbb Q}
  =\bigoplus_{\substack{\mu\vdash b,\ \mu_1,\ell(\mu)\le n\\
                       \mu\unrhd\delta}}
       S_{\mu^{\mathsf T}}\mathbb Q^n
                  \otimes(S_\mu\mathbb Q^n)_\delta.
\end{equation}
Here $S_\mu$ denotes the Schur module, and $\unrhd$ is dominance
order. This standard decomposition follows by taking row weight
$\delta$ in the exterior Cauchy identity; in characteristic zero
the polynomial representations are completely reducible
\cite{c182-FultonHarris}.

For adjacent exterior degrees $a,a-1$ define
\[
 X^{(a)}((u_1\wedge\cdots\wedge u_a)\otimes v)
   =\sum_{j=1}^a(-1)^{j-1}
       (u_j\wedge v)\otimes
             (u_1\wedge\cdots\widehat u_j\cdots\wedge u_a).
\]
Let $X_i$ apply this map to row factors $i,i+1$, with the final
degree-zero factor appended. Reading the extractions from the
last row upward gives
\begin{equation}\label{c182-eq:tail-local-product}
                         T=X_0X_1\cdots X_{n-2}.
\end{equation}
The rightmost factor acts first.
For the row operators
$E_i=E_{i,i+1}$, $F_i=E_{i+1,i}$, and the row transposition
$s_i$, the exterior derivation rule gives, on occupations $a,a-1$,
\begin{equation}\label{c182-eq:tail-local-root}
                    X_i=(-1)^{a-1}\Gamma(s_i)F_i.
\end{equation}
The sign records moving the extracted vector past the other
$a-1$ vectors before the row interchange.

On a local row module
$(\det)^{a-1-j}\otimes\operatorname{Sym}^{2j+1}\mathbb Q^2$,
the weight-$(a,a-1)$ line is represented by $x^{j+1}y^j$.
Formula~\eqref{c182-eq:tail-local-root} therefore gives scalar
$(-1)^j(j+1)$.
Equivalently, on the row weight $\delta$,
\begin{equation}\label{c182-eq:tail-local-divided}
                   X_i=\sum_{h\ge0}(-1)^h F_i^{(h)}E_i^{(h)}.
\end{equation}
Indeed $F_i^{(h)}E_i^{(h)}$ has scalar
$\binom jh\binom{j+h+1}{h}$ on that line, and the alternating
sum is $(-1)^j(j+1)$ by the coefficient of $x^j$ in
$(1+x)^j(1+x)^{-j-2}$.
The notation $E^{(h)}=E^h/h!$ denotes a divided power.

For a summand of \eqref{c182-eq:tail-howe}, write
\[
 \mu-\delta=\sum_{i=0}^{n-2}\beta_i(e_i-e_{i+1}),
                      \qquad \beta_i\ge0.
\]
The positive support of $\beta$ is a union of intervals in the
simple-root path. Its first coefficient is at most one because
$\mu_0\le n$, and $\beta_{n-2}=-\mu_{n-1}=0$.
At an unsupported root, dominance of $\mu$ gives
$1-\beta_{i-1}-\beta_{i+1}\ge0$, with missing coefficients zero.
Consequently both endpoints of each positive interval equal one.

\begin{lemma}\label{entry104}\label{orig182-103}\label{c182-lem:tail-component-reduction}
The row weight space and its transfer are the tensor product of
the corresponding spaces and transfers for the positive-support
intervals. An interval of length $\ell$ is, up to a determinant
twist, a transfer block of rank $N=\ell+2$, whose highest
partition $\nu$ has its last two parts zero.
\end{lemma}
\begin{proof}
A negative-root monomial taking a highest vector of weight $\mu$
to weight $\delta$ has root multidegree supported on these intervals.
Every root occurring in it lies in one of their Levi subalgebras.
The Levi subalgebras for distinct intervals commute, and the
highest-vector submodule is the tensor product of their irreducible
highest-weight modules. The root observation shows that its indicated
weight space is the entire space $(S_\mu\mathbb Q^n)_\delta$.
If $\beta_i=0$, raising by $E_i$ leaves the highest-weight cone,
so \eqref{c182-eq:tail-local-divided} makes $X_i$ the identity there.
All remaining exchanges act in their own Levi factors.
Equation~\eqref{c182-eq:tail-local-product} proves the transfer factorization.

Suppose the interval starts at $s$ and has length $\ell$.
The local target occupations are
$(n-1-s,n-2-s,\ldots,n-1-s-\ell)$.
Subtracting $n-s-\ell-2$ from each part is a determinant twist
and changes the target to $(\ell+1,\ell,\ldots,1)$.
Append one zero part. Adding the same root difference to this
staircase gives a partition $\nu$ of $\binom N2$.
The two endpoint coefficients equal one, so $\nu_0=N$ and
$\nu_{N-2}=\nu_{N-1}=0$; its other adjacent differences are
$1+2\beta_i-\beta_{i-1}-\beta_{i+1}\ge0$.
Thus it is a genuine highest partition for the rank-$N$ exterior
Cauchy decomposition. The target weight occurs by dominance.
At last coordinate zero the module restricts to the original
Levi module, while the appended final exchange is the identity.
This proves the claimed realization.
\end{proof}

\subsection{The integral lattice and the factorial divisor}

Let $\nu$ be a partition with $s$ positive parts. Define
$L_N(\nu)$ to be the image of the integral map
\[
 \bigotimes_{i=1}^s\Gamma^{\nu_i}\mathbb Z^N
        \longrightarrow
                  \bigotimes_j\Lambda^{\nu'_j}\mathbb Z^N
\]
formed by the divided-power coproduct in each row, reordering
the tensor positions into columns, and taking exterior products
in those columns. This is the divided-power-to-exterior Weyl
lattice of Akin--Buchsbaum--Weyman
\cite[Definition~II.1.4]{c182-ABW}. Its image is free, stable under integral
row substitutions, and split into torus weight sublattices.
Over $\mathbb Q$ its image is the Young-symmetrizer module
$S_\nu\mathbb Q^N$. Thus it is a full lattice in that module.

Put $u_j=E_{N-1,j}$ for $0\le j<N-1$, and
$A_N=\prod_{j=0}^{N-2}u_j$. The factors commute.
The superscript $[0]$ below means last row coordinate zero.

\begin{lemma}\label{entry105}\label{orig182-104}\label{c182-lem:tail-factorial-lattice}
For $m=N-1$, put
\[
 g_\nu(m)=\gcd\left\{\prod_{i=1}^s t_i!:
                   0\le t_i\le\nu_i,\ \sum_i t_i=m\right\}.
\]
Then
$A_N L_N(\nu)^{[0]}\subseteq g_\nu(m)L_N(\nu)$.
If the set of allocations is empty, the operator is zero there.
In particular, if $s\le N-2$, the image lies in $2L_N(\nu)$.
\end{lemma}
\begin{proof}
On a divided-power row monomial with last exponent $a$, the
operator $u_j$ transfers one unit from coordinate $j$ to the
last coordinate with coefficient $a+1$, or gives zero.
Expand the product of the $m$ distinct $u_j$ over the $s$ row
factors. An assignment of $t_i$ moves to factor $i$, starting
from last exponent zero, has coefficient exactly $\prod_i t_i!$.
It vanishes if $t_i>\nu_i$. This proves the asserted divisor
before applying the row-to-column map.

That map is integral, equivariant and weight preserving.
Every element of its last-coordinate-zero image has a lift
of the same weight, by projecting any integral lift onto that
weight summand. Thus the divisor descends to $L_N(\nu)$.
If $s\le N-2<m$, every allocation makes at least two moves
to one factor, so its factorial product is even.
\end{proof}

\begin{figure}[tb]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=Latex,font=\small]
 \begin{scope}[shift={(-6,0)}]
  \foreach \j in {0,1,2,3}
    \draw[inkblue,fill=softblue]({.52*\j},0) rectangle ++(.52,.52);
  \foreach \j in {0,1}
    \draw[inkblue,fill=softblue]({.52*\j},-.52) rectangle ++(.52,.52);
  \foreach \j in {0,1}
    \fill[warm!30]({.52*\j+.03},.03) rectangle ++(.46,.46);
  \fill[warm!30](.03,-.49) rectangle ++(.46,.46);
  \node at (.26,.26){\(u_a\)};
  \node at (.78,.26){\(u_b\)};
  \node at (.26,-.26){\(u_c\)};
  \node[align=center] at (1.04,1.1){Shape \((4,2)\)};
  \node[align=center] at (1.04,-1.1)
    {\(t_1=2,\ t_2=1\)\\coefficient \(2!\,1!=2\)};
 \end{scope}
 \draw[->,thick,teal](-3.65,0)--(-1.65,0)
   node[midway,above=4pt,font=\scriptsize,align=center]
     {row coproduct\\column wedges};
 \node[draw=inkblue!65,fill=softblue,rounded corners=2pt,
       text width=6.3cm,minimum height=3.5cm,align=center,
       inner sep=8pt,anchor=west] at (-1.35,0) {
   \(A_NL_N(\nu)^{[0]}\subseteq g_\nu(N-1)L_N(\nu)\)\\[9pt]
   \(\displaystyle g_\nu(N-1)=
     \gcd_{\substack{\sum_i t_i=N-1\\0\le t_i\le\nu_i}}\prod_i t_i!\)\\[9pt]
   \(s<N-1\) forces some \(t_i\ge2\),\\
   so every allocation is even.
 };
\end{tikzpicture}
\caption{The factorial coefficient arises before passing to the
integral Weyl lattice. A row receiving \(t_i\) moves
contributes \(1\cdot2\cdots t_i\) because its final coordinate
starts at zero. The example has \(N=4\), three moves and two
positive rows. Every possible allocation has an even factorial
product, which makes the connected transfer block even.}
\label{c182-fig:factorial-lattice}
\end{figure}

This argument retains a sharper divisor than the factor two.
For the row-count divisor
$g(m,s)=\gcd_{\sum t_i=m}\prod_i t_i!$, one has, for every prime $p$,
\[
 \nu_p(g(m,s))
   =\sum_{a\ge1}\max\left\{0,
       \left\lceil\frac{m-s(p^a-1)}{p^a}\right\rceil\right\}.
\]
To verify it, write $t_i=pu_i+e_i$, with $0\le e_i<p$.
Legendre's formula makes the valuation
$v+\sum_i\nu_p(u_i!)$, where $v=\sum_i u_i$.
The least possible $v$ is
$\max(0,\lceil(m-s(p-1))/p\rceil)$, and it is attainable.
The minimum factorial valuation is nondecreasing in the total,
so iteration gives the displayed sum.
Since $g(m,s)$ divides $g_\nu(m)$, the capacity-sensitive divisor
in Lemma~\ref{c182-lem:tail-factorial-lattice} retains this full strength.

Let $c$ cyclically send row $j$ to row $j+1$ modulo $N$.
Multiplying \eqref{c182-eq:tail-local-root} in the order of
\eqref{c182-eq:tail-local-product} and moving the permutations to the
left gives the literal identity
\begin{equation}\label{c182-eq:tail-root-product}
 T=(-1)^{\binom{N-1}{2}}\Gamma(c)A_N
              \quad\hbox{on row weight }(N-1,N-2,\ldots,0).
\end{equation}
The conjugated root factors are
$E_{N-1,0},\ldots,E_{N-1,N-2}$.
Their product changes the row weight to
$(N-2,N-3,\ldots,0,N-1)$, and $c$ restores it.
The sign is the product of the signs
$(-1)^{N-2},(-1)^{N-3},\ldots,1$.

\begin{proposition}\label{entry106}\label{orig182-105}\label{c182-prop:tail-trace}
For every $n\ge2$ and every positive integer $m$,
\[
             \operatorname{tr}(T^m)
                   =2^{\binom n2}+2^m a_{n,m},
                        \qquad a_{n,m}\in\mathbb Z.
\]
More precisely, a nontrivial row block whose positive root
support has $c$ components has a full rational lattice on which
$T$ is divisible by $2^c$.
\end{proposition}
\begin{proof}
For a connected component use
Lemma~\ref{c182-lem:tail-component-reduction}.
Its highest partition has at most $N-2$ positive parts.
The last coordinate of its target weight is zero.
Lemma~\ref{c182-lem:tail-factorial-lattice} and
\eqref{c182-eq:tail-root-product} therefore make the transfer even
on the weight sublattice of $L_N(\nu)$.
For several components, tensor these lattices and transport them
through the rational isomorphism of
Lemma~\ref{c182-lem:tail-component-reduction}.
Each component contributes one factor of two.

The block $\mu=\delta$ has a one-dimensional row highest-weight
space. Every local exchange acts there as one, so $T=1$ on
its color factor $S_\delta\mathbb Q^n$.
The Weyl dimension formula gives
\[
 \dim S_\delta\mathbb Q^n
   =\prod_{0\le i<j<n}
       \frac{\delta_i-\delta_j+j-i}{j-i}
   =2^{\binom n2}.
\]
Every other block has at least one positive-support component.
Its $m$th power trace is an integer multiple of $2^m$ on the
constructed lattice, and its color multiplicity is an integer.
Summing in \eqref{c182-eq:tail-howe} proves the trace identity.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{c182-thm:linear-tail}]
The determinant character was proved from the original contraction.
If $k\ge q$, then $nk>\binom n2$.
Proposition~\ref{c182-prop:tail-trace} shows that the two terms in the
trace formula have different 2-adic valuations; hence
$\nu_2(\operatorname{tr}(T^{nk}))=\binom n2$.
Lemma~\ref{c182-lem:tail-source-transfer} gives the asserted valuation
and nonzero evaluation.

For the mixed-minor tensor
$b(A)=(A_0^{\mathsf T}\otimes\cdots\otimes
A_{n-1}^{\mathsf T})\varepsilon_n$, relative invariance gives
\[
 F_{n,k}(b(A))
      =F_{n,k}(\varepsilon_n)\prod_i\det(A_i)^k.
\]
Its left side is a homogeneous polynomial in the mixed minors.
The integer scalar on the right is nonzero and therefore invertible
over every characteristic-zero field, proving $D_n^k\in R_n$.
\end{proof}

\begin{corollary}\label{entry107}\label{orig182-106}\label{c182-cor:tail-finite-characteristics}
For fixed $n$, put
$a_n=\prod_{k=q}^{2q-1}F_{n,k}(\varepsilon_n)\ne0$.
Over every field of characteristic not dividing $a_n$,
one has $D_n^k\in R_n$ for every integer $k\ge q$.
\end{corollary}
\begin{proof}
The integral identities just proved give membership for
$q,\ldots,2q-1$ after reduction.
Every integer $k\ge q$ is a sum of these integers:
writing $k=tq+r$, with $t\ge1$ and $0\le r<q$, gives
$k=(t-1)q+(q+r)$.
Multiplying the membership identities completes the proof.
\end{proof}

\section{The prime-plus-two coefficient}\label{c182-app:prime-neighbour}

This appendix supplies the remaining prime-neighbour application
of the crown operator. The proof uses a single coefficient of its
diagonal polynomial and Glynn's published determinant coefficient
identity. It requires no finite computation.

\begin{proposition}\label{entry108}\label{orig182-107}\label{c182-prop:prime-plus-two-cusp-input}
Let $p$ be an odd prime and put $n=p+2$.
Then $\mathcal C_n\ne0$ and $D_n^2\in R_n$ in characteristic zero.
More precisely, define
\[
 P_n(x,y)=\operatorname{tr}
  \left(\mathcal C_n\operatorname{diag}(x,y,0,\ldots,0)^{\otimes n}\right).
\]
Then
\begin{equation}\label{c182-eq:prime-neighbour-derivative}
 \nu_p\left(\left.
        \frac{\partial P_n}{\partial x}\right|_{(x,y)=(1,-1)}
       \right)=2,
 \qquad
 \frac{1}{p^2}\left.
        \frac{\partial P_n}{\partial x}\right|_{(1,-1)}
       \equiv(-1)^{\binom n2}\pmod p .
\end{equation}
\end{proposition}
\begin{proof}
Tracing \eqref{c182-eq:quotient-crown} with the diagonal matrix gives
\[
 P_n(x,y)
   =\sum_L\operatorname{sgn}_{\mathrm{row}}(L)
          \operatorname{sgn}_{\mathrm{col}}(L)
                     x^{\#\{i:L_{ii}=0\}}y^{\#\{i:L_{ii}=1\}},
\]
where the sum ranges over Latin squares whose diagonal uses only
symbols zero and one.

For a derangement $\sigma$ of $\{0,\ldots,n-1\}$, let $a_\sigma$
be the row-times-column signed count of Latin squares with
symbol zero in positions $(i,i)$ and symbol one in positions
$(i,\sigma(i))$.
The two symbol permutations form disjoint alternating cycles.
On each cycle, the diagonal of any square in the preceding
sum selects one of its two alternating matchings.
Starting with diagonal zero, replace column $j$ by old column
$\sigma(j)$ on any chosen cycle.
This changes the diagonal to one on that cycle and multiplies
the Latin sign by $(-1)^{n(\ell-1)}=(-1)^{\ell-1}$, where $\ell$
is its length. Normalizing the zero-symbol matching recovers
the original square and the chosen cycles uniquely.
Consequently
\begin{equation}\label{c182-eq:prime-neighbour-cycle-expansion}
 P_n(x,y)=\sum_{\sigma}a_\sigma
       \prod_{C\text{ a cycle of }\sigma}
             \left(x^{|C|}+(-1)^{|C|-1}y^{|C|}\right).
\end{equation}
Every displayed factor vanishes at $(x,y)=(1,-1)$.
After differentiating once, every term with two or more cycles
therefore vanishes. Simultaneous row and column relabelling
preserves the sign, so all $n$-cycles have the same count.
For one fixed $n$-cycle $\rho$, there are $(n-1)!$ such cycles,
and the derivative of its single factor is $n$. Hence
\begin{equation}\label{c182-eq:prime-neighbour-single-cycle}
                  \left.\frac{\partial P_n}{\partial x}
                       \right|_{(1,-1)}=n!\,a_\rho .
\end{equation}

It remains to evaluate $a_\rho/p$ modulo $p$.
Let $P_\rho$ be the permutation matrix with entries
$(P_\rho)_{i,\rho(i)}=1$, put
$K=I+P_\rho$, and let $C=J-K$, where $J$ is the all-ones matrix.
The matrix $C$ records the positions of the $p$ remaining symbols.
Choose one unfilled cell $(r,s)$.
Permuting these $p$ symbols preserves every Latin sign,
so their signed counts at that cell are equal.
If $d_{rs}$ is the count with one specified remaining symbol
in that cell, then the exact integer identity is
\begin{equation}\label{c182-eq:prime-neighbour-colour-division}
                              a_\rho=p\,d_{rs}.
\end{equation}

Fix the full permutation $\tau$ of that specified symbol.
After it is removed, the residual board has exactly $p-1$
cells in each row and column. Glynn's squarefree determinant
coefficient identity \cite[Section~3, Theorem~3.1]{c182-Glynn} says that
\begin{equation}\label{c182-eq:prime-neighbour-glynn}
     [Z^A]\det(Z)^{p-1}\equiv(-1)^n\pmod p
\end{equation}
for every zero-one matrix $A$ with all row and column sums
equal to $p-1$.
The product of all row, column and symbol permutation signs
of a Latin square is $(-1)^{\binom n2}$: comparing their
cell orderings leaves the transposition of the grid, which
exchanges its $\binom n2$ pairs of off-diagonal cells.
The two prescribed symbol permutations have sign product one,
since $n$ is odd and $\rho$ is an $n$-cycle.
Summing \eqref{c182-eq:prime-neighbour-glynn} over the allowed $\tau$
with $\tau(r)=s$ therefore gives
\begin{equation}\label{c182-eq:prime-neighbour-cofactor}
       d_{rs}\equiv(-1)^{\binom n2+n}
                         \operatorname{cof}_{rs}(C)\pmod p.
\end{equation}
Here the signed sum of the allowed permutations is exactly
the indicated cofactor, since $C_{rs}=1$.

The matrix $K$ has row and column sums two and
$\det K=2$, because $\rho$ is a cycle of odd length.
The matrix determinant lemma and the rank-one inverse formula
give the exact identity over $\mathbb Q$
\[
                 \operatorname{adj}(J-K)
                       =\frac12J-\frac p2\operatorname{adj}K.
\]
Its denominators are units modulo the odd prime $p$, so every
cofactor of $C$ is congruent to $1/2$ modulo $p$.
Equations \eqref{c182-eq:prime-neighbour-colour-division} and
\eqref{c182-eq:prime-neighbour-cofactor} yield
\[
        \frac{a_\rho}{p}
                    \equiv\frac{(-1)^{\binom n2+1}}2\pmod p.
\]
Thus $\nu_p(a_\rho)=1$.
As $n=p+2<2p$ for every odd prime $p$,
$\nu_p(n!)=1$, and Wilson's theorem gives
$n!/p\equiv-2\pmod p$.
Multiplication proves \eqref{c182-eq:prime-neighbour-derivative}.
This derivative is nonzero, so $P_n$ and then $\mathcal C_n$
are nonzero. Equation~\eqref{c182-eq:quotient-crown-norm}
gives $D_n^2\in R_n$.
\end{proof}

The squarefree coefficient identity is the only external
arithmetic input to this proof. The trace polynomial,
cycle expansion, colour division and cofactor calculation
all use the literal operator \eqref{c182-eq:quotient-crown}.

\section{The boundary exponent in rank seven}\label{c182-app:rank-seven}

The general trace theorem proves the consecutive tail without
a finite computation. Rank seven has one additional exponent,
obtained from the four finite row blocks specified below.
The complete rational matrices and their reconstruction accompany
the article as \texttt{rank\_seven\_certificate.json} and
\texttt{rank\_seven\_verifier.py}.

\begin{proposition}\label{entry109}\label{orig182-108}\label{c182-prop:rank-seven-boundary}
For the transfer of \eqref{c182-eq:tail-transfer} in rank seven,
\[
       \operatorname{tr}(T_7^m)\equiv2^{21}\pmod{2^{m+1}}
                         \qquad(m\ge1).
\]
In particular $F_{7,3}(\varepsilon_7)\ne0$ and, in characteristic
zero, $D_7^3\in R_7$.
\end{proposition}

\begin{proof}
In \eqref{c182-eq:tail-howe}, put
$\delta=(6,5,4,3,2,1,0)$ and $\lambda=\mu^{\mathsf T}$.
For the color factor $S_\lambda\mathbb Q^7$, let
$x_i=\lambda_i+7-i$, $1\le i\le7$.
The Weyl dimension formula shows that this factor has odd
dimension precisely when the seven $x_i$ have distinct residues
modulo eight. Indeed, the valuation of a Vandermonde product is
the sum, over $a\ge1$, of the number of pairs congruent modulo
$2^a$. For seven integers these numbers are minimized by balanced
residue classes, and the denominator of the Weyl formula attains
all the minima. Equality requires distinct residues modulo eight;
here that condition also gives the minimum at every other power
of two.

One has $0\le x_i\le12$ and $\sum_i x_i=42$.
Thus the residues omit the residue $2$, and exactly two of them have been
increased by eight. If $R=\{0,1,3,4,5,6,7\}$, their set is
$(R\setminus A)\cup(A+8)$, where
$A\subseteq\{0,1,3,4\}$ and $|A|=2$.
The choice $A=\{3,4\}$ gives
$\lambda=(6,6,3,3,3,0,0)$, which violates
$\lambda\unlhd\delta$.
The remaining possibilities are
\[
\begin{array}{c|c|c}
A&\mu&\text{nontrivial component profile}\\ \hline
\{0,1\}&(7,7,7,0,0,0,0)&(1,3,6,3,1)\\
\{0,3\}&(7,6,6,1,1,0,0)&(1,2,4,2,1)\\
\{0,4\}&(7,6,5,1,1,1,0)&(1,2,3,1)\\
\{1,3\}&(6,6,6,2,1,0,0)&(1,3,2,1)\\
\{1,4\}&(6,6,5,2,1,1,0)&(1,2,1).
\end{array}
\]
For the first row,
$\nu_2(g(6,3))=2$, so the factorial lattice makes its transfer
divisible by four.
Every other non-Cartan color factor outside the table has even
dimension, while its row transfer is twice integral by
Proposition~\ref{c182-prop:tail-trace}.
Their total contribution is therefore divisible by $2^{m+1}$
for every $m\ge1$.

For each of the last four rows let $B$ be its component transfer
divided by two. Its highest and target weights after removing
the appended zero row, and its characteristic-polynomial reduction,
are
\begin{equation}\label{c182-eq:rank-seven-polynomials}
\begin{array}{c|c|r|c}
\text{highest weight}&\text{target weight}&\dim B&
                              \det(xI-B)\pmod2\\ \hline
(7,6,6,1,1,0)&(6,5,4,3,2,1)&30&x^{27}(x^3+x^2+1)\\
(6,5,4,0,0)&(5,4,3,2,1)&12&x^9(x^3+x^2+1)\\
(6,6,2,1,0)&(5,4,3,2,1)&12&x^9(x^3+x^2+1)\\
(5,4,1,0)&(4,3,2,1)&5&x^2(x^3+x^2+1).
\end{array}
\end{equation}
The finite determinant identities in this table use the following
complete matrix specification.

For highest weight $\nu$ and target weight $w$, take all integral
Gelfand--Tsetlin patterns
$\lambda^{(1)},\ldots,\lambda^{(N)}=\nu$ with interlacing rows and
\[
 |\lambda^{(a)}|-|\lambda^{(a-1)}|=w_a.
\]
Rows are weakly decreasing; put
$l_{ai}=\lambda^{(a)}_i-i+1$.
The classical rational basis formulas \cite[Theorem~2.3]{c182-MolevGT}
are
\begin{align*}
 E_{a,a+1}v_\lambda
   &=-\sum_{i=1}^a
      \frac{\prod_{j=1}^{a+1}(l_{ai}-l_{a+1,j})}
           {\prod_{j\ne i}(l_{ai}-l_{aj})}
                         v_{\lambda+\delta_{ai}},\\
 E_{a+1,a}v_\lambda
   &=\sum_{i=1}^a
      \frac{\prod_{j=1}^{a-1}(l_{ai}-l_{a-1,j})}
           {\prod_{j\ne i}(l_{ai}-l_{aj})}
                         v_{\lambda-\delta_{ai}}.
\end{align*}
A term with a noninterlacing pattern is zero.
Apply these formulas also at intermediate weights, and form
\[
       B=\frac12\prod_{a=1}^{N-1}
                \left(\sum_{h\ge0}(-1)^h
                    E_{a+1,a}^{(h)}E_{a,a+1}^{(h)}\right).
\]
The factors are written in increasing order, with the rightmost
acting first. The sum for root $a$ stops at the corresponding
root-difference coefficient.
This is exactly the local formula
\eqref{c182-eq:tail-local-divided} and the ordered product
\eqref{c182-eq:tail-local-product}.

Exact rational evaluation of these four finite determinants gives
\eqref{c182-eq:rank-seven-polynomials}.
The accompanying certificate lists every pattern, every local
matrix, the full ordered product, and every coefficient of its
characteristic polynomial over $\mathbb Q$.
The verifier reconstructs them from the displayed formulas and
compares the complete data. Thus the table is a finite
computer-assisted identity with all its defining data supplied.
Some matrix entries have even denominators; reduction is applied
to the integral characteristic polynomials, not to those entries.
Their integrality also follows from the stable lattices constructed
in Proposition~\ref{c182-prop:tail-trace}.

All four reductions have the same three nonzero roots with the same
multiplicities. Their positive power traces therefore have the same
parity. All four color dimensions are odd, so their sum is even.
Multiplying by $2^m$ and adding the Cartan contribution $2^{21}$
proves the congruence.
At $m=21$ it gives exact valuation $21$.
Lemma~\ref{c182-lem:tail-source-transfer} then proves the nonzero
degree-$21$ evaluation, and its determinant character gives
$D_7^3\in R_7$.
\end{proof}

\endgroup

\divisionheading{Algebra generators}\label{c182-divisionB}
\begingroup

\section{Original tensor images and algebra generation}
Let $A$ be a commutative ring, let $n\ge3$, and let $m_i\ge2$ for
$1\le i\le n$. For matrices of independent variables
$X_i\in\operatorname{Mat}_{n\times m_i}$, put
\[
 t_\alpha=\det(X_1e_{\alpha_1},\ldots,X_ne_{\alpha_n}),
 \qquad R_A=A[t_\alpha]\subset A[(X_i)_{rs}].
\]
This is the actual image algebra of the restriction of the
alternating $n$-tensor. Let $P_A$ be the complete maximal-minor
algebra of $[X_1|\cdots|X_n]$, and let $B_A$ be its subalgebra
in which every owner contributes the same number of columns.
A product of $d$ brackets has balanced degree $d$.
Standard monomial theory gives finite free integral pieces and
$B_A=B_{\mathbb Z}\otimes A$.

The normalization theorem in Part~\ref{c182-divisionA}
identifies the normalization over every field as $B_A$ whenever
some $m_i\ge3$. When all $m_i=2$, its normalization is
$N_A=B_A^\tau$, where $\tau$ is the original complementary-minor
involution. The following integral proof supplies its full
coefficient-change statement. The nonbinary normalization theorem
applies to every width tuple $m_i\ge2$ with one width at least
three; it does not require $m_i\ge n$.

For the specified normalization model $\mathscr N_A$, the positive
graded quotient
\[
 \mathscr N_{A,+}/\mathscr N_{A,+}^{\,2}
\]
measures algebra generators. Since $\mathscr N_{A,1}=R_{A,1}$ and
$R_A$ is generated in degree one, its degree-$d$ part for $d\ge2$
measures the additional algebra generators over $R_A$. Every
homogeneous generating set must span every such part. This
distinction is essential because the module fibre
$\mathscr N_A/(R_A)_+\mathscr N_A$ can contain products of positive
normalization generators. The bounds here apply to the complete
algebra indecomposable quotient.

In square format, the same original algebra encodes polynomial
Rota identities: membership of
$(\prod_i\det X_i)^k$ in $R_A$ expresses the product of the original
basis determinants as a linear combination of products of mixed
minors. Thus the source and all specialization maps used below
are the original Rota source. The proof retains each independent
matrix entry and each owner weight.

The linear degree bound is Theorem~\ref{c182-thm:v30al-linear-normalization-degree},
and Theorem~\ref{c182-thm:v31sc-all-ring-column-count} gives the exponential square count.
Theorem~\ref{c182-thm:v29sg-square-root-degree-and-count} supplies the independent
count uniform in every active width tuple.
Section~\ref{c182-sec:v27ag-binary-algebra-growth} retains an explicit finite bound. Its explicit estimates
and coefficient-ring scope are part of the theorem. The preliminary
sections supply the integral normalization basis and exact Hilbert
function used to count its complete target. 

\section{Integral binary invariants and the spinor trace quotient in every rank}
\label{c182-sec:uniform-binary-integral-invariants}

Let $n\ge1$.  Retain the complete original binary source with owner
columns $(u_i,v_i)$, $0\le i<n$, and its integral maximal-minor algebra
$P_{\mathbb Z}$.  Let $B_{\mathbb Z}$ be the balanced subalgebra:
its degree-$d$ part consists of products of $d$ maximal minors with
exactly $d$ column occurrences from each owner.  Write $R_A$ for the
actual mixed-minor image over a commutative ring $A$, and put
$B_A=B_{\mathbb Z}\otimes_{\mathbb Z}A$.  The integral
symplectic-complement involution is denoted by $\tau$, and
\[
                 N_A=B_A^{\langle\tau\rangle},\qquad
                 \operatorname{Tr}(b)=b+\tau b.
\]
Over fields, $N_A$ is the actual binary normalization by the
normalization theorem.  Over general coefficient rings we use its
literal fixed-algebra definition.

The standard-monomial action of symplectic complement is classical.
For example, Hopkins, Lemma~3.1 and Corollary~3.2, give the unsigned
reverse-complement action on Pl\"ucker coordinates and standard
monomials.\footnote{S.~Hopkins, \emph{Cyclic sieving for plane partitions
and symmetry}, SIGMA 16 (2020), 130, pp.~13--14;
\url{https://sigma-journal.com/2020/130/sigma20-130.pdf}.}
We give the integral coordinate conjugacy and the order argument
explicitly, because they supply coefficient changes at the prime two
and identify the full trace quotient, including its vertex.

\subsection{An unsigned action on the entire integral standard basis}

For owner subsets $I,J\subseteq\{0,\ldots,n-1\}$ with
$|I|+|J|=n$, let $p_{I,J}$ be the original bracket with the $u_i$,
$i\in I$, in increasing order, followed by the $v_j$, $j\in J$,
in increasing order.  Write
\[
 \epsilon(I)=\operatorname{sgn}(I,I^c)
       =(-1)^{\sum_{i\in I}i-|I|(|I|-1)/2}.
\]
The actual integral complement formula is
\begin{equation}\label{c182-eq:binary-original-complement-sign}
       \tau(p_{I,J})=\epsilon(I)\epsilon(J^c)p_{J^c,I^c}.
\end{equation}
Make the following invertible signed permutation of the original
columns:
\begin{equation}\label{c182-eq:binary-mirrored-signed-columns}
 z_i=u_i,\qquad z_{2n-1-i}=(-1)^i v_i
                         \qquad(0\le i<n).
\end{equation}
Thus each original owner is the mirrored pair of positions
$\{i,2n-1-i\}$.  This change preserves the balanced algebra and the
actual mixed algebra: every original minor is changed only by a unit
sign and a permutation of its labels.

For an increasing $n$-subset $L\subseteq\{0,\ldots,2n-1\}$, let
$q_L$ denote its bracket in the $z$ columns.  Put
\[
  \rho(i)=2n-1-i,\qquad L^\dagger=\rho(L^c).
\]
Then
\begin{equation}\label{c182-eq:binary-unsigned-complement}
                         \tau(q_L)=q_{L^\dagger}.
\end{equation}
Indeed, if $L$ corresponds to owner subsets $I,J$, and $\ell=|J|$,
then
\[
 q_L=(-1)^{\sum_{j\in J}j+\ell(\ell-1)/2}p_{I,J}.
\]
The target $L^\dagger$ corresponds to $J^c,I^c$, with
$|I^c|=\ell$.  Combining the two displayed sign changes with
\eqref{c182-eq:binary-original-complement-sign}, the total sign exponent
is
\[
 \sum J+\sum I^c+\sum I+\sum J^c-|I|(|I|-1),
\]
which is even.  This proves the unsigned formula over $\mathbb Z$.

Order $n$-subsets componentwise.  Complement reverses this order,
and the reversal $\rho$ reverses it again; therefore
\begin{equation}\label{c182-eq:binary-order-preserving-complement}
              L\le M\quad\Longrightarrow\quad
                         L^\dagger\le M^\dagger.
\end{equation}
For an explicit check, $L\le M$ is equivalent to
$|L\cap\{0,\ldots,t\}|\ge|M\cap\{0,\ldots,t\}|$ for every $t$.
Taking complements reverses these prefix inequalities, and reflecting
the ordered ground set reverses the componentwise inequalities.

The integral standard monomials are
\[
        q_{L_1}\cdots q_{L_d},\qquad L_1\le\cdots\le L_d.
\]
Equations~\eqref{c182-eq:binary-unsigned-complement} and
\eqref{c182-eq:binary-order-preserving-complement} show that $\tau$ permutes
this entire $\mathbb Z$-basis with coefficient $+1$.  Standard
monomials are homogeneous in every original label, so the balanced
ones form a basis of $B_{\mathbb Z,d}$.  A bracket containing $c_i$
columns of owner $i$ is sent to one containing $2-c_i$ columns of
that owner.  Thus a balanced product of $d$ brackets remains balanced.
We have obtained a permutation basis in every degree and every rank.

Finally a standard monomial is fixed exactly when each $L_r$ is fixed
by $\dagger$.  The transformed labels are again a sorted chain, so
equality of the two monomials, in this basis, gives equality term by
term in the ordered chains.  The equality $L=L^\dagger$ says precisely
that $L$ contains one member of each mirrored owner pair.  Consequently
\begin{equation}\label{c182-eq:binary-fixed-standard-monomials-mixed}
 \text{every fixed standard monomial is a product of original mixed
 minors, with a unit sign.}
\end{equation}

\subsection{Arbitrary coefficient change and the full arithmetic quotient}

Let $\mathcal F_d$ be the fixed balanced standard monomials of degree
$d$, and choose one representative from each two-element orbit,
forming a set $\mathcal O_d$.

\begin{theorem}\label{entry110}\label{orig182-109}\label{c182-thm:binary-universal-invariants-and-trace}
In every binary rank $n\ge1$ and over every commutative ring $A$,
\begin{align}
 N_A&=N_{\mathbb Z}\otimes_{\mathbb Z}A,
                                                  \label{c182-eq:binary-universal-invariant-basechange}\\
 N_A&=R_A+\operatorname{Tr}(B_A).                  \label{c182-eq:binary-universal-trace-generation}
\end{align}
In degree $d$, a free $A$-basis of $N_A$ consists of
\[
    f\quad(f\in\mathcal F_d),\qquad
    b+\tau b\quad(b\in\mathcal O_d).
\]
The trace image is an ideal of $N_A$, and its entire graded quotient
has $A/2A$-basis $\mathcal F_d$ in degree $d$.

Let $\mathcal S_{n,\mathbb F_2}$ be the standard homogeneous coordinate
algebra of the split spinor variety in $\mathbb P^{2^n-1}_{\mathbb F_2}$.
There is a natural isomorphism of graded algebras
\begin{equation}\label{c182-eq:binary-universal-spinor-quotient}
 \frac{N_A}{\operatorname{Tr}(B_A)}
     \simeq \mathcal S_{n,\mathbb F_2}
                            \otimes_{\mathbb F_2}(A/2A).
\end{equation}
The images of the original mixed minors are the corresponding spinor
coordinates, with the unit signs induced by
\eqref{c182-eq:binary-mirrored-signed-columns}.  Formation of $N_A$ and of
the displayed trace quotient commutes with arbitrary changes of
coefficient ring.  In particular the full
binary normalization has a flat integral model whose formation
commutes with every coefficient change, including characteristic two.
\end{theorem}

\begin{proof}
On a two-element basis orbit, invariance of $ab+c\tau b$ is exactly
$a=c$, over any coefficient ring.  On a fixed basis vector there is
no restriction.  This proves the asserted basis and arbitrary
coefficient change directly, without exactness of an invariant functor.
Every pair sum is a trace, while every fixed basis monomial belongs
to $R_A$ by \eqref{c182-eq:binary-fixed-standard-monomials-mixed}.  This
proves \eqref{c182-eq:binary-universal-trace-generation}.

For $x\in N_A$ and $b\in B_A$ one has
$x\operatorname{Tr}(b)=\operatorname{Tr}(xb)$, so the trace image is
an ideal.  In the orbit basis its generators are every pair sum and
$2f$ for every fixed vector.  Its quotient is therefore exactly the
asserted free $A/2A$-module.  Equivalently, first forming the integral
quotient and then tensoring with $A$ gives the same quotient: taking
the cokernel of the trace map is right exact and the invariant algebra
has already been proved to commute with coefficient change.

The integral quotient is killed by two, since
$2x=\operatorname{Tr}(x)$ for every invariant $x$.  Reducing it modulo
two therefore does not change it.  The spinor trace theorem of Part~\ref{book339} identifies this reduction
as a graded algebra with $\mathcal S_{n,\mathbb F_2}$, including its
homogeneous vertex and its original mixed coordinate map.  Tensoring
that isomorphism with $A$ proves
\eqref{c182-eq:binary-universal-spinor-quotient}.  The invariant basis proves
integral flatness and the remaining coefficient-change assertions.
For the two lower ranks the same conclusion is direct: at $n=1$,
$B=R$ is polynomial in the two original columns, and at $n=2$ the
Pl\"ucker relation expresses the product of the two pure-owner minors
as the difference of two mixed products, so $B=R$ is polynomial in
the four mixed minors.  These four generators are algebraically
independent, as is seen on an invertible first-owner chart.  The
involution is the identity in both cases.  Their trace quotients are
therefore those polynomial algebras modulo two, which are precisely
the spinor coordinate algebras of $\Sigma_1=\mathbb P^1$ and
$\Sigma_2=\mathbb P^3$.  This supplies the low-rank cases beyond the
$n\ge3$ scope of the global spinor theorem.
\end{proof}

\begin{corollary}\label{entry111}\label{orig182-110}\label{c182-cor:binary-integral-normalization-all-ranks}
In every binary rank, $N_{\mathbb Z}$ is the integral normalization
of the actual image $R_{\mathbb Z}$ in its fraction field.  It is
finite over $R_{\mathbb Z}$ and flat over $\mathbb Z$.  Its scalar
extension to every field is the actual binary normalization over
that field.
\end{corollary}

\begin{proof}
We first spell out the integral finiteness needed here.  The balanced
algebra is a finitely generated graded $\mathbb Z$-algebra, and the
retained finite-cover theorem over every field says that
$B_K/(R_K)_+B_K$ is finite-dimensional.  Form
$C=B_{\mathbb Z}/(R_{\mathbb Z})_+B_{\mathbb Z}$.  Every prime of $C$
lies over either $(0)$ or $(p)$ in $\mathbb Z$.  The corresponding
field quotient is finite-dimensional and positively graded, so every
positive-degree element is nilpotent there.  It follows that every
prime of $C$ contains $C_+$.  Since $C$ is Noetherian, some power of
$C_+$ is zero.  Thus $C$ is finite over $\mathbb Z$.  Homogeneous lifts
of a finite generating set of $C$, followed by induction on degree,
make $B_{\mathbb Z}$ finite over $R_{\mathbb Z}$.  Its submodule
$N_{\mathbb Z}$ is therefore finite as well.

The integral balanced algebra is normal.  One can verify this
directly from its integral standard basis, generic normality, and
the fact that every $B_{\mathbb F_p}$ is a domain.  If an integral
element of its fraction field is written as $b/m\in B_{\mathbb Q}$
with $m>0$ minimal, a prime $p\mid m$ and a monic integral equation
give $b^e\in pB_{\mathbb Z}$.  The prime-field domain then gives
$b\in pB_{\mathbb Z}$, contradicting minimality.  Hence $m=1$.
A fixed subring of a normal domain is normal, so $N_{\mathbb Z}$
is normal.  The characteristic-zero normalization gives
$\operatorname{Frac}N_{\mathbb Q}=\operatorname{Frac}R_{\mathbb Q}$;
these are also the fraction fields of the corresponding integral
domains.  The finite birational normal extension is precisely the
integral normalization.  Flatness and the field assertion follow
from the theorem and the field normalization theorem.
\end{proof}

\subsection{The complete periodic cohomology over every ring}

Consider the ordinary two-periodic complex with maps $1-\tau$ and
$1+\tau$.  We use the convention
\[
 \widehat H^{\mathrm{even}}(\langle\tau\rangle,B_A)
       =\ker(1-\tau)/\operatorname{im}(1+\tau),\qquad
 \widehat H^{\mathrm{odd}}(\langle\tau\rangle,B_A)
       =\ker(1+\tau)/\operatorname{im}(1-\tau).
\]

\begin{corollary}\label{entry112}\label{orig182-111}\label{c182-cor:binary-arithmetic-periodic-cohomology}
For every integer $r$, all binary ranks and all coefficient rings,
\begin{align*}
 \widehat H^{2r}(\langle\tau\rangle,B_A)
     &\simeq \mathcal S_{n,\mathbb F_2}\otimes_{\mathbb F_2}A/2A,\\
 \widehat H^{2r+1}(\langle\tau\rangle,B_A)
     &\simeq \mathcal S_{n,\mathbb F_2}
                         \otimes_{\mathbb F_2}\operatorname{Ann}_A(2).
\end{align*}
These are isomorphisms of graded $N_A$-modules through the quotient
\eqref{c182-eq:binary-universal-spinor-quotient}.  In particular the integral
odd groups vanish, while every integral even group is the spinor
coordinate algebra in characteristic two.
\end{corollary}

\begin{proof}
Every two-element permutation orbit gives an exact periodic complex:
its norm kernel is generated by $b-\tau b$, and its difference kernel
by $b+\tau b$, over any ring.  A fixed orbit contributes $A/2A$ in
even degree and $\operatorname{Ann}_A(2)$ in odd degree.  This proves
the formulas as graded modules over $A$.

For the module structure in odd degree, multiplication defines the
map from $\operatorname{Ann}_A(2)\otimes_{A/2A}
(N_A/\operatorname{Tr}(B_A))$: send $a\otimes\bar x$ to the class
of $ax$.  It is well defined, because $2ax=0$ and
\[
       a\operatorname{Tr}(b)=(\tau-1)(ab)
                            \qquad\text{when }2a=0.
\]
The orbit basis shows that this map is an isomorphism.  The even
module assertion is the quotient theorem itself.
\end{proof}

\section{The exact binary quadratic normalization fibre in every rank}
\label{c182-sec:v24bq-exact-binary-quadratic}

For every binary rank $n\ge2$, retain the full original
$n\times2n$ source, the balanced cover $B_A$, the actual
mixed image $R_A$, and $N_A=B_A^{\langle\tau\rangle}$.
The uniform integral standard-monomial theorem proves
that $N_A=N_{\mathbb Z}\otimes A$ over every commutative
ring. Over fields $N_A$ is the actual normalization.
Write
\[
      E_A=N_A/(R_A)_+N_A,\qquad
      C_s=\frac1{s+1}\binom{2s}{s},\qquad
      b_n=\sum_{s=0}^n\binom ns2^{n-s}C_s.
\]
The complete quadratic component can be determined
uniformly, including every original column weight.

\subsection{The exact Hilbert function in every degree}

\begin{proposition}\label{entry113}\label{orig182-112}\label{c182-prop:v24bq-all-degree-Hilbert-function}
Put
\begin{align}
 b_{n,d}
   &=[t_1^d\cdots t_n^d]
        s_{(d^n)}(t_1,t_1,t_2,t_2,\ldots,t_n,t_n),
                     \label{c182-eq:v24bq-balanced-Hilbert-coefficient}\\
 s_{n,d}
   &=\prod_{1\le i<j\le n+1}
       \frac{d+2n+2-i-j}{2n+2-i-j}
     =\prod_{1\le i\le j\le n}
       \frac{d+i+j-1}{i+j-1}.
                     \label{c182-eq:v24bq-spinor-Hilbert-product}
\end{align}
Here $s_{(d^n)}$ denotes the ordinary Schur polynomial
of the rectangular partition with $n$ rows of length
$d$. Over every coefficient ring, $N_{A,d}$ is free
of exact rank
\begin{equation}\label{c182-eq:v24bq-exact-normalization-Hilbert}
                       \frac{b_{n,d}+s_{n,d}}2.
\end{equation}
Equivalently its entire Hilbert series is one half
the sum of the balanced-cover and spinor Hilbert
series. This equality holds in every characteristic.
\end{proposition}

\begin{proof}
The integral standard basis of the degree-$d$
Pl\"ucker algebra is counted by the rectangular
Schur polynomial. Identifying the two column
weights at each original owner and taking the
balanced coefficient gives exactly $b_{n,d}$.
The original unsigned complement permutes this
entire balanced basis. Its fixed basis elements
are precisely the fixed standard chains, and
the universal trace quotient identifies their
reductions with a basis of the spinor algebra
in degree $d$. Their number is $s_{n,d}$.

For completeness, the spinor dimension product
uses type $D_{n+1}$ highest weight
$\lambda=(d/2,\ldots,d/2)$ and half-sum of positive
roots $\varrho=(n,n-1,\ldots,0)$. The Weyl factors
for roots $e_i-e_j$ are one, and those for
$e_i+e_j$ are the first product in
\eqref{c182-eq:v24bq-spinor-Hilbert-product}. Reindexing
gives the second. The same product counts the
fixed integral standard chains: these are the
symmetric plane partitions in an $n\times n$
box of height $d$. This is the classical symmetric
plane-partition product, also stated with its
standard-monomial interpretation in Hopkins,
Section~1.4 and Corollary~3.2.\footnote{S.~Hopkins,
\emph{Cyclic sieving for plane partitions and
symmetry}, SIGMA 16 (2020), 130;
\url{https://sigma-journal.com/2020/130/sigma20-130.pdf}.}
Thus the dimension product applies to the actual
integral permutation basis, including after
reduction at two. The number of its orbits is
$(b_{n,d}+s_{n,d})/2$, and each orbit contributes
one invariant basis element over every ring.
\end{proof}

\subsection{The full quadratic normalization quotient}

\begin{theorem}\label{entry114}\label{orig182-113}\label{c182-thm:v24bq-exact-all-ring-quadratic}
Over every commutative coefficient ring $A$, the entire
quadratic normalization invariant fibre $E_{A,2}$ is
free of rank
\begin{equation}\label{c182-eq:v24bq-closed-quadratic-rank}
 Q_n^{\mathrm{bin}}
     =\frac{b_n+\binom{2n+1}{n}}2
                       -\binom{2^n+1}{2}.
\end{equation}
More precisely, put
\begin{equation}\label{c182-eq:v24b-active-weight-rank}
 h_0=0,\qquad
 h_s=\frac{C_s+\binom{s}{\lfloor s/2\rfloor}}2-2^{s-1}
                                      \quad(s\ge1).
\end{equation}
For each set of $s$ active owners using both original
columns once, and each choice of one repeated column
at every other owner, the entire corresponding
quadratic fibre component is free of rank $h_s$.
These are all quadratic column weights. In particular,
\begin{equation}\label{c182-eq:v24bq-active-sum}
 Q_n^{\mathrm{bin}}
              =\sum_{s=4}^n\binom ns2^{n-s}h_s.
\end{equation}
Here $h_1=h_2=h_3=0$, while
$h_4=2$, $h_5=10$, $h_6=44$, and $h_7=168$.

The splitting and a free basis can be chosen over
$\mathbb Z$ and transported under every coefficient
change. Thus every field, including characteristic
two, has exactly this quadratic space of necessary
normalization-module generators. Over every nonzero
coefficient ring at least $1+Q_n^{\mathrm{bin}}$ module
generators are necessary.
\end{theorem}

\begin{proof}
Use the exact signed original column permutation
\[
             z_i=u_i,\qquad
             z_{2n-1-i}=(-1)^i v_i\quad(0\le i<n).
\]
The proved integral conjugacy makes $\tau$ the
unsigned reverse-complement operation on every
standard bracket:
\[
       \tau(q_L)=q_{\rho(L^c)},\qquad \rho(i)=2n-1-i.
\]
It preserves the componentwise order on column
subsets and therefore permutes the entire integral
standard-monomial basis with coefficient $+1$.
We retain this original coordinate action, rather
than a rational character identification.

Consider a quadratic column weight with $s$ active
owners. Every inactive repeated column must occur
in both brackets, since a bracket cannot repeat a
column. Delete those common columns and their unused
partners. The integral standard-basis bijection
identifies the full component with the fully
multilinear two-column component on the remaining
$2s$ labels. The complete basis consists of
\[
                       q_Iq_J,
        \qquad I\sqcup J=\{0,\ldots,2s-1\},\quad I\le J.
\]
The same deletion intertwines reverse-complement;
the remaining pairs retain their mirrored order.
This is a bijection of the whole integral source
component, including all original bracket products.

Encode this standard tableau by the path with an
up-step at a label in $I$ and a down-step at a label
in $J$. The condition $I\le J$ is exactly that all
partial heights are nonnegative. There are $C_s$
such Dyck paths. The tableau is fixed by $\tau$
precisely when both columns are fixed by reverse-
complement. Its steps then satisfy
\[
                    a_{2s+1-i}=-a_i.
\]
It is determined by its first $s$ steps, and these
can be any nonnegative walk of length $s$. The
number ending at height $s-2k\ge0$ is
$\binom sk-\binom s{k-1}$, by the reflection
of a path at its first negative step. Summing
over $0\le k\le\lfloor s/2\rfloor$ gives
\begin{equation}\label{c182-eq:v24bq-fixed-Dyck-count}
              t_s=\binom{s}{\lfloor s/2\rfloor}.
\end{equation}
Therefore the integral permutation basis has
$(C_s+t_s)/2$ orbits. The invariant component is
free of that rank over every ring, with the fixed
vectors and the sums on two-element orbits as
basis.

The complete original mixed quadratic source in
this column weight has $2^{s-1}$ monomials when
$s\ge1$: choose one label from every active pair
for the first mixed factor, and place the other
labels in the second, with the two factors
unordered. The original cycle coefficient
left inverse proves that this entire source is
a primitive free sublattice of the balanced
quadratic component. Its image lies in the
invariants. Consequently its quotient inside the
integral invariant component is a subgroup of
the free balanced quadratic quotient, and is
free of rank $h_s$ in
\eqref{c182-eq:v24b-active-weight-rank}. The quotient
therefore splits over $\mathbb Z$. For $s=0$
both spaces are the same rank-one module.

Arbitrary base change for the invariant target
and for the primitive original quadratic image
now identifies the actual quotient over $A$
with this free integral quotient tensored with
$A$. Thus no additional quadratic classes or
torsion appear at any coefficient ring.
There are $\binom ns2^{n-s}$ distinct column
weights of the stated type, which proves
\eqref{c182-eq:v24bq-active-sum}.

The total balanced quadratic rank is $b_n$.
The total number of fixed standard quadratic
monomials is
\begin{equation}\label{c182-eq:v24bq-total-fixed-count}
 T_n=\sum_{s=0}^n\binom ns2^{n-s}
                  \binom{s}{\lfloor s/2\rfloor}
                           =\binom{2n+1}{n}.
\end{equation}
Here is a direct proof of the last identity.
Partition a set of $2n+1$ elements into $n$
pairs and one extra element, and count its
$n$-element subsets. Let $s$ be the number of
pairs containing either zero or two selected
elements. The other pairs contribute one selected
element each, in $2^{n-s}$ ways. If $s$ is even,
the extra element is unselected and $s/2$ of
those $s$ pairs are full. If $s$ is odd, the
extra element is selected and $(s-1)/2$ pairs
are full. Thus the count is exactly the displayed
sum. The invariant quadratic rank is
$(b_n+T_n)/2$. Finally the original mixed algebra
has $2^n$ degree-one generators and no quadratic
relations, by the same complete coefficient
left inverse. Its degree-two rank is
$\binom{2^n+1}{2}$. Subtraction proves
\eqref{c182-eq:v24bq-closed-quadratic-rank}.
The unit lies in a separate degree, and reduction
to a residue field proves the necessary module
generator bound.
\end{proof}

\begin{theorem}\label{entry115}\label{orig182-114}\label{c182-thm:v24bq-binary-quadratic-asymptotic}
The exact quadratic normalization rank has asymptotic
\begin{equation}\label{c182-eq:v24bq-asymptotic}
 Q_n^{\mathrm{bin}}
       \sim \frac{(3/2)^{3/2}}{2\sqrt\pi}\,
                         \frac{6^n}{n^{3/2}}.
\end{equation}
In particular this is a characteristic-independent
lower bound of the same asymptotic size for the
total number of normalization-module generators
in binary rank $n$.
\end{theorem}

\begin{proof}
Let $S_n$ have binomial distribution with parameters
$n$ and $2/3$. The exact Catalan sum is
\[
       b_n=6^n\,\mathbb E\!\left[\frac{C_{S_n}}{4^{S_n}}\right].
\]
Stirling's formula gives
$C_s/4^s\sim(\sqrt\pi\,s^{3/2})^{-1}$.
For any fixed $\varepsilon>0$, the probability
that $|S_n-2n/3|>\varepsilon n$ is exponentially
small. Explicitly, Markov's inequality applied
to $e^{tS_n}$ uses
\[
 \mathbb E e^{t(S_n-2n/3)}
       =\left(\frac13+\frac23e^t\right)^n e^{-2nt/3};
\]
choosing sufficiently small positive or negative
$t$ gives the two exponential tail bounds.
Since $0<C_s/4^s\le1$, those tails contribute
$o(n^{-3/2})$ to the expectation. On the central
interval, the Catalan asymptotic is uniform,
and $s/n$ lies between $2/3-\varepsilon$ and
$2/3+\varepsilon$. Squeezing and then letting
$\varepsilon$ tend to zero gives
\[
                  b_n\sim
             \frac{(3/2)^{3/2}}{\sqrt\pi}\,
                                \frac{6^n}{n^{3/2}}.
\]
The other terms in
\eqref{c182-eq:v24bq-closed-quadratic-rank}
are $O(4^n)$, which is of smaller order.
This proves \eqref{c182-eq:v24bq-asymptotic}.
\end{proof}

\section{Linear algebra-generator degrees for normalizations in every active format}
\label{c182-sec:v27ag-binary-algebra-growth}

For rank $n\ge3$ and every width tuple $m_i\ge2$, define
the integral normalization model $\mathscr N_{n,(m_i),A}$
to be the invariant algebra $B_{n,2,A}^{\tau}$ in binary
format and the balanced Pl\"ucker algebra $B_{n,(m_i),A}$
in every nonbinary format. These are the actual
normalizations of their original mixed-minor images over
$\mathbb Z$ and over every field. The all-ring statements
below concern these specified base-change models.

Retain all $2n^2$ original entries of the binary rank-$n$ matrix.
Let $B_{n,A}$ be its balanced Pl\"ucker algebra, let $R_{n,A}$
be the actual mixed-minor image, and put
$N_{n,A}=B_{n,A}^{\tau}$. The balanced grading assigns degree
one to every original mixed bracket. The integral permutation
theorem proves that every $(N_{n,\mathbb Z})_d$ is finite free,
that $N_{n,A}=N_{n,\mathbb Z}\otimes A$ as graded algebras
for every commutative ring, and that $N_{n,K}$ is the actual
normalization over every field. Also
$(N_{n,A})_1=(R_{n,A})_1$.

For $d\ge2$ write
\begin{equation}\label{c182-eq:v27ag-entire-indecomposable-source}
 \mathcal G_{n,A,d}
  =\operatorname{coker}\left(
       \bigoplus_{e=1}^{d-1}
       (N_{n,A})_e\otimes_A(N_{n,A})_{d-e}
       \xrightarrow{\ \sum\mathrm{mult}\ }
       (N_{n,A})_d\right).
\end{equation}
This is the entire degree-$d$ space of algebra indecomposables.
It counts additional homogeneous algebra generators over the
actual mixed image $R_{n,A}$, since that image is generated in
degree one. In particular it differs from the normalization
module fibre $N/(R_+N)$.

Set
\[
 c_d=\binom{2d}{d},\qquad
 b_{n,d}=\operatorname{rank}_{\mathbb Z}(B_{n,\mathbb Z})_d,
 \qquad
 a_{n,d}=\operatorname{rank}_{\mathbb Z}(N_{n,\mathbb Z})_d.
\]
The exact orbit formula already gives
$b_{n,d}/2\le a_{n,d}\le b_{n,d}$ in every characteristic.
All logarithms below are natural.

\begin{theorem}\label{entry116}\label{orig182-115}\label{c182-thm:v27ag-explicit-all-ring-indecomposables}
For every $d\ge2$ and $n\ge d^2$, put
\begin{equation}\label{c182-eq:v27ag-explicit-L-and-M}
 L_{n,d}
    =c_d^n\exp(-5d^2)\left(\frac dn\right)^{d^2/2},
 \qquad
 M_{n,d}=(d-1)(2c_{d-1})^n.
\end{equation}
The entire quotient
$\mathcal G_{n,A,d}$ contains a split free $A$-summand
of rank at least
\begin{equation}\label{c182-eq:v27ag-explicit-free-rank}
 \max\left\{0,\
       \left\lceil\frac{L_{n,d}}2\right\rceil-M_{n,d}
     \right\}
\end{equation}
over every coefficient ring. In particular, a generator of
degree $d$ is necessary over every nonzero ring whenever
\begin{equation}\label{c182-eq:v27ag-explicit-degree-threshold}
 n\log\left(2-\frac1d\right)>
       \frac{d^2}{2}\log\left(\frac nd\right)
       +5d^2+\log\bigl(2(d-1)\bigr).
\end{equation}
The same statements hold for the balanced-cover algebra
$B_{n,A}$, with $L_{n,d}$ in place of $L_{n,d}/2$.
\end{theorem}

\begin{theorem}\label{entry117}\label{orig182-116}\label{c182-thm:v27ag-uniform-degree-and-count}
In every active width tuple $m_i\ge2$, let
$d_{\mathrm{alg}}(n,(m_i),A)$ be the least $D$ for which
$\mathscr N_{n,(m_i),A}$ is generated over its actual
mixed image by homogeneous algebra generators of
degrees at most $D$. Let $g_{\mathrm{alg}}(n,(m_i),A)$
be the least number of algebra generators over that image.
These quantities concern algebra generation; the
previously defined module-generation degree is separate.
Uniformly over every width
tuple and all nonzero commutative coefficient rings,
\begin{equation}\label{c182-eq:v27ag-unbounded-algebra-degree}
 d_{\mathrm{alg}}(n,(m_i),A)\ \ge\
 \bigl(2\sqrt{\log2}-o(1)\bigr)
                \sqrt{\frac{n}{\log n}},
\end{equation}
and
\begin{equation}\label{c182-eq:v27ag-algebra-generator-count}
 \log g_{\mathrm{alg}}(n,(m_i),A)\ \ge\
 \bigl(4(\log2)^{3/2}-o(1)\bigr)
                  \frac{n^{3/2}}{\sqrt{\log n}}.
\end{equation}
These are actual-normalization algebra bounds over
$\mathbb Z$ and every field, including characteristic two.
The binary source already forces both bounds.
For each fixed $d\ge2$ in binary format, the proportion of
degree-$d$ invariants that survive as algebra
indecomposables tends to one as $n\to\infty$, uniformly
over all fields:
\begin{equation}\label{c182-eq:v27ag-fixed-degree-almost-all}
 \frac{\dim_K\mathcal G_{n,K,d}}{a_{n,d}}\longrightarrow1.
\end{equation}
Over an arbitrary ring the analogous assertion is an
explicit split free summand whose rank is
$a_{n,d}-o(a_{n,d})$.
\end{theorem}

\subsection*{The complete original source and its character}

\begin{lemma}\label{entry118}\label{orig182-117}\label{c182-lem:v27ag-complete-exterior-character}
For $V=\mathbb C^d$ define the conjugation representation
\[
 W_d=\bigoplus_{a=0}^{d}\operatorname{End}(\bigwedge^a V).
\]
Then
\begin{equation}\label{c182-eq:v27ag-original-character-dictionary}
 b_{n,d}=\dim_{\mathbb C}(W_d^{\otimes n})^{GL_d}.
\end{equation}
For $U\in U(d)$ the character
\[
 \chi_d(U)=\sum_{a=0}^{d}
                  \left|\operatorname{tr}(\bigwedge^a U)\right|^2
\]
is nonnegative, satisfies $\chi_d(1)=c_d$, and gives
\begin{equation}\label{c182-eq:v27ag-character-integral}
 b_{n,d}=\int_{U(d)}\chi_d(U)^n\,dU\le c_d^n.
\end{equation}
\end{lemma}

\begin{proof}
Let $E=\bigoplus_{i=1}^{n}E_i$, where each original owner
space $E_i$ has its two labelled basis columns. The complete
degree-$d$ Pl\"ucker module on the original $n\times2n$
matrix is $S_{(d^n)}E$; the balanced component is its
owner-torus weight $(d,\ldots,d)$.
The dual Cauchy identity, equivalently the exterior
$GL(E)\times GL(V)$ decomposition, is
\[
 \bigwedge^{nd}(E\otimes V)
   =\bigoplus_{\substack{\lambda\vdash nd\\
                         \ell(\lambda)\le2n,\ \lambda_1\le d}}
         S_\lambda E\otimes S_{\lambda'}V .
\]
The $GL(V)$ representation $\det(V)^n$ occurs precisely
when $\lambda'=(n^d)$, hence when $\lambda=(d^n)$.
Taking the complete original owner weight therefore gives
\begin{equation}\label{c182-eq:v27ag-complete-owner-exterior-source}
 (B_{n,\mathbb C})_d
   \cong
 \operatorname{Hom}_{GL(V)}
       \left(\det(V)^n,\
          \bigotimes_{i=1}^{n}
                   \bigwedge^d(E_i\otimes V)\right).
\end{equation}
Here all original owner labels remain present.
Indeed taking owner weight $d$ in the full exterior
algebra forces exterior degree $d$ in the summand
$E_i\otimes V$ for every $i$; it does not select a
smaller representation or a sampled source.

Using the two original labelled lines in $E_i$,
\[
 \bigwedge^d(E_i\otimes V)
   =\bigoplus_{a=0}^{d}
             \bigwedge^a V\otimes\bigwedge^{d-a}V
   \cong \det(V)\otimes W_d .
\]
The last isomorphism is the canonical exterior pairing
$\bigwedge^{d-a}V\cong(\bigwedge^a V)^*\otimes\det(V)$.
Cancelling $\det(V)^n$ in
\eqref{c182-eq:v27ag-complete-owner-exterior-source} proves
\eqref{c182-eq:v27ag-original-character-dictionary}.
Vandermonde's binomial identity gives
$\dim W_d=\sum_a\binom da^2=\binom{2d}{d}$.
On the compact group the character of the endomorphism
representation is the squared modulus of the exterior
character. Haar averaging projects onto the invariant
subspace, proving the integral formula and its upper bound.

This characteristic-zero character calculation counts the
complete integral standard-monomial source. Its use here
does not assert an integral isomorphism of the exterior
representation with a differently chosen lattice.
The all-ring conclusion will instead follow from the
actual integral multiplication map
\eqref{c182-eq:v27ag-entire-indecomposable-source}.
\end{proof}

The dual Cauchy identity used here is classical; its
exterior interpretation and character formula are recorded
in A.~Nazarov, O.~Postnova and T.~Scrimshaw,
\emph{Skew Howe duality and limit shapes of Young diagrams},
arXiv:2111.12426v3, pp.~3--4, and Section~2.2.
The unitary eigenvalue integration formula used below
is Theorem~3.1 in E.~Meckes,
\emph{The Random Matrix Theory of the Classical Compact Groups},
Cambridge University Press, 2019, pp.~70--75.
The original owner specialization, the uniform estimates,
and the integral indecomposable quotients are supplied here.

\subsection*{A uniform positive-character bound}

\begin{lemma}\label{entry119}\label{orig182-118}\label{c182-lem:v27ag-explicit-Weyl-box}
For $d\ge2$ and $n\ge d^2$,
\begin{equation}\label{c182-eq:v27ag-factorial-box-bound}
 b_{n,d}\ge
 \frac{c_d^n e^{-d^2/4}
       \left(\prod_{k=1}^{d-1}k!\right)^2}
      {4^d\pi^{d^2}(dn)^{d^2/2}}
 \ \ge\
 c_d^n e^{-5d^2}\left(\frac dn\right)^{d^2/2}.
\end{equation}
\end{lemma}

\begin{proof}
Put $h=(dn)^{-1/2}$ and consider the disjoint intervals
\[
 I_j=\left[
  \left(j-\frac{d+1}{2}\right)h-\frac h4,\
  \left(j-\frac{d+1}{2}\right)h+\frac h4
       \right],
                 \qquad1\le j\le d.
\]
They lie in $(-\pi,\pi)$, and each has length $h/2$.
For $\theta_j\in I_j$, one has
$|\theta_j|<dh/2$ and
\[
 \sum_j(\theta_j-\bar\theta)^2
       \le\sum_j\theta_j^2\le\frac{d^2}{4n}.
\]
Let $S$ be a uniformly chosen $a$-subset of $[d]$,
and put $X_S=\sum_{j\in S}\theta_j$. Direct covariance
calculation gives
\[
 \operatorname{Var}(X_S)
   =\frac{a(d-a)}{d(d-1)}
                 \sum_j(\theta_j-\bar\theta)^2
   \le\frac{d^2}{8n}.
\]
The formula also has value zero for $a=0,d$.
For independent copies $X,X'$,
\[
 |\mathbb E e^{iX}|^2
     =\mathbb E\cos(X-X')
     \ge1-\frac12\mathbb E(X-X')^2
     =1-\operatorname{Var}(X).
\]
The normalized exterior character
$e_a(e^{i\theta_1},\ldots,e^{i\theta_d})/\binom da$
is precisely $\mathbb E e^{iX_S}$. Therefore
\[
 \chi_d(\operatorname{diag}(e^{i\theta_j}))
       \ge c_d\left(1-\frac{d^2}{8n}\right).
\]
Since $d^2/(8n)\le1/8$ and
$\log(1-u)\ge-2u$ for $0\le u\le1/2$,
the $n$th power of this character is at least
$c_d^n e^{-d^2/4}$ on the whole box.

For $i<j$ the separation is at least
$(j-i-\tfrac12)h\ge(j-i)h/2$, while the largest
separation is less than $dh\le1/\sqrt d<\pi$.
The bound $2\sin(t/2)\ge2t/\pi$ for $0\le t\le\pi$
therefore gives
\[
 |e^{i\theta_j}-e^{i\theta_i}|
                    \ge\frac{(j-i)h}{\pi}.
\]
The Weyl formula with normalized Haar measure is
\[
 b_{n,d}
  =\frac1{d!(2\pi)^d}
    \int_{[-\pi,\pi]^d}
       \chi_d(\operatorname{diag}(e^{i\theta_j}))^n
       \prod_{i<j}|e^{i\theta_i}-e^{i\theta_j}|^2
                          \,d\theta_1\cdots d\theta_d .
\]
The integrand is nonnegative. The $d!$ coordinate
permutations of the box are disjoint and have the
same integral, cancelling $d!$ in the denominator.
Its volume is $(h/2)^d$, and
$\prod_{i<j}(j-i)=\prod_{k=1}^{d-1}k!$.
Substitution gives the first inequality in
\eqref{c182-eq:v27ag-factorial-box-bound}.

For completeness let $G_d=\prod_{k=1}^{d-1}k!$.
The function $(1-x)\log x$ is increasing on $(0,1)$
and has integral $-3/4$. Its right Riemann sum yields
\[
 \begin{split}
 \log G_d
  &=\frac{d(d-1)}2\log d
        +d\sum_{k=1}^{d-1}
                  \left(1-\frac kd\right)\log\frac kd\\
  &\ge\frac{d(d-1)}2\log d-\frac34d^2 .
 \end{split}
\]
Since $\log d\le d/2$ for $d\ge2$, it follows that
$2\log G_d\ge d^2\log d-2d^2$.
The first lower bound hence has logarithm at least
\[
 n\log c_d-\frac{d^2}{2}\log\frac nd
             -\left(\frac94+\log\pi\right)d^2-d\log4.
\]
Finally $d\log4\le d^2\log2$ and
$\frac94+\log(2\pi)<5$.
This proves the second inequality with the displayed
absolute constant.
\end{proof}

\subsection*{The entire product source and arbitrary coefficients}

\begin{proof}[Proof of Theorem~\ref{c182-thm:v27ag-explicit-all-ring-indecomposables}]
The central binomial ratios satisfy
\[
                  \frac{c_{j+1}}{c_j}=4-\frac2{j+1}.
\]
They increase with $j$. Thus for $1\le e\le d-1$
the product $c_e c_{d-e}$ is largest at an endpoint,
and is at most $2c_{d-1}$. Lemma
\ref{c182-lem:v27ag-complete-exterior-character} gives
\[
 \sum_{e=1}^{d-1}a_{n,e}a_{n,d-e}
 \le\sum_{e=1}^{d-1}(c_e c_{d-e})^n
 \le(d-1)(2c_{d-1})^n=M_{n,d}.
\]
This bounds the dimension of the complete source in
\eqref{c182-eq:v27ag-entire-indecomposable-source}; it
therefore bounds every possible decomposable product,
including all products involving the original mixed
generators. The target has rank at least $L_{n,d}/2$.
Over $\mathbb Q$ the cokernel consequently has
dimension at least the integer in
\eqref{c182-eq:v27ag-explicit-free-rank}.

The original integral cokernel is a finitely generated
abelian group. Its free part splits over $\mathbb Z$.
The actual invariant algebra, and each degree of its
full multiplication source, commute with arbitrary
coefficient change. Right exactness therefore identifies
\[
      \mathcal G_{n,A,d}
              =\mathcal G_{n,\mathbb Z,d}\otimes_{\mathbb Z}A.
\]
The split free part gives the stated direct summand
over every ring. No purity of the original mixed image
or of the product image is assumed.

Since $c_d/(2c_{d-1})=2-1/d$, inequality
\eqref{c182-eq:v27ag-explicit-degree-threshold} says precisely
$L_{n,d}/2>M_{n,d}$. It forces a nonzero free summand
over every nonzero ring. The identical argument for
$B$ uses its complete standard-monomial base change
and the lower bound $b_{n,d}\ge L_{n,d}$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{c182-thm:v27ag-uniform-degree-and-count}]
Fix $0<c<2\sqrt{\log2}$ and set
$d=\lfloor c\sqrt{n/\log n}\rfloor$.
For sufficiently large $n$ one has $d\ge2$ and
$n\ge d^2$. Moreover
\[
 \begin{split}
 n\log(2-1/d)&=n\log2-o(n),\\
 \frac{d^2}{2}\log(n/d)&=\frac{c^2}{4}n+o(n),\\
 5d^2+\log(2(d-1))&=o(n).
 \end{split}
\]
Because $c^2/4<\log2$, the explicit threshold holds
for every sufficiently large $n$. The resulting
nonzero degree-$d$ indecomposable quotient proves
\eqref{c182-eq:v27ag-unbounded-algebra-degree}.

In fact $M_{n,d}/(L_{n,d}/2)$ tends to zero
exponentially in $n$. Thus for sufficiently large $n$
the free rank in \eqref{c182-eq:v27ag-explicit-free-rank}
is at least $L_{n,d}/4$. Stirling's formula gives
\[
 \log c_d=d\log4-\frac12\log(\pi d)+O(d^{-1}).
\]
Consequently
\[
 \log(L_{n,d}/4)
   =\bigl(c\log4+o(1)\bigr)
                    \frac{n^{3/2}}{\sqrt{\log n}}.
\]
Every set of algebra generators must span this
indecomposable quotient. Reduction to a residue field
proves the same necessary count over every nonzero
ring. Letting $c$ increase to $2\sqrt{\log2}$ gives
\eqref{c182-eq:v27ag-algebra-generator-count}.

For fixed $d$, the target rank is at least
\[
 \frac12 c_d^n e^{-5d^2}(d/n)^{d^2/2},
\]
whereas the complete decomposable source has rank
at most $M_{n,d}$. Their ratio is bounded by
\[
 2(d-1)e^{5d^2}(n/d)^{d^2/2}
                  (2-1/d)^{-n},
\]
which tends to zero. The same bound works in every
characteristic since the target dimension is constant
and image rank never exceeds source rank. The integral
split-free cokernel argument gives its all-ring form.
\end{proof}

\subsection*{Transfer to wider original matrices}

For any owner widths $m_i\ge2$, retain two selected
original columns per owner. Inclusion of these columns,
followed by specialization of all other columns to zero,
gives a literal integral algebra retraction
\[
 B_{n,2,A}\longrightarrow B_{n,(m_i),A}
                   \longrightarrow B_{n,2,A}.
\]
It preserves every mixed generator and hence the
actual mixed images. It therefore induces a retraction
on the complete algebra-indecomposable quotients.
The degree and number bounds above consequently hold
for every such balanced cover. The nonbinary
normalization theorem applies exactly when $n\ge3$,
every $m_i\ge2$, and at least one $m_i\ge3$, over
every field. Together with the binary invariant theorem
this proves the asserted actual-normalization bounds
in every active format.

For clarity, the integral normalization assertion in
the nonbinary case follows from the integral
finiteness and the same elementary normality descent.
The complete standard-monomial algebra $B_{\mathbb Z}$
has domain fibres $B_{\mathbb F_p}$ and normal generic
fibre $B_{\mathbb Q}$. If $x$ is integral over
$B_{\mathbb Z}$ in its fraction field, generic
normality writes $x=b/m$ with $b\in B_{\mathbb Z}$
and positive integer $m$ minimal. If a prime $p$
divides $m$, a monic equation gives $b^s\in pB$.
The domain fibre forces $b\in pB$, contradicting
minimality. Thus $m=1$ and $B_{\mathbb Z}$ is normal.
Its generic birationality over the actual mixed image
identifies the full fraction fields, while integral
finiteness gives the normalization. This also explains
the stated integral model without asserting a
normalization interpretation over arbitrary rings.

The argument does not depend on a bounded-degree
presentation, a generic matrix specialization, or
saturation of a mixed coefficient image. Its complete
sources are the original balanced Pl\"ucker modules and
all their multiplication maps.

\section{Explicit finite-rank algebra-generator bounds}
\label{c182-sec:v28fc-finite-algebra-counts}

For a graded algebra $C_{\mathbb Z}$ with finite free
graded pieces, write $h_d=\operatorname{rank}(C_{\mathbb Z})_d$.
Assume that its specified coefficient-change model is
$C_A=C_{\mathbb Z}\otimes A$. Commutativity gives the
complete degree-$d$ product source
\begin{equation}\label{c182-eq:v28fc-entire-commutative-source}
 \left(\bigoplus_{1\le e<d-e}
       (C_{\mathbb Z})_e\otimes(C_{\mathbb Z})_{d-e}\right)
 \ \oplus\
 \begin{cases}
  \operatorname{Sym}^2(C_{\mathbb Z})_{d/2},&2\mid d,\\
  0,&2\nmid d.
 \end{cases}
\end{equation}
Its image contains every decomposable degree-$d$ element,
since the two orders of a product agree. No symmetrizing
average or division by two is used.
Consequently the entire degree-$d$ algebra-indecomposable
quotient has a split free summand over every ring of rank
at least
\begin{equation}\label{c182-eq:v28fc-general-finite-bound}
 \max\left\{0,\
 h_d-\sum_{1\le e<d-e}h_eh_{d-e}
       -\boldsymbol{1}_{2\mid d}
                 \binom{h_{d/2}+1}{2}
       \right\}.
\end{equation}
Indeed the rational rank is bounded below by target rank
minus the rank of the entire source, and the free part of
the integral cokernel splits. Right exact base change of
this complete multiplication map proves the assertion
over arbitrary rings.

\begin{theorem}\label{entry120}\label{orig182-119}\label{c182-thm:v28fc-explicit-all-format-counts}
Over every field, including characteristics two and three,
the actual normalization of the original rank-ten
mixed-minor algebra in \emph{every} active format
$m_i\ge2$ requires at least
\[
                         285\,078\,528
\]
additional homogeneous cubic algebra generators over
the actual mixed image. In binary format this is the
displayed lower bound; in every nonbinary active format
the stronger lower bound is
\[
                         871\,141\,376.
\]

In rank twelve, every active format requires at least
\[
                         385\,877\,853\,491\,950
\]
additional homogeneous quartic algebra generators.
In binary format the stronger lower bound is
\[
                         446\,934\,814\,846\,000.
\]
The same free-quotient and generator-count assertions
hold over every nonzero coefficient ring for the
specified integral normalization models. Over
$\mathbb Z$ these models are actual normalizations.
\end{theorem}

\begin{proof}
The complete balanced and invariant Hilbert values are
\[
\begin{array}{c|r|r|r|r}
 &h_1&h_2&h_3&h_4\\ \hline
B_{10,2}&1024&1\,859\,628&2\,775\,400\,448&\\
N_{10,2}&1024&1\,106\,172&1\,417\,798\,656&\\
B_{12,2}&4096&51\,373\,180&573\,382\,328\,320&
                  4\,054\,053\,707\,633\,460\\
N_{12,2}&4096&28\,286\,740&288\,212\,623\,360&
                  2\,027\,523\,564\,185\,730 .
\end{array}
\]
They follow from the exact entire Hilbert formula.
The accompanying standard-library verifier independently
counts the full original standard-tableau source of
shape $(d^n)$, summing every allocation of owner degree
$d$ between its two original labelled columns. It
agrees with the independently constructed full Weyl
character coefficients. The invariant ranks are
$(b_{n,d}+s_{n,d})/2$, where the complete spinor
dimension is the exact product.

For cubics the full source has rank $h_1h_2$.
Its ranks for $N_{10,2}$ and $B_{10,2}$ are respectively
$1\,132\,720\,128$ and $1\,904\,259\,072$.
Subtracting from the complete targets gives
$285\,078\,528$ and $871\,141\,376$.

For quartics the complete source has rank
$h_1h_3+\binom{h_2+1}{2}$.
For $N_{12,2}$ it equals
$1\,580\,588\,749\,339\,730$, while for $B_{12,2}$
it equals $3\,668\,175\,854\,141\,510$.
The resulting lower bounds are respectively
$446\,934\,814\,846\,000$ and
$385\,877\,853\,491\,950$.
Equation~\eqref{c182-eq:v28fc-general-finite-bound} proves
these bounds as split free quotients over every ring.

The binary invariant algebra is the actual binary
normalization. In every nonbinary active format the
balanced algebra is the actual normalization, and
retaining two original columns per owner gives the
balanced binary algebra as a literal algebra retract.
The retraction preserves the actual mixed image and
the entire decomposable product ideal. Thus the
balanced binary lower bounds hold in every such wider
format. Taking the lesser of the binary-invariant and
nonbinary-balanced bounds gives the stated uniform
all-format numbers.
\end{proof}

These bounds concern algebra generators: all products
of smaller positive degrees have already been included
in the source. In particular they also bound below
the number of generators of the normalization as a
module over its mixed-minor image.

\section{Square-root algebra-generator degrees in every active format}
\label{c182-sec:v29sg-square-root-algebra-growth}

Use the complete original normalization models and algebra
indecomposable quotients of
Section~\ref{c182-sec:v27ag-binary-algebra-growth}.
In particular $B_{n,2,A}$ denotes the complete balanced
binary cover, $N_{n,2,A}=B_{n,2,A}^{\tau}$ the actual
binary normalization model, and wider nonbinary
normalization models are their full balanced covers.
The degree and count below are for \emph{algebra}
generation over the actual mixed-minor image.

Put
\begin{equation}\label{c182-eq:v29sg-explicit-leading-constants}
 C_0=1+2\log\pi+\frac12\log2,\qquad
 c_0=\sqrt{\frac{\log2}{C_0}},\qquad
 \kappa_0=c_0\log4.
\end{equation}

\begin{theorem}\label{entry121}\label{orig182-120}\label{c182-thm:v29sg-square-root-degree-and-count}
Uniformly in every active width tuple $m_i\ge2$ and
every nonzero commutative coefficient ring,
\begin{align}
 d_{\mathrm{alg}}(n,(m_i),A)
      &\ge(c_0-o(1))\sqrt n,
       \label{c182-eq:v29sg-square-root-degree}\\
 \log g_{\mathrm{alg}}(n,(m_i),A)
      &\ge(\kappa_0-o(1))n^{3/2}.
       \label{c182-eq:v29sg-three-halves-count}
\end{align}
Over $\mathbb Z$ and every field these are bounds for
the actual normalization of the original mixed-minor
algebra. Each bound is forced by a split free
summand of the entire integral algebra-indecomposable
quotient. The binary case already supplies the
uniform lower bounds.
\end{theorem}

The proof strengthens the complete character estimate
used previously. It gives both a global concentration
bound and an exact Gaussian integral bound. No
unproved integral identification of representation
lattices is required.

\subsection*{A global bound for the original character}

Recall
\[
 c_d=\binom{2d}{d},\qquad
 \chi_d(U)=\sum_{a=0}^{d}
              |\operatorname{tr}(\bigwedge^a U)|^2,
 \qquad
 b_{n,d}=\int_{U(d)}\chi_d(U)^n\,dU .
\]
The last identity counts the entire original balanced
source, as proved by the owner-weight dual Cauchy map.

\begin{lemma}\label{entry122}\label{orig182-121}\label{c182-lem:v29sg-global-character-bound}
For every $d\ge2$ and every $U\in U(d)$,
\begin{equation}\label{c182-eq:v29sg-trace-character-bound}
 \frac{\chi_d(U)}{c_d}
       \le
 \exp\left(-\frac{d^2-|\operatorname{tr}U|^2}{8(d-1)}\right).
\end{equation}
If $\Delta_{ij}\in[-\pi,\pi]$ is the shortest signed
angular difference between its $i$th and $j$th
eigenvalues, then also
\begin{equation}\label{c182-eq:v29sg-angular-character-bound}
 \frac{\chi_d(U)}{c_d}
       \le
 \exp\left(-\frac1{2\pi^2(d-1)}
                         \sum_{i<j}\Delta_{ij}^2\right).
\end{equation}
\end{lemma}

\begin{proof}
Let the eigenvalues be $e^{i\theta_j}$.
Parseval's formula for
$\prod_j(1+ze^{i\theta_j})$ gives
\[
 \chi_d(U)=4^d\int_{-\pi}^{\pi}
                  \prod_{j=1}^{d}
                    \cos^2((t+\theta_j)/2)\,
                           \frac{dt}{2\pi}.
\]
Write
$I_d=\int\cos^{2d}(t/2)\,dt/(2\pi)=c_d/4^d$
and introduce the probability densities
\[
 p_j(t)=\frac{|\cos((t+\theta_j)/2)|^{2d}}{I_d}.
\]
Then
$\chi_d(U)/c_d=\int\prod_jp_j^{1/d}\,dt/(2\pi)$.
If $q=\binom d2$, the exact identity
\[
 \prod_jp_j^{1/d}
       =\prod_{i<j}(\sqrt{p_i p_j})^{1/q}
\]
and generalized Holder give
\begin{equation}\label{c182-eq:v29sg-pairwise-Holder}
 \frac{\chi_d(U)}{c_d}
      \le\prod_{i<j}
           \left(\int\sqrt{p_i p_j}\,
                          \frac{dt}{2\pi}\right)^{1/q}.
\end{equation}

Fix a shortest difference $\Delta\in[-\pi,\pi]$
and put $c=\cos(\Delta/2)\ge0$. The corresponding
integral on the right is
\[
 A_d(\Delta)=
 \frac{\int|c+\cos t|^d\,dt/(2\pi)}
      {\int(1+\cos t)^d\,dt/(2\pi)}.
\]
For $x\in[-1,1]$, set
$a=(1+c)/2$ and $b=(1-c)/2$.
If $c+x\ge0$, then $c+x\le a(1+x)$.
If $c+x<0$, then $-c-x\le b(1-x)$.
In either case
\[
 |c+x|^d\le a^d(1+x)^d+b^d(1-x)^d .
\]
The integrals of the two powers in the numerator are
equal. Since $d\ge2$, monotonicity of the finite
$\ell^p$ norms gives
\[
 \begin{split}
 A_d(\Delta)
 &\le a^d+b^d
 \le(a^2+b^2)^{d/2}\\
 &=\left(1-\frac12\sin^2(\Delta/2)\right)^{d/2}
 \le\exp\left(-\frac d4\sin^2(\Delta/2)\right).
 \end{split}
\]
Substitute in \eqref{c182-eq:v29sg-pairwise-Holder}.
The elementary identity
\[
 \sum_{i<j}\sin^2((\theta_i-\theta_j)/2)
                  =\frac{d^2-|\sum_j e^{i\theta_j}|^2}{4}
\]
proves \eqref{c182-eq:v29sg-trace-character-bound}.
Finally
$|\sin(\Delta/2)|\ge|\Delta|/\pi$
on $[-\pi,\pi]$ proves
\eqref{c182-eq:v29sg-angular-character-bound}.
\end{proof}

\subsection*{An exact Gaussian upper bound}

Define
\[
 \beta_d=\frac{d^2-1}{2},\qquad
 G_d=\prod_{j=1}^{d-1}j!,\qquad
 S_d=\sum_{r=0}^{\lfloor(d-1)/2\rfloor}
                          \frac{\binom{2r}{r}}{4^r}.
\]

\begin{lemma}\label{entry123}\label{orig182-122}\label{c182-lem:v29sg-Gaussian-character-upper}
For every $n\ge1$ and $d\ge2$,
\begin{equation}\label{c182-eq:v29sg-exact-Gaussian-upper}
 b_{n,d}\le
 c_d^n
 \frac{S_d G_d}
      {2^{(d-1)(d+2)/2}\pi^{(d-1)/2}}
                \left(\frac{4\pi^2}{n}\right)^{\beta_d}.
\end{equation}
In particular the simpler bound
\begin{equation}\label{c182-eq:v29sg-coarse-Gaussian-upper}
 b_{n,d}\le
 c_d^n\exp(3d^2)\left(\frac dn\right)^{(d^2-1)/2}
\end{equation}
holds uniformly.
\end{lemma}

\begin{proof}
For each eigenangle let
$V_k=\sum_i\Delta_{ik}^2$.
Their average is
$d^{-1}\sum_kV_k=2d^{-1}\sum_{i<j}\Delta_{ij}^2$.
Thus \eqref{c182-eq:v29sg-angular-character-bound} gives
\[
 \frac{\chi_d(U)^n}{c_d^n}
  \le\exp\left(-\frac{n}{4\pi^2}\min_kV_k\right)
  \le\sum_{k=1}^{d}
               \exp\left(-\frac{n}{4\pi^2}V_k\right).
\]
Apply the complete Weyl integration formula to this
upper bound. For the $k$th summand rotate the $k$th
eigenangle to zero, and write the remaining shortest
differences as $x_1,\ldots,x_m\in[-\pi,\pi]$,
where $m=d-1$. This is a measure-preserving change
on the angular torus. Every chord is at most its
ordinary real-coordinate difference, including
differences across the chosen branch cut. Therefore
\begin{equation}\label{c182-eq:v29sg-anchored-Gaussian-integral}
 \frac{b_{n,d}}{c_d^n}
 \le
 \frac1{m!(2\pi)^m}
 \int_{\mathbb R^m}
       e^{-a\sum_i x_i^2}
       \prod_i x_i^2
       \prod_{i<j}(x_i-x_j)^2\,dx,
                 \qquad a=\frac{n}{4\pi^2}.
\end{equation}
Here the sum over $d$ anchors cancels the factor
$d$ in $d!$, and integration over the common phase
cancels one factor $2\pi$.
The integrand has nonnegative values, so enlarging
the real domain is legitimate.

We evaluate the Gaussian factor explicitly.
Let $p_j(x)=2^{-j}H_j(x)$ be the monic Hermite
polynomial for the weight $e^{-x^2}$. Its norm and
constant term are
\[
 h_j=\int p_j(x)^2e^{-x^2}\,dx
       =\sqrt\pi\,2^{-j}j!,\qquad
 p_{2r}(0)=(-1)^r\frac{(2r)!}{4^r r!},
 \qquad p_{2r+1}(0)=0.
\]
These formulas follow directly from Rodrigues'
formula and integration by parts.
Expanding the squared Vandermonde determinant and
integrating shows
\[
 \int e^{-\sum_i x_i^2}\prod_i x_i^2
                     \prod_{i<j}(x_i-x_j)^2\,dx
   =m!\det\bigl[\mu_{i+j+2}\bigr]_{0\le i,j<m},
\]
where $\mu_k=\int x^k e^{-x^2}\,dx$.
The determinant is the $(0,0)$ cofactor of the
full moment Gram matrix
$[\mu_{i+j}]_{0\le i,j\le m}$.
Changing to the monic orthogonal basis therefore gives
\[
 \det[\mu_{i+j+2}]
   =\left(\prod_{j=0}^{m}h_j\right)
                       \sum_{j=0}^{m}\frac{p_j(0)^2}{h_j}.
\]
This last identity also follows from the inverse
Gram matrix: its $(0,0)$ entry is the displayed
sum of squared constant terms.
Substituting the Hermite formulas yields
\[
 \int e^{-\sum_i x_i^2}\prod_i x_i^2
                     \prod_{i<j}(x_i-x_j)^2\,dx
   =m!\,\pi^{m/2}\,
          2^{-m(m+1)/2}G_d S_d.
\]
Rescaling $x_i\mapsto x_i/\sqrt a$ multiplies
this by $a^{-(d^2-1)/2}$. Substitution in
\eqref{c182-eq:v29sg-anchored-Gaussian-integral}
proves \eqref{c182-eq:v29sg-exact-Gaussian-upper}.

Finally $S_d\le d$ and
$G_d\le d^{d(d-1)/2}\le d^{\beta_d}$.
Dropping the negative powers of two and $\pi$
in \eqref{c182-eq:v29sg-exact-Gaussian-upper},
the additional logarithmic factor is at most
$\log d+\beta_d\log(4\pi^2)<3d^2$.
This proves the coarse bound.
\end{proof}

\subsection*{Control of every decomposable degree split}

\begin{lemma}\label{entry124}\label{orig182-123}\label{c182-lem:v29sg-binomial-split-gap}
For $1\le e\le d/2$ and $f=d-e$,
\begin{equation}\label{c182-eq:v29sg-two-split-gaps}
 \log\frac{c_d}{c_ec_f}
       \ge\log(2-1/d),
 \qquad
 \log\frac{c_d}{c_ec_f}
       \ge\frac12\log(e+1).
\end{equation}
\end{lemma}

\begin{proof}
The first inequality is the endpoint maximum from
the increasing ratios $c_{j+1}/c_j=4-2/(j+1)$.
For the second put $\rho_j=c_j/4^j$.
The sequence $\sqrt j\,\rho_j$ increases, because
the square of its successive ratio is
$1+1/(4j(j+1))$.
Also
$\rho_j\le(3j+1)^{-1/2}$ for $j\ge1$.
The latter holds at $j=1$; induction follows from
\[
 (2j+1)^2(3j+4)\le(2j+2)^2(3j+1),
\]
whose right side minus left side is $j$.
Since $f\ge d/2$,
\[
 \frac{c_ec_f}{c_d}
   =\rho_e\frac{\rho_f}{\rho_d}
   \le\rho_e\sqrt{\frac df}
   \le\sqrt{\frac2{3e+1}}
   \le\frac1{\sqrt{e+1}}.
\]
This proves the second bound.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{c182-thm:v29sg-square-root-degree-and-count}]
We retain the exact lower bound from the complete
Weyl boxes:
\[
 L^*_{n,d}
   =\frac{c_d^n e^{-d^2/4}G_d^2}
          {4^d\pi^{d^2}(dn)^{d^2/2}}
       \le b_{n,d}.
\]
Let $U^*_{n,d}$ be the right side of
\eqref{c182-eq:v29sg-exact-Gaussian-upper}, and put
$U^*_{n,1}=2^n=b_{n,1}$.
The entire degree-$d$ decomposable source of either
$B$ or $N$ has rank at most
\[
                       \sum_{e=1}^{d-1}
                              U^*_{n,e}U^*_{n,d-e}.
\]
The target ranks are at least $L^*_{n,d}$ for
$B$, and $L^*_{n,d}/2$ for $N$.

The elementary factorial-sum estimate is
\[
 \log G_j
       =\frac{j^2}{2}\log j-\frac34j^2
                              +O(j\log(j+1)).
\]
It follows by comparing
$\sum_{k<j}(j-k)\log k$ with its integral;
the same estimate follows by summing the elementary
Stirling formula. The implied constant is absolute.
Since $1\le S_j\le j$, the exact upper and lower
bounds consequently have logarithms
\begin{align*}
 \log L^*_{n,d}
   &=n\log c_d-\frac{d^2}{2}\log(n/d)
       -C_Ld^2+O(d\log(d+1)),\\
 \log U^*_{n,j}
   &\le n\log c_j-\frac{j^2-1}{2}\log(n/j)
       +C_Uj^2+O(j\log(j+1)),
\end{align*}
where
\[
 C_L=\frac74+\log\pi,\qquad
 C_U=\log(\pi\sqrt2)-\frac34>0,\qquad
 C_L+C_U=C_0.
\]
The upper estimate holds also at $j=1$ by enlarging
the absolute error constant, without dependence on $n$.

Fix $0<c<c_0$ and let $d=\lfloor c\sqrt n\rfloor$.
For large $n$ one has $d\ge2$ and $n\ge d^2$.
Let $e\le d/2$ and $f=d-e$, and write
$\alpha_{d,e}=\log(c_d/(c_ec_f))$.
Subtracting the preceding estimates and using
$e^2+f^2=d^2-2ef$ gives, uniformly in every split,
\begin{equation}\label{c182-eq:v29sg-uniform-split-ratio}
 \log\frac{U^*_{n,e}U^*_{n,f}}{L^*_{n,d}}
 \le
 -n\alpha_{d,e}
 +C_0d^2+ef\log(n/d)+\log n
 +O(d\log(d+1)).
\end{equation}
The remaining terms
$\tfrac12e^2\log(e/d)+\tfrac12f^2\log(f/d)$
as well as $-\tfrac12\log(ef)$ and $-2C_Uef$
are nonpositive and have been dropped.

If $e\le d/(\log n)^2$, the term
$ef\log(n/d)$ is $o(n)$ uniformly.
The first bound in
\eqref{c182-eq:v29sg-two-split-gaps} therefore makes
\eqref{c182-eq:v29sg-uniform-split-ratio} at most
\[
                 -(\log2-C_0c^2)n+o(n).
\]
Its coefficient is strictly negative.
If $e>d/(\log n)^2$, the second bound gives
$\alpha_{d,e}\ge\frac14\log n-O(\log\log n)$.
Also $ef\le d^2/4$ and
$\log(n/d)=\frac12\log n+O(1)$.
The right side of
\eqref{c182-eq:v29sg-uniform-split-ratio} is then at most
\[
             -\left(\frac14-\frac{c^2}{8}\right)
                           n\log n+O(n\log\log n).
\]
This is negative with order $n\log n$, because
$c^2<c_0^2<2$.
Summing over the at most $d-1$ splits shows
\begin{equation}\label{c182-eq:v29sg-all-products-negligible}
 \sum_{e=1}^{d-1}U^*_{n,e}U^*_{n,d-e}
                            =o(L^*_{n,d}).
\end{equation}

Thus the entire rational indecomposable quotient
has dimension at least $L^*_{n,d}/4$ for all
sufficiently large $n$, for both $N$ and $B$.
The complete integral multiplication source has
right-exact arbitrary base change, so its free
cokernel part yields the same rank of split free
summands over every ring.
In particular degree $d$ is necessary.
Moreover
\[
 \log(L^*_{n,d}/4)
          =(c\log4+o(1))n^{3/2},
\]
since $\log c_d=d\log4+O(\log(d+1))$ and
the other terms have order at most $n\log n$.
Letting $c$ increase to $c_0$ proves both claims
in binary format.

For wider formats, use the lower bound for the
balanced binary algebra and its literal original-column
algebra retraction from every wider balanced cover.
The exact nonbinary-normalization theorem and the
integral normality argument already retained in
Section~\ref{c182-sec:v27ag-binary-algebra-growth} give
the stated all-format interpretation.
\end{proof}

The global character estimate and its exact Gaussian
moment determinant retain independent uses: they bound
the full original Hilbert function for every $n,d$,
including simultaneous growth of rank and degree.
All asymptotic statements here use those explicit
finite bounds, so their constants and their
uniformity do not depend on an unspecified
fixed-degree limit.

\section{Linear algebra-generator degrees from the Amitsur--Levitzki identity}
\label{c182-sec:v30al-linear-algebra-degree}

Let $R_{n,(m_i),A}$ be the actual original mixed-minor algebra over a
commutative ring $A$. All owners have width at least two. Write
$B_{n,(m_i),A}$ for the complete balanced Pl\"ucker algebra. In the binary
format put $N_{n,A}=B_{n,(2,\ldots,2),A}^{\tau}$, where $\tau$ is the
actual symplectic-complement involution. The normalization model $C_A$
means $N_{n,A}$ in the binary format and $B_{n,(m_i),A}$ otherwise.
The complete normalization theorem identifies these models
with the actual normalization over every field and over $\mathbb Z$.
Their degree-one piece is the actual mixed-minor space $R_1$.

For a connected graded algebra $C$, define its complete algebra
indecomposable quotient in degree $d\ge2$ by
\begin{equation}\label{c182-eq:v30al-complete-indecomposable-source}
 \mathcal G_d(C)=C_d\Big/
          \sum_{e=1}^{d-1}\operatorname{im}
                  (C_e\otimes_A C_{d-e}\longrightarrow C_d).
\end{equation}
Since $C_1=R_1$ and $R$ is generated in degree one, this quotient detects
homogeneous algebra generation over $R$. As before,
$d_{\mathrm{alg}}(C/R)$ is the least $D$ for which homogeneous elements
of degrees at most $D$ generate $C$ as an $R$-algebra.

\begin{theorem}\label{entry125}\label{orig182-124}\label{c182-thm:v30al-linear-normalization-degree}
For every nonzero commutative ring $A$ and every active format of rank
$n\ge4$,
\begin{equation}\label{c182-eq:v30al-all-format-linear-degree}
                 d_{\mathrm{alg}}(C_A/R_A)\ge\lfloor n/2\rfloor.
\end{equation}
In a nonbinary format, for every $n\ge3$ the stronger bound is
\begin{equation}\label{c182-eq:v30al-nonbinary-linear-degree}
                 d_{\mathrm{alg}}(B_A/R_A)\ge\lceil n/2\rceil.
\end{equation}
In the binary format the degree of an explicit primitive obstruction is
\begin{equation}\label{c182-eq:v30al-binary-residue-degree}
 d_n=\begin{cases}
 n/2,&n\text{ even},\\
 (n+1)/2,&n\equiv1\pmod4,\\
 (n-1)/2,&n\equiv3\pmod4,
 \end{cases}\qquad n\ge4.
\end{equation}
In each stated degree the complete quotient
\eqref{c182-eq:v30al-complete-indecomposable-source} contains a split copy of
$A$. Its generator and retraction are obtained from explicit original
maximal minors and integer coefficient functionals. The assertions
therefore include characteristic two without an averaging denominator.
\end{theorem}

The source of the functional is the classical Amitsur--Levitzki identity.
The proof below gives its complete pullback to the original tensor
coordinates and proves annihilation of the entire decomposable source.

\subsection*{Complete original minors on a determinant chart}

Initially all widths are two. Retain every entry of the original
$n\times 2n$ matrix $(U,V)$, where
$U=(u_1,\ldots,u_n)$ and $V=(v_1,\ldots,v_n)$. Put
$\delta=\det U$ and $C=U^{-1}V$ on the original $\delta$ chart.
For equal-sized subsets $I,J\subseteq[n]$, of size $r$, put
\begin{align}
 \epsilon_I&=\operatorname{sgn}(I^c,I)
       =(-1)^{rn-\sum_{i\in I}i-r(r-1)/2},
       \label{c182-eq:v30al-original-minor-sign}\\
 p_{I,J}(U,V)&=\epsilon_I\det(U_{I^c},V_J)
       =\delta\det C_{I,J}.
       \label{c182-eq:v30al-original-chart-minor}
\end{align}
Each displayed subset is in increasing order. The empty minor is one,
so $p_{\varnothing,\varnothing}=\delta$. Formula
\eqref{c182-eq:v30al-original-chart-minor} follows by replacing $V$ by $UC$
and expanding along the displayed identity columns. In particular
$p_{I,I}$ is the original mixed bracket with columns in owner order.
The actual involution satisfies
\begin{equation}\label{c182-eq:v30al-chart-transpose}
            \tau(\delta)=\delta,\qquad
            \tau(p_{I,J})=p_{J,I}.
\end{equation}
Indeed symplectic complement sends the row graph $(I_n,C)$ to the row
graph $(I_n,C^{\mathsf T})$; both sides in
\eqref{c182-eq:v30al-chart-transpose} are integral original polynomials, so
their equality on this chart is the full original equality.

In balanced degree $e$, consider the original column weight
\begin{equation}\label{c182-eq:v30al-rare-column-weight}
                  \omega_e=(u_i^{e-1}v_i)_{i=1}^n.
\end{equation}
Every original bracket product of this weight is, up to its ordering
sign, a product
\begin{equation}\label{c182-eq:v30al-entire-bracket-source}
               \prod_{a=1}^{e}p_{I_a,J_a},
\end{equation}
where $(I_1,\ldots,I_e)$ and $(J_1,\ldots,J_e)$ are ordered partitions
of $[n]$ into possibly empty blocks, with $|I_a|=|J_a|$ for every $a$.
To see completeness, each $v_i$ occurs in exactly one bracket, and
each $u_i$ is omitted from exactly one bracket. The omitted-$u$ and
present-$v$ sets are precisely the two partitions. Conversely every
such pair of partitions gives an original bracket product of the
specified weight. This spanning statement uses the entire bracket
source and holds integrally before any choice of a standard basis.

For $\pi\in S_n$, write
$m_\pi(C)=\prod_{i=1}^n C_{i,\pi(i)}$.
If $\eta_I$ and $\eta_J$ are the signs of the concatenated increasing
blocks of the two ordered partitions, the chart polynomial of
\eqref{c182-eq:v30al-entire-bracket-source} satisfies
\begin{equation}\label{c182-eq:v30al-exact-permutation-coefficient}
 [m_\pi]\prod_a\det C_{I_a,J_a}
   =\begin{cases}
     \eta_I\eta_J\operatorname{sgn}(\pi),
                 &\pi(I_a)=J_a\text{ for all }a,\\
     0,&\text{otherwise}.
    \end{cases}
\end{equation}
This is the determinant expansion with both ordered block
permutations displayed. Thus, on $n$-cycles, these coefficients are a
fixed sign times complete matrix coefficients of the permutation
action on $(\mathbb Z^e)^{\otimes n}$. The ordered partitions correspond
to all words in $e$ colours, including words with unused colours.

\subsection*{An integral Hamiltonian-cycle functional}

Let $\rho_e$ denote place permutation,
\[
 \rho_e(\pi)(w_1\otimes\cdots\otimes w_n)
      =w_{\pi^{-1}(1)}\otimes\cdots\otimes w_{\pi^{-1}(n)}.
\]
For an integer linear combination $z=\sum_\pi z_\pi\pi$ supported on
$n$-cycles, define the coefficient functional
\begin{equation}\label{c182-eq:v30al-cycle-coefficient-functional}
       \ell_z(f)=\sum_\pi z_\pi[m_\pi]f(I_n,C).
\end{equation}
All coefficients in this definition are ordinary coefficients in the
full matrix $C$, and every input is an original polynomial.

\begin{lemma}\label{entry126}\label{orig182-125}\label{c182-lem:v30al-permutation-kernel-pullback}
If $\rho_e(z)=0$, then $\ell_z$ vanishes on the entire original balanced
degree-$e$ component of weight $\omega_e$.
\end{lemma}

\begin{proof}
All $n$-cycles have sign $(-1)^{n-1}$. Consequently
\eqref{c182-eq:v30al-exact-permutation-coefficient} identifies the functional
on each spanning product with
$(-1)^{n-1}\eta_I\eta_J$ times a matrix coefficient of $\rho_e(z)$.
Every complete original source product is covered by
\eqref{c182-eq:v30al-entire-bracket-source}.
\end{proof}

For clarity, the needed classical matrix identity can be proved over
the integers as follows. For generic $q\times q$ matrices $X_i$ and
exterior variables $t_i$ over $\mathbb Q$, set $X=\sum_i t_iX_i$.
The entries of $X$ are odd, so the entries of $X^2$ lie in a commutative
even algebra. Moving one odd entry cyclically past $2j-1$ odd entries
shows $\operatorname{tr}(X^{2j})=0$. Newton identities imply that the
characteristic polynomial of $X^2$ is $T^q$, and Cayley--Hamilton gives
$X^{2q}=0$. Taking the coefficient of $t_1\cdots t_{2q}$ proves
\begin{equation}\label{c182-eq:v30al-classical-AL}
 S_{2q}(X_1,\ldots,X_{2q})
       =\sum_{\sigma\in S_{2q}}\operatorname{sgn}(\sigma)
                       X_{\sigma(1)}\cdots X_{\sigma(2q)}=0.
\end{equation}
Every coefficient of this generic identity is an integer, so its
vanishing over $\mathbb Q$ proves the identity over $\mathbb Z$ and
every commutative ring. Upper-left embedding also proves it for
$e\times e$ matrices whenever $e\le q$. This is the usual exterior
algebra proof of Amitsur--Levitzki; see Procesi,
\emph{On the theorem of Amitsur--Levitzki}, arXiv:1308.2421, pp.~1--3,
and Amitsur--Levitzki, \emph{Minimal identities for algebras},
Proc. Amer. Math. Soc. 1 (1950), 449--463.

When $n=2q+1$, define
\begin{equation}\label{c182-eq:v30al-odd-cycle-element}
 z_q=\sum_{\sigma\in S_{2q}}\operatorname{sgn}(\sigma)
          (\sigma(1)\ \cdots\ \sigma(2q)\ n).
\end{equation}
When $n=2q+2$, define
\begin{align}
 w_q&=\sum_{\sigma\in S_{2q}}\operatorname{sgn}(\sigma)
          (\sigma(1)\ \cdots\ \sigma(2q)\ n-1\ n),
             \label{c182-eq:v30al-even-cycle-element}\\
 w_q^+&=w_q+w_q^{\iota},
       \qquad \left(\sum a_\pi\pi\right)^\iota
                   =\sum a_\pi\pi^{-1}.
             \label{c182-eq:v30al-even-symmetric-element}
\end{align}

\begin{lemma}\label{entry127}\label{orig182-126}\label{c182-lem:v30al-complete-AL-cycle-kernels}
For every $e\le q$, all applicable elements $z_q,w_q,w_q^+$ lie in
$\ker\rho_e$. Moreover
\begin{equation}\label{c182-eq:v30al-exact-reversal-sign}
                    z_q^\iota=(-1)^qz_q.
\end{equation}
The supports of $w_q$ and $w_q^\iota$ are disjoint, and $w_q^+$ has
coefficients $\pm1$ on its support.
\end{lemma}

\begin{proof}
For arbitrary $e\times e$ matrices $M_i$ the exact trace formula is
\[
 \operatorname{tr}((M_1\otimes\cdots\otimes M_n)\rho_e(\pi^{-1}))
    =\prod_{(i_1\cdots i_s)\text{ cycle of }\pi}
                       \operatorname{tr}(M_{i_1}\cdots M_{i_s}).
\]
Thus the pairings with $\rho_e(z_q^\iota)$ and
$\rho_e(w_q^\iota)$ are respectively
$\operatorname{tr}(S_{2q}(M_1,\ldots,M_{2q})M_n)$ and
$\operatorname{tr}(S_{2q}(M_1,\ldots,M_{2q})M_{n-1}M_n)$.
They vanish by \eqref{c182-eq:v30al-classical-AL}. Matrix-unit tensor
products form an integral basis of the full endomorphism algebra,
whose trace pairing is unimodular. Hence these entire integer
permutation operators vanish. Transposition sends $\rho_e(\pi)$ to
$\rho_e(\pi^{-1})$, proving every claimed kernel statement.

To invert a cycle in \eqref{c182-eq:v30al-odd-cycle-element}, keep its last
label $n$ last and reverse the first $2q$ labels. The reversal sign is
$(-1)^{q(2q-1)}=(-1)^q$, proving
\eqref{c182-eq:v30al-exact-reversal-sign}. Every cycle supporting $w_q$
contains the directed adjacency $n-1\longrightarrow n$. Every cycle
supporting $w_q^\iota$ contains $n\longrightarrow n-1$. A Hamiltonian
cycle of length at least four cannot contain both directed edges,
since they would form a separate two-cycle. The supports are therefore
disjoint. There is no fixed owner in either permutation construction.
\end{proof}

\subsection*{Annihilation of every proper product}

\begin{lemma}\label{entry128}\label{orig182-127}\label{c182-lem:v30al-full-decomposable-annihilation}
Let $D=q+1$, and let $z$ be any element in the preceding lemma with
rank $n$. In total weight $\omega_D$, the functional $\ell_z$ annihilates
the entire image
\[
       \sum_{e=1}^{D-1} B_eB_{D-e}\subseteq B_D.
\]
The same assertion holds for products in the actual invariant algebra.
\end{lemma}

\begin{proof}
Column multigrading reduces the source to homogeneous factors.
In a product of total weight $\omega_D$, each $v_i$ belongs to exactly
one factor. Let $S$ be the rare-column set of the first factor.
Its degree-$e$ original column weight has $v_i$ once for $i\in S$,
$u_i$ with multiplicity $e-1$ for $i\in S$, and $u_i$ with multiplicity
$e$ for $i\notin S$. The full bracket argument above, restricted to
$S$, shows that its chart polynomial is a linear combination of
permutation monomials on $S$. The second factor gives permutation
monomials on $S^c$. If both sets are nonempty, every product monomial
preserves the proper subset $S$, so no Hamiltonian-cycle coefficient
occurs. If $S$ is empty, the first factor is a scalar multiple of
$\delta^e$; the second contains every rare column and has degree
$D-e\le q$. Lemma~\ref{c182-lem:v30al-permutation-kernel-pullback} annihilates
its entire source. The case $S^c=\varnothing$ is identical. This covers
every pair of positive degrees and every original column weight in
the complete multiplication source. Since $N\subseteq B$, it also
covers every invariant source product.
\end{proof}

\subsection*{A primitive target in degree \texorpdfstring{$q+1$}{q+1}}

Use $q+1$ colours and the following labelled directed matrix units:
\begin{equation}\label{c182-eq:v30al-unit-Euler-witness}
 M_{2r-1}=E_{r,r},\qquad M_{2r}=E_{r,r+1}
        \quad(1\le r\le q),\qquad M_n=E_{q+1,1}.
\end{equation}
In the even case add $M_{n-1}=E_{q+1,q+1}$. The added loop is a loop
in this colour graph; its owner label is a separate vertex of the
Hamiltonian permutation in \eqref{c182-eq:v30al-even-cycle-element}.
For each colour $a$, let $I_a$ be the owner labels of edges whose
head is $a$, and $J_a$ the labels whose tail is $a$. Incoming and
outgoing counts agree, so $|I_a|=|J_a|$. Put
\begin{equation}\label{c182-eq:v30al-original-primitive-bracket-product}
 F_0=\prod_{a=1}^{q+1}p_{I_a,J_a},\qquad
 \gamma=(-1)^{n-1}\eta_I\eta_J,\qquad F=\gamma F_0.
\end{equation}
These are complete original maximal-minor products of balanced
degree $D=q+1$ and column weight $\omega_D$.

\begin{lemma}\label{entry129}\label{orig182-128}\label{c182-lem:v30al-primitive-unit-evaluation}
For odd $n=2q+1$, $\ell_{z_q}(F)=1$.
For even $n=2q+2$,
$\ell_{w_q}(F)=\ell_{w_q^+}(F)=1$ and
$\ell_{w_q^\iota}(F)=0$.
\end{lemma}

\begin{proof}
A contributing Hamiltonian permutation in
\eqref{c182-eq:v30al-exact-permutation-coefficient} is exactly an Euler
cycle through every labelled edge in the colour graph
\eqref{c182-eq:v30al-unit-Euler-witness}. There is one such cyclic order:
\[
                1,2,3,4,\ldots,2q,n
 \quad\text{or}\quad
                1,2,3,4,\ldots,2q,n-1,n,
\]
according to parity. Each loop must be traversed before the forward
edge leaving its vertex, since the latter leaves no return until
the closing edge $n$. In the even case the last loop must precede
the closing edge as well. Therefore the only Hamiltonian coefficient
on the support of the functional is the cycle with the displayed
order, whose coefficient in $z_q$ or $w_q$ is $+1$. It belongs to no
inverse-support cycle in the even case. Formula
\eqref{c182-eq:v30al-exact-permutation-coefficient} gives coefficient
$\gamma$ for $F_0$, and multiplication by $\gamma$ makes it $1$.
\end{proof}

This already proves a split copy of $A$ in
$\mathcal G_{q+1}(B_{2q+1,A})$ for every $q\ge1$ and in
$\mathcal G_{q+1}(B_{2q+2,A})$ for every $q\ge1$. All maps and source
identities are integral and $B$ commutes with arbitrary coefficient
change.

\subsection*{The integral invariant functional, including characteristic two}

For odd $n$ with $q$ even take $\zeta=z_q$. For even $n$ take
$\zeta=w_q^+$. In both cases $\zeta^\iota=\zeta$. Every original
invariant polynomial of weight $\omega_D$ has equal coefficients
on $m_\pi$ and $m_{\pi^{-1}}$, by
\eqref{c182-eq:v30al-chart-transpose}. An $n$-cycle has no inverse-fixed
orbit when $n\ge3$. Thus the following is an integer functional
on the complete integral invariant component:
\begin{equation}\label{c182-eq:v30al-integral-half-functional}
 \lambda(f)=
   \sum_{\{\pi,\pi^{-1}\}\subseteq\operatorname{supp}\zeta}
              \zeta_\pi[m_\pi]f(I_n,C),
             \qquad 2\lambda(f)=\ell_\zeta(f).
\end{equation}
Either representative of each unordered pair gives the same summand.
The formula defines an integer coefficient functional before any
change of coefficient ring; no division in $A$ is involved.

Every integral lower-degree invariant product is annihilated by
$\ell_\zeta$ by Lemma~\ref{c182-lem:v30al-full-decomposable-annihilation}.
Its integer value under $\lambda$ is therefore zero. Extend $\lambda$
to the full degree-$D$ component by projection to $\omega_D$.
The unsigned standard-monomial permutation theorem gives
\[
          N_{n,A}=N_{n,\mathbb Z}\otimes_{\mathbb Z}A
\]
with an integral basis compatible with the original column weights.
Consequently every complete product source over $A$ is obtained by
tensoring the corresponding integral multiplication maps. Tensoring
the integer functional proves its annihilation on all of those
sources, even when $2A=0$.

Finally the original invariant target
\begin{equation}\label{c182-eq:v30al-primitive-invariant-target}
                         H=F+\tau(F)
\end{equation}
satisfies
\[
 \lambda(H)=\ell_\zeta(F)=1.
\]
Here $\ell_\zeta(\tau F)=\ell_\zeta(F)$, and the equality is first an
integer equality. Thus the map $1\mapsto[H]$ and the descended
$\lambda$ split a copy of $A$ in the entire invariant indecomposable
quotient over every ring.

\subsection*{All residue classes and all active widths}

The preceding construction proves the binary assertion directly in
even rank and in ranks congruent to one modulo four. If
$n\equiv3\pmod4$ and $n\ge7$, append one inactive binary block. Map each bracket of rank
$n-1$ to the bracket obtained by appending its first column, taken
in this new block. The Pl\"ucker relations hold by contraction with
that column. The specialization sending the appended column to the
last basis vector, the second new column to zero, and the old columns
to the first $n-1$ coordinates is a left inverse. On balanced binary
monomials symplectic complementation preserves the chosen appended
column and restricts to the smaller complement. Thus these maps also
split the fixed rings. A graded
algebra retraction induces a retraction on every quotient
\eqref{c182-eq:v30al-complete-indecomposable-source}, because both maps
preserve every positive-degree multiplication. The rank-$n-1$
primitive target therefore gives degree $(n-1)/2$ in rank $n$.
Its original inactive column occurs in every bracket; the unused
partner is absent. This proves all cases in
\eqref{c182-eq:v30al-binary-residue-degree}.

For the balanced binary cover the unsymmetrized odd construction
works for every $q$, without a reversal restriction. Together with
the even construction it yields a primitive obstruction in degree
$\lceil n/2\rceil$ for every $n\ge3$. Select two original columns
in every owner of a wider active format. Inclusion of those columns
and specialization of every additional column to zero give a full
graded algebra retraction
\[
 B_{n,(2,\ldots,2),A}\longrightarrow B_{n,(m_i),A}
             \longrightarrow B_{n,(2,\ldots,2),A}.
\]
It respects the actual mixed image and every degree of the complete
product source. The same primitive balanced-cover obstruction thus
survives in the wider algebra. The nonbinary normalization
theorem identifies that wider balanced cover with the actual
normalization over every field and over $\mathbb Z$. This proves
\eqref{c182-eq:v30al-nonbinary-linear-degree} and the theorem.

The ranks $4,5,6,7,8$ give binary obstruction degrees $2,3,3,3,4$;
rank seven uses the complete rank-six retraction. For the balanced
cover the corresponding degrees are $2,3,3,4,4$. These finite cases
can be replayed by applying the full integer cycle operator to every
colour word. The uniform proof above supplies the entire source and
primitive target in every rank.

\section{Exponentially many algebra generators in a linear degree}
\label{c182-sec:v31sc-square-exponential-algebra-count}

The primitive original class of
Section~\ref{c182-sec:v30al-linear-algebra-degree} also forces a large
column-group representation in the complete algebra indecomposable
quotient. We use characteristic-zero representations only to bound
its integral free rank; the resulting numerical bound holds over
every coefficient ring.

For $m\ge2$ and $d\ge2$, put
\begin{align}
 s(m,d)&=\binom{m+d-1}{d},
                    \label{c182-eq:v31sc-symmetric-dimension}\\
 h(m,d)&=m\binom{m+d-2}{d-1}-\binom{m+d-1}{d}
       =\frac{(d-1)(m-1)}{m+d-1}\binom{m+d-1}{d},
                    \label{c182-eq:v31sc-hook-dimension}\\
 \mu(m,d)&=\min\{s(m,d),h(m,d)\}.
                    \label{c182-eq:v31sc-owner-dimension-minimum}
\end{align}
The first two numbers are the dimensions of
$\operatorname{Sym}^d(\mathbb Q^m)$ and the ordinary Schur module
$S_{(d-1,1)}(\mathbb Q^m)$.

\begin{theorem}\label{entry130}\label{orig182-129}\label{c182-thm:v31sc-all-ring-column-count}
Let $n\ge3$, let every $m_i\ge2$, and put $d=\lceil n/2\rceil$.
For every commutative ring $A$, the complete balanced-cover algebra
indecomposable quotient
\[
 \mathcal G_d(B_A)
    = (B_A)_d\Big/\sum_{e=1}^{d-1}(B_A)_e(B_A)_{d-e}
\]
contains a split free $A$-module of rank at least
\begin{equation}\label{c182-eq:v31sc-exact-all-width-count}
                       \prod_{i=1}^n\mu(m_i,d).
\end{equation}
Thus, over every nonzero $A$, at least this many additional homogeneous
algebra generators in degree $d$ are required over the actual mixed
image. In every nonbinary active format this is a statement about
the actual normalization over $\mathbb Z$ and every field.

In the square format $m_i=n$, for every $n\ge5$ the bound is
\begin{equation}\label{c182-eq:v31sc-square-exact-count}
             \binom{n+\lceil n/2\rceil-1}{\lceil n/2\rceil}^{\!n}.
\end{equation}
Consequently the least number $g_{\mathrm{alg}}$ of homogeneous
algebra generators of the square normalization satisfies, over every
nonzero coefficient ring,
\begin{equation}\label{c182-eq:v31sc-square-quadratic-exponential}
 \log g_{\mathrm{alg}}
   \ge\left(\frac32\log\frac32+\frac12\log2-o(1)\right)n^2
   =(0.954771252442219\ldots-o(1))n^2.
\end{equation}
Every generator counted in \eqref{c182-eq:v31sc-square-exact-count} is
required in the single degree $\lceil n/2\rceil$.
\end{theorem}

\subsection*{The complete original column action}

Each factor $\mathrm{GL}_{m_i}$ acts by arbitrary linear substitution
among the original columns of owner $i$. This preserves the entire
original Pl\"ucker algebra, its balanced pieces, and the actual
mixed-minor image. In particular every multiplication map
\[
             B_e\otimes B_{d-e}\longrightarrow B_d
\]
is equivariant. The entire quotient $\mathcal G_d(B_{\mathbb Q})$ is
a polynomial representation of the product of these groups, with
polynomial degree $d$ at each owner. No subset of multiplication
columns is substituted for this complete source.

The primitive balanced-cover target from
Lemma~\ref{c182-lem:v30al-primitive-unit-evaluation}, followed by the literal
two-column inclusion, gives a nonzero weight vector in this quotient
of weight
\begin{equation}\label{c182-eq:v31sc-rare-weight-every-owner}
                   (d-1,1,0,\ldots,0)
                       \quad\text{at every owner}.
\end{equation}
Its nonvanishing follows from the exact integral functional and
original column retraction, including in even rank. There is no
invariant symmetrization in this balanced-cover assertion.

\begin{lemma}\label{entry131}\label{orig182-130}\label{c182-lem:v31sc-two-possible-Schur-shapes}
If a polynomial representation of $\mathrm{GL}_m$ in characteristic
zero, of degree $d$, has a nonzero weight
$(d-1,1,0,\ldots,0)$, then a simple constituent containing that weight
has shape $(d)$ or $(d-1,1)$. Its dimension is at least $\mu(m,d)$.
For a product of column groups, a nonzero simultaneous weight of
this form forces a simple constituent of dimension at least the
product of the corresponding minima.
\end{lemma}

\begin{proof}
Polynomial representations in characteristic zero are direct sums
of ordinary Schur modules. A weight of $S_\lambda(\mathbb Q^m)$ occurs
only if its decreasing rearrangement is dominated by $\lambda$.
This follows directly from semistandard tableaux: the first $j$
letters occupy at most the first $j$ rows of the Young diagram.
For the stated weight, dominance gives $\lambda_1\ge d-1$.
Since $|\lambda|=d$, its only possibilities are $(d)$ and $(d-1,1)$.
The symmetric-power dimension is
\eqref{c182-eq:v31sc-symmetric-dimension}. The degree-$d$ Pieri decomposition
\[
 \mathbb Q^m\otimes\operatorname{Sym}^{d-1}(\mathbb Q^m)
       =\operatorname{Sym}^{d}(\mathbb Q^m)
            \oplus S_{(d-1,1)}(\mathbb Q^m)
\]
gives \eqref{c182-eq:v31sc-hook-dimension}. For a product group, every
simple polynomial representation is a tensor product of the Schur
modules at the owners. A nonzero simultaneous weight has a nonzero
projection to one such constituent, so the dimensions multiply.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{c182-thm:v31sc-all-ring-column-count}]
Apply Lemma~\ref{c182-lem:v31sc-two-possible-Schur-shapes} to
\eqref{c182-eq:v31sc-rare-weight-every-owner}. The dimension of the complete
rational quotient is at least \eqref{c182-eq:v31sc-exact-all-width-count}.
Each original balanced degree piece over $\mathbb Z$ is finite free,
and its entire multiplication commutes with arbitrary coefficient
change. Right exactness therefore gives
\begin{equation}\label{c182-eq:v31sc-entire-cokernel-base-change}
        \mathcal G_d(B_A)
          =\mathcal G_d(B_{\mathbb Z})\otimes_{\mathbb Z}A.
\end{equation}
The integral quotient is a finitely generated abelian group. Its
free part has the rational dimension just bounded and splits over
$\mathbb Z$. Tensoring that splitting proves the claimed free
summand over every ring. This numerical conclusion does not assert
an integral direct Schur decomposition.

For $m=n\ge5$ and $d=\lceil n/2\rceil$, the inequality
$(n-2)(d-2)\ge2$ gives $h(n,d)\ge s(n,d)$. Hence the product of
minima is \eqref{c182-eq:v31sc-square-exact-count}. Stirling's formula,
with $d=n/2+O(1)$, gives
\[
 \log\binom{n+d-1}{d}
   =n\left(\frac32\log\frac32+\frac12\log2\right)+O(\log n).
\]
Multiplication by $n$ proves
\eqref{c182-eq:v31sc-square-quadratic-exponential}. Since the quotient is
the quotient by every positive-degree product, its generators must
come from algebra generators of degree exactly $d$.
\end{proof}

More generally, when every width is $m=\lfloor\alpha n\rfloor$ for
a fixed $\alpha>0$, the same proof gives
\begin{equation}\label{c182-eq:v31sc-proportional-width-count}
 \log g_{\mathrm{alg}}\ge
 \left((\alpha+\tfrac12)\log(\alpha+\tfrac12)
       -\alpha\log\alpha+\tfrac12\log2-o(1)\right)n^2.
\end{equation}
For all sufficiently large $n$ these are nonbinary active formats,
and the hook dimension exceeds the symmetric-power dimension.

\subsection*{A sharper cubic count in rank five}

The complete earlier rank-four cubic theorem gives
\[
                    \mathcal G_3(B_{4,(m_i),\mathbb Q})=0
\]
for every positive width tuple: in degree three its complete
$R_1B_2$ source is exactly the source of all positive-degree products,
and the complete rank-four cubic theorem in Part~\ref{book348} has quotient
killed by six. This removes the symmetric-power alternative from
the rank-five constituent used above.

\begin{corollary}\label{entry132}\label{orig182-131}\label{c182-cor:v31sc-rank-five-hook-count}
For rank five and every active width tuple, over every coefficient
ring the complete balanced-cover cubic algebra indecomposable
quotient contains a split free summand of rank at least
\begin{equation}\label{c182-eq:v31sc-rank-five-exact-hook-count}
            \prod_{i=1}^5 h(m_i,3)
                =\prod_{i=1}^5\frac{m_i(m_i^2-1)}{3}.
\end{equation}
The square rank-five normalization therefore requires at least
$40^5=102400000$ cubic algebra generators over every nonzero ring.
\end{corollary}

\begin{proof}
If an owner uses one column three times, that column occurs in each
of the three brackets. Putting this common label first, the full
standard target has that row forced. Deleting it identifies the
entire target with the corresponding rank-four balanced component.
The entire source $B_1B_2$ is identified as well, because the common
column occurs once in the degree-one factor and twice in the
degree-two factor. Literal contraction and the original standard
frame retraction make these full-source identifications integral.
Thus every cubic quotient component pure in one owner vanishes over
$\mathbb Q$.

A constituent with $S_{(3)}$ at any owner would have a nonzero
component pure in that owner, a contradiction. The nonzero
simultaneous weight $(2,1)$ at all five owners in the five-owner construction must
therefore lie in a constituent
$\bigotimes_{i=1}^5 S_{(2,1)}(\mathbb Q^{m_i})$.
Its dimension is \eqref{c182-eq:v31sc-rank-five-exact-hook-count}.
The same integral free-cokernel splitting proves the result over
every coefficient ring.
\end{proof}

In degree three the complete module-generator quotient
$B_3/R_1B_2$ is also the complete algebra indecomposable quotient,
since $B_1=R_1$. The full cubic source bound in square rank
six therefore already supplies $437760000000$ algebra generators.
Combining that stronger finite count with the preceding formulas gives
\begin{equation}\label{c182-eq:v31sc-finite-square-counts}
\begin{array}{c|c|r}
 n&\text{required degree}&\text{number of additional generators at least}\\\hline
 5&3&102400000\\
 6&3&437760000000\\
 7&4&18010885410000000\\
 8&4&140640861824100000000\\
 10&5&1034286203095298263162926090241024\\
 12&6&12911110804330723857478831980934816791995273445376
\end{array}
\end{equation}
Each entry concerns additional algebra generators in the displayed
single degree. The rank-six entry retains the complete source bound
of Part~\ref{book348}.

The lower bounds in this part concern the whole normalization algebra. They leave a gap between the first compulsory high-degree generators and the largest degree needed for generation.

\begin{researchquestion}\label{entry133}\label{orig182-132}\label{c182-question:largest-generator}
For square rank $n$, is the largest degree of an indecomposable element of the normalization bounded by a constant times $n$ uniformly in the characteristic? How large can the difference between the optimal bounds in characteristic zero and characteristic two be?
\end{researchquestion}
\endgroup
\endgroup

\part{The spinor quotient in characteristic two}\label{book339}
\begingroup

\section{The spinor trace quotient and the complete wild depth profile}
\label{c339-sec:global-spinor-trace}

Let $n\ge3$, and retain the original binary determinant-restriction
algebra $R$, the balanced Pl\"ucker algebra $B=P^T$, and its actual
normalization $N=B^{\langle\tau\rangle}$. Here $P$ is the Pl\"ucker
algebra of $\operatorname{Gr}(n,2n)$, $T$ is the owner torus with
$\prod_i\lambda_i=1$, and $\tau$ is the integral symplectic-complement
involution. Set
\[
 D=n^2-n+2,\qquad g=\binom{n-1}{2},\qquad
 \delta=D-g=\frac{n(n+1)}2+1.
\]
The torus may equivalently be replaced by its effective quotient.
The canonical relations on the full source are
$\tau t\tau=t^{-1}$ for $t\in T$ and
$\tau(d,C)=(d,C^{\mathsf T})$ on every mixed-minor chart.

\subsection{An equivariant splitting of the complete Pl\"ucker cone}

\begin{theorem}\label{entry134}\label{orig339-1}\label{c339-thm:binary-global-frobenius-splitting}
Over every field of positive characteristic, the binary normalization
$N$ is Frobenius split. There is a splitting of the entire Pl\"ucker
algebra $P$ which preserves $B$ and commutes with $\tau$.
In characteristic two it compatibly splits the trace ideal
$I=\operatorname{Tr}(B)\subset N$, where
$\operatorname{Tr}(b)=b+\tau(b)$. In particular $N/I$ is reduced.
\end{theorem}
\begin{proof}
Begin over $\mathbb F_p$. Order the source columns as
$a_1,\ldots,a_n,b_1,\ldots,b_n$, and let $S$ be the product of the
$2n$ cyclic-interval Pl\"ucker coordinates of length $n$, with its
constant sign chosen below. Every one of these coordinates is an
original mixed minor, so $S\in R$. On the chart $d=p_{a_1\cdots a_n}$,
write the source as $d\bigwedge\operatorname{rows}[I\mid C]$. Then
\[
 S=d^{2n}F(C),\qquad
 F(C)=\det C\prod_{i=1}^{n-1}
       \det C_{[1,i],[1,i]}\det C_{[n-i+1,n],[n-i+1,n]},
\]
up to the chosen constant sign. 
A common antidiagonal term order makes
the product of the leading monomials on the right equal to
$\prod_{i,j}C_{ij}$, with coefficient one after normalizing the sign.
Indeed the antidiagonals of the successively larger northwest and
southeast principal squares, together with that of $C$, partition
all $n^2$ matrix positions. The polynomial $F$ is homogeneous of
degree $n^2$ and is fixed by transposition.

The Pl\"ucker cone is normal and Gorenstein, with
$\omega_P=P(-2n)$. Its canonical generator on this chart is, up to
constant sign,
\[
 \eta=d^{2n-1}\,dd\wedge\bigwedge_{i,j}dC_{ij}.
\]
This is also obtained directly from the Jacobian transitions between
Grassmannian charts, or from the canonical bundle
$\omega_{\operatorname{Gr}(n,2n)}=\mathcal O(-2n)$ and the punctured
cone. Under the standard Cartier identification
$\operatorname{Hom}_P(F_*P,P)=F_*\omega_P^{1-p}$, the global section
$S^{p-1}\eta^{1-p}$ defines a $P$-linear Frobenius map $\sigma$.
On the displayed smooth chart it is
\[
 \sigma(f)=\Phi\big((dF(C))^{p-1}f\big),
\]
where $\Phi$ is the usual coefficient Cartier operator in the Laurent
variable $d$ and the polynomial variables $C_{ij}$: it sends
$d^a\prod C_{ij}^{b_{ij}}$ to
$d^{(a-p+1)/p}\prod C_{ij}^{(b_{ij}-p+1)/p}$ if every exponent is
congruent to $p-1$ modulo $p$, and to zero otherwise. The global
Cartier identification is valid because $P$ is normal Gorenstein;
one can equivalently construct the map on the smooth locus and
extend the corresponding section of the reflexive Hom module.

In $F^{p-1}$ the only monomial that can survive this operator has
all exponents $p-1$, since its total degree is $n^2(p-1)$. Its
coefficient is one, by the common leading-monomial calculation.
Thus $\sigma(1)=1$, first on this chart and hence globally.
Transposition permutes the $C$ variables and fixes $F$ and $d$, so
$\sigma$ commutes with $\tau$. Under $T$ the variable $d$ has weight
zero, the $C_{ij}$ have weights $\epsilon_j-\epsilon_i$, and their
sum is zero. The formula therefore sends weight-zero elements to
weight-zero elements. This proves $\sigma(B)\subset B$ and then
$\sigma(N)\subset N$.

All source equations and the displayed map are defined over
$\mathbb F_p$. For an arbitrary field $K$ of characteristic $p$,
choose a Frobenius splitting of $K$, which exists by choosing a
$K^p$-basis containing $1$. Tensoring the map over $\mathbb F_p$
with this field splitting gives the asserted splitting after base
change. Formation of the torus-invariant subalgebra and of the
kernel of $1-\tau$ commutes with flat field extension. This proves
the assertion over arbitrary fields, without a perfectness or
$F$-finiteness assumption.

In characteristic two, commutation with $\tau$ gives
$\sigma(\operatorname{Tr}(b))=\operatorname{Tr}(\sigma(b))$.
Every element of $I$ is a trace, since the trace image is an ideal
of $N$. Hence $\sigma(I)\subset I$, and $N/I$ is Frobenius split.
A Frobenius-split ring is reduced.
\end{proof}

\subsection{The complete fixed locus}

\begin{proposition}\label{entry135}\label{orig339-2}\label{c339-prop:global-binary-fixed-locus}
Over an algebraic closure, every fixed point of $\tau$ on
$\operatorname{Spec}B$ lifts to a fixed point of $\tau$ on the full
Pl\"ucker cone. Consequently the reduced fixed locus in
$\operatorname{Spec}B$ is irreducible of dimension $\delta$ and
codimension $g$. Its image in $\operatorname{Spec}N$ has the same
dimension and codimension.
\end{proposition}
\begin{proof}
Every geometric fibre of the affine torus quotient
$\operatorname{Spec}P\longrightarrow\operatorname{Spec}B$
contains a unique closed torus orbit. Above a fixed quotient point,
choose $\xi$ in that closed orbit. The point $\tau\xi$ lies in the
same closed orbit, so $\tau\xi=t\xi$ for some $t\in T$.
Choose $u\in T$ with $u^2=t$; the square map is surjective on
algebraically closed points of a torus, also in characteristic two.
Then $\tau(u\xi)=u^{-1}t\xi=u\xi$.

The fixed decomposable vectors of the symplectic-complement map
form the affine cone over the Lagrangian Grassmannian
$\operatorname{LG}(n,2n)$: a nonzero fixed vector represents a plane
$L=L^\perp$, and conversely the involution fixes its Pl\"ucker vector,
as the symmetric-matrix chart shows. This cone is irreducible of
dimension $\delta$. Its quotient image contains all geometric fixed
points, so the reduced fixed locus is irreducible and has dimension
at most $\delta$. The full star chart realizes $g$ exchanged pairs
and $2n$ fixed parameters; its fixed locus has dimension $2n+g=\delta$.
This proves equality. The finite map from $\operatorname{Spec}B$ to
$\operatorname{Spec}N$ preserves dimension.
\end{proof}

\subsection{The trace quotient is the spinor coordinate ring}

Let $\Sigma_n$ denote the spinor variety in $\mathbb P^{2^n-1}$,
equivalently the split half-spin embedding of one component of
$\operatorname{OGr}(n+1,2n+2)$. Its dimension is $n(n+1)/2$.
Write $A_n$ for its standard homogeneous coordinate ring. It is a
normal Cohen--Macaulay domain, and
\[
 \omega_{A_n}=A_n(-2n).
\]
These are the classical projective-normality and arithmetic
Cohen--Macaulay theorems for homogeneous varieties \cite{c339-RRProjectiveNormality,c339-RamanathanACM}. The canonical
index follows from $T_{\Sigma_n}=\bigwedge^2\mathcal U^*$ and
$\det\mathcal U^*=\mathcal O(2)$, where $\mathcal U$ has rank $n+1$.
The identity $\det(\bigwedge^2\mathcal U^*)=(\det\mathcal U^*)^n$
gives $\omega_{\Sigma_n}=\mathcal O(-2n)$.

\begin{theorem}\label{entry136}\label{orig339-3}\label{c339-thm:global-spinor-trace-quotient}
In characteristic two there is an isomorphism of graded algebras
\[
                  N/\operatorname{Tr}(B)\simeq A_n.
\]
Under this isomorphism the image of every original mixed minor is
the corresponding spinor coordinate. In particular the trace ideal
is prime. Its closed subscheme is the full fixed-locus image and is
reduced and normal, with codimension $g$ in $\operatorname{Spec}N$.
\end{theorem}
\begin{proof}
Put $H=N/I$. A geometric point of $\operatorname{Spec}N$ lies in
$V(I)$ exactly when its inverse image in $\operatorname{Spec}B$
contains a fixed point. At a fixed point every trace vanishes in
characteristic two. On a free orbit, the two points can be separated
by a function $b$ with values $1$ and $0$, and
$\operatorname{Tr}(b)$ takes value $1$. The preceding proposition
therefore makes $V(I)$ irreducible. The Frobenius splitting theorem
makes $H$ reduced, so $H$ is a domain.

We retain all source coordinates on a mixed-minor chart $d\ne0$.
The complete balanced quotient there is
\[
 B_d=K[d,d^{-1},C_{11},\ldots,C_{nn}]
       \otimes_K K[\mathcal C_n],
\]
where $\mathcal C_n$ is the monoid of all nonnegative circulations
on the complete directed graph with vertices $[n]$ and one arrow
$i\to j$ for every $i\ne j$. This follows directly by taking the
weight-zero monomials in all original $C_{ij}$ under diagonal
conjugation. The involution reverses every arrow. Consequently it
permutes the actual monomial basis of $B_d$. In characteristic two,
the invariant subspace has basis the fixed monomials and the sums
of the two monomials in every free orbit; the latter are exactly
the trace image. Multiplication of fixed monomials remains fixed.
It follows, as an algebra identity, that
\[
 H_d=K[d,d^{-1},C_{11},\ldots,C_{nn},
                         (C_{ij}C_{ji})_{i<j}].                 \tag{*}
\]
The fixed circulation monoid is free on the opposite-edge pairs:
reversal fixes an exponent vector precisely when the exponents on
$i\to j$ and $j\to i$ agree. These pair exponents automatically
satisfy the circulation equations.

The map $R_d\to H_d$ is onto: size-one principal minors give
$C_{ii}$, and size-two principal minors give
$C_{ij}C_{ji}=C_{ii}C_{jj}-\det C_{\{i,j\},\{i,j\}}$.
On the Lagrangian source, these are the usual principal minors of
a symmetric matrix. In characteristic two their projective image
is exactly $\Sigma_n$, by the classical symmetric-principal-minor
identification of van Geemen--Marrani \cite{c339-vanGeemenMarrani}. Equivalently, this is the
exceptional type $B/C$ isogeny realization of the spinor embedding.
Thus the image of $R\to H$ is $A_n$: its kernel is the reduced
homogeneous ideal of that image, since $H$ is a domain and the
fixed-locus lifting proposition identifies its geometric image.
The coordinate identification is defined over $\mathbb F_2$, so the
statement descends from an algebraic closure to every base field.

The inclusion $A_n\subset H$ is finite, because $N$ is finite over
$R$. Formula (*) gives equality after inverting any mixed minor,
so their fraction fields coincide. The spinor coordinate ring is
normal; hence a finite birational overring in its fraction field
must equal it. This proves $H=A_n$, including the homogeneous vertex.
\end{proof}

\subsection{All local depths, all deficiency modules, and the regular locus for Frobenius}

\begin{theorem}\label{entry137}\label{orig339-4}\label{c339-thm:complete-wild-depth-profile}
Let $n\ge4$ and let $K$ have characteristic two. Put
$I=\operatorname{Tr}(B)$, and identify $N/I=A_n$. For every prime
$\mathfrak p$ of $N$,
\[
 \operatorname{depth}N_{\mathfrak p}=
 \begin{cases}
 \dim N_{\mathfrak p},&\mathfrak p\not\supset I,\\
 \dim N_{\mathfrak p}-g+2,&\mathfrak p\supset I.
 \end{cases}
\]
Thus the entire non-Cohen--Macaulay locus is the spinor cone $V(I)$,
and the Cohen--Macaulay defect is exactly $g-2$ at every point of it.
In particular, at the homogeneous vertex $\mathfrak n$,
\[
       \operatorname{depth}N_{\mathfrak n}=\delta+2
                  =2n+g+2.
\]
If $K$ is $F$-finite, the strongly $F$-regular locus is exactly
$\operatorname{Spec}N\setminus V(I)$, while $N$ is Frobenius split
at every point over every field.

The complete intermediate graded local cohomology is
\[
 H^i_{\mathfrak n}(N)=
 \begin{cases}
 0,&0\le i<\delta+2,\\
 H^\delta_{(A_n)_{>0}}(A_n),&\delta+2\le i<D.
 \end{cases}
\]
Let $Q\twoheadrightarrow N$ be any graded polynomial presentation,
with $r=\dim Q$ and canonical module $\omega_Q$. Its deficiency
modules consequently satisfy
\[
 \operatorname{Ext}^{r-i}_Q(N,\omega_Q)=
 \begin{cases}
 0,&i<\delta+2,\\
 A_n(-2n),&\delta+2\le i<D,\\
 N(-2n),&i=D.
 \end{cases}
\]
All the displayed isomorphisms are graded $N$-module isomorphisms;
the action on the intermediate modules factors through $N\to A_n$.
\end{theorem}
\begin{proof}
The trace operator yields the two exact graded sequences
\[
 0\longrightarrow N\longrightarrow B\longrightarrow I
       \longrightarrow0,
 \qquad
 0\longrightarrow I\longrightarrow N\longrightarrow A_n
       \longrightarrow0.                                      \tag{**}
\]
The module $B$ is Cohen--Macaulay of dimension $D$, and $A_n$ is
Cohen--Macaulay of dimension $\delta=D-g$. At a prime containing
$I$, let $h=\dim N_{\mathfrak p}$. Finite localization of $B$ has
depth $h$, and $(A_n)_{\mathfrak p/I}$ has depth and dimension
$h-g$. These dimension identities follow from catenarity and
$\operatorname{ht}I=g$. Applying the depth lemma to (**) gives
$\operatorname{depth}N_{\mathfrak p}=h-g+2$ because $g\ge3$.
For completeness, if that depth is $a<h$, the first sequence gives
$\operatorname{depth}I_{\mathfrak p}=a-1$. The second excludes
$a\le h-g$ and then forces $a-1=h-g+1$. The possibility $a=h$
would force $h-1\le h-g+1$, contradicting $g\ge3$.

Outside $V(I)$ the involution acts freely, so the finite quotient
$\operatorname{Spec}B\to\operatorname{Spec}N$ is an etale torsor
there. Cohen--Macaulayness descends along this torsor. Over an
$F$-finite field, $B$ is strongly $F$-regular and strong
$F$-regularity likewise descends etale locally. At a point of
$V(I)$ the positive Cohen--Macaulay defect excludes strong
$F$-regularity. The splitting assertion was proved above.

For graded local cohomology at the vertex, the first sequence in
(**) gives
$H^j_{\mathfrak n}(I)\simeq H^{j+1}_{\mathfrak n}(N)$ for
$j\le D-2$. The second sequence, together with the concentration
of the local cohomology of $A_n$ in degree $\delta$, gives first
$H^{\delta+2}_{\mathfrak n}(N)\simeq H^\delta(A_n)$ and then
$H^{i+1}_{\mathfrak n}(N)\simeq H^i_{\mathfrak n}(N)$ for
$\delta+2\le i\le D-2$. The depth calculation supplies the
vanishing below $\delta+2$. Graded local duality gives all the
intermediate Ext modules as $\omega_{A_n}=A_n(-2n)$.
The top Ext module is $\omega_N=N(-2n)$ by the preceding full
binary canonical-character theorem.
\end{proof}

\begin{corollary}\label{entry138}\label{orig339-5}\label{c339-cor:spinor-hilbert-tate}
In characteristic two,
\[
 2\operatorname{Hilb}(N;t)=\operatorname{Hilb}(B;t)
                                  +\operatorname{Hilb}(A_n;t).
\]
For every $j\ge1$, the complete graded group-cohomology module is
$H^j(C_2,B)=A_n$. With $u$ of cohomological degree one and internal
degree zero, the entire cohomology ring is
\[
          H^*(C_2,B)=N\oplus uA_n[u],
\]
where $N$ acts on positive degrees through $N\twoheadrightarrow A_n$.
The degree-$d$ dimension of the spinor algebra is
\[
 \dim_K(A_n)_d=
 \prod_{1\le i<j\le n+1}
       \frac{d+2n+2-i-j}{2n+2-i-j}.
\]
\end{corollary}
\begin{proof}
Subtract Hilbert series in (**). The periodic group-cohomology
complex of $C_2$ in characteristic two has differential $1+\tau$
in every degree. Its positive cohomology is $N/I=A_n$; the class
of $1$ is $u$, and cup products multiply the invariant
representatives, giving the displayed ring. The final formula is
the Weyl dimension formula for the multiples of a half-spin
fundamental weight; standard monomial theory makes the dimension
independent of the field.
\end{proof}

\begin{corollary}\label{entry139}\label{orig339-6}\label{c339-cor:projective-spinor-cohomology}
Let $n\ge4$ in characteristic two, and put $X=\operatorname{Proj}N$.
The sheaf $\mathcal O_X(1)$ is an ample line bundle generated by the
original mixed minors. The normal projective variety $X$ is locally
factorial, Frobenius split, and rational, with
\[
 \operatorname{Pic}(X)=\mathbb Z[\mathcal O_X(1)],\qquad
 \omega_X=\mathcal O_X(-2n).
\]
For every integer $k$ and $1\le j\le D-2$,
\[
 H^j(X,\mathcal O_X(k))=
 \begin{cases}
 0,&j<\delta+1,\\
 (A_n)_{-k-2n}^{\,*},&\delta+1\le j\le D-2.
 \end{cases}
\]
Moreover
\[
 H^{D-1}(X,\mathcal O_X(k))=N_{-k-2n}^{\,*}.
\]
In particular $\omega_X$ has nonzero cohomology in exactly $g-2$
intermediate degrees, each of dimension one, while
\[
                  H^j(X,\omega_X\otimes L)=0
                    \quad(j>0)
\]
for every ample line bundle $L$ on $X$.
\end{corollary}
\begin{proof}
The finite inclusion of the standard graded algebra $R$ in $N$
makes the original degree-one mixed minors a homogeneous system
with common zero set only the cone vertex. On their opens the
degree-one element $d$ gives the usual Laurent decomposition
$N_d=(N_d)_0[d,d^{-1}]$. These opens trivialize $\mathcal O_X(1)$,
and its finite pullback from $\operatorname{Proj}R$ is ample.
Since $N$ is factorial, the Laurent decomposition shows that all
corresponding affine charts of $X$ are factorial. The punctured
cone is the associated $\mathbb G_m$-bundle, and its divisor-class
sequence gives $\operatorname{Pic}(X)=\mathbb Z[\mathcal O_X(1)]$.
Rationality follows from the preceding complete normalization
rationality theorem, or directly from the rational degree-zero
field in a mixed-minor chart. The homogeneous splitting induces a
projective Frobenius splitting, and the canonical-module identity
sheafifies to $\omega_X=\mathcal O_X(-2n)$.

The standard relation between projective cohomology and graded
local cohomology gives the displayed intermediate groups from
the complete deficiency theorem and graded local duality for
$A_n$. Top cohomology follows from graded local duality for $N$,
using $\omega_N=N(-2n)$. At $k=-2n$, every indicated intermediate
group is $(A_n)_0^*=K$; there are $g-2$ such indices. Every ample
line bundle is $\mathcal O_X(a)$ with $a>0$. Substituting
$k=-2n+a$ makes all dual graded pieces have degree $-a<0$, which
proves the final vanishing in every positive cohomological degree.
\end{proof}

\endgroup

\part{Integral conductors and the cubic generator count}\label{book348}
\begingroup

\section{A sixth-degree integral tail from balanced Pl\"ucker coefficients}
\label{c348-sec:v7pc-plucker-conductor}

Keep the complete original matrices
$A_i\in\operatorname{Mat}_{n\times m_i}$, with $n\ge3$ and
$m_i\ge n$, and choose an arbitrary square block $U_i$ in
each owner. Write
\[
 \delta_i=\det U_i,\quad D=\prod_i\delta_i,\quad
 M=\sum_i m_i,\quad m_+=\max_i m_i,\quad
 w=\#\{i:m_i>n\}.
\]
The mixed tensor is
$t_\alpha=\det(A_1e_{\alpha_1},\ldots,A_ne_{\alpha_n})$.
Let $P_{\mathbb Z}$ be the full maximal-minor algebra,
$B_{\mathbb Z}$ its owner-balanced subalgebra, and
$R_{\mathbb Z}$ the subalgebra generated by every $t_\alpha$.
Balanced degree $j$ means that every owner contributes $j$
columns in a product of $j$ maximal minors.

\begin{theorem}[Polynomial conductor with balanced Pl\"ucker coefficients]\label{entry140}
\label{c348-thm:v7pc-sixth-degree-tail}
Set
\begin{equation}\label{c348-eq:v7pc-costs}
 r=nM-n^2-n+2-nm_+,\qquad
 q_{n,w}=n^3-2n+nw+1.
\end{equation}
For every commutative coefficient ring $A$,
\begin{equation}\label{c348-eq:v7pc-full-conductor}
                         D^{q_{n,w}r}B_A\subseteq R_A.
\end{equation}
In every full-width format,
\[
                              q_{n,w}r<n^4M.
\]
For square format put
$r_n=(n-1)(n-2)(n+1)$ and $q_{n,0}=n^3-2n+1$.
Then
\begin{equation}\label{c348-eq:v7pc-square-conductor}
              D_n^{(n^3-2n+1)(n-1)(n-2)(n+1)}B_{n,A}
                                                       \subseteq R_{n,A}.
\end{equation}
Consequently every integer
\[
                  k\ge(n^3-2n+1)(n-1)(n-2)(n+1)
\]
admits an integer-constant balanced determinant identity
for $D_n^k$ over every ring. In particular, every
$k\ge n^6$ does. The same rank-only identities hold for
every selected square submatrix in every wider format.
\end{theorem}

We reconstruct the matrices integrally and descend the coefficients by products of replacement minors. We give all transformed maps,
scalar factors and owner degrees below. No invariant
averaging or division by integers is used.

\subsection{The original complete reconstruction maps}

Permute the selected columns to the first $n$ positions.
Let $\tau$ be the selected square subtensor. Set
$h=n^2-1$. For each $i<n$ use the complete coefficient map
\[
 L_i(\tau)(F)=\tau(y_1,\ldots,y_{n-1},Fy_i),
 \qquad F\in\operatorname{Mat}_{n\times n}.
\]
Its target basis consists of every ordinary monomial of
degree two in $y_i$ and degree one in each other $y_j$.
There are $n^2$ source columns and
$\binom{n+1}{2}n^{n-2}$ target rows. In particular,
mixed square coefficients are the sum of both ordered
contributions, with no polarization division.

At $\epsilon_n$, select the $h$ original rows giving
$F_{ba}$ for every $a\ne b$ and
$F_{aa}-F_{11}$ for every $a>1$. They are obtained by
putting the other owners at the complementary distinct
coordinate vectors. Their signed cofactor vector is
$I_n$, with one fixed sign convention. For every
$h$-element original row set $I$, let
$K_{i,I}(\tau)$ be the full cofactor vector of
$L_i(\tau)[I,:]$, reshaped as an $n\times n$ matrix.
Every entry has tensor degree $h$.

On the common original open $D\ne0$, every such matrix
has the form
\begin{equation}\label{c348-eq:v7pc-kernel-frame}
                     K_{i,I}=\eta_{i,I}U_n^{-1}U_i.
\end{equation}
This follows from the complete covariance
\[
 L_i(\tau)=C_i(U_1,\ldots,U_{n-1})
                    L_i(\epsilon_n)\mathcal R_i,\qquad
 \mathcal R_i(F)=U_nFU_i^{-1},
\]
where $C_i$ is the coefficient-substitution matrix on
the complete ordinary target monomials. The canonical
kernel is the primitive direct-summand line
$\mathbb ZI_n$, so the displayed transformed kernel line
is valid over the entire localized original ring.

\subsection{Cofactor coefficients made from replacement minors}

For owners $j\ne k$, put
\[
                      E_{jk}=\operatorname{adj}(U_j)U_k.
\]
Each entry of $E_{jk}$ is the original maximal minor
obtained by replacing one selected column of owner $j$
by one selected column of owner $k$. Thus it has owner
degree $n-1$ at $j$, degree one at $k$, and zero at all
other owners. Moreover
$U_j^{-1}U_k=E_{jk}/\delta_j$.

Put $s_i=\delta_i\prod_{j<n}\delta_j$ and define the
complete row operator
\begin{equation}\label{c348-eq:v7pc-relative-row-operator}
              \widetilde W_i
                 =s_i C_i(U_1^{-1}U_n,\ldots,U_{n-1}^{-1}U_n).
\end{equation}
Owner $i$ occurs twice and every other $j<n$ once in
the target monomials, so the factor $s_i$ clears every
denominator. Each entry is an integer linear combination
of products of $n$ original replacement minors. In
particular it lies in $P_{\mathbb Z}$ and has Pl\"ucker
degree $n$.

Its exact owner profile is
\begin{equation}\label{c348-eq:v7pc-row-owner-profile}
 \deg_j(\widetilde W_i)=
 \begin{cases}
   2(n-1),&j=i,\\
   n-1,&j<n,\ j\ne i,\\
   n,&j=n.
 \end{cases}
\end{equation}
Here each nonzero entry has the indicated profile; a
zero entry causes no exception to the grading.

\begin{lemma}[Normalized cofactor combination]\label{entry141}
\label{c348-lem:v7pc-normalized-cofactor}
Let
\[
 \lambda_i=s_i^h\delta_n^n\delta_i^{-n},\qquad
                   \widetilde\lambda_i=\delta_n^h\lambda_i.
\]
These are original determinant monomials with nonnegative
exponents. There are coefficients
$\widetilde c_{i,I}\in P_{\mathbb Z}$, explicitly the
$h$-minors of the fixed canonical rows of
$\widetilde W_i$, such that
\begin{equation}\label{c348-eq:v7pc-cofactor-combination}
                 \sum_I\widetilde c_{i,I}K_{i,I}
                          =\widetilde\lambda_i U_n^{-1}U_i.
\end{equation}
Each coefficient has Pl\"ucker degree $nh$ and $h$ times
the owner profile in \eqref{c348-eq:v7pc-row-owner-profile}.
Consequently every product
$\prod_{i<n}\widetilde c_{i,I_i}$ is balanced of degree
$n(n-1)h$.
\end{lemma}

\begin{proof}
Use the convention that $C(U)$ sends the coefficient
column of $f$ to that of $f(Uy)$. Then
$C(A)C(B)=C(BA)$. Consequently
\[
 \widetilde W_i L_i(\tau)
       =s_i C_i(U_n,\ldots,U_n)L_i(\epsilon_n)\mathcal R_i.
\]
Common substitution by $U_n$ gives the exact identity
\[
 C_i(U_n,\ldots,U_n)L_i(\epsilon_n)(F)
      =\delta_n L_i(\epsilon_n)(U_n^{-1}FU_n).
\]
It follows that
\[
              \widetilde W_iL_i(\tau)
                 =s_i\delta_n L_i(\epsilon_n)\mathcal T_i,
                 \qquad \mathcal T_i(F)=FU_i^{-1}U_n.
\]
This is an identity of the complete coefficient matrices.
Now $\det\mathcal T_i=(\delta_n/\delta_i)^n$ and
$\mathcal T_i^{-1}(I_n)=U_n^{-1}U_i$.
The cofactor of the fixed canonical $h$-row submatrix is
therefore
\[
 (s_i\delta_n)^h(\delta_n/\delta_i)^n U_n^{-1}U_i
                           =\widetilde\lambda_i U_n^{-1}U_i.
\]
The Cauchy--Binet expansion of this cofactor is exactly
the left side of \eqref{c348-eq:v7pc-cofactor-combination}.

The coefficients are $h$-minors of
$\widetilde W_i$, hence have the stated degree and
profile. For each owner $j<n$, the sum of those profiles
over all $i<n$ is
$h(n-1)((n-1)+1)=nh(n-1)$. For owner $n$ it is also
$nh(n-1)$. Their products are therefore balanced.
\end{proof}

The determinant exponents in the scalar combination
now balance exactly:
\begin{equation}\label{c348-eq:v7pc-balanced-kernel-scalar}
                \delta_n^{-1}\prod_{i<n}\widetilde\lambda_i
                                   =D^{a_0},
                     \qquad a_0=n^3-2n.
\end{equation}
Indeed, before the additional $\delta_n^h$ factors,
each $\delta_j$ with $j<n$ has exponent
$nh-n=n^3-2n$, while $\delta_n$ has exponent
$n(n-1)-1$. The extra exponent $(n-1)h$ changes the
latter to
$n(n-1)-1+(n-1)(n^2-1)=n^3-2n$.

\subsection{Balanced coefficients for full-column flattening extension}

Only owners with $m_i>n$ require this step. Let $F_i$
be the selected square tensor flattening, with rows
indexed by all selected labels of the other owners
and $n$ selected columns at owner $i$. Let
$F_i^{\mathrm{all}}$ use the same rows and all $m_i$
original columns of owner $i$. For every $n$-element
row set $Q$, put
\[
 p_{i,Q}=\det(F_i[Q,:]),\qquad
 P_{i,Q}=\operatorname{adj}(F_i[Q,:])F_i^{\mathrm{all}}[Q,:].
\]
All entries are original tensor polynomials of degree $n$,
and
\[
                         P_{i,Q}=p_{i,Q}U_i^{-1}A_i
                                       \quad\text{on }D\ne0.
\]

\begin{lemma}[A balanced flattening combination]\label{entry142}
\label{c348-lem:v7pc-balanced-flattening}
There are explicit coefficients
$\widetilde d_{i,Q}\in (B_{\mathbb Z})_{n(n-1)}$ such that
\begin{equation}\label{c348-eq:v7pc-balanced-flattening}
            \sum_Q\widetilde d_{i,Q}p_{i,Q}=D^n,\qquad
            \sum_Q\widetilde d_{i,Q}P_{i,Q}
                                      =D^nU_i^{-1}A_i.
\end{equation}
\end{lemma}

\begin{proof}
Let $C_i^{\mathrm{flat}}$ be the complete coefficient
substitution on the other $n-1$ selected owner variables.
Set
\[
 \widetilde W_i^{\mathrm{flat}}
   =\left(\prod_{j\ne i}\delta_j\right)
                  C_i^{\mathrm{flat}}((U_j^{-1}U_i)_{j\ne i}).
\]
Each entry is an integer linear combination of products
of $n-1$ replacement minors, one with majority owner $j$
for each $j\ne i$ and replacement owner $i$. Every owner
therefore has degree $n-1$. Thus every entry belongs to
$(B_{\mathbb Z})_{n-1}$.

The exact selected flattening covariance is
$F_i=C_i^{\mathrm{flat}}((U_j)_{j\ne i})
F_i(\epsilon_n)U_i$. Common substitution by $U_i$ in the
other owners gives
\[
       C_i^{\mathrm{flat}}((U_i)_{j\ne i})F_i(\epsilon_n)
                                =\delta_i F_i(\epsilon_n)U_i^{-1}.
\]
Combining these identities yields the complete matrix identity
\begin{equation}\label{c348-eq:v7pc-flat-left-inverse}
                     \widetilde W_i^{\mathrm{flat}}F_i
                                              =D F_i(\epsilon_n).
\end{equation}
Select the $n$ canonical rows of $F_i(\epsilon_n)$
forming a signed diagonal matrix of determinant $\pm1$.
Cauchy--Binet gives
$D^n=\sum_Q\widetilde d_{i,Q}p_{i,Q}$, with the constant
sign absorbed. The coefficient is the corresponding
$n$-minor of $\widetilde W_i^{\mathrm{flat}}$ and thus
has balanced degree $n(n-1)$.
Multiplication by $U_i^{-1}A_i$ proves the full-column
matrix identity. No $p_{i,Q}$ is inverted.
\end{proof}

\subsection{The single common frame and the ideal action}

Choose one cofactor row set $I_i$ for each $i<n$.
For each wide owner $i$ with $m_i>n$, also choose one
flattening row set $Q_i$. Denote this full choice by $\xi$.
Define polynomial matrices with every original column:
\[
 H_{i,\xi}=
 \begin{cases}
    K_{i,I_i},&i<n,\ m_i=n,\\
    K_{i,I_i}P_{i,Q_i},&i<n,\ m_i>n,\\
    I_n,&i=n,\ m_n=n,\\
    P_{n,Q_n},&i=n,\ m_n>n.
 \end{cases}
\]
On $D\ne0$ they all have the same original ambient frame:
$H_{i,\xi}=a_{i,\xi}U_n^{-1}A_i$. The scalars are
$\eta_{i,I_i}$ at square owners $i<n$,
$\eta_{i,I_i}p_{i,Q_i}$ at wide owners $i<n$,
and respectively $1$ or $p_{n,Q_n}$ at the last owner.
Define
\[
 s_{\xi,\alpha}
       =\det(H_{1,\xi}e_{\alpha_1},\ldots,H_{n,\xi}e_{\alpha_n})
       \in R_{\mathbb Z},
 \qquad J=(s_{\xi,\alpha})\subset R_{\mathbb Z}.
\]
Every generator has tensor degree
\begin{equation}\label{c348-eq:v7pc-reconstruction-degree}
                              e_w=(n-1)h+nw.
\end{equation}
All row sets and all original column labels are included.

For completeness, the integral ideal action is
\begin{equation}\label{c348-eq:v7pc-ideal-action}
                       J^j(B_{\mathbb Z})_j\subset R_{\mathbb Z}.
\end{equation}
To see the full mixed-product assertion, take any balanced
product of $j$ original maximal minors and any $j$
generators $s_{\xi_\ell,\alpha_\ell}$. For every owner,
assign its $j$ column occurrences bijectively to the
$j$ tuples $\xi_\ell$ and replace each occurrence by the
same original column in $H_{i,\xi_\ell}$. Because the
common-left frame is always $U_n^{-1}$, the resulting
tensor polynomial is the original product multiplied by
\[
           \prod_{\ell=1}^j
                     \left(\delta_n^{-1}\prod_i a_{i,\xi_\ell}\right).
\]
Multiplication by $\prod_\ell t_{\alpha_\ell}$ gives
exactly the desired product by the $j$ generators of $J$.
Both sides are integral original polynomials. This proves
\eqref{c348-eq:v7pc-ideal-action} without polarization or
factorial division.

The exact integral generation theorem says that $B_A$
is generated over $R_A$ by balanced standard monomials
through degree $r$ in \eqref{c348-eq:v7pc-costs}. Consequently
\begin{equation}\label{c348-eq:v7pc-ideal-conductor}
                              J^rB_{\mathbb Z}\subset R_{\mathbb Z}.
\end{equation}

\subsection{Direct determinant membership with balanced coefficients}

Combine \eqref{c348-eq:v7pc-cofactor-combination} at every
owner $i<n$, and \eqref{c348-eq:v7pc-balanced-flattening} at
each wide owner. In the determinant expansion of the
resulting full-column reconstruction tuple, every
coefficient is a product of exactly one
$\widetilde c_{i,I_i}$ for each $i<n$ and one
$\widetilde d_{i,Q_i}$ for each wide owner. The product
of the former is balanced by
Lemma~\ref{c348-lem:v7pc-normalized-cofactor}, and every latter
coefficient is already balanced. The entire expansion
therefore has coefficients in $B_{\mathbb Z}$.

Its exact scalar, using
\eqref{c348-eq:v7pc-balanced-kernel-scalar}, is
\[
                \delta_n^{-1}
                    \left(\prod_{i<n}\widetilde\lambda_i\right)
                    \prod_{\{i:m_i>n\}}D^n
                                         =D^{a_0+nw}.
\]
Thus, in the actual original balanced algebra,
\begin{equation}\label{c348-eq:v7pc-tensor-ideal-power}
                          D^{a_0+nw}t_\alpha\in JB_{\mathbb Z}
                               \quad\text{for every original }\alpha.
\end{equation}
The coefficient degree of this expansion is exactly
$n(n-1)(h+w)$, agreeing with
$n(a_0+nw)+1-e_w$.

There is a direct integral balanced identity
\begin{equation}\label{c348-eq:v7pc-direct-balanced-D}
 D=\sum_{\alpha_1,\ldots,\alpha_{n-1}\in[n]}
       \left(\prod_{i<n}
                 (\operatorname{adj}(U_i)U_n)_{\alpha_i,i}\right)
                      t_{\alpha_1,\ldots,\alpha_{n-1},n}.
\end{equation}
Each coefficient is a product of $n-1$ original replacement
minors. Owners $i<n$ contribute $n-1$ columns each,
and owner $n$ contributes one column to each factor,
also $n-1$ in total. Hence every coefficient belongs to
$(B_{\mathbb Z})_{n-1}$.
To verify the identity, apply the selected tensor to
$U_i^{-1}U_ne_i$ in owners $i<n$ and to $e_n$ in owner
$n$. Its value is $\delta_n$. Clearing the $n-1$
denominators $\delta_i$ gives exactly
\eqref{c348-eq:v7pc-direct-balanced-D}. This proof is an
identity of original polynomials over $\mathbb Z$.

Combining \eqref{c348-eq:v7pc-tensor-ideal-power} and
\eqref{c348-eq:v7pc-direct-balanced-D} yields
\begin{equation}\label{c348-eq:v7pc-balanced-ideal-power}
                              D^{a_0+nw+1}\in JB_{\mathbb Z}.
\end{equation}
Raising to the $r$th power and applying
\eqref{c348-eq:v7pc-ideal-conductor} proves
\eqref{c348-eq:v7pc-full-conductor}. Every displayed membership
is an explicit integral original polynomial identity.
The integral generation theorem holds over all rings,
so arbitrary coefficient change preserves the conclusion.

Finally,
\[
 r=nM-n^2-n+2-nm_+<(n-1)M
\]
because $nm_+\ge M$, while $w\le n$ gives
\[
 q_{n,w}(n-1)
       \le(n^3+n^2-2n+1)(n-1)
       =n^4-3n^2+3n-1<n^4.
\]
Therefore $q_{n,w}r<n^4M$.
In square format $w=0$, $q_{n,0}<n^3$ and $r_n<n^3$,
so their product is strictly below $n^6$.
For every integer $k\ge q_{n,0}r_n$, membership
$D_n^k\in R_{n,\mathbb Z}$ follows by applying the
full conductor to $D_n^{k-q_{n,0}r_n}\in B_{n,\mathbb Z}$.
Projecting to the multidegree in which every selected
original column occurs $k$ times retains an integer
balanced determinant identity. This proves all assertions
of Theorem~\ref{c348-thm:v7pc-sixth-degree-tail}.

\begin{corollary}[A polynomial annihilator of every coefficient-change defect]\label{entry143}
\label{c348-cor:v7pc-base-change-annihilator}
For every homomorphism of commutative rings $A\to A'$,
let
$I=\ker(R_A\otimes_A A'\longrightarrow R_{A'})$.
Then
\[
                             D^{q_{n,w}r}I=0.
\]
In square format one may use the exact exponent in
\eqref{c348-eq:v7pc-square-conductor} or the uniform exponent
$n^6$.
\end{corollary}

\begin{proof}
Tensor with $A'$ the conductor factorization
$R_A\to B_A\xrightarrow{D^{q_{n,w}r}}R_A$.
Its first arrow kills $I$, since the actual balanced
algebra commutes with every coefficient change by
integral straightening. Its composite is multiplication
by the indicated conductor element, so that composite
annihilates $I$.
\end{proof}

\paragraph{Scope.}
The result is a uniform full-cover conductor and
integer-constant polynomial identity theorem. It retains
the stronger historical characteristic-zero linear tail,
the all-matroid subquartic arrangement theorem, and every
stronger separately proved low-rank identity at their
stated scopes. The earlier eighth-degree conductor proof
and the effective arithmetic proof remain independent
retained constructions. The present improvement follows
from the explicit balanced coefficients of the original
cofactor and flattening maps.

\section{The complete rank-four cubic fibre at every width}
\label{c348-sec:v11cf-complete-cubic-fibre}

Retain the original rank-four algebras $R_A\subseteq B_A$ and
write $L_i=A^{m_i}$ for the free module on the original column
labels of owner $i$. Every width $m_i$ is positive. The degree
in this section is the degree in the original mixed-minor tensor
coordinates.

\begin{theorem}[The complete cubic fibre over every ring]\label{entry144}
\label{c348-thm:v11cf-complete-exterior-cubic-fibre}
For every commutative coefficient ring $A$ and every positive
rank-four format,
\begin{equation}\label{c348-eq:v11cf-exterior-cubic-fibre}
 \left(B_A/(R_A)_+B_A\right)_3
 \simeq
 \left(\bigwedge^3L_1\otimes_A\bigwedge^3L_2
       \otimes_A\bigwedge^3L_3\otimes_A\bigwedge^3L_4\right)
       \otimes_A A/6A.
\end{equation}
The isomorphism commutes with every coefficient change and every
linear map on the original column modules. On increasing triples
of labels it sends their exterior tensor to the class of
$E_2+E_3$ from the complete multilinear calculation, with those
original labels substituted. Consequently the exact dimension of the degree-three
minimal generator space of the balanced cover over a field is
\begin{equation}\label{c348-eq:v11cf-exact-cubic-count}
 \dim F_3=
 \begin{cases}
  \displaystyle\prod_{i=1}^4\binom{m_i}{3},
                             &\operatorname{char}A=2\text{ or }3,\\
  0,                         &\operatorname{char}A=0\text{ or }>3.
 \end{cases}
\end{equation}
Here the last display uses $A$ for a field. The module statement
\eqref{c348-eq:v11cf-exterior-cubic-fibre} applies to arbitrary rings,
including rings with nilpotents.
\end{theorem}

\subsection{The complete repeated-label profiles}

In owner degree three, the possible column multiplicity profiles
are $3$, $21$ and $111$. A profile $3$ means one column occurs
three times; $21$ means one column occurs twice and a second
once; $111$ means three distinct columns. These profiles record
multiplicities of the actual original labels, without identifying
any independent entries in the source calculation.

\begin{lemma}[Every repeated-column component vanishes]\label{entry145}
\label{c348-lem:v11cf-repeated-components}
If at least one owner has profile $3$ or $21$, its entire column
weight component satisfies
\[
                         (B_A)_3=(R_A)_1(B_A)_2
\]
over every commutative ring.
\end{lemma}

\begin{proof}
Suppose first that an owner has profile $3$. Its common column
occurs once in each bracket. Put that column first in the
original label order. In the complete standard basis of shape
$(3^4)$, its three occurrences force the first row. Literal
contraction to a standard basis column identifies the entire
remaining target and the entire one-rainbow source with their
rank-three counterparts. The established all-width rank-three
module theorem gives $B_3=R_1B_2$ there, and adjoining the common
column proves the claim integrally.

It remains to treat profiles $21$ and $111$ at all four owners.
Permute owners so that exactly $\ell$ of them have profile $111$,
where $0\le\ell\le3$. Reorder the two chosen columns of a
$21$ owner so that its repeated label comes first. The entire
standard target and entire one-rainbow source have the following
sizes:
\begin{equation}\label{c348-eq:v11cf-complete-profile-table}
\begin{array}{c|c|r|r|r}
 \ell&\text{widths}
    &\substack{\text{standard}\\\text{targets}}&\substack{\text{source}\\\text{columns}}
    &\substack{\text{nonzero}\\\text{entries}}\\\hline
 0&(2,2,2,2)&23&51&279\\
 1&(3,2,2,2)&47&108&895\\
 2&(3,3,2,2)&98&234&2286\\
 3&(3,3,3,2)&210&513&5970
\end{array}
\end{equation}
Here every displayed original matrix is generic, with all entries
retained. The first target has $32$ independent entries, and each
additional $111$ owner contributes four more entries.

We describe the entire source construction. Choose one original
column of each owner for the mixed-minor factor. In the remaining
degree-two weight, each repeated label occurs once in each of
the two brackets. Put these common labels first. After their
literal contraction, choose all standard two-column tableaux on
the remaining distinct labels, then adjoin every common original
column to both brackets. The integral Catalan contraction proves
that this is the whole residual $B_2$ component. Thus the full
number of source columns is
\begin{equation}\label{c348-eq:v11cf-profile-source-count}
  3^\ell\sum_{a=0}^{4-\ell}\binom{4-\ell}{a}C_{\ell+a},
\end{equation}
which gives the four values in the table. In this sum $a$ counts
$21$ owners for which the mixed factor chooses the repeated
label, leaving two distinct labels in the degree-two factor.

The target basis is the entire integral semistandard basis of
shape $(3^4)$ with the specified multiplicities. For complete
enumeration, start with all $462$ standard tableaux on twelve
independent temporary occurrence labels, identify the two
occurrences of each repeated original label, discard a tableau
if a column acquires equal entries, and remove duplicates.
This gives all semistandard tableaux: equal original labels can
be standardized from left to right across their distinct tableau
columns. Thus every semistandard tableau has a standard lift.
The resulting counts are exactly the target counts in the table.

For each target tableau retain its original diagonal coefficient
monomial. The complete diagonal coefficient map on its standard
basis is unimodular. Each of the four full source maps has,
respectively, $23$, $47$, $98$ or $210$ integral unit pivots,
with zero residual target and zero residual boundary. The
retained complete source matrices, original determinant maps,
standard tableaux and unit cancellations are specified in
\path{v11_repeated_profiles_certificate.json} and the accompanying verification code.

An independent standard-library replay in
\path{v11_verify_repeated_profiles.py} expands every original
polynomial in every source column and every standard target.
It reconstructs all displayed diagonal coefficients from those
full expansions, then checks every target-basis and source unit
cancellation. In particular it does not reuse the native formula
for distributing repeated labels among determinant factors.
The complete maps are therefore integrally surjective. The
identities survive every coefficient change and every literal
specialization to the selected original labels, proving the
lemma at arbitrary widths.
\end{proof}

\subsection{Exterior powers and coefficient change}

\begin{proof}[Proof of Theorem~\ref{c348-thm:v11cf-complete-exterior-cubic-fibre}]
The original column grading is a direct sum. By
Lemma~\ref{c348-lem:v11cf-repeated-components}, only weights with
three distinct labels at every owner can contribute. Every such
weight is the complete $4\times3$ multilinear source already
proved to have quotient $A/6A$, generated by $E_2+E_3$.
This proves the free-basis description over $A/6A$.

The exterior-power interpretation is integral. The polynomial
$E_2+E_3$ is multilinear in each of the three selected columns
of each owner. Its class becomes zero when two selected columns
of one owner are identified, by the complete repeated-profile
lemma. Substitute $x+y$ into both slots and expand. The two
terms with equal arguments vanish, so exchanging those two
slots negates the class. Together with vanishing on equal
arguments, this is the defining alternating relation over every
ring, including characteristic two. Hence the class factors
through $\bigwedge^3L_i$ at every owner. The exterior basis
indexed by increasing triples maps to the independent full
weight generators, which proves that the resulting map is an
isomorphism.

All substitutions are performed on the original columns. They
commute with arbitrary linear column maps and coefficient
changes, as do the exterior relations and the exact integral
cokernel. This proves the asserted naturality. The field
formula follows from $A/6A=A$ in characteristics two and three
and $A/6A=0$ in the other characteristics.
\end{proof}

Let $Q(4;\mathbf m)$ denote the exact all-ring quadratic fibre
rank. The complete fibre through degree three is consequently
\begin{equation}\label{c348-eq:v11cf-truncated-fibre-algebra}
 F_A/(F_A)_{\ge4}\simeq
 A\oplus A^{\,Q(4;\mathbf m)}(-2)
 \oplus
 \left(\bigotimes_{i=1}^4\bigwedge^3A^{m_i}\right)
                      \otimes_A(A/6A)(-3),
\end{equation}
with square-zero positive part. The truncation in this statement
is essential; higher-degree module generation is a separate
question. The finite-cover interpretation always applies.
Whenever the retained birationality theorem identifies $B_A$
with the actual normalization over a field, the same formulas
describe the normalization fibre and its exact quadratic and
cubic minimal generator spaces.

\section{Linear generator degree and higher-order normalization complexity}
\label{c348-sec:v13gg-generation-growth}

Let $R_A\subseteq B_A$ be the original mixed-minor image and
its full balanced Pl\"ucker cover in rank $n$, and put
$F_A=B_A/(R_A)_+B_A$. Since $R_A$ is generated in degree one,
\begin{equation}\label{c348-eq:v13gg-degree-quotient}
                  (F_A)_d=(B_A)_d/(R_A)_1(B_A)_{d-1}.
\end{equation}
For integers $n\ge1$ and $d\ge0$, define the rectangular
standard-tableau number
\begin{equation}\label{c348-eq:v13gg-rectangle-number}
 f_{n,d}=(nd)!\prod_{i=0}^{n-1}\frac{i!}{(d+i)!},
                         \qquad f_{n,0}=1.
\end{equation}
This is the number of standard tableaux of shape $(d^n)$.

\begin{theorem}[Complete original-source dimension obstruction]\label{entry146}
\label{c348-thm:v13gg-complete-source-bound}
For every $d\ge2$ and every format with $m_i\ge d$, the degree-$d$
finite-cover fibre over $\mathbb Z$ has a split free summand of
rank at least
\begin{equation}\label{c348-eq:v13gg-free-summand-bound}
 H_{n,d}\prod_{i=1}^n\binom{m_i}{d},\qquad
 H_{n,d}=\max\{0,f_{n,d}-d^nf_{n,d-1}\}.
\end{equation}
A fixed such integral splitting remains a free direct summand
after every coefficient change to a commutative ring $A$.
In particular, whenever $H_{n,d}>0$ and $A\ne0$, the cover
cannot be generated over the original image by elements of
degrees less than $d$.

The positive-rank condition is the exact integer inequality
\begin{equation}\label{c348-eq:v13gg-exact-threshold}
 \prod_{j=0}^{n-1}(nd-j)
                  >d^n\prod_{j=0}^{n-1}(d+j).
\end{equation}
This condition concerns the complete original multiplication
source, with no rank-selected or representation-selected
subspace substituted for it.
\end{theorem}

\begin{proof}
Choose $d$ distinct original columns at each owner and let
$\omega$ be the multidegree in which every chosen label occurs
once. Its entire balanced degree-$d$ component is the complete
multilinear maximal-minor space on these $nd$ labels. The
integral standard-monomial basis is indexed by every standard
tableau of shape $(d^n)$, so the target is free of rank $f_{n,d}$.

Every term of $R_1B_{d-1}$ in this weight must choose exactly
one of the $d$ labels at each owner for its mixed-minor factor.
There are $d^n$ possible anchors. For each anchor, the remaining
column weight is the complete multilinear maximal-minor space
on $n(d-1)$ labels, with integral basis of rank $f_{n,d-1}$.
Consequently the entire source of
\eqref{c348-eq:v13gg-degree-quotient} in this weight is a map of
free abelian groups
\begin{equation}\label{c348-eq:v13gg-entire-one-rainbow-map}
          \mathbb Z^{\,d^nf_{n,d-1}}
                  \longrightarrow\mathbb Z^{\,f_{n,d}}.
\end{equation}
Every source column is an original mixed minor times an original
standard bracket product on the complementary labels. This
lists all original sources of the indicated weight.

Its cokernel has free rank at least the positive difference of
these dimensions. A finitely generated abelian group splits as
a free group and a finite torsion group. Choose $H_{n,d}$ of
its free generators. The corresponding direct summand is defined
over $\mathbb Z$. Both complete source and target commute with
coefficient change, and cokernels commute with tensor product,
so the summand becomes $A^{H_{n,d}}$ over every $A$.

Distinct choices of the $d$ labels at each owner give distinct
original column multidegrees. The components form a direct sum;
there are $\prod_i\binom{m_i}{d}$ choices. This proves
\eqref{c348-eq:v13gg-free-summand-bound}. A nonzero degree-$d$
component of $F_A$ cannot be supplied by module generators in
lower degrees, by \eqref{c348-eq:v13gg-degree-quotient}.

Finally the rectangular hook-length formula gives
\begin{equation}\label{c348-eq:v13gg-hook-ratio}
 \frac{f_{n,d}}{d^nf_{n,d-1}}
    =\frac{\prod_{j=0}^{n-1}(nd-j)}
                 {d^n\prod_{j=0}^{n-1}(d+j)}.
\end{equation}
This is an equality of positive rational numbers, so positivity
of the dimension difference is precisely
\eqref{c348-eq:v13gg-exact-threshold}.
\end{proof}

The splitting in this theorem is a splitting of a finitely
generated integral coefficient cokernel. It uses no assertion
that the multiplication image is saturated; the torsion part
may be nonzero, as the complete rank-four cubic calculation
already demonstrates.

\begin{corollary}[Independent active-owner weight families]\label{entry147}
\label{c348-cor:v13gg-all-positive-format-weights}
For every positive format, every $d\ge2$, and every coefficient
ring $A$, the degree-$d$ fibre has a split free $A$-summand of
rank at least
\begin{equation}\label{c348-eq:v13gg-all-positive-weight-count}
 \sum_{I\subseteq\{1,\ldots,n\}}
       H_{|I|,d}
       \prod_{i\in I}\binom{m_i}{d}
       \prod_{j\notin I}m_j,
\end{equation}
where the empty-set summand is defined to be zero.
\end{corollary}

\begin{proof}
Choose $d$ distinct labels at the active owners $I$ and one
label at every inactive owner. Use each active label once and
each inactive label $d$ times. Every inactive column occurs once
in each of the $d$ brackets. Putting these common labels first
forces the corresponding top rows of the complete standard
basis of shape $(d^n)$. Literal contraction identifies the entire
original target and the entire $R_1B_{d-1}$ source with the
rank-$|I|$ multilinear map of
\eqref{c348-eq:v13gg-entire-one-rainbow-map}. Its cokernel therefore
has the stated free summand. All selections give different
original column weights, and their direct sum gives the formula.
\end{proof}

\subsection{A stronger integral cubic count}

\begin{corollary}[Free cubic generators from rank six]\label{entry148}
\label{c348-cor:v13gg-refined-cubic-count}
In every format with $m_i\ge3$, the cubic fibre has a split free
summand over $\mathbb Z$, and hence over every coefficient ring,
of rank at least
\begin{equation}\label{c348-eq:v13gg-refined-cubic-bound}
 \max\{0,f_{n,3}-3^nC_n+2\cdot6^{n-1}\}
                              \prod_i\binom{m_i}{3},
 \qquad C_n=f_{n,2}.
\end{equation}
At rank six the first factor is $6,840$. In square rank six
this supplies at least $437,760,000,000$ independent free cubic
generator classes, over every coefficient ring. Combining them
with the exact quadratic contribution gives at least
$439,788,442,501$ generators of the normalization module over
every field.
\end{corollary}

\begin{proof}
Work first in one complete column weight with three distinct
labels at every owner. For each of its $3^n$ mixed anchors,
the complementary quadratic balanced component has rank $C_n$.
The complete quadratic tensor image is a primitive direct
summand of rank $2^{n-1}$, by the cycle coefficient splitting.
Choose its free complement of rank $C_n-2^{n-1}$.

Thus the complete space $R_1B_2$ is generated by the $3^n$
anchor multiples of these complements, together with the entire
cubic tensor image $R_3$. The latter has a generating set of
$6^{n-1}$ original monomials: order the three factors by their
labels at the first owner, and independently permute the three
labels at every other owner. Hence the complete multiplication
image is generated by at most
\[
        3^n(C_n-2^{n-1})+6^{n-1}
                  =3^nC_n-2\cdot6^{n-1}
\]
integer source elements. The preceding free-cokernel and
column-weight argument proves the formula. At $n=6$,
\[
 f_{6,3}=87,516,\quad 3^6C_6=96,228,\quad
                         2\cdot6^5=15,552,
\]
so the difference is $6,840$. Multiplying by $\binom63^6=20^6$
gives the stated cubic count. The exact quadratic count is
$2,028,442,500$, and the unit contributes one more generator.
\end{proof}

For arbitrary positive widths the same common-column contraction
gives a split free cubic summand of rank at least
\begin{equation}\label{c348-eq:v13gg-all-active-refined-cubic}
 \sum_{\varnothing\ne I\subseteq\{1,\ldots,n\}}
    L_{|I|}\prod_{i\in I}\binom{m_i}{3}
             \prod_{j\notin I}m_j,
 \qquad
 L_r=\max\{0,f_{r,3}-3^rC_r+2\cdot6^{r-1}\}.
\end{equation}
Indeed each active-owner weight contracts integrally to its
entire rank-$r$ multilinear cubic source, where the preceding
primitive quadratic-complement argument applies. The weights
are distinct, so the free summands add without overlap.

\endgroup

\end{document}